\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,mathrsfs,microtype,booktabs,enumitem}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{xcolor,eso-pic}
\definecolor{slatenavy}{HTML}{4A607A}
\AddToShipoutPictureBG{\AtPageLowerLeft{\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{11mm}){\color{slatenavy}\rule{1.3mm}{1.3mm}}\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{\dimexpr\paperheight-12.3mm\relax}){\color{slatenavy}\rule{1.3mm}{1.3mm}}}}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,hypertexnames=false]{hyperref}
\hypersetup{
  pdftitle={The Free-Boundary Version of Yau's (1982) Conjecture Holds with Optimal Regularity in Every Ambient Dimension at Least Three},
  pdfauthor={Dave Goel}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\makeatletter\renewcommand{\paragraph}{\@startsection{paragraph}{4}{0pt}{0.6\baselineskip}{-0.6em}{\normalfont\itshape}}\makeatother

\title[The free-boundary version of Yau's conjecture]{The Free-Boundary Version of Yau's (1982) Conjecture Holds with Optimal Regularity in Every Ambient Dimension at Least Three}
\author{Dave Goel}
\subjclass[2020]{Primary 53A10; Secondary 49Q05, 53C42, 49Q20}
\keywords{minimal hypersurfaces, free boundary, Yau's conjecture, min-max theory, volume spectrum, singular sets, stable hypersurfaces, constant mean curvature, maximum principle}

\begin{document}

\maketitle

\begin{center}
\vspace{-1.2\baselineskip}
\footnotesize $\vphantom{1}$\href{https://doi.org/10.5281/zenodo.25779235}{December 30, 2026, 05:35 UTC}\footnotemark[1] \textperiodcentered{} \href{https://mathpreprints.org/WVHGW.VGHGF}{mathpreprints.org/WVHGW.VGHGF}
\end{center}
\vspace{0.5\baselineskip}

\begin{abstract}
We prove that every compact smooth manifold with nonempty boundary, of dimension $D\ge8$ and with an arbitrary smooth Riemannian metric, contains infinitely many distinct connected free-boundary minimal hypersurfaces. Each is smoothly embedded outside a closed singular set of Hausdorff dimension at most $D-8$, discrete when $D=8$. Its regular interior has zero mean curvature, its regular boundary meets the ambient boundary orthogonally, and its regular part is locally free-boundary stable. This is the optimal regularity bound for the class under consideration. In dimensions three through seven the corresponding theorem, without singular sets, is due to Zhichao Wang. Hence the free-boundary version of Yau's conjecture holds for every smooth metric on a compact manifold with nonempty boundary in every dimension at least three, with singular sets of dimension at most $D-8$ allowed from dimension eight on. No curvature, convexity, or genericity assumption is made, and in general a hypersurface may have empty boundary. If the manifold is connected, has nonnegative Ricci curvature and has strictly mean-convex boundary, then each hypersurface meets the ambient boundary exactly in its nonempty free boundary, the closure of its regular boundary. This applies to every smooth strictly mean-convex bounded domain in $\mathbb{R}^D$. The proof is by contradiction. It follows the scheme of our earlier work on closed manifolds of dimension at least nine, which goes back to Song's cylindrical ends and counting argument, and it uses the theory of Bellettini, Li, Parise, and Sarnataro for stable free-boundary minimal hypersurfaces, whose compactness arguments we adapt to the constant-mean-curvature regimes needed here. The new ingredients include a maximum principle for two stable hypersurfaces that may both be singular at a common boundary point, a way to cut a manifold in one step along possibly singular hypersurfaces that touch its boundary, and a detailed proof of regularity and stability up to the boundary for the hypersurfaces that realize the min-max widths.\footnotemark[2]
\end{abstract}
\footnotetext[1]{\raggedright Public chronology (UTC; \href{https://mathpreprints.org/WVHGW.VGHGF}{mathpreprints.org/WVHGW.VGHGF} and \href{https://github.com/david44hello/paper_free_boundary_minimal_hypersurfaces/tree/main/timestamps}{timestamp proofs}):
\begin{itemize}[leftmargin=1.05em,topsep=0.5pt,itemsep=0.2pt,parsep=0pt]\raggedright
\item \textbf{2026-12-30, 05:35 UTC} --- v1: \href{https://doi.org/10.5281/zenodo.25779235}{doi:10.5281/zenodo.25779235} (latest \href{https://doi.org/10.5281/zenodo.25779234}{25779234}) \textperiodcentered{} \href{https://github.com/david44hello/paper_free_boundary_minimal_hypersurfaces/tree/v1}{GitHub v1}
\end{itemize}}
\footnotetext[2]{\raggedright \mathchardef\UrlBigBreakPenalty=10000 \renewcommand{\UrlFont}{\ttfamily\scriptsize}Lean source link (when available): \url{https://github.com/david44hello/paper_free_boundary_minimal_hypersurfaces/tree/main/lean}}
\setcounter{footnote}{2}

\section{Introduction}\label{intro:sec}

Yau's conjecture \cite{Yau82} asks whether every closed Riemannian
three-manifold contains infinitely many distinct closed minimal surfaces.
In the setting of compact Riemannian manifolds with nonempty boundary,
the corresponding free-boundary problem asks for infinitely many
distinct free-boundary minimal hypersurfaces, that is, hypersurfaces
of zero mean curvature meeting the ambient boundary orthogonally along
their boundaries. From ambient dimension eight onward, codimension-one
variational problems can produce minimizing cones with singularities,
such as one half of the Simons cone in $\mathbb{R}^8_+$, so the natural
formulation incorporates optimal codimension-seven regularity.

We use the following terms. An integral $n$-varifold $V$ in a compact
Riemannian manifold $(M^{n+1},\partial M,g)$ is \emph{free-boundary
stationary} if its first variation $\delta V(X)$ vanishes for every $C^1$
vector field $X$ on $M$ that is tangent to $\partial M$ along $\partial M$.
It has \emph{multiplicity one} if its integer density is one almost
everywhere with respect to its weight measure. For a closed set $S\subset M$, the
\emph{regular part} $\operatorname{reg}(S)$ is the largest relatively open
subset of $S$ that is a smoothly embedded minimal hypersurface with
boundary $\partial\operatorname{reg}(S)\subset\partial M$, meeting
$\partial M$ orthogonally along $\partial\operatorname{reg}(S)$. The
\emph{singular set} is
$\operatorname{Sing}(S)=S\setminus\operatorname{reg}(S)$, and the
\emph{free boundary} of $S$ is the closure
$\overline{\partial\operatorname{reg}(S)}$. The points of
$(S\setminus\overline{\partial\operatorname{reg}(S)})\cap\partial M$ are
called \emph{interior touching points}. For the supports in
Theorem~\ref{main}, Lemma~\ref{core:notouchsing} shows that all such points
are regular, with tangent plane $T_x\partial M$ at each such point $x$.
Finally, $S$ is \emph{locally
free-boundary stable} on $\operatorname{reg}(S)$ if every point of $S$ has
a relatively open neighborhood $W\subset M$, so small that
$\operatorname{reg}(S)\cap W$ is two-sided, such that
\[
\int_{\operatorname{reg}(S)\cap W}
\Big(|\nabla\varphi|^2-\big(|A_S|^2+\operatorname{Ric}_g(\nu,\nu)\big)\varphi^2\Big)
-\int_{\partial\operatorname{reg}(S)\cap W}\mathrm{II}_{\partial M}(\nu,\nu)\varphi^2
\ge 0
\]
for all Lipschitz functions $\varphi$ with compact support in
$\operatorname{reg}(S)\cap W$. Here $\nu$ is a unit normal of $S$, $A_S$ is
the second fundamental form of $S$, and $\mathrm{II}_{\partial M}$ is the
second fundamental form of $\partial M$ with respect to the inward unit
normal. The functions $\varphi$ need not vanish where $S$ touches
$\partial M$.

\begin{theorem}\label{main}
Let $(M^{n+1},\partial M,g)$ be a compact smooth Riemannian manifold
with nonempty boundary ($\partial M\ne\emptyset$) of ambient dimension
$D=n+1\ge 8$. There exist infinitely many distinct connected closed
supports $S\subset M$ of multiplicity-one free-boundary stationary
integral $n$-varifolds in $(M,\partial M,g)$, each smoothly embedded up
to $\partial M$ outside a closed singular set $\operatorname{Sing}(S)$
of Hausdorff dimension at most $D-8=n-7$ (discrete when $D=8$), having
zero mean curvature on its regular interior
$\operatorname{reg}(S)\setminus\partial\operatorname{reg}(S)$, meeting
$\partial M$ orthogonally along $\partial\operatorname{reg}(S)\subset\partial M$,
and locally free-boundary stable on $\operatorname{reg}(S)$ in the
sense above.
\end{theorem}

Different supports are required, so higher integer multiplicities on a
fixed stationary varifold do not count. No curvature, convexity, or
genericity assumption is imposed on the smooth metric $g$. The free
boundary of $S$ may be empty, as in Wang's low-dimensional theorem
\cite{Wan24} and in the existence theorem of Bellettini, Li, Parise, and
Sarnataro \cite[Theorem~1.8 and Remark~1.10]{BLPS26}. For the sufficiently
elongated truncated ellipsoids of \cite[Appendix~D.1]{BLPS26}, every
free-boundary minimal hypersurface realizing the first width is disjoint
from the ambient boundary. A component of $\partial M$ that is itself minimal and locally
stable is also allowed as $S$, and there are only finitely many of these.
If $M$ is connected with nonnegative Ricci curvature and strictly
mean-convex boundary, then the free boundary is never empty, and there is
no interior touching.

\begin{corollary}\label{main:nonempty}
Under the hypotheses of Theorem~\ref{main}, suppose additionally that
$(M^{n+1},\partial M,g)$ ($D=n+1\ge 8$) is connected with
$\operatorname{Ric}_g\ge 0$ on $M$ and strictly mean-convex boundary
($H_{\partial M}>0$ with respect to the inward unit normal). Then every
nonempty connected closed support $S$ with the properties listed in
Theorem~\ref{main} satisfies
$(S\setminus\overline{\partial\operatorname{reg}(S)})\cap\partial M=\emptyset$
(no interior touching with $\partial M$) and has nonempty free
boundary $\partial S:=\overline{\partial\operatorname{reg}(S)}\ne\emptyset$.
In particular, $M$ contains infinitely many such $S$.
\end{corollary}

In particular, every smooth strictly mean-convex bounded domain in
$\mathbb{R}^D$ ($D\ge 8$) contains infinitely many distinct connected
free-boundary minimal hypersurfaces of this kind that meet the boundary of
the domain exactly along their nonempty free boundary. Corollary~\ref{main:nonempty}
is proved in Section~\ref{spectrum:sec}.

\subsection*{Background and relation to prior work}
In the closed setting ($\partial M=\emptyset$), Marques and Neves
\cite{MN17} proved infinitude under positive Ricci curvature in
dimensions $3\le D\le 7$, Irie,
Marques, and Neves \cite{IMN18} proved density for generic metrics in
dimensions $3\le D\le 7$ via the Weyl law for the volume spectrum
\cite{LMN18}, Song \cite{Son23} settled Yau's conjecture for every
smooth metric in $3\le D\le 7$ using cylindrical ends attached to a
region bounded by minimal hypersurfaces, and Y.~Li \cite{Li23} proved
infinitude with optimal regularity for generic metrics in all closed
manifolds of dimension $D\ge 8$. For every smooth metric on a closed
manifold, infinitude with optimal regularity is proved in \cite{Goel8} for
$D=8$ and in \cite{Goel9} for $D\ge 9$.

In the free-boundary setting, M.~Li and Zhou \cite{LZ21b} established
free-boundary Almgren--Pitts min-max regularity in dimensions
$3\le D\le 7$; Guang, Li, Wang, and Zhou \cite{GLWZ21} proved generic
density in $3\le D\le 7$; and Wang \cite[Theorem~1.3]{Wan24} settled
free-boundary Yau infinitude for every smooth metric in $3\le D\le 7$
(producing almost properly embedded hypersurfaces) by combining Song's
cylindrical-end strategy with a three-stage cutting procedure for
hypersurfaces that touch $\partial M$ internally. Recently, Bellettini, Li, Parise, and Sarnataro \cite{BLPS26}
(building on Bellettini's interior De~Giorgi tilt-sheeting framework
\cite{Bel25})
established the free-boundary Schoen--Simon compactness and optimal
regularity theory ($\dim_{\mathcal H}(\operatorname{Sing})\le n-7$,
discrete when $n=7$) via intrinsic De~Giorgi iteration on geometrically
adapted tilt functions, deducing by reduction of \cite{LZ21b} to their
compactness theorem the existence of at least one optimally regular
free-boundary minimal hypersurface in every compact
$(M^{n+1},\partial M,g)$ of dimension $D\ge 3$
\cite[Theorem~1.8]{BLPS26}. We need in addition connectedness, scalar
stability across touching sets, discreteness of the singular set for $n=7$,
and compactness for constant mean curvature and varying metrics, and we
prove these here.

The proof follows the scheme of \cite{Goel9} for closed manifolds, which
uses the core and volume spectrum argument of Song \cite{Son23} in the form
of \cite{Goel8}. Sections~\ref{core:sec}--\ref{spectrum:sec} run parallel to
the sections of \cite{Goel9}. From there we take the finite cover defined by
the parity of crossings, the exhaustion of the core by the terminal sets of
a one-sided variational scheme, the finite warped ends together with a
change of the metric near the singular set, and the gap between consecutive
widths in terms of the areas of components of the regular part. The local
annular selection and the parity argument for one-sided components build on
\cite{Goel8,Goel9}. We also use their device of assigning disjoint height
intervals to different components in the polynomial sweepout. For
hypersurfaces that touch the boundary we start from Wang \cite{Wan24}, for
free-boundary min-max theory from Li and Zhou \cite{LZ21b}, and for stable
free-boundary compactness from \cite{BLPS26}. New in this paper is what a
curved boundary requires in the presence of singularities. These parts are
listed under \emph{New ingredients} below.

\subsection*{Idea of the proof}
We may assume that $M$ is connected. Call a set $S$ with the properties
listed in Theorem~\ref{main} a \emph{wall}, and suppose that there are only
finitely many walls. We follow the strategy that Song \cite{Son23}
introduced for closed manifolds, that Wang \cite{Wan24} adapted to manifolds
with boundary in low dimensions, and that \cite{Goel9} extended to closed
manifolds with singular walls.

\emph{A core.} We cut $M$ along disjoint walls, inside a suitable finite
cover. Among the resulting chambers whose boundary walls all locally
minimize area from the inside, we choose one of least volume, and among
these one with the most boundary walls. Call it $U$ and its boundary walls
$S_1,\dots,S_q$. They are pairwise disjoint and do not belong to $U$. Any two
walls contained in $U$ intersect. The case without boundary walls is
ruled out separately, so $q\ge1$. If $A_0$ is the largest area of a boundary
wall, then every wall in $U$ has area larger than $A_0$, where the area of a
one-sided wall is counted twice.

\emph{Widths that grow linearly.} In low dimensions one attaches a
half-infinite cylinder to $U$ along each $S_j$. Here the $S_j$ may be
singular. We therefore exhaust $U$ from the inside by regions $\Omega_c$
whose boundaries $\Gamma_c$ in $U$ have constant mean curvature $c$, where
$c\downarrow0$ through admissible values. We approximate $\Gamma_c$ from the inside by smooth
hypersurfaces and attach cylinders of length $T$ to them. Let $b_p(c)$ be the
limit of the $p$-th min-max width as the approximation improves and then
$T\to\infty$. Let $A_c$ be the largest area of a component of the regular
part of $\Gamma_c$. Then
\[
b_{p+1}(c)-b_p(c)\ge A_c,\qquad b_p(c)\le pA_c+Cp^{1/(n+1)},
\]
with $C$ independent of $p$ and $c$. Along a sequence $c\downarrow0$ the
numbers $A_c$ converge to a positive limit $A_*$, which is smaller than the
area of every wall in $U$, counted as above, and the widths $b_p(c)$ converge
to numbers $w_p$.

\emph{Walls that realize the widths.} We replace the cylinders by finite
warped ends. For the conformal metrics used in the avoidance argument, every
nonzero locally stable free-boundary minimal support satisfying the
hypotheses of Theorem~\ref{exhaustion:package}(3) in $\Omega_c$
meets $\overline{E}_0$, where $E_0$ is a fixed region containing
all walls in $U$. Together with separation from the boundary walls $S_j$ and
the estimates on the warped ends, this prevents loss of min-max
mass in the limit. It follows that each $w_p$ is a sum of areas of
disjoint walls in $U$ with positive integer multiplicities, and the
multiplicity of a one-sided wall is even. Since any two walls in $U$
intersect, only one wall $\Sigma$ occurs for each $p$, and $w_p$ is an integer
multiple of the area of $\Sigma$, or of twice this area if $\Sigma$ is
one-sided.

\emph{Counting.} Hence the numbers $w_p/A_*$ lie in finitely many arithmetic
progressions $\alpha_i\mathbb N$ with $\alpha_i>1$. They increase by at least
$1$ at each step, and $w_p/(pA_*)\to1$. This is impossible: the finitely many
progressions leave common gaps longer than $1$, these gaps recur with
positive frequency, and so $w_p/A_*\ge(1+\delta)p$ for some $\delta>0$ and all
large $p$.

\subsection*{New ingredients}
Four new geometric and analytic issues arise from the combination of
arbitrary curved boundaries and higher-dimensional singularities. The
notation is that of the sections named in each item.
\begin{enumerate}
\item \emph{Free-boundary singular maximum principle
(Theorem~\ref{core:maxp}).} Distinct walls and one-sided barriers can
meet at boundary singular points $\operatorname{Sing}\cap\partial M$,
where neither interior singular maximum principles \cite{Ilm96,Wic14}
nor free-boundary maximum principles requiring at least one smooth barrier \cite{LZ21a,Wan24} apply.
Combining \cite{BLPS26}, Euclidean half-space reflection of tangent
cones \cite[Lemma~2.2]{LZ21b} with a spherical-link Frankel slab
argument in $S^n$, quantitative
regularity scales with adapted boundary-preserving graphs, an exact
mean-value linear elliptic equation, and a radial ODE on the symmetric
half-link, we give a direct proof of the free-boundary singular
maximum principle both for $H=0$ and for strict one-sided forcing
$H^{\mathrm{out}}=c'>b$ against either a constant-mean-curvature
comparison hypersurface ($|H|=b$ with bounded first variation) or a
minimal hypersurface in a conformal metric $e^{2f}g$
($n|\nabla^g f|_g\le b$).
\item \emph{Touching sets, extended-manifold perimeter, and the
crossing-parity core (Section~\ref{core:sec}).} Without boundary
convexity, walls can touch $\partial M$ internally, even on sets of
positive $n$-measure. Using embedded boundary-parallel sheeting
\cite[Theorem~1.12(ii)]{BLPS26}, we rule out interior touching
singularities. A \emph{pinched-side instability lemma}
(Lemma~\ref{core:pinched}) paired with an \emph{extended-manifold
perimeter} (charging exact unit area across proper walls in an ambient
extension and zero on zero-density pinched touching sets) shows that the boundary
walls of the core are proper on the side of the core. In place of the
three-stage cutting of \cite{Wan24} we choose a chamber of least volume
once.
\item \emph{Constant-mean-curvature compactness
and parity-cover avoidance (Section~\ref{exhaustion:sec}).} In the
one-sided Almgren--Taylor--Wang exhaustion, we extend the intrinsic
tilt-sheeting framework of \cite{BLPS26} to constant mean curvature
$H=c$ via a self-contained Kato/Caccioppoli cancellation and direct
varying-metric and mixed $(n-1)$-stratum slicing proofs, eliminate
boundary-parallel mass on $\partial_0 U$ off a countable exceptional
set via Stampacchia's lemma, and avoid the distance function used in \cite{Goel9}, whose Laplacian need
not have the required upper bound near a concave part of the boundary, by a
\emph{parity-cover avoidance theorem} that needs no condition on the boundary
curvature, using a small conformal shift
$g^{(c)}=e^{-2\alpha_c\phi_\partial}g$, an exact Fermi-coordinate
orthogonal lens calibration, a compact inner continuity level, and a
step-size induction for the discrete flow.
\item \emph{Two-stage free-boundary warped ends and annular regularity
(Sections~\ref{collar:sec}--\ref{spectrum:sec}).} We cover the singular
and high-curvature locus of $\Gamma_c$ by Fermi and interior balls,
adapt the finite warped ends of \cite{Goel9} to the free boundary
using a two-stage transition, a boundary-preserving flow $F_{Z_i}$
inspired by \cite[Section~4]{BLPS26}, and convex corner rounding,
establish free-boundary annular
almost-minimizing regularity (with full scalar stability inherited from
properly embedded perimeter-minimizing replacements), separate walls using vector fields
tangent only along $\overline{\partial_0 U}$, prove even multiplicity
of one-sided components across touching sets, and conclude via the
bound of \cite{LMN18} for the growth of the widths and Song's counting argument
\cite{Son23}.
\end{enumerate}

\section{Free-boundary singular maximum principle and the crossing-parity core}\label{core:sec}

Since a nonempty compact smooth manifold with nonempty boundary has
finitely many connected components, at least one of which has nonempty
boundary, we replace $M$ by such a connected component and assume
throughout Sections~\ref{core:sec}--\ref{spectrum:sec} that
$(M^{n+1},\partial M,g)$ is a connected compact smooth Riemannian
manifold with nonempty boundary $\partial M\ne\emptyset$ and $n\ge 7$
($D=n+1\ge 8$). By \cite[Remark~2.1]{BLPS26} (which realizes $(M,\partial M,g)$
as a closed subset of a smooth ambient manifold with an extended metric),
attaching an exterior collar to $\partial M$, doubling the resulting
enlarged compact manifold-with-boundary to obtain a smooth closed manifold
$\widehat M$, and extending the positive-definite metric via a partition
of unity away from $M$, we fix a smooth isometric embedding of
$(M,\partial M,g)$ as a compact domain with smooth boundary in a closed
smooth Riemannian manifold $(\widehat M,g)$ of the same dimension. All areas below are $n$-dimensional Hausdorff
measures $\mathcal H^n$. Denote by $\mathbf n=n_{\partial M}$ the
inward unit normal of $\partial M$, by
$\mathrm{II}_{\partial M}(Y,Z)=g(\nabla_Y Z,\mathbf n)$ its scalar
second fundamental form, and by $\mathfrak X^{\mathrm{tan}}(M)$ the
space of $C^1$ vector fields on $M$ tangent to $\partial M$ along
$\partial M$.

A \emph{wall} in $(M,\partial M,g)$ is a connected closed support
$S\subset M$ of a multiplicity-one free-boundary stationary integral
$n$-varifold $|S|$ ($\delta|S|(X)=0$ for all
$X\in\mathfrak X^{\mathrm{tan}}(M)$) such that, letting
$\operatorname{reg}(S)\subset S$ be the maximal relatively open subset
on which $S$ is a smoothly embedded $n$-dimensional hypersurface with
boundary $\partial\operatorname{reg}(S)\subset\partial M$ satisfying
zero mean curvature on
$\operatorname{reg}_i(S):=\operatorname{reg}(S)\setminus\partial\operatorname{reg}(S)$
and orthogonal contact with $\partial M$ along
$\operatorname{reg}_b(S):=\partial\operatorname{reg}(S)$ (following
\cite[Definition~2.2 and Remark~2.8]{BLPS26}), and setting
$\operatorname{Sing}(S):=S\setminus\operatorname{reg}(S)$:
\begin{enumerate}
\item[(W1)] $\dim_{\mathcal H}(\operatorname{Sing}(S))\le n-7$
(discrete when $n=7$), $H_S\equiv 0$ on $\operatorname{reg}_i(S)$
(including any interior touching points
$\operatorname{reg}_i(S)\cap\partial M$), and $\operatorname{reg}(S)$
meets $\partial M$ orthogonally along $\operatorname{reg}_b(S)$;
\item[(W2)] $S$ is \emph{locally free-boundary stable}: every point
$x\in S$ admits a relatively open neighborhood $W_x\subset M$ on which
$\operatorname{reg}(S)\cap W_x$ (or its unit normal double cover
in $W_x$) satisfies the full scalar stability inequality
\begin{equation}\label{core:stab}
\begin{aligned}
\int_{\operatorname{reg}(S)\cap W_x}
\Big(|\nabla\varphi|^2-\big(|A_S|^2+{}&\operatorname{Ric}_g(\nu,\nu)\big)\varphi^2\Big)\\
&-\int_{\operatorname{reg}_b(S)\cap W_x}\mathrm{II}_{\partial M}(\nu,\nu)\varphi^2
\ge 0
\end{aligned}
\end{equation}
for all $\varphi\in C_c^{0,1}(\operatorname{reg}(S)\cap W_x)$ (with no
vanishing requirement on $\operatorname{reg}_i(S)\cap\partial M$; cf.\ \cite[Theorem~1.1(iv), Question~1.20, Definition~2.12, eqs.~(1.1) and~(2.1), and Remark~2.3]{BLPS26}).
\end{enumerate}
We emphasize that condition~(W1) explicitly excludes non-minimal
components of $\partial M$ (which are tangentially stationary without
being minimal; cf.\ \cite[Remark~C.1]{BLPS26}). A connected component
$\Gamma_0$ of $\partial M$ with identically vanishing mean curvature
($H_{\Gamma_0}\equiv 0$) and local scalar stability is a wall with
$\operatorname{reg}_b(\Gamma_0)=\emptyset$. Define the \emph{interior
touching set} of a wall $S$ by
\[
\operatorname{Touch}(S):=\big(S\setminus\overline{\operatorname{reg}_b(S)}\big)\cap\partial M.
\]
Sidedness of a wall refers to the normal line bundle of
$\operatorname{reg}(S)$. Throughout, the normal double cover parametrizes
the two choices of a unit normal at each regular point. The ambient
manifold need not be orientable.

In the core optimization (Proposition~\ref{core:package}) and the
subsequent contradiction argument of Sections~\ref{exhaustion:sec}--\ref{spectrum:sec},
we assume for contradiction that the family of walls in
$(M,\partial M,g)$ is finite; by contrast, the local and general results
Theorem~\ref{core:maxp}, Lemmas~\ref{core:notouchsing}--\ref{core:separation},
the varying-metric CMC compactness theorem (Theorem~\ref{exhaustion:blps_c}),
the curved-metric $\Lambda$-minimizer regularity subsection and
Lemma~\ref{exhaustion:calib} in Section~\ref{exhaustion:sec}, and the
smooth-domain min-max selection and free-boundary annular regularity
results (Lemmas~\ref{collar:selection} and~\ref{collar:interior}) in
Section~\ref{collar:sec} are completely unconditional and do not invoke
this finiteness hypothesis or the core construction of
Proposition~\ref{core:package} (in particular, Lemma~\ref{core:notouchsing}
applies unconditionally in the proof of Corollary~\ref{main:nonempty},
Theorem~\ref{exhaustion:blps_c} applies without circularity in
Theorem~\ref{core:maxp} and Lemma~\ref{core:separation}, and
Lemmas~\ref{collar:selection}--\ref{collar:interior} apply without
circularity in the $q=0$ exclusion of Proposition~\ref{core:package}). We write
$|S|:=\mathcal H^n(S)$ for the area of a wall and $P(E;W)$ for the
relative perimeter of a Caccioppoli set $E$ inside a relatively open
subset $W$ of a manifold-with-boundary (charging zero cost along its
free boundary). For $c\ge 0$, we say a regular hypersurface $\Gamma$
bounding a phase $\Omega$ has \emph{outward mean curvature}
$H^{\mathrm{out}}_\Gamma=c$ when its geometric mean curvature vector on
$\operatorname{reg}_i(\Gamma)$ satisfies $\vec H_\Gamma=c\,\nu_{\mathrm{out}}$,
so that $\delta|\Gamma|(X)=-c\int_\Omega\operatorname{div}_g X$ for all
$X\in\mathfrak X^{\mathrm{tan}}$ supported away from
$\partial W\setminus\partial M$ (with orthogonal contact along
$\operatorname{reg}_b(\Gamma)$).

\subsection{Free-boundary singular maximum principle}\label{core:maxp:subsec}

We first establish the singular maximum principle up to $\partial M$
for locally free-boundary stable hypersurfaces of optimal regularity,
covering both minimal--minimal disjointness and strict mean-curvature
separation. For $c'>0$ and a relatively open subset
$U\subset(M^{n+1},\partial M,g)$, we call a relatively open
finite-perimeter subset $F_1\subset U$ a \emph{local inward
$\mathcal F_{c'}$-minimizer in $U$} if for every relatively compact open
subset $D\Subset U$ and every finite-perimeter competitor $G\subset F_1$
with $\operatorname{spt}(\mathbf 1_{F_1\setminus G})\Subset D$, one has
\[
P_g(F_1;D)+c'|F_1\setminus G|_g \le P_g(G;D),
\]
where $P_g(\cdot;D) := |D\mathbf 1_\cdot|_g(D\cap M^\circ)$
is the relative perimeter in $(M,\partial M,g)$ (equivalently,
$P_g(F_1;D)+c'|F_1\cap D|_g \le P_g(G;D)+c'|G\cap D|_g$, matching
$\mathcal F_{c'}(E)=P+c'|E|_g$ in Section~\ref{exhaustion:sec};
when $F_1=\widetilde F\cap U$ is the restriction of a globally defined
finite-perimeter phase $\widetilde F$, this simply means inward
$\mathcal F_{c'}$-minimality against deletions compactly supported in $U$).

\begin{theorem}[Free-boundary singular maximum principle]\label{core:maxp}
Let $U\subset(M^{n+1},\partial M,g)$ ($n\ge 7$) be relatively open, and
let $S_1,S_2\subset U$ be relatively closed supports of
multiplicity-one integral $n$-varifolds $V_1=|S_1|_g$ and
$V_2=|S_2|_g$ (with $V_{2,f}:=|S_2|_{e^{2f}g}$ denoting the conformally
induced $e^{2f}g$-area varifold in part~(b)(ii)) with
locally finite mass in $U$, each smoothly embedded up to $\partial M$
outside its genuine closed singular set $\operatorname{Sing}(S_i)$ with
$\dim_{\mathcal H}(\operatorname{Sing}(S_i))\le n-7$, and both
satisfying the local scalar free-boundary stability inequality
\eqref{core:stab} on $\operatorname{reg}(S_i)$ (with respect to the
ambient metric $g$, or $e^{2f}g$ for $S_2$ in part~(b)(ii)).
\begin{enumerate}
\item[(a)] \emph{(Minimal--minimal case.)} Suppose both $V_1$ and $V_2$
are free-boundary stationary in $U$ and satisfy~(W1) (genuine geometric
$H_{S_i}\equiv 0$ on $\operatorname{reg}_i(S_i)$, including any
touching sheets, and orthogonal contact along $\operatorname{reg}_b(S_i)$).
If $\operatorname{reg}(S_1)\cap\operatorname{reg}(S_2)=\emptyset$, then
$S_1\cap S_2=\emptyset$.
\item[(b)] \emph{(Strict forcing case.)} Suppose
$F_1\subset U$ is a finite-perimeter local inward $\mathcal F_{c'}$-minimizer
in $U$ ($c'>0$) taken in its \emph{canonical relatively open representative}
\[
F_1 = U\setminus\operatorname{spt}\bigl(\mathbf 1_{U\setminus F_1}\,d\operatorname{vol}_g\bigr)
\]
(so every relatively open ball or Fermi half-ball in $U$ on which $F_1$
has full measure lies pointwise in $F_1$, including its $\partial M$
boundary points, and $\partial_U F_1 = S_1$ in the relative topology of
$U$), with relative reduced-boundary support
$S_1=\overline{\partial F_1\cap(U\setminus\partial M)}\cap U=\operatorname{spt}\bigl(|D\mathbf 1_{F_1}|_g\llcorner(U\setminus\partial M)\bigr)\cap U$,
phase switching across every regular sheet of $S_1$, genuine geometric
$H^{\mathrm{out}}_{S_1}=c'$ on $\operatorname{reg}_i(S_1)$, and
orthogonal contact along $\operatorname{reg}_b(S_1)$; and suppose
$S_2\subset U\setminus F_1$ is disjoint from $F_1$ and satisfies either:
(i) genuine geometric constant mean curvature $|H_{S_2}|_g=b\in[0,c')$
on $\operatorname{reg}_i(S_2)$ with orthogonal contact along
$\operatorname{reg}_b(S_2)$ and the global constant-$b$
tangential first-variation bound $|\delta_g V_2(X)|\le b\int|X|\,d\|V_2\|$ for all $X\in C_c^1(U,TM)$ tangent to $\partial M$, or (ii) $V_{2,f}=|S_2|_{e^{2f}g}$ is free-boundary
stationary in a smooth conformal metric $e^{2f}g$ on $U$ satisfying
genuine geometric $H_{S_2,e^{2f}g}\equiv 0$ on $\operatorname{reg}_i(S_2)$,
orthogonal contact along $\operatorname{reg}_b(S_2)$, and
$n|\nabla f|_g\le b<c'$ on $U$ (which automatically implies the same constant-$b$ tangential first-variation bound for $V_2$ via Step~0 of Theorem~\ref{exhaustion:blps_c}). Then $S_1\cap S_2=\emptyset$.
\end{enumerate}
\end{theorem}

\begin{proof}
Suppose for contradiction that $K:=S_1\cap S_2\ne\emptyset$, and fix
$p\in K$.

\emph{Step 1: Regular--regular contact and local two-sidedness.}
In part~(a), $\operatorname{reg}(S_1)\cap\operatorname{reg}(S_2)=\emptyset$
by hypothesis. In part~(b), suppose $p\in\operatorname{reg}(S_1)\cap\operatorname{reg}(S_2)$.
Since $S_2\subset U\setminus F_1$, near $p$ the smooth sheet $S_2$ lies
on the outward side of $F_1$, while
$H^{\mathrm{out}}_{S_1}=c'>b\ge|H_{S_2}|_g$ (for either orientation of
$S_2$). If $p\in U\setminus\partial M$, the smooth interior Hopf
maximum principle gives a contradiction. If $p\in\operatorname{reg}_b(S_1)\cap\operatorname{reg}_b(S_2)$,
both sheets meet $\partial M$ orthogonally, and the smooth
free-boundary Hopf boundary-point lemma gives a contradiction. One
sheet cannot be smooth interior-touching at $p$ while the other is
smooth boundary-orthogonal: if $p\in\operatorname{reg}_b(S_1)$, then by
phase switching across $\operatorname{reg}_b(S_1)$ and the canonical
relatively open representative property
$F_1=U\setminus\operatorname{spt}(\mathbf 1_{U\setminus F_1}\,d\operatorname{vol}_g)$,
$F_1$ contains pointwise a full relative Fermi half-ball of $M$ centered
on $\partial M$ near $p$ on its occupied side (including its boundary
points on $\partial M$), into which a tangent sheet
$S_2=\{t=u(y)\ge 0\}$ would enter, contradicting
$S_2\subset U\setminus F_1$; conversely, if
$p\in\operatorname{reg}_i(S_1)\cap\partial M$, then $F_1$ cannot occupy
the pinched side $\{0<t<u(y)\}$ (by the local lower volume density bound
$|F_1\cap B^+_s(p)|\ge c_0 s^{n+1}$ of an inward $\mathcal F_{c'}$-minimizer,
obtained directly by deleting $F_1\cap B^+_s(p)$ and applying the
local ambient isoperimetric inequality to the even reflection of the
truncated phase $F_1\cap B^+_s(p)$ in a Fermi chart as in
Lemma~\ref{core:pinched}(b) below, versus
$|(\{0<t<u(y)\})\cap B^+_s(p)|=O(s^{n+2})$), so
$F_1=\{t>u(y)\}$ near $p$ and $S_2\subset\{0\le t\le u(y)\}$ cannot
meet $\partial M$ orthogonally at $p$. Finally, if both sheets are
smooth interior-touching at $p$, both are smooth hypersurfaces without
boundary in the ambient extension $\widehat M$ near $p$ with genuine
geometric mean curvatures $H^{\mathrm{out}}_{S_1}=c'>b\ge|H_{S_2}|_g$,
contradicting the smooth interior Hopf maximum principle in
$\widehat M$. Hence $\operatorname{reg}(S_1)\cap\operatorname{reg}(S_2)=\emptyset$
in both parts~(a) and~(b).

We note that on any contractible small geodesic ball or Fermi half-ball
$B^+_r(x)\Subset U$, each $\operatorname{reg}(S_i)\cap B^+_r(x)$
($i\in\{1,2\}$) is automatically \emph{two-sided}, including across any
interior touching points. Indeed, any closed loop
$\gamma\subset\operatorname{reg}(S_i)\cap B^+_r(x)$ is homotopic inside
$\operatorname{reg}(S_i)\cap B^+_r(x)$ to a loop in
$\operatorname{reg}_i(S_i)\cap B^+_r(x)$ (retracting slightly inward
off $\operatorname{reg}_b(S_i)$). Take a smooth representative there and pull the
hypersurface normal line bundle back to the parameter circle. On the
closed set of parameters at ambient boundary contacts the inward normal
of $\partial M$ is a unit section of this line bundle. It extends
smoothly near that set by orthogonal projection of the inward Fermi
field onto the normal line. Extend this section over the circle with a
cutoff, then perturb away from the contact set to be transverse to zero.
Exponentiating a small positive multiple of the section along the loop
gives a closed curve $\tilde\gamma$ in the interior of the ball, avoiding
$\operatorname{Sing}(S_i)$. Indeed the push points strictly inward near
the contact set, and the rest of the compact loop has positive boundary
clearance. By the tubular neighborhood theorem on a compact regular
patch containing the loop, the crossings of $S_i$ are exactly the
simple zeros of the section. Their parity equals the normal orientation
character of $\gamma$, since each zero changes the sign in a local frame.

The interior of the ball is contractible. Fill $\tilde\gamma$ there by
a smooth disk map and perturb its interior, fixing the boundary, to
miss $\operatorname{Sing}(S_i)$ and meet $\operatorname{reg}(S_i)$
transversely. For avoidance one can perturb by a small translation in
ball coordinates times a cutoff equal to one off a boundary collar
already disjoint from the singular set. The bad translations on the
inner disk lie in the image of the product of the singular set and the
disk under subtraction of the disk map, of Hausdorff dimension at most
$n-7+2<n+1$. A further small transverse perturbation preserves avoidance.
The preimage of the regular sheet is a compact one-manifold with
boundary the crossing parameters. Their number is even, proving
two-sidedness.
Thus the local varying-metric compactness
Theorem~\ref{exhaustion:blps_c}(1) below (extending
\cite[Theorem~1.1]{BLPS26} locally and to varying metrics with
vanishing limiting mean curvature) applies locally to all rescaled
blow-ups of $S_1$ and $S_2$ (whose rescaled mean curvatures tend to
$0$).

If $p\in K\setminus\partial M$, the interior singular maximum principle
\cite{Ilm96,Wic14} immediately yields a contradiction in part~(a), and
Steps~2--4 below apply verbatim without reflection in an interior ball
$B_r(p)\Subset U\setminus\partial M$ in part~(b). Henceforth assume
$p\in K\cap\partial M$ and work in Fermi coordinates
$(y,t)\in B^n_r(0)\times[0,r)$ centered at $p$ with $g=dt^2+h_t(y)$.

\emph{Step 2: Coincidence, connectedness, and non-flatness of tangent cones.}
Take any sequence of scales $r_j\downarrow 0$ and rescale $(M,g)$
around $p$ in Fermi coordinates by $r_j^{-1}$, so the rescaled ambient
metrics converge smoothly to Euclidean half-space
$(\mathbb{R}^{n+1}_+,g_{\mathrm{Euc}})$ and the rescaled mean
curvatures tend to $0$ ($c' r_j\to 0$, $b r_j\to 0$). In part~(b)(ii),
we first replace $f$ locally by the constant-shifted conformal factor
$\tilde f:=f-f(p)$ (so $\tilde f(p)=0$, preserving minimality, scalar
stability, the gradient bound $n|\nabla^g\tilde f|_g\le b$, and all
supports). Explicitly distinguishing the conformally induced
$e^{2\tilde f}g$-area integral varifold $V_{2,\tilde f}$ (which is
free-boundary stationary in $e^{2\tilde f}g$) from the $g$-area
varifold $V_2=|S_2|_g$, their weight measures satisfy
$d\|V_{2,\tilde f}\|=e^{n\tilde f}\,d\|V_2\|$. Since
$\tilde f(p)=0$, we have $e^{n\tilde f(x)}=1+O(\operatorname{dist}_g(x,p))$
and the rescalings of $e^{2\tilde f}g$ around $p$ converge smoothly to
unit-normalized Euclidean half-space
$(\mathbb{R}^{n+1}_+,g_{\mathrm{Euc}})$; hence the rescalings
$r_j^{-1}V_{2,\tilde f}$ and $r_j^{-1}V_2$ share the exact same
Euclidean tangent cone $\mathbf C_2$ with identical multiplicities and
densities. Before invoking Theorem~\ref{exhaustion:blps_c}(1), we verify
the uniform rescaled mass bounds, finite densities at $p$, and stability
exhaustion: for $V_1$ in part~(b), Step~0 of Theorem~\ref{exhaustion:blps_c}
(which uses only locally finite mass, $|\vec H_{S_1}|_g=c'$ on
$\operatorname{reg}_i(S_1)$, and $\mathcal H^{n-2}(\operatorname{Sing} S_1)=0$,
without circularity) extends the global constant-$c'$ tangential
first-variation bound across $\operatorname{Sing}(S_1)$.
Inward $\mathcal F_{c'}$-minimality also gives
$P_g(F_1;B^+_r(p))\le Cr^n$, but this relative perimeter bound alone
does not control mass on $\partial M$. For the full varifold mass we
use the first-variation bound and monotonicity. In detail, bounded-$H$
(or conformal) free-boundary monotonicity (Steps~4--5 of
Theorem~\ref{exhaustion:blps_c} and \cite[Lemma~3.14 and Proposition~3.17]{LPS26}) yields
uniform rescaled mass bounds
$\sup_{0<r\le r_0}r^{-n}\|V_i\|(B^+_r(p))<\infty$, finite densities
$\Theta^n(\|V_i\|,p)<\infty$ for $i=1,2$ in all cases, and full
tangent-varifold conicality of every blow-up limit. Moreover, letting $W_p\subset U$ be a common local
stability neighborhood of $p$ for $S_1$ and $S_2$, the scalar stability
inequality~\eqref{core:stab} holds globally on exhausting half-balls
$B^+_R(0)\Subset r_j^{-1}W_p$ for large $j$. By local two-sidedness
(Step~1) and the local varying-metric compactness
Theorem~\ref{exhaustion:blps_c}(1) below (applied with $a_j\to 0$ on
exhausting half-balls $B^+_R(0)$ via diagonal extraction), passing to
a subsequence, $r_j^{-1}V_1\to\mathbf C_1$ and $r_j^{-1}V_2\to\mathbf C_2$
in the varifold sense and locally smoothly as ordered $C^{2,\alpha}$
graphs away from their singular sets, where $\mathbf C_1,\mathbf C_2$
are free-boundary stationary, scalar-stable integral $n$-cones in
$\mathbb{R}^{n+1}_+=\{x_{n+1}\ge 0\}$ satisfying~(W1)--(W2) with
$\dim_{\mathcal H}(\operatorname{Sing}(\mathbf C_i))\le n-7$. Let
$C_i:=\operatorname{spt}\|\mathbf C_i\|$. Notice that at this stage we
allow $\mathbf C_1,\mathbf C_2$ to be flat or boundary-parallel.

We first isolate the individual smooth CMC sheets of $r_j^{-1}S_i$ over
any connected compact smooth subdomain $K\Subset\operatorname{reg}(C_i)\setminus\{0\}$
(choosing a slightly larger connected smooth open domain
$K'\Subset\operatorname{reg}(C_i)\setminus\{0\}$ with $K\Subset K'$,
or taking a closed ball/half-ball $\overline{B^+_R(0)}\Subset B^+_{2R}(0)$
when $C_i$ is flat): by Theorem~\ref{exhaustion:blps_c}(1) (which handles
all varying-metric rescalings, including $a_j=0$), for large $j$ the rescaled
hypersurface $r_j^{-1}S_i$ over $K'$ decomposes into $m_i$ ordered
$C^{1,\alpha}$ graphs $v_{j,1}\le\dots\le v_{j,m_i}$ converging in
$C^{1,\alpha}_{\mathrm{loc}}(K')$ to $0$ and smoothly away from the
projection $\pi(\operatorname{Sing}(r_j^{-1}S_i))$. Since $K'$ is a
connected smooth $n$-manifold (with boundary along $\{x_{n+1}=0\}$) and
$\dim_{\mathcal H}(\operatorname{Sing}(S_i))\le n-7$, the complement
$K'\setminus\pi(\operatorname{Sing}(r_j^{-1}S_i))$ is connected and
$\mathcal H^{n-2}(\pi(\operatorname{Sing}(r_j^{-1}S_i)))=0$ (zero
$2$-capacity). Hence on $K'\setminus\pi(\operatorname{Sing}(r_j^{-1}S_i))$,
each individual ordered sheet $v_{j,\beta}$ has a \emph{constant}
geometric mean-curvature sign $\sigma_{j,\beta}\in\{\pm b_i r_j\}$
(or exact $H_{e^{2f}g}=0$ in~(b)(ii)). In the boundary-orthogonal case
the sheet meets $\partial M_j$ orthogonally over
$(K'\cap\partial M_j)\setminus\pi(\operatorname{Sing}(r_j^{-1}S_i))$.
Testing the divergence-form minimal/CMC graph equation against
$2$-capacity cutoffs $\chi_\varepsilon\to 1$ in $W^{1,2}(K')$ shows that
each $v_{j,\beta}\in C^{1,\alpha}_{\mathrm{loc}}(K')$ solves the smooth
divergence-form CMC equation weakly across all of $K'$ (in the
boundary-parallel case $K'$ is an open domain in $\partial M_j$ with no
lateral boundary condition, whereas in the boundary-orthogonal case
$v_{j,\beta}$ satisfies the natural zero-flux oblique conormal boundary
condition along $K'\cap\partial M_j$, reducing to homogeneous Neumann
in Fermi coordinates), and hence by interior and oblique Schauder
bootstrapping each individual ordered sheet $v_{j,\beta}$ is a
\emph{smooth $C^\infty$ classical CMC graph} on $K'$ (and in particular
on $K\Subset K'$, even if two oppositely oriented CMC sheets of $S_2$
touch at a singular point of $S_2$), with $\|v_{j,\beta}\|_{C^4(K)}\to 0$.

We next rule out any reducible mixed boundary-parallel cone before
connectedness of $\operatorname{reg}(C_i)\setminus\{0\}$ is known: for
each $i\in\{1,2\}$, if $\operatorname{reg}_i(C_i)\cap\{x_{n+1}=0\}\ne\emptyset$
then $C_i=\{x_{n+1}=0\}$. Indeed, if
$\operatorname{reg}_i(C_i)\cap\{x_{n+1}=0\}\ne\emptyset$, then by the
smooth Hopf maximum principle against $\{x_{n+1}=0\}$ (using~(W1) on
$\operatorname{reg}_i(C_i)$) and connectedness of
$\{x_{n+1}=0\}\setminus\operatorname{Sing}(C_i)$ (since
$\dim_{\mathcal H}(\operatorname{Sing}(C_i))\le n-7$), the entire open
set $\{x_{n+1}=0\}\setminus\operatorname{Sing}(C_i)$ lies in
$\operatorname{reg}_i(C_i)$ with a constant positive integer
multiplicity $m_0\ge 1$ in $\mathbf C_i$ (and in a small ball around
each point of $\{x_{n+1}=0\}\setminus\operatorname{Sing}(C_i)$,
$\mathbf C_i$ coincides with $m_0|\{x_{n+1}=0\}|$). Consequently
$\operatorname{reg}_b(C_i)=\emptyset$ (any point of
$\operatorname{reg}_b(C_i)\subset\{x_{n+1}=0\}$ would meet
$\{x_{n+1}=0\}\subset C_i$ orthogonally, hence belong to
$\operatorname{Sing}(C_i)$), and the nonnegative residual integral cone
$\mathbf R:=\mathbf C_i-m_0|\{x_{n+1}=0\}|$ is free-boundary stationary
in $\mathbb R^{n+1}_+$ with
$\operatorname{spt}\|\mathbf R\|\cap\{x_{n+1}=0\}\subset\operatorname{Sing}(C_i)$
($\mathcal H^{n-2}$-measure $0$). If $\mathbf R\ne 0$, then
$0\in\operatorname{spt}\|\mathbf R\|$ by conicality, and
\cite[Proposition~B.5]{BLPS26} makes $\mathbf R$ interior-stationary in
all of $\mathbb R^{n+1}$ while supported in $\{x_{n+1}\ge 0\}$, so
\cite{SW89} forces $\{x_{n+1}=0\}\subset\operatorname{spt}\|\mathbf R\|$,
contradicting
$\operatorname{spt}\|\mathbf R\|\cap\{x_{n+1}=0\}\subset\operatorname{Sing}(C_i)$.
Thus $\mathbf R=0$ and $C_i=\{x_{n+1}=0\}$.

Now handle the boundary-parallel case: suppose $C_1=\{x_{n+1}=0\}$
(or $C_2=\{x_{n+1}=0\}$). We claim the other cone must also be
$\{x_{n+1}=0\}$. Indeed, if $C_i=\{x_{n+1}=0\}$ and the other cone
$C_{3-i}\ne\{x_{n+1}=0\}$, then by the dichotomy just proved
$\operatorname{reg}_i(C_{3-i})\cap\{x_{n+1}=0\}=\emptyset$, so
necessarily $\operatorname{reg}_b(C_{3-i})\ne\emptyset$: otherwise
$C_{3-i}\cap\{x_{n+1}=0\}\subset\operatorname{Sing}(C_{3-i})$ would have
$\mathcal H^{n-2}$-measure $0$, so \cite[Proposition~B.5]{BLPS26} would
make $\mathbf C_{3-i}$ interior-stationary in all of $\mathbb{R}^{n+1}$
while supported in $\{x_{n+1}\ge 0\}$ with $0\in C_{3-i}$, forcing
$\{x_{n+1}=0\}\subset C_{3-i}$ by \cite{SW89}, a contradiction. Picking any point
$q\in\operatorname{reg}_b(C_{3-i})\setminus\{0\}\subset\{x_{n+1}=0\}$,
the smooth vertical-tangent sheets of $r_j^{-1}S_{3-i}$ near $q$ meet
$\partial M_j$ orthogonally, whereas $r_j^{-1}S_i$ consists of nearly
horizontal smooth graphs $t=v_{j,\beta}(y)\ge 0$ over a ball
$B^n_\sigma(q)\subset\partial M_j$ with $\|v_{j,\beta}\|_{C^1}\to 0$.
In both parts~(a) and~(b), for large $j$ a smooth vertical sheet of
$r_j^{-1}S_{3-i}$ crosses a smooth horizontal sheet of $r_j^{-1}S_i$
transversely along an $(n-1)$-dimensional submanifold (or meets it
along $\partial M_j$ if $v_{j,\beta}\equiv 0$), which cannot be
contained in the codimension-$\ge 7$ set
$\operatorname{Sing}(S_1)\cup\operatorname{Sing}(S_2)$: this produces a
point of $\operatorname{reg}(S_1)\cap\operatorname{reg}(S_2)$,
contradicting Step~1 (and in part~(b), by phase switching and the
canonical relatively open representative property of $F_1$, forcing a
smooth sheet of $r_j^{-1}S_2$ to cross a regular sheet of $r_j^{-1}S_1$
into $r_j^{-1}F_1$---including along $\partial M_j$ if $v_{j,\beta}\equiv 0$---contradicting
$S_2\subset U\setminus F_1$).
Thus if either $C_1$ or $C_2$ is $\{x_{n+1}=0\}$, then
$C_1=C_2=\{x_{n+1}=0\}$.

Now suppose neither $C_1$ nor $C_2$ is $\{x_{n+1}=0\}$. By the
dichotomy proved above,
$\operatorname{reg}_i(C_i)\cap\{x_{n+1}=0\}=\emptyset$ for $i=1,2$.
By the reflection principle \cite[Lemma~2.2]{LZ21b} (see also
\cite[Lemma~C.2]{BLPS26}), the doubled cones
$\widetilde{\mathbf C}_i:=\mathbf C_i+\theta_\#\mathbf C_i$ (where
$\theta$ reflects across $\{x_{n+1}=0\}$) are stationary integral
$n$-cones in $\mathbb{R}^{n+1}$. Because $\operatorname{reg}_b(C_i)$
meets $\{x_{n+1}=0\}$ orthogonally, even Schwarz reflection across
$\{x_{n+1}=0\}$ for the minimal surface equation with homogeneous
Neumann condition preserves smoothness across $\operatorname{reg}_b(C_i)$,
so $\widetilde C_i:=\operatorname{spt}\|\widetilde{\mathbf C}_i\|$ has
$\operatorname{Sing}(\widetilde C_i)=\operatorname{Sing}(C_i)\cup\theta(\operatorname{Sing}(C_i))$
of Hausdorff dimension $\le n-7$, and its link
$\Sigma_i:=\widetilde C_i\cap S^n\subset S^n$ is a compact minimal
hypersurface in the round unit sphere $S^n$ with
$\dim_{\mathcal H}(\operatorname{Sing}(\Sigma_i))\le n-8$.

We verify that $\operatorname{reg}(\Sigma_1)$ and $\operatorname{reg}(\Sigma_2)$
cannot cross transversely at any point $x_0\in S^n$, and that at any
tangency point $x_0\in\operatorname{reg}(\Sigma_1)\cap\operatorname{reg}(\Sigma_2)$
(including $x_0\in\{x_{n+1}=0\}$) they coincide locally. First, if
$\operatorname{reg}(\Sigma_1)$ and $\operatorname{reg}(\Sigma_2)$
crossed transversely at $x_0\in S^n_+$, then (even when
$x_0\in\{x_{n+1}=0\}$, since both meet $\{x_{n+1}=0\}$ orthogonally and
their tangents in $\{x_{n+1}=0\}$ cross transversely) they also cross
transversely at nearby interior points in $\{x_{n+1}>0\}$. At such an
interior point, the smooth $C^\infty$ graphical sheets $v_{j,\beta}$ of
$r_j^{-1}S_1$ and $r_j^{-1}S_2$ cross transversely for large $j$ along
an $(n-1)$-dimensional submanifold: in part~(a) this hits
$\operatorname{reg}(S_1)\cap\operatorname{reg}(S_2)$ (since
$\dim_{\mathcal H}(\operatorname{Sing}(S_1)\cup\operatorname{Sing}(S_2))\le n-7<n-1$),
while in part~(b) a smooth sheet of $r_j^{-1}S_2$ crosses into
$r_j^{-1}F_1$, a contradiction in both cases. Second, if
$\operatorname{reg}(\Sigma_1)$ and $\operatorname{reg}(\Sigma_2)$ meet
tangentially at $x_0\in S^n_+$ (including $x_0\in\{x_{n+1}=0\}$), their
local graphical difference $u=u_2-u_1$ over $T_{x_0}\Sigma_1$ solves a
homogeneous linear elliptic PDE $Lu=0$ (even in $x_{n+1}$ if
$x_0\in\{x_{n+1}=0\}$) with $u(0)=0$. If $u$ changed sign in every
neighborhood of $0$, picking $y\in\{u>0\}$ closer to $\{u=0\}$ than to
the boundary of the chart and taking a maximal open ball
$B_\rho(y)\subset\{u>0\}$ touching $\{u=0\}$ at a point $z$, the smooth
Hopf boundary-point lemma yields $\nabla u(z)\ne 0$, producing a
transverse intersection of $\operatorname{reg}(\Sigma_1)$ and
$\operatorname{reg}(\Sigma_2)$ at $z$ (and if $z\in\{x_{n+1}=0\}$, even
symmetry of $u$ gives transverse intersection in $\{x_{n+1}>0\}$ near
$z$), which we just ruled out. Hence $u$ has a definite sign near $0$,
and the strong Hopf maximum principle forces $u\equiv 0$ near $0$.

Now let $\Gamma_1^0$ be any connected component of
$\operatorname{reg}(\Sigma_1)$ and $\Gamma_2^0$ any connected component
of $\operatorname{reg}(\Sigma_2)$. Because $\Gamma_1^0$ is a connected
component of the open smooth hypersurface
$\operatorname{reg}(\Sigma_1)=\Sigma_1\setminus\operatorname{Sing}(\Sigma_1)$,
it is relatively closed in $S^n\setminus\operatorname{Sing}(\Sigma_1)$,
so its closure $L_1:=\overline{\Gamma_1^0}$ satisfies
$L_1\setminus\operatorname{Sing}(\Sigma_1)=\Gamma_1^0$. Since
$\dim_{\mathcal H}(\operatorname{Sing}(\Sigma_1))\le n-8$, the
complement $S^n\setminus\operatorname{Sing}(\Sigma_1)$ is simply
connected, so $\Gamma_1^0$ is two-sided, $|L_1|$ is stationary in $S^n$
by $2$-capacity extension (using $\mathcal H^{n-3}(\operatorname{Sing}(\Sigma_1))=0$
and $O(r^{n-1})$ area growth inherited from $|\Sigma_1|$), and $L_1$
separates $S^n$ into two open regions $H_+,H_-$ (adding the
codimension-$\ge 8$ closed set $\operatorname{Sing}(\Sigma_1)$ neither
disconnects open subsets nor joins distinct components across
$\Gamma_1^0$). If $\Gamma_2^0\cap\Gamma_1^0\ne\emptyset$, remove the closed set
$\mathcal S:=\operatorname{Sing}(\Sigma_1)\cup\operatorname{Sing}(\Sigma_2)$
(of Hausdorff dimension $\le n-8$, hence codimension $\ge 7$ in each
$\Gamma_i^0$) from both $\Gamma_1^0$ and $\Gamma_2^0$; the remainders
$\Gamma_1^0\setminus\mathcal S$ and $\Gamma_2^0\setminus\mathcal S$
are connected smooth $(n-1)$-manifolds whose nonempty intersection is
relatively closed by continuity and relatively open by local
coincidence on $\operatorname{reg}(\Sigma_1)\cap\operatorname{reg}(\Sigma_2)$,
so $\Gamma_1^0\setminus\mathcal S=\Gamma_2^0\setminus\mathcal S$, and
taking closures yields $L_2:=\overline{\Gamma_2^0}=L_1$. Otherwise $\Gamma_2^0\cap\Gamma_1^0=\emptyset$. Removing the closed set
$\operatorname{Sing}(\Sigma_1)$ (of Hausdorff dimension $\le n-8$,
hence codimension $\ge 7$ in the $(n-1)$-manifold $\Gamma_2^0$) leaves
a \emph{connected} manifold $\Gamma_2^0\setminus\operatorname{Sing}(\Sigma_1)$
disjoint from $L_1\subset\Gamma_1^0\cup\operatorname{Sing}(\Sigma_1)$
(since $L_1\setminus\operatorname{Sing}(\Sigma_1)=\Gamma_1^0$), which
must therefore lie entirely in one open side, say $H_+$. Taking
closures gives
$L_2=\overline{\Gamma_2^0}=\overline{\Gamma_2^0\setminus\operatorname{Sing}(\Sigma_1)}\subset\overline{H_+}$.
\begin{itemize}
\item If $L_1\cap L_2\ne\emptyset$, then
$\operatorname{reg}(L_1)\cap\operatorname{reg}(L_2)=\emptyset$: indeed,
if some $x\in\operatorname{reg}(L_1)\cap\operatorname{reg}(L_2)$ existed,
then because $L_2\subset\overline{H_+}$ lies on one side of $L_1$ near
$x$ and both $|L_1|,|L_2|$ are stationary minimal hypersurfaces in
$S^n$, the smooth interior Hopf maximum principle would force
$L_1\cap B_\rho(x)=L_2\cap B_\rho(x)$ on a small ball $B_\rho(x)$;
since $\mathcal H^{n-1}(\operatorname{Sing}(\Sigma_1)\cup\operatorname{Sing}(\Sigma_2))=0$,
this $(n-1)$-disk would contain points of
$(L_1\setminus\operatorname{Sing}(\Sigma_1))\cap(L_2\setminus\operatorname{Sing}(\Sigma_2))=\Gamma_1^0\cap\Gamma_2^0$,
contradicting $\Gamma_1^0\cap\Gamma_2^0=\emptyset$. Because
$\Gamma_i^0\subset\operatorname{reg}(L_i)$ gives
$\operatorname{Sing}(L_i)\subset\operatorname{Sing}(\Sigma_i)$, it
follows that
$L_1\cap L_2\subset\operatorname{Sing}(L_1)\cup\operatorname{Sing}(L_2)\subset\operatorname{Sing}(\Sigma_1)\cup\operatorname{Sing}(\Sigma_2)$
has $\dim_{\mathcal H}(L_1\cap L_2)\le n-8$, so
$\mathcal H^{n-2}(L_1\cap L_2)=0$; Wickramasekera's sharp varifold
maximum principle \cite[Theorem~19.1(a)]{Wic14} applied to the
stationary integral $(n-1)$-varifolds $|L_1|,|L_2|$ in $S^n$
immediately yields a contradiction.
\item If $L_1\cap L_2=\emptyset$, then $L_2\subset H_+$ separates $S^n$
into two open sides, one containing $L_1$, leaving a nonempty open slab
$D\subset H_+$ bounded by $L_1$ and $L_2$. Set
$U_1:=S^n\setminus\overline{H_+}$ and let $U_2$ be the open component
of $S^n\setminus L_2$ disjoint from $D$; then $U_1,U_2$ are nonempty
open sets with $\operatorname{dist}_{S^n}(\overline{U_1},\overline{U_2})>0$.
Minimize $(n-1)$-perimeter $P(E;S^n)$ among all Caccioppoli sets
$E\subset S^n$ satisfying $U_1\subset E\subset S^n\setminus U_2$. Since
$E=U_1$ is admissible with $P(U_1;S^n)\le\mathcal H^{n-1}(L_1)<\infty$,
BV compactness and lower semicontinuity yield a minimizer $E_0$ with
$0<|U_1|\le|E_0|\le|S^n|-|U_2|<|S^n|$, so
$\Sigma_0:=\operatorname{spt}|D\mathbf 1_{E_0}|\subset\overline{D}$ is
nonempty with $\mathcal H^{n-1}(\Sigma_0)>0$. Near every point of
$\operatorname{reg}(L_1)$ (resp.\ $\operatorname{reg}(L_2)$), $L_1$
(resp.\ $L_2$) is locally calibrated in a small open ball $B_\rho$ disjoint
from $U_2$ (resp.\ $U_1$) by a smooth minimal foliation; for any
unconstrained local competitor $G$ with
$\operatorname{spt}(\mathbf 1_{G\triangle E_0})\Subset B_\rho$ (agreeing
with $E_0$ on a neighborhood of $\partial B_\rho$ and outside $B_\rho$):
near $\operatorname{reg}(L_1)$, replacing $G$ locally inside $B_\rho$ by
$(G\setminus B_\rho)\cup((G\cup U_1)\cap B_\rho)=G\cup U_1$ preserves
$U_1\subset\cdot\subset S^n\setminus U_2$ and agrees with $E_0$ near
$\partial B_\rho$, while $G\cap U_1$ agrees with $U_1$ near
$\partial B_\rho$ (since $E_0\supset U_1$), so local calibration of $L_1$
gives $P(U_1;B_\rho)\le P(G\cap U_1;B_\rho)$ and submodularity on $B_\rho$
gives $P(G\cup U_1;B_\rho)\le P(G;B_\rho)$; symmetrically, near
$\operatorname{reg}(L_2)$, setting $H:=S^n\setminus U_2$ (so $\partial H=L_2$),
the locally truncated competitor
$(G\setminus B_\rho)\cup((G\cap H)\cap B_\rho)=G\setminus U_2$ preserves
$U_1\subset\cdot\subset S^n\setminus U_2$ and agrees with $E_0$ near
$\partial B_\rho$, while $G\cup H$ agrees with $H$ near $\partial B_\rho$
(since $E_0\subset H$), so local calibration of $L_2$ gives
$P(H;B_\rho)\le P(G\cup H;B_\rho)$ and submodularity on $B_\rho$ gives
$P(G\setminus U_2;B_\rho)=P(G\cap H;B_\rho)\le P(G;B_\rho)$. Thus $E_0$ is
an \emph{unconstrained} local perimeter minimizer on all of
$S^n\setminus(\operatorname{Sing}(L_1)\cup\operatorname{Sing}(L_2))$.
In particular, by \cite{SS81,Sim83}, on
$S^n\setminus(\operatorname{Sing}(L_1)\cup\operatorname{Sing}(L_2))$
the boundary $\partial^* E_0$ is smoothly embedded outside a closed
singular set of Hausdorff dimension $\le n-8$. Near any point
$x\in\operatorname{Sing}(L_1)$ (resp.\ $x\in\operatorname{Sing}(L_2)$)
and any small ball $B_\rho(x)$ disjoint from $U_2$ (resp.\ $U_1$),
filling by $E_0\cup B_\rho(x)$ (resp.\ emptying by $E_0\setminus B_\rho(x)$)
is admissible and yields $P(E_0;B_\rho(x))\le\mathcal H^{n-1}(\partial B_\rho(x))\le C\rho^{n-1}$.
Since $\mathcal H^{n-3}(\operatorname{Sing}(L_1)\cup\operatorname{Sing}(L_2))=0$,
$2$-capacity cutoffs (\cite[Proposition~B.5]{BLPS26} in the closed
manifold $S^n$) extend stationarity of $|\partial^* E_0|$ across
$\operatorname{Sing}(L_1)\cup\operatorname{Sing}(L_2)$. Now pick any
connected component $\Gamma$ of
$\operatorname{reg}(\partial^* E_0)\setminus(\operatorname{Sing}(L_1)\cup\operatorname{Sing}(L_2))$
(nonempty since $\mathcal H^{n-1}(\Sigma_0)>0$). Because
$L_1\cap L_2=\emptyset$ and $\partial^* E_0\subset\overline{D}$ lies on
one side of both $L_1$ and $L_2$, the smooth Hopf maximum principle
leaves three mutually exclusive cases for $\Gamma$:
(A)~$\Gamma\subset\operatorname{reg}(L_1)$ (disjoint from $L_2$),
(B)~$\Gamma\subset\operatorname{reg}(L_2)$ (disjoint from $L_1$), or
(C)~$\Gamma\subset D$ (disjoint from $L_1\cup L_2$). In every case,
for \emph{any} nonnegative $\varphi\in C_c^\infty(\Gamma)$ ($\varphi\ge 0$),
flowing $\Gamma$ in the inward-into-$D$ direction (enlarging $E_0$ in
Case~(A), shrinking $E_0$ in Case~(B), or either sign in Case~(C))
produces a globally admissible family $E_\tau$ ($\tau\ge 0$) keeping
$U_1\subset E_\tau\subset S^n\setminus U_2$, with first variation $0$
and nonnegative second variation, yielding $Q_\Gamma(\varphi)\ge 0$ for
all $\varphi\ge 0$ (hence $Q_\Gamma(\psi)=Q_\Gamma(|\psi|)\ge 0$ for
all $\psi\in C_c^{0,1}(\Gamma)$). Note
that $\overline{\Gamma}\setminus\Gamma$ is contained in the closed set
$Z:=\operatorname{Sing}(\partial^* E_0)\cup\operatorname{Sing}(L_1)\cup\operatorname{Sing}(L_2)$
(cutting off both the obstacle singular set
$\operatorname{Sing}(L_1)\cup\operatorname{Sing}(L_2)$ and the interior
singular set $\operatorname{Sing}(\partial^* E_0)$), which satisfies
$\dim_{\mathcal H}(Z)\le n-8$ (hence $\mathcal H^{n-3}(Z)=0$), while
$\mathcal H^{n-1}(\Gamma\cap B_\rho(x))\le P(E_0;B_\rho(x))\le C\rho^{n-1}$
uniformly for every $x\in S^n$ and small $\rho>0$. Indeed, any ball
of diameter less than the distance between the two closed obstacles
misses at least one of them. Either filling or emptying it is therefore
admissible and costs at most the area of its sphere. If $Z$ is empty,
test stability with the constant one. Otherwise, since
$\mathcal H^{n-3}(Z)=0$ and $Z\subset S^n$ is compact, for each
$k\ge 1$ cover $Z$ by finitely many geodesic balls $B_{r_i}(z_i)\subset S^n$
with $\sum_i r_i^{n-3}<1/k$, let $\chi_{k,i}\in C^{0,1}(S^n,[0,1])$ vanish
on $B_{r_i}(z_i)$, equal $1$ outside $B_{2r_i}(z_i)$, and satisfy
$|\nabla\chi_{k,i}|\le 2/r_i$, and set $\chi_k:=\min_i\chi_{k,i}\in C_c^{0,1}(\Gamma)$.
Then $0\le\chi_k\le 1$ vanishes on a neighborhood of $Z$, $\chi_k\to 1$
pointwise on $\Gamma$, and the uniform $\rho^{n-1}$ area bound on
$\Gamma$ gives
$\int_\Gamma|\nabla\chi_k|^2\le\sum_i\int_{\Gamma\cap B_{2r_i}(z_i)}(4/r_i^2)\le C\sum_i r_i^{n-3}<C/k\to 0$.
Testing $Q_\Gamma(\chi_k)\ge 0$ and sending $k\to\infty$ gives
$\int_\Gamma(|A_\Gamma|^2+(n-1))\le 0$, contradicting
$\operatorname{Ric}_{S^n}=n-1>0$ and $\mathcal H^{n-1}(\Gamma)>0$.
\end{itemize}
Thus $L_1=L_2$ for every pair of regular components $\Gamma_1^0$ of
$\Sigma_1$ and $\Gamma_2^0$ of $\Sigma_2$. Applying the same argument
to two distinct components of $\Sigma_1$ (or of $\Sigma_2$) proves
simultaneously that
$\operatorname{reg}(\Sigma_1)=\operatorname{reg}(\Sigma_2)$ is
\emph{connected} (hence $\operatorname{reg}(C_1)\setminus\{0\}=\operatorname{reg}(C_2)\setminus\{0\}$
is connected) and that $C_1=C_2=:C$ along every blow-up sequence.

We now rule out any \emph{flat} tangent cone $C=P$ (an interior plane,
orthogonal half-plane, or $\{x_{n+1}=0\}$). If $C=P$, then by our
smooth-sheet decomposition above applied at a single sufficiently small
scale $r=r_{j_0}>0$ (and then shrinking $r>0$ slightly to discard any
sheets not passing through $p$),
$S_1\cap B^+_r(p)=\bigcup_{\alpha=1}^{m_1}\operatorname{graph}(u_\alpha)$
and $S_2\cap B^+_r(p)=\bigcup_{\beta=1}^{m_2}\operatorname{graph}(v_\beta)$
are finite unions of ordered smooth $C^\infty$ graphs through $p$
solving the minimal/CMC graph equation (with homogeneous Neumann
condition along $\partial M$ if $P$ is an orthogonal half-plane).
\begin{itemize}
\item In part~(a), two ordered smooth minimal graphs touching at $p$
coincide by smooth Hopf / free-boundary Hopf, so multiplicity~$1$
forces $m_1=m_2=1$, giving $p\in\operatorname{reg}(S_1)\cap\operatorname{reg}(S_2)$,
contradicting Step~1.
\item In part~(b), we first show $m_1=1$. Suppose $m_1\ge 2$, so two
adjacent smooth sheets $u_\alpha\le u_{\alpha+1}$ of $S_1$ touch at $p$.
Since $\mathbf 1_{F_1}$ switches across every regular sheet and
$H^{\mathrm{out}}_{S_1}=c'>0$, on $\{u_\alpha<z<u_{\alpha+1}\}$ either:
(1)~$F_1$ is empty in the gap and occupies $\{z<u_\alpha\}$ and
$\{z>u_{\alpha+1}\}$, so $\nu_{\mathrm{out}}(u_\alpha)$ points upward
($\mathcal H_{\mathrm{up}}(u_\alpha)=+c'$) while
$\nu_{\mathrm{out}}(u_{\alpha+1})$ points downward
($\mathcal H_{\mathrm{up}}(u_{\alpha+1})=-c'$), whence
$u_{\alpha+1}-u_\alpha\ge 0$ vanishes at $p$ with
$\mathcal H_{\mathrm{up}}(u_{\alpha+1})-\mathcal H_{\mathrm{up}}(u_\alpha)=-2c'<0$,
contradicting smooth (or free-boundary) Hopf; or (2)~$F_1$ occupies the
gap $\{u_\alpha<z<u_{\alpha+1}\}$, so $\mathcal H_{\mathrm{up}}(u_\alpha)=-c'$
and $\mathcal H_{\mathrm{up}}(u_{\alpha+1})=+c'$; then
$\mathcal H_{\mathrm{up}}(u_{\alpha+1})-\mathcal H_{\mathrm{up}}(u_\alpha)=+2c'>0$
forces $\mathcal H^n(\{u_{\alpha+1}=u_\alpha\})=0$ by Stampacchia's
lemma. At the contact point both smooth graphs pass through the
origin and have the same tangent plane $P$. Their difference and
its first derivatives therefore vanish there. Taylor's theorem gives
$\max_{B_\rho}(u_{\alpha+1}-u_\alpha)=O(\rho^2)$, so deleting the
occupied slab $\{u_\alpha<z<u_{\alpha+1}\}$ inside $B_\rho\times\mathbb R$
is an admissible inward competitor removing at least the upper sheet
$\operatorname{graph}(u_{\alpha+1})$ over the positive-gap set
$\{u_{\alpha+1}>u_\alpha\}$ (which lies strictly in $\{t>0\}$ in the
boundary-parallel case and has full $n$-measure in $B_\rho$, hence
contributes relative perimeter $\ge c_1\rho^n$ regardless of whether
$\operatorname{graph}(u_\alpha)$ meets $\{t=0\}$) while adding lateral
boundary area $O(\rho^{n+1})$ and decreasing volume, contradicting inward
$\mathcal F_{c'}$-minimality for small $\rho>0$. Hence $m_1=1$, so $S_1\cap B^+_r(p)=\operatorname{graph}(u_1)$
is a single smooth $C^\infty$ graph through $p$ (with $F_1=\{t>u_1\}$
if $P=\{x_{n+1}=0\}$ by the lower volume density of $F_1$). Now take
any smooth $C^\infty$ graph $v_{\beta_0}$ of $S_2$ passing through $p$:
since $S_2\subset U\setminus F_1$, $\operatorname{graph}(v_{\beta_0})$
lies on the outward side of $\operatorname{graph}(u_1)$, touches it at
$p$, and has smooth $|H(v_{\beta_0})|\le b<c'=H^{\mathrm{out}}(u_1)$
(meeting $\partial M$ orthogonally if $P$ is an orthogonal half-plane),
contradicting the smooth interior or free-boundary Hopf maximum
principle!
\end{itemize}
Therefore every tangent cone of $S_1$ and $S_2$ at $p$ is
\emph{non-flat} (in particular, $p\in\operatorname{Sing}(S_1)\cap\operatorname{Sing}(S_2)$).

\emph{Step 3: Compact non-flat cone class, quantitative regularity scale, and exact linear equation.}
Let $\mathcal C_\Lambda$ be the class of nonzero free-boundary
stationary, scalar-stable integral $n$-cones $\mathbf C\ne 0$ in
$\mathbb{R}^{n+1}_+$ satisfying~(W1)--(W2), with
$\dim_{\mathcal H}(\operatorname{Sing}(\mathbf C))\le n-7$, and density
bound $\Theta^n(\|\mathbf C\|,0)\le\Lambda$, where $\Lambda$ strictly
exceeds the densities of $V_1,V_2$ at $p$, equipped with the varifold
topology (in the interior case $p\in K\setminus\partial M$ of part~(b),
we use the exact analogue in $\mathbb{R}^{n+1}$ without a reflecting
plane $\{x_{n+1}=0\}$, replacing \cite{BLPS26} by interior
Schoen--Simon compactness \cite{SS81,Wic14} and $\Omega_+(C)$ by a
compact subdomain $\Omega(C)\Subset\operatorname{reg}(C\cap S^n)$ with
$\mu_1(\Omega(C))<0$). For any $\mathbf C\in\mathcal C_\Lambda$ with
support $C:=\operatorname{spt}\|\mathbf C\|$, the single-cone
reflected-link structural argument of Step~2 (ruling out reducible
boundary-parallel cones and distinct regular link components via
Wickramasekera's maximum principle and the Frankel slab contradiction)
shows that $\operatorname{reg}(C)\setminus\{0\}$ is connected whenever
$C$ is non-flat (and trivially when $C$ is a single flat plane or
half-plane).
By the constancy theorem on connected $\operatorname{reg}(C)\setminus\{0\}$,
every $\mathbf C\in\mathcal C_\Lambda$ has the form $\mathbf C=m|C|$
for a single constant positive integer multiplicity $m$; since
$\Theta^n(\|C\|,0)\ge\frac{1}{2}$ by boundary monotonicity (or $\ge 1$
in the interior case), the integer weight satisfies
$1\le m\le 2\Lambda$. Given any sequence $\mathbf C_k=m_k|C_k|\in\mathcal C_\Lambda$,
passing to a subsequence freezes the integer multiplicity $m_k\equiv m$;
the unit-density multiplicity-one cones $|C_k|$ are two-sided (Step~1),
satisfy~(W1)--(W2) (note that by conical dilation invariance, local
stability around the vertex immediately implies stability on every
compact subset of $\operatorname{reg}(C_k)$), and have uniform density
bound $\le\Lambda/m$, so
\cite[Theorem~1.1]{BLPS26} applies directly to $|C_k|$ and yields
varifold convergence $|C_k|\to\mathbf C'$ (hence
$\mathbf C_k\to m\mathbf C'\in\mathcal C_\Lambda$ in the varifold
topology) together with locally smooth ($C^\infty$ by elliptic
bootstrapping) graphical convergence of the unit supports
$C_k\to C':=\operatorname{spt}\|\mathbf C'\|$ away from
$\operatorname{Sing}(\mathbf C')$. Thus $\mathcal C_\Lambda$ is compact
in the varifold topology. Moreover, if $\mathbf C_k=m|C_k|\to\mathbf C_\infty$
has flat support $P$, then $|C_k|\to\mathbf C'$ also has flat support
$P$, and embedded sheeting \cite[Theorems~1.12(ii) and~1.15(ii)]{BLPS26}
forces the conical support $C_k$ to be a smooth minimal graph over $P$,
hence flat, for all large $k$. Thus the subset of cones with flat
support is relatively open in $\mathcal C_\Lambda$, and the subclass
$\mathcal C_\Lambda^{\mathrm{nf}}\subset\mathcal C_\Lambda$ of cones
with non-flat support is compact in the varifold topology, with
$\operatorname{reg}(C)\setminus\{0\}$ connected for every
$\mathbf C\in\mathcal C_\Lambda^{\mathrm{nf}}$.

For every $\mathbf C\in\mathcal C_\Lambda^{\mathrm{nf}}$, its doubled
link $\Sigma_{\widetilde C}=\widetilde C\cap S^n$ is non-flat with
$\int_{\operatorname{reg}(\Sigma_{\widetilde C})}|A_{\Sigma_{\widetilde C}}|^2>0$
and $\operatorname{cap}_2(\operatorname{Sing}(\Sigma_{\widetilde C}))=0$.
Approximating $\varphi\equiv 1$ by $\theta$-invariant smooth cutoffs
supported in $\operatorname{reg}(\Sigma_{\widetilde C})$ yields
$\theta$-invariant smooth compact connected domains
$\Omega(C)\Subset\Omega'(C)\Subset\operatorname{reg}(\Sigma_{\widetilde C})$
such that the first Dirichlet eigenvalue of
$-\Delta_\Sigma-|A_\Sigma|^2$ on $\Omega(C)$ is strictly negative
($\mu_1(\Omega(C))<0$), with a positive $\theta$-invariant
eigenfunction $\phi_\Omega>0$ satisfying $\phi_\Omega=0$ on
$\partial\Omega(C)$ and $\partial_{x_{n+1}}\phi_\Omega=0$ along
$\Omega_+(C)\cap\{x_{n+1}=0\}$, where
$\Omega_+(C):=\Omega(C)\cap S^n_+$ and
$\Omega'_+(C):=\Omega'(C)\cap S^n_+$. By compactness of
$\mathcal C_\Lambda^{\mathrm{nf}}$, we claim that for any sequence
$|C_k|\to\mathbf C'=m'|C|$ of unit-density cones in
$\mathcal C_\Lambda^{\mathrm{nf}}$ converging locally smoothly as
graphs over a neighborhood of $[1/4,4]\cdot\overline{\Omega'_+(C)}$,
the limit multiplicity must satisfy $m'=1$ (single-sheet persistence).
Indeed, if $m'\ge 2$, then for large $k$ the spherical links
$C_k\cap S^n_+$ over $\overline{\Omega'_+(C)}$ contain at least two
distinct smooth minimal graphs $h_{k,1}<h_{k,2}$ (disjoint by smooth
interior and free-boundary Hopf) converging smoothly to $0$ with
$\partial_{x_{n+1}}h_{k,\alpha}=0$ along $\Omega'_+(C)\cap\{x_{n+1}=0\}$.
Normalizing $\phi_k:=(h_{k,2}-h_{k,1})/\max_{\overline{\Omega_+(C)}}(h_{k,2}-h_{k,1})>0$
and applying the interior and oblique-boundary Harnack and Schauder
estimates on the larger regular domain $\Omega'_+(C)\Supset\Omega_+(C)$
yields a smooth strictly positive solution $\phi>0$ on all of
$\overline{\Omega_+(C)}$ (including up to $\partial\Omega(C)\cap S^n_+$)
of the spherical Jacobi equation
$(\Delta_\Sigma+|A_\Sigma|^2+(n-1))\phi=0$ with
$\partial_{x_{n+1}}\phi=0$ along $\Omega_+(C)\cap\{x_{n+1}=0\}$.
Writing $\phi_\Omega=\psi\phi$ ($\psi=0$ on
$\partial\Omega(C)\cap S^n_+$, $\partial_{x_{n+1}}\psi=0$ on
$\{x_{n+1}=0\}$), Picone's identity
$|\nabla_\Sigma(\psi\phi)|^2=\phi^2|\nabla_\Sigma\psi|^2+\nabla_\Sigma(\psi^2\phi)\cdot\nabla_\Sigma\phi$
and integration by parts over $\Omega_+(C)$ yield
\[
\mu_1(\Omega(C))\int_{\Omega_+(C)}\phi_\Omega^2
=\int_{\Omega_+(C)}\phi^2|\nabla_\Sigma\psi|^2
+\int_{\Omega_+(C)}\psi^2\phi(-\Delta_\Sigma\phi-|A_\Sigma|^2\phi)
\ge (n-1)\int_{\Omega_+(C)}\phi_\Omega^2>0,
\]
contradicting $\mu_1(\Omega(C))<0$. Hence $m'=1$, so the unit supports
$C_k$ converge as a \emph{single} smooth minimal graph over
$[1/4,4]\cdot\overline{\Omega_+(C)}$, and both $\mu_1<0$ and the
single-sheet regular geometry persist on small varifold neighborhoods
in $\mathcal C_\Lambda^{\mathrm{nf}}$. A finite subcover of compact
$\mathcal C_\Lambda^{\mathrm{nf}}$ therefore gives a single uniform
constant $M:=\max_i M_i\ge 32$ such that every $\mathbf C\in\mathcal C_\Lambda^{\mathrm{nf}}$
admits such a domain $\Omega(C)$ (note that every boundary point of a
nonflat cone $\mathbf C\in\mathcal C_\Lambda^{\mathrm{nf}}$ in
$\operatorname{reg}(C)\setminus\{0\}$ is boundary-orthogonal by
Step~2, which ruled out reducible boundary-parallel sheets for nonflat
cones) on which every point $x\in[1/4,4]\cdot\Omega_+(C)$ satisfies the
following strict full-cylinder estimates. We use the Euclidean tangent
planes as bases, and the intervals in the normal direction are centered
at the indicated cylinder centers. On the regular patch we require
$|A_C|<M/4$ and $|\nabla A_C|<M^2/4$.
\begin{itemize}
\item If $x_{n+1}\ge 3/(2M)$, then in the interior cylinder
$\mathcal C_{1/M}(x,T_x C):=D_{1/M}(0)\times(-1/M,1/M)$
the support $C$ is a single smooth minimal graph over the full disk,
of slope $<1/20$ and height $|u|<1/(4M)$.
\item If $x_{n+1}\le 5/(2M)$, put $x_\partial=(x',0)$ and take
$P_{x_\partial}$ to be the vertical $n$-plane through $x_\partial$
parallel to the tangent plane at the nearest free-edge point of $C$.
In the half-cylinder
$\mathcal C^+_{3/M}(x_\partial,P_{x_\partial})
:=D^+_{3/M}(0)\times(-3/(2M),3/(2M))$
the support $C$ is a single smooth minimal graph over the full half-disk,
meeting the boundary orthogonally, of slope $<1/45$ and height
$|u|<3/(8M)$.
\end{itemize}
Here is the uniformity argument. On each enlarged compact regular patch,
choose $M_i\ge32$ so large that the cylinders at scale $M_i$ lie in
single-sheet charts with room to spare, with curvature bounds
$M_i/40,M_i^2/40$ and slopes $<1/50$. This is possible by smooth
embeddedness, the tubular neighborhood of the regular edge and
orthogonality there. In the boundary case the footpoint $x_\partial$
approaches that edge uniformly as the height tends to zero on the
compact patch. Shrink the varifold neighborhood before taking the
finite subcover so that the bounds $M_i/30,M_i^2/30$ and slopes
$<1/45$ persist by single-sheet convergence. The cylinders can be
chosen with an open margin also at the height thresholds.

For $M\ge M_i$, shrinking the disk of an existing graph preserves
the height estimates by the slope bound, since the graph contains
$x$ and in the second case $x-x_\partial$ is vertical, hence parallel
to the base. In particular the oscillation on the smaller half-disk
is at most $6/(45M)<3/(8M)$. The only new interior charts have
$3/(2M)\le x_{n+1}<3/(2M_i)$. Every point of the new cylinder is
within $\sqrt2/M$ of $x$, so it has positive last coordinate,
base radius at most $3/(2M_i)+\sqrt2/M<3/M_i$ about $x_\partial$,
and normal height at most $\sqrt2/M<3/(2M_i)$ over $P_{x_\partial}$.
Thus the whole cylinder lies in the original half-cylinder.
Orthogonal projection of the old graph to $T_xC$ is injective there:
every secant over the convex half-disk makes angle at most
$2\arctan(1/45)$ with $T_x C$. This also gives slope
$\le\tan(2\arctan(1/45))<1/20$. The branch through $x$ extends over
the full new disk by continuation along its radii, since its height
remains below $1/(20M)$ and it cannot reach a cap or the old chart
boundary. These estimates give the required overlap on
$[3/(2M),5/(2M)]$.

For small $r>0$, working in the rescaled Fermi chart $B^+_{10}(0)$
centered at $p$ (with metric $g_r:=r^{-2}g$, boundary $\{x_{n+1}=0\}$,
and boundary footpoint $\hat x_\partial:=(\hat x',0)$ for
$\hat x=(\hat x',\hat x_{n+1})$), define the \emph{quantitative
regularity region} $R_M(r)$ as the set of points
$x\in\operatorname{reg}(S_1)\cap\overline{A^+_{r/2,2r}(p)}$
(where $A^+_{a,b}(p):=B^+_b(p)\setminus\overline{B^+_a(p)}$) whose
rescaled position $\hat x:=x/r$ satisfies one of the following two
nonempty full-graph conditions (with both sheet lists nonempty,
$m_1,m_2\ge 1$, and $\hat x$ lying on one of the listed $r^{-1}S_1$
graphs):
\begin{enumerate}
\item[(i)] \emph{(Interior type.)} $\hat x_{n+1}\ge 2/M$, and there
exists an $n$-plane $P_{\hat x}\subset\mathbb R^{n+1}$ through $\hat x$
such that in the cylinder
$\mathcal C_{1/M}(\hat x,P_{\hat x}):=D_{1/M}(0)\times(-1/M,1/M)\Subset\{x_{n+1}>0\}$
(in Euclidean coordinates $(y,z)\in P_{\hat x}\times P_{\hat x}^\perp$
centered at $\hat x$), each of $r^{-1}S_1$ and $r^{-1}S_2$ is a nonempty
finite union of \emph{full} ordered smooth $C^\infty$ graphs
$u_1\le\dots\le u_{m_i}$ ($m_i\ge 1$) over the entire disk $D_{1/M}(0)$
(with $|u_\alpha|<1/(2M)$ so no sheet meets the top or bottom cap and no
artificial interior boundary occurs), $\hat x$ lies on one of the
$r^{-1}S_1$ graphs, and $|\nabla u_\alpha|\le 1/2$, $|A|\le M$,
$|\nabla A|\le M^2$ on every individual sheet;
\item[(ii)] \emph{(Boundary-orthogonal type.)} $\hat x_{n+1}<2/M$, and
there exists a vertical $n$-plane $P_{\hat x_\partial}\perp\{x_{n+1}=0\}$
through the footpoint $\hat x_\partial=(\hat x',0)$ such that in the
footpoint-centered half-cylinder
$\mathcal C^+_{3/M}(\hat x_\partial,P_{\hat x_\partial}):=D^+_{3/M}(0)\times(-3/(2M),3/(2M))$
(note $|\hat x-\hat x_\partial|<2/M$, so $\hat x$ lies strictly inside
the half-cylinder with lateral margin $>1/M$), each of $r^{-1}S_1$ and
$r^{-1}S_2$ is a nonempty finite union of \emph{full} ordered smooth
$C^\infty$ graphs $u_1\le\dots\le u_{m_i}$ ($m_i\ge 1$) over the entire
half-disk $D^+_{3/M}(0)$ meeting $\{x_{n+1}=0\}$ orthogonally, with
$|u_\alpha|<3/(4M)$, $\hat x$ lying on one of the $r^{-1}S_1$ graphs,
and $|\nabla u_\alpha|\le 1/2$, $|A|\le M$, $|\nabla A|\le M^2$ on
every individual sheet.
\end{enumerate}
Along any subsequence $r_k\downarrow 0$ for which
$r_k^{-1}V_1,r_k^{-1}V_2$ converge to cones in $\mathcal C_\Lambda^{\mathrm{nf}}$
with common support $C$, for every point $x\in\operatorname{reg}(C)\cap A^+_{3/4,3/2}(0)$
lying on the selected patch $[1/4,4]\cdot\Omega_+(C)$ (where the strict
full-cylinder margins $<1/(4M)$ or $<3/(8M)$, slope $<1/20$, $|A_C|<M/4$,
$|\nabla A_C|<M^2/4$ hold on both sides of the overlap buffer
$[3/(2M),5/(2M)]$, so whichever side of the height threshold $2/M$ the
converging point $x_k$ falls on, the corresponding full-cylinder
condition~(i) or~(ii) holds with uniform margin), the individual smooth
ordered graphs of $r_k^{-1}S_1$ over that regular patch are pairwise
disjoint for all sufficiently large $k$: in part~(a) two touching minimal
graphs would coincide by smooth interior or free-boundary Hopf,
contradicting multiplicity~$1$ of $S_1$; in part~(b) two adjacent ordered
$c'r_k$-CMC graphs of $r_k^{-1}S_1$ cannot touch at an empty-gap point
(where subtracting the opposite-sign CMC equations yields
$\mathcal H_{\mathrm{up}}(u_{\alpha+1})-\mathcal H_{\mathrm{up}}(u_\alpha)=-2c'r_k<0$,
contradicting smooth or free-boundary Hopf since first derivatives agree
at a homogeneous Neumann edge) nor at an occupied-gap point (where
deleting the $O(\rho^2)$-thin occupied slab over $B_\rho$ removes relative
perimeter $\ge c_1\rho^n$ along the upper sheet while adding $O(\rho^{n+1})$
lateral area and reducing volume, contradicting inward $\mathcal F_{c'}$-minimality
as in Step~2). Consequently every corresponding graphical sheet point
$x_k\in r_k^{-1}S_1$ converging to $x$ genuinely lies in
$r_k^{-1}\operatorname{reg}(S_1)$, and therefore belongs to
$r_k^{-1}R_M(r_k)$ for all sufficiently large $k$ (in particular
$R_M(r)\ne\emptyset$ for all sufficiently small $r>0$ by compactness of
$\mathcal C_\Lambda^{\mathrm{nf}}$).
In the rest of this step, $M$ in $R_M$ denotes the cylinder constant.
The scalar function $g(r)$ below measures rescaled separation, while
$\operatorname{dist}_g$ denotes distance in the ambient metric.
In both parts~(a) and~(b) set
\[
g(r):=\sup_{x\in R_M(r)} r^{-1}\operatorname{dist}_g(x,S_2).
\]
In both cases $g(r)>0$ (since $S_1\cap S_2\subset\operatorname{Sing}(S_1)\cap\operatorname{Sing}(S_2)$
by Step~2, $S_2$ is closed, and $R_M(r)\ne\emptyset$ for small $r$) and
$\lim_{r\downarrow 0}g(r)=0$ (because every sequence $r_k\downarrow 0$
admits a subsequence along which $r_k^{-1}S_1$ and $r_k^{-1}S_2$
converge in Hausdorff distance on $\overline{A^+_{1/2,2}(0)}$ to a
common tangent cone support $C$, without assuming tangent-cone
uniqueness or any interference from distant branches of $C$). Choose a sequence $r_j\downarrow 0$ with
\begin{equation}\label{core:scalesel}
g(r_j)\ge\frac{1}{2}\sup_{0<\rho\le r_j}g(\rho)
\qquad\text{for all }j.
\end{equation}
Passing to a subsequence, $r_j^{-1}V_1,r_j^{-1}V_2$ converge to cones
in $\mathcal C_\Lambda^{\mathrm{nf}}$ with common support $C$, locally
smoothly away from $\operatorname{Sing}(C)$, and rescaled points
$\hat q_j\in r_j^{-1}R_M(r_j)$ realizing at least $\frac{1}{2}g(r_j)$
converge to a point $q_0\in C\cap\overline{A^+_{1/2,2}(0)}$. We prove
that $q_0\in\operatorname{reg}(C)$ even if $\hat q_j$ approaches the
closed annular boundary $\partial A^+_{1/2,2}(0)$: pass to a further
subsequence of fixed type~(i) or~(ii) in the definition of
$R_M(r_j)$ whose reference planes $P_j$ converge to a limiting $n$-plane
$P_0$ (recentering at the boundary footpoints
$\hat q_{j,\partial}\to q_{0,\partial}$ in type~(ii), where
$|q_0-q_{0,\partial}|\le 2/M$). The uniform local mass bound
$\le C(n)\Lambda$ on the scaled fixed ball $B^+_3(0)$ (from the
density bound $\Lambda$) and the slope bound $\le 1/2$ uniformly bound
the sheet counts $1\le m_{i,j}\le m_{\max}(M,\Lambda)$, so after
passing to a subsequence $m_{i,j}\equiv m_i\ge 1$ is constant. Set
$\rho_0:=3/(4M)$ and $\rho_1:=1/(2M)$ in type~(i) (centered at $q_0$),
and $\rho_0:=11/(4M)$ and $\rho_1:=9/(4M)>2/M$ in type~(ii) (centered
at $q_{0,\partial}$, so $q_0$ lies strictly inside the shrunk cylinder
of radius $\rho_1$ with lateral margin $\ge 1/(4M)$ and vertical height
margin $\ge 3/(4M)$ since $\hat q_j$ lies on one of the listed graphs
with $|u_\alpha|<3/(4M)$). Since
$\hat q_j\to q_0$ (resp.\ $\hat q_{j,\partial}\to q_{0,\partial}$) and
$P_j\to P_0$, for all sufficiently large $j$ the full ordered graphs
over $P_j$ of slope $\le 1/2$ re-express via the implicit function
theorem as \emph{full} ordered smooth graphs
$\tilde u_{j,1}^{(i)}\le\dots\le\tilde u_{j,m_i}^{(i)}$ over the fixed
limiting base domain $D_{\rho_0}(0)$ (resp.\ $D^+_{\rho_0}(0)$) of
$P_0$, with no interior edges inside the cylinder over $D_{\rho_0}$
(resp.\ $D^+_{\rho_0}$), uniform gradient bound $\le 3/4$, and uniform
$C^{2,1}$ bounds from $|A|\le M$ and $|\nabla A|\le M^2$. Each
individual graph $\tilde u_{j,\alpha}^{(i)}$ solves the constant-mean-curvature
(or conformal-minimal) graph equation
$\mathcal H_{g_j}(\tilde u_{j,\alpha}^{(i)})=\pm b_i r_j\to 0$ (or
$\mathcal H_{e^{2\tilde f_j}g_j}(\tilde u_{j,\alpha}^{(i)})=0$) with
homogeneous Neumann conormal condition along $\{x_{n+1}=0\}$ in
type~(ii). By Arzel\`a--Ascoli on $D_{\rho_0}$ (resp.\ $D^+_{\rho_0}$),
each ordered sheet converges in $C^{2,\beta}$ to ordered minimal graphs
$\tilde u_1^{(i)}\le\dots\le\tilde u_{m_i}^{(i)}$, and interior and
oblique-Neumann Schauder elliptic bootstrapping on the fixed smaller
domain $D_{\rho_1}$ (resp.\ $D^+_{\rho_1}$) upgrades this to smooth
$C^\infty$ convergence. In particular, on the fixed smaller ball
$B^+_{1/(4M)}(q_0)$ (contained in the convergence cylinder in both
types, with $q_0$ lying on $\operatorname{graph}(\tilde u_\alpha^{(1)})$
for some $\alpha$), $C=\bigcup_{\alpha=1}^{m_1}\operatorname{graph}(\tilde u_\alpha^{(1)})$
is a finite union of ordered smooth minimal graphs; by the smooth
interior/free-boundary strong maximum principle, any two ordered graphs
$\tilde u_\alpha^{(1)}\le\tilde u_{\alpha+1}^{(1)}$ either coincide
identically or are disjoint, so the distinct limiting graphs are
pairwise disjoint smooth minimal graphs on $B^+_{1/(4M)}(q_0)$. Hence
$q_0\in\operatorname{reg}(C)\cap\overline{A^+_{1/2,2}(0)}$ with
$B^+_{1/(4M)}(q_0)\cap\operatorname{Sing}(C)=\emptyset$.

Fix an exhaustion $K_1\Subset K_2\Subset\cdots$ of the connected
manifold $\operatorname{reg}(C)\setminus\{0\}$ by compact connected
subdomains containing $q_0$. On each $K=K_m$ (inside a slightly larger
compact subdomain $K'\Subset\operatorname{reg}(C)\setminus\{0\}$),
patching local boundary-tangent extensions of the $g_j$-unit normal of
$C$ along $K'$ (cf.\ \cite[Lemma~4.3]{BLPS26}) via a finite smooth
partition of unity on $K'$ and normalizing yields a compatible smooth
unit vector field $Z_j$ on a tubular neighborhood of $K\subset C$ with
uniform $C^4$ bounds, tangent to $\partial M_j$ along $\partial M_j$,
equal to the $g_j$-unit normal of $C$ along $K$, and converging in
$C^4(K)$ to a boundary-tangent extension of the Euclidean unit normal of
$C$ on $K$, so that the flow $F_{Z_j}(x,s)$ preserves $\partial M_j$
identically and the adapted height difference over $K$ between two
sheets converging in $C^4(K)$ to $0$ agrees with ambient distance up to
$1+o_j(1)$. Let $u_j^{(1)}\in C^\infty(K)$ denote the reference sheet of
$r_j^{-1}S_1$ containing $\hat q_j$ (with base-point projection
$\bar q_j\in K$, $\bar q_j\to q_0$, so $F_{Z_j}(\bar q_j,u_j^{(1)}(\bar q_j))=\hat q_j$).
By Step~2, over $K$ all individual ordered sheets of $r_j^{-1}S_1$ and
$r_j^{-1}S_2$ are smooth $C^\infty$ $F_{Z_j}$-graphs over $K$ solving
the exact minimal/CMC graph equation and orthogonality condition on all
of $K$ (even if two oppositely oriented sheets of $r_j^{-1}S_2$ touch
over a small singular set of $S_2$), with $C^4(K)$-norm tending to $0$:
\begin{itemize}
\item In part~(a), all sheets of $r_j^{-1}S_1$ and $r_j^{-1}S_2$ over
$K$ are pairwise disjoint smooth minimal graphs solving
$\mathcal H_j(u)=0$ and $\mathcal B_j(u)=0$ along $\partial M_j$ (with
the sign convention $\mathcal B_j(u):=-g_j(\nu_{\Gamma_u},\mathbf n_j)$,
where $\mathbf n_j$ is the inward unit normal to $\partial M_j$). Passing
to a further subsequence, fix whether $r_j^{-1}S_2$ has sheets on only
one side or on both sides of $u_j^{(1)}$ over $K$ for all $j$. If
$r_j^{-1}S_2$ has sheets on only one side of $u_j^{(1)}$ (flipping the
sign of $Z_j$ if needed), let $u_j^{(2)}>u_j^{(1)}$ be the nearest
sheet of $r_j^{-1}S_2$ above $u_j^{(1)}$ and put
$\tilde u_j:=u_j^{(2)}-u_j^{(1)}>0$. If $r_j^{-1}S_2$ has sheets on
both sides of $u_j^{(1)}$, let $u_j^{(2),-}<u_j^{(1)}<u_j^{(2),+}$ be
the nearest sheets of $r_j^{-1}S_2$ below and above $u_j^{(1)}$, and
put $\tilde u_j^+:=u_j^{(2),+}-u_j^{(1)}>0$ and
$\tilde u_j^-:=u_j^{(1)}-u_j^{(2),-}>0$; then
$\min(\tilde u_j^+,\tilde u_j^-)$ agrees with
$\operatorname{dist}(\cdot,r_j^{-1}S_2)$ along $u_j^{(1)}$ up to
$1+o_j(1)$.
\item In part~(b), because $F_1$ is an inward $\mathcal F_{c'}$-minimizer
with phase switching across every regular sheet of $S_1$, $r_j^{-1}F_1$
cannot enclose a collapsing occupied slab of $\mathbf 1_{F_1}=1$
between two sheets of $r_j^{-1}S_1$ over any regular ball
$B_\sigma(x_0)\Subset K$ (since $C$ is non-flat and meets $\partial M_j$
orthogonally along its regular free boundary, neither sheet can contain
an open subset of $\partial M_j$; choosing a generic slicing radius
$\sigma$, deleting such a slab inside the cylinder over $B_\sigma(x_0)$
is an admissible inward competitor removing two sheets of total relative
perimeter at least $2\mathcal H^n(C\cap B_\sigma(x_0))-o_j(1)>0$ while
adding lateral boundary area $o_j(1)$ and decreasing volume, strictly
reducing $\mathcal F_{c'r_j}$). By constancy of the cone multiplicity on
connected $\operatorname{reg}(C)\setminus\{0\}$, $r_j^{-1}S_1$ has at
most two sheets ($m_1\in\{1,2\}$) over $\operatorname{reg}(C)\setminus\{0\}$.
Because $S_2\subset U\setminus F_1$, every smooth sheet of $r_j^{-1}S_2$
lies in the complement of $r_j^{-1}F_1$ (on the unique outward side of
the single sheet of $r_j^{-1}S_1$ when $m_1=1$, or inside the gap
between the two sheets of $r_j^{-1}S_1$ when $m_1=2$). Orienting
$u_j^{(1)}$ by the outward normal of $F_1$, let $u_j^{(2)}>u_j^{(1)}$
be the nearest (lowest) individual smooth $C^\infty$ ordered sheet of
$r_j^{-1}S_2$ in the $+Z_j$ direction over $K$ (strictly above
$u_j^{(1)}$ everywhere on $K$ by smooth interior and free-boundary
Hopf, since $H^{\mathrm{out}}(u_j^{(1)})=c'r_j>br_j\ge|H(u_j^{(2)})|$).
Let $\Psi_j(x):=r_j x$ denote the coordinate rescaling map from the
rescaled Fermi chart back to the original Fermi chart around $p$, and in
case~(b)(ii) set $f_j:=(f-f(p))\circ\Psi_j$ (so in the rescaled metric
$g_j=r_j^{-2}\Psi_j^* g$ we have
$n|\nabla^{g_j}f_j|_{g_j}=r_j\,n|\nabla^g f|_g\circ\Psi_j\le br_j$, and
the $g_j$-mean curvature of $r_j^{-1}S_2$ along its $g_j$-unit normal
$\nu_j$ is $n\,df_j(\nu_j)$).
Its adapted height $\tilde u_j:=u_j^{(2)}-u_j^{(1)}>0$ agrees with
$\operatorname{dist}(\cdot,r_j^{-1}S_2)$ along $u_j^{(1)}$ up to
$1+o_j(1)$, while $\mathcal H_j(u_j^{(1)})=c'r_j$,
$\mathcal H_j(u_j^{(2)})\le br_j$ (constant $\pm br_j\le br_j$ in~(b)(i),
and $n\,df_j(\nu_j)\le br_j$ in~(b)(ii)), and
$\mathcal B_j(u_j^{(2)})=\mathcal B_j(u_j^{(1)})=0$.
\end{itemize}

Set $w_j:=\tilde u_j/g(r_j)>0$ (or $w_j^\pm:=\tilde u_j^\pm/g(r_j)>0$
in the two-sided case of part~(a)). By the fundamental theorem of
calculus along the linear path
$u_j(t):=(1-t)u_j^{\mathrm{lower}}+t u_j^{\mathrm{upper}}$ ($t\in[0,1]$),
$w_j$ (resp.\ each of $w_j^+,w_j^-$) solves the exact linear elliptic
PDE and exact linear oblique boundary condition
\begin{equation}\label{core:linpde}
\tilde L_j w_j = F_j \quad\text{on }K,
\qquad
\tilde B_j w_j = 0 \quad\text{on }K\cap\partial M_j,
\end{equation}
where $\tilde L_j:=\int_0^1 D\mathcal H_j(u_j(t))\,dt$ and
$\tilde B_j:=\int_0^1 D\mathcal B_j(u_j(t))\,dt$ (with
$\mathcal B_j(u):=-g_j(\nu_{\Gamma_u},\mathbf n_j)$ in both parts~(a)
and~(b), where $\mathbf n_j$ is the inward unit normal to $\partial M_j$,
so that $D\mathcal B_j(0)\to+\partial_{x_{n+1}}$). Because the norms $\|u_j^{\mathrm{lower}}\|_{C^4(K)}$ and
$\|u_j^{\mathrm{upper}}\|_{C^4(K)}$ tend to $0$ by elliptic
bootstrapping on the smooth individual sheets, the leading
coefficients of $\tilde L_j$ converge in $C^2(K)$ (and lower-order
coefficients in $C^1(K)$) to the Jacobi operator $L_C$ of $C$
($L_C w=\operatorname{div}_C(\nabla_C w)+|A_C|^2 w$) and $\tilde B_j$
converges in $C^2$ to $\partial_{x_{n+1}}$. Moreover,
$F_j\equiv 0$ in~(a); $F_j\equiv-\Lambda_j$ or
$-(c'+b)r_j/g(r_j)\le-\Lambda_j$ in~(b)(i); and
\[
F_j=\frac{n\,df_j(\nu_j)-c'r_j}{g(r_j)}\le-\Lambda_j
\]
in~(b)(ii), where $\Lambda_j:=\frac{(c'-b)r_j}{g(r_j)}\ge 0$.

By \eqref{core:scalesel}, for every $\rho\in(0,1]$ and every
$x\in\operatorname{reg}(C)\cap A^+_{3\rho/4,3\rho/2}(0)$ (strictly
away from the annular edges $\partial A^+_{\rho/2,2\rho}(0)$) lying on
the scaled radial patch $[\rho/4,4\rho]\cdot\Omega_+(C)$ (the $\rho$-rescaling
of $[1/4,4]\cdot\Omega_+(C)$ in the persistence statement above, where
the strict full-cylinder margins of scale $\rho/M$ or $3\rho/M$ with
slope $<1/20$, $|A_C|<M/(4\rho)$, $|\nabla A_C|<M^2/(4\rho^2)$ hold on
both sides of the overlap buffer $[3\rho/(2M),5\rho/(2M)]$), the
corresponding graphical sheet point $x_j:=F_{Z_j}(x,u_j^{(1)}(x))$ on
$u_j^{(1)}$ genuinely lies in $r_j^{-1}\operatorname{reg}(S_1)$ (by the
pairwise sheet disjointness proved above) and satisfies
$r_j x_j\in R_M(\rho r_j)$ for large $j$, hence
\begin{equation}\label{core:growth}
w_j(x)\le\rho\frac{g(\rho r_j)}{g(r_j)}+o_j(1)\le 2\rho+o_j(1)
\end{equation}
(with $\min(w_j^+(x),w_j^-(x))\le 2\rho+o_j(1)$ in the two-sided
case of part~(a)). To bound $\Lambda_j$ in part~(b), fix an open
$n$-dimensional interior regular ball $B$ whose closure satisfies
$\overline B\Subset\operatorname{reg}(C)\cap A^+_{3/4,3/2}(0)\cap[1/4,4]\cdot\Omega_+(C)$
(which exists because $[1/4,4]\cdot\Omega_+(C)$ is an $n$-dimensional
radial patch around the radius-$1$ link) and a nonnegative
$\eta\in C_c^\infty(B)$ with $\int_B\eta=1$. We have $0<w_j\le 3$
uniformly on $\overline B$ for all sufficiently large $j$: if instead
$y_j\in\overline B$ had $w_j(y_j)>3$ along a subsequence, passing to a
further subsequence converging to some
$y_\infty\in\overline B\Subset\operatorname{reg}(C)\cap A^+_{3/4,3/2}(0)\cap[1/4,4]\cdot\Omega_+(C)$,
the moving-center persistence and sheet disjointness at $\rho=1$ imply
that the corresponding sheet points $x_j:=F_{Z_j}(y_j,u_j^{(1)}(y_j))$ on $u_j^{(1)}$ over $y_j$
satisfy $r_j x_j\in R_M(r_j)$ for large $j$, while the uniform small-slope
comparison between adapted graphical height and normal distance gives
$w_j(y_j)\le(1+o_j(1))\,r_j^{-1}\operatorname{dist}_g(r_j x_j,S_2)/g(r_j)\le 1+o_j(1)<3$,
a contradiction. Integrating $\tilde L_j w_j=F_j\le-\Lambda_j$ against
$\eta$ and integrating by parts twice onto $\eta$ gives
$-\Lambda_j\ge\int_B w_j(\tilde L_j^*\eta)\ge -C_0$, where
$\|\tilde L_j^*\eta\|_{L^\infty(B)}$ is uniformly bounded because the
leading coefficients of $\tilde L_j$ converge in $C^2(B)$ (hence their
second derivatives are uniformly bounded on $B$). Thus in part~(b), $\Lambda_j\le C_0$ uniformly, so
$\frac{r_j}{g(r_j)}=\frac{\Lambda_j}{c'-b}$ and
$\|F_j\|_{C^{0,\alpha}(K)}\le C_K$ are uniformly bounded in~(b)(i)
and~(b)(ii) (while in part~(a) we simply have $F_j\equiv 0$).

In part~(b) and the one-sided case of part~(a), $w_j>0$ satisfies
$w_j(\bar q_j)\in[\frac{1}{2}-o_j(1),1+o_j(1)]$ with $\bar q_j\to q_0$.
In part~(b) pass to a further subsequence with
$r_j/g(r_j)\to\lambda_\infty\in[0,\infty)$. In case~(b)(i) also
fix the sign of the second sheet's constant mean curvature along
this subsequence, since there are at most two choices. Thus $F_j$
converges smoothly on compacta to
$F_\infty\in C^\infty(\operatorname{reg}(C)\setminus\{0\})$
with $F_\infty\le 0$. By connectedness of $\operatorname{reg}(C)\setminus\{0\}$,
the interior and oblique-boundary inhomogeneous Harnack inequalities
(providing uniform upper bounds on each $K_m$ from
$w_j(\bar q_j)\le 1+o_j(1)$ and $\|F_j\|_{L^\infty(K_m)}\le C_m$)
together with $C^{2,\alpha}$ Schauder estimates applied to
\eqref{core:linpde} on $K_m$ (via diagonal extraction) yield a
nonnegative limit $w\in C^{2,\alpha}_{\mathrm{loc}}(\operatorname{reg}(C)\setminus\{0\})$
(in fact $C^\infty$ by elliptic bootstrapping since $F_\infty\in C^\infty$,
though $C^{2,\alpha}_{\mathrm{loc}}$ already suffices for Step~4) with
$w\ge 0$, $w(q_0)\ge\frac{1}{2}$,
\[
L_C w = w_{rr}+\frac{n-1}{r}w_r+\frac{1}{r^2}\big(\Delta_\Sigma w+|A_\Sigma|^2 w\big)
= F_\infty \le 0,
\qquad
\partial_{x_{n+1}} w = 0 \quad\text{on }\partial\operatorname{reg}(C),
\]
and obeying $w(r,\omega)\le 2r$ for all
$(r,\omega)\in(0,1]\times\Omega_+(C)$ by~\eqref{core:growth}. Since
$\Delta_C w\le -|A_C|^2 w\le 0$, $w\ge 0$, and $w(q_0)\ge\frac{1}{2}>0$,
the strong interior minimum principle and oblique-boundary Hopf lemma on
the connected manifold $\operatorname{reg}(C)\setminus\{0\}$ force
$w>0$ everywhere on $\operatorname{reg}(C)\setminus\{0\}$. In the
two-sided case of part~(a), at $\bar q_j\to q_0$ we have
$\min(w_j^+(\bar q_j),w_j^-(\bar q_j))\in[\frac{1}{2}-o_j(1),1+o_j(1)]$.
If one of $w_j^\pm(\bar q_j)$ diverges to $+\infty$ along a subsequence
while the other stays bounded, Harnack forces the diverging one to
$+\infty$ uniformly on every $K_m$, so the bounded one converges to a
smooth positive solution $w>0$ of $L_C w=0$, $\partial_{x_{n+1}}w=0$
obeying $w(r,\omega)\le 2r$ on $(0,1]\times\Omega_+(C)$. If both
$w_j^\pm(\bar q_j)$ stay bounded, Harnack and Schauder yield two smooth
positive solutions $w^+,w^->0$ of $L_C w^\pm=0$,
$\partial_{x_{n+1}}w^\pm=0$ with $\min(w^+,w^-)(r,\omega)\le 2r$ on
$(0,1]\times\Omega_+(C)$. For every $\delta>0$, set $u:=w^+-w^-$ (so $L_C u=0$ and
$\partial_{x_{n+1}}u=0$) and define the smooth approximation
\[
w_\delta:=\frac{1}{2}\Big(w^++w^--\sqrt{u^2+\delta^2}\Big)
\in C^\infty\big(\operatorname{reg}(C)\setminus\{0\}\big).
\]
Direct computation gives $\partial_{x_{n+1}}w_\delta=0$ on
$\partial\operatorname{reg}(C)$ and
$L_C(\sqrt{u^2+\delta^2})=\frac{\delta^2}{(u^2+\delta^2)^{3/2}}|\nabla_C u|^2+\frac{\delta^2|A_C|^2}{\sqrt{u^2+\delta^2}}\ge 0$,
hence $L_C w_\delta\le 0$ classically everywhere, with
$w_\delta\le\min(w^+,w^-)\le 2r$ on $(0,1]\times\Omega_+(C)$ and
$w_\delta\to w:=\min(w^+,w^-)>0$ uniformly on compacta as
$\delta\downarrow 0$. Observe that $w_\delta>0$ precisely where
$4w^+w^->\delta^2$: on any fixed compact radial interval
$[r_0,1]\subset(0,1]$, continuity and strict positivity of $w^+,w^-$ on
the compact set $[r_0,1]\times\overline{\Omega_+(C)}$ give
$m_{r_0}:=\min_{[r_0,1]\times\overline{\Omega_+(C)}}(4w^+w^-)>0$, so for
every $\delta\in(0,\sqrt{m_{r_0}})$ we have $w_\delta>0$ everywhere on
$[r_0,1]\times\overline{\Omega_+(C)}$ (including along the Dirichlet
boundary $[r_0,1]\times(\partial\Omega(C)\cap S^n_+)$).

\emph{Step 4: Radial ODE contradiction on the symmetric half-link.}
Recall the $\theta$-invariant domain $\Omega(C)$ and positive
eigenfunction $\phi_\Omega>0$ with eigenvalue $\mu_1<0$, restricted to
the half-link $\Omega_+(C)=\Omega(C)\cap S^n_+$. Fix any $r_0\in(0,1)$.
For any smooth $v\in C^\infty(\operatorname{reg}(C)\setminus\{0\})$
satisfying $v>0$ on $[r_0,1]\times\overline{\Omega_+(C)}$, $L_C v\le 0$,
and $\partial_{x_{n+1}}v=0$ on $\partial\operatorname{reg}(C)$ (taking
$v=w$ in the single-function cases, or $v=w_\delta$ with
$0<\delta<\sqrt{m_{r_0}}$ in the two-sided case), define
\[
f_v(r):=\int_{\Omega_+(C)}v(r,\omega)\phi_\Omega(\omega)\,d\mathcal H^{n-1}(\omega)
\qquad(r_0\le r\le 1).
\]
Integrating $L_C v\le 0$ against $\phi_\Omega$ over $\Omega_+(C)$ and
applying Green's second identity (the boundary integral along
$\Omega_+(C)\cap\{x_{n+1}=0\}$ vanishes identically because both
$\partial_{x_{n+1}}v=0$ and $\partial_{x_{n+1}}\phi_\Omega=0$, while
on $\partial\Omega(C)\cap S^n_+$ we have $\phi_\Omega=0$, $v>0$, and
$\partial_{\nu_{\mathrm{out}}}\phi_\Omega\le 0$, and $\mu_1 f_v(r)<0$)
yields
\[
f_v''(r)+\frac{n-1}{r}f_v'(r)
\le-\frac{1}{r^2}\int_{\Omega_+(C)}(\Delta_\Sigma v+|A_\Sigma|^2 v)\phi_\Omega
=\frac{\mu_1}{r^2}f_v(r)+\frac{1}{r^2}\int_{\partial\Omega(C)\cap S^n_+}v\,\partial_{\nu_{\mathrm{out}}}\phi_\Omega
\le 0
\]
for all $r\in[r_0,1]$. Hence $(r^{n-1}f_v'(r))'\le 0$ on $[r_0,1]$; in
the variable $\tau:=r^{2-n}\in[1,r_0^{2-n}]$, this states precisely that
$F_v(\tau):=f_v(\tau^{-1/(n-2)})$ is concave on $[1,r_0^{2-n}]$. Sending
$\delta\downarrow 0$ in the two-sided case preserves concavity on
$[1,r_0^{2-n}]$, and exhausting as $r_0\downarrow 0$ shows that in every
case $F(\tau):=\int_{\Omega_+(C)}w(\tau^{-1/(n-2)},\omega)\phi_\Omega(\omega)\,d\mathcal H^{n-1}(\omega)$
is a strictly positive concave function on $[1,\infty)$ satisfying
$0<F(\tau)\le 2\tau^{-1/(n-2)}\int_{\Omega_+(C)}\phi_\Omega\to 0$ as
$\tau\to+\infty$. Choosing $\tau_2>\tau_1\ge 1$ with $F(\tau_2)<F(\tau_1)$,
concavity yields $F(\tau)\le F(\tau_2)+\frac{F(\tau_2)-F(\tau_1)}{\tau_2-\tau_1}(\tau-\tau_2)\to-\infty$
as $\tau\to+\infty$, contradicting $F>0$. This completes the proof.
\end{proof}

\subsection{Interior touching, decomposition, and crossing-parity cuts}\label{core:cuts:subsec}

\begin{lemma}[No interior touching singularities]\label{core:notouchsing}
Unconditionally (without any finiteness assumption on the set of walls),
let $S\subset(M^{n+1},\partial M,g)$ be a wall (or any embedded locally
free-boundary stable minimal hypersurface satisfying~(W1)--(W2)). Every
interior touching point $x\in\operatorname{Touch}(S)=(S\setminus\overline{\operatorname{reg}_b(S)})\cap\partial M$
lies in $\operatorname{reg}_i(S)$ (i.e., $x\notin\operatorname{Sing}(S)$).
\end{lemma}

\begin{proof}
Fix $x\in\operatorname{Touch}(S)$, and choose a small ball
$B_r(x)\subset\widehat M$ disjoint from $\overline{\operatorname{reg}_b(S)}$
with $B_r(x)\cap M\subset W_x$ (a stability neighborhood of $x$ from~(W2)).
Then $\operatorname{reg}(S)\cap B_r(x)$ is a smooth minimal hypersurface
without boundary in $B_r(x)\setminus\operatorname{Sing}(S)$ with genuine
geometric $H_S\equiv 0$ by~(W1). Since
$\dim_{\mathcal H}(\operatorname{Sing}(S))\le n-7$,
$B_r(x)\setminus\operatorname{Sing}(S)$ is simply connected, so
$\operatorname{reg}(S)\cap B_r(x)$ is automatically two-sided, and
\cite[Proposition~B.5]{BLPS26} shows that $|S|$ is interior-stationary
in $B_r(x)\subset\widehat M$. Any tangent cone
$\mathbf C\in\operatorname{VarTan}(|S|,x)$ is therefore an
interior-stationary integral $n$-cone in $\mathbb{R}^{n+1}$ supported
in the closed half-space $\{x_{n+1}\ge 0\}$ with
$0\in\operatorname{spt}\|\mathbf C\|$. By White's stationary integral
decomposition theorem \cite[Theorem~4(2)]{Whi10} applied to the
mean-convex half-space $\{x_{n+1}\ge 0\}$, $\mathbf C=\mathbf W+\mathbf W'$
where $\mathbf W,\mathbf W'$ are stationary integral varifolds with
$\operatorname{spt}\|\mathbf W\|=\{x_{n+1}=0\}$ and
$\operatorname{spt}\|\mathbf W'\|\cap\{x_{n+1}=0\}=\emptyset$. By the
constancy theorem on the smooth plane $\{x_{n+1}=0\}$, $\mathbf W=m|\{x_{n+1}=0\}|$
for a positive integer $m\ge 1$ (so $\mathbf W$ is itself a cone, and
hence $\mathbf W'=\mathbf C-\mathbf W$ is also a cone); since
$0\notin\operatorname{spt}\|\mathbf W'\|$, conicality forces
$\mathbf W'=0$, whence $\operatorname{spt}\|\mathbf C\|=\{x_{n+1}=0\}$.
Hence every tangent cone of $|S|$ at $x$ has support $\{x_{n+1}=0\}$, so
for sufficiently small $R\downarrow 0$, interior monotonicity gives
Hausdorff confinement of $S\cap B_R(x)$ into height $o(R)$ over
$\partial M$; consequently, on the smaller buffered Fermi cylinder
$B^n_{R/4}(x)\times[0,R/2)\subset B_R(x)\cap M\subset W_x$, the
hypersurface $S$ lies within height $o(R)\ll R/4$ of $\partial M$ and
has vanishing normalized $L^2$ tilt-excess $E_{S,P}(R/4)\to 0$ (verifying
all hypotheses of \cite[Theorems~1.11 and~1.12(ii)]{BLPS26}). Embedded
boundary-parallel sheeting \cite[Theorem~1.12(ii)]{BLPS26} (using
two-sidedness and~(W2)) then decomposes $S$ over $B^n_{R/8}(x)$ into
finitely many ordered smooth minimal graphs
$0\le u_1\le\dots\le u_m$ over $\partial M$ with $u_1(x)=0$; by the
smooth interior Hopf maximum principle, any sheet touching $u_1$ at $x$
coincides with $u_1$, and multiplicity~$1$ of $|S|$ forces $u_1$ to be
isolated (giving $m=1$ after shrinking the neighborhood around $x$), so
$S$ is a single smooth minimal graph over $\partial M$ near $x$ and
$x\in\operatorname{reg}_i(S)$.
\end{proof}

\begin{lemma}\label{core:decompose}
Let $V$ be a locally free-boundary stable embedded free-boundary
stationary integral $n$-varifold in a smooth relatively open subset
$W\subset(M^{n+1},\partial M,g)$ with compact support satisfying~(W1)--(W2)
(genuine geometric $H\equiv 0$ on $\operatorname{reg}_i(V)$ and
orthogonal contact along $\operatorname{reg}_b(V)$, with
$\dim_{\mathcal H}(\operatorname{Sing}(V))\le n-7$). Then the connected
components of $\operatorname{spt}\|V\|$ are finitely many disjoint
walls, each having connected regular part and carrying a single
positive integer multiplicity. Moreover, any two walls $S_1,S_2$ in $(M,\partial M,g)$ lying mutually
on one side of each other (meaning that near every common point in
$\operatorname{reg}(S_1)\cap\operatorname{reg}(S_2)$, each lies locally
on one side of the other in the smooth ambient extension $\widehat M$,
ruling out transverse orthogonal--tangential crossings) either coincide
or are disjoint.
\end{lemma}

\begin{proof}
On $\operatorname{reg}(V)$ the multiplicity $\theta$ is locally
constant: away from interior touching points this is the standard
constancy theorem for stationary interior varifolds
\cite[Theorem~4.6(3)]{All72} (and \cite{Sim83}), which suffices on
$\operatorname{reg}(V)$ because $\operatorname{reg}_b(V)$ has
$\mathcal H^n$-measure zero and $\operatorname{reg}_i(V)$ is dense in
$\operatorname{reg}(V)$, while near any interior touching point
$x\in\operatorname{reg}_i(V)\cap\partial M$, $V$ is supported on a
smooth minimal graph $\Gamma_u:=\operatorname{graph}(u)=\{t=u(y)\ge 0\}$
with genuine geometric mean curvature $H_{\Gamma_u}\equiv 0$ over a
base ball $B^n_\rho\subset\partial M$ in Fermi coordinates
$(y,t)$ ($g=dt^2+h_t(y)$). We verify that the nonnegative integer
density $\theta$ of any free-boundary stationary integral $n$-varifold
supported in $\Gamma_u$ (even if $\theta$ may vanish on part of
$\Gamma_u$) is constant on $\Gamma_u$: for any smooth compactly
supported tangential vector field $W\in C_c^\infty(\Gamma_u;T\Gamma_u)$,
since the upward unit normal $\nu_{\Gamma_u}$ satisfies
$g(\nu_{\Gamma_u},\partial_t)>0$ everywhere on $\Gamma_u$, set
$f:=-g(W,\partial_t)/g(\nu_{\Gamma_u},\partial_t)\in C_c^\infty(\Gamma_u)$.
Then $W+f\nu_{\Gamma_u}$ is everywhere orthogonal to $\partial_t$ along
$\Gamma_u$, so $(W+f\nu_{\Gamma_u})(y,u(y))=\sum_{a=1}^n Y^a(y)\partial_{y^a}$
for a unique smooth compactly supported horizontal field $Y$ on
$B^n_\rho$. Choosing a smooth ambient cutoff $\eta(y,t)$ compactly supported in
the Fermi chart with $\eta\equiv 1$ on a neighborhood of
$\operatorname{supp}(W)$, the ambient horizontal field
$X(y,t):=\eta(y,t)\sum_{a=1}^n Y^a(y)\partial_{y^a}$
satisfies $X(y,0)=\eta(y,0)Y(y)\in T_{(y,0)}\partial M$ everywhere on
$\partial M$, so $X\in\mathfrak X^{\mathrm{tan}}(M)$ is admissible.
Because $X|_{\Gamma_u}=W+f\nu_{\Gamma_u}$ and $H_{\Gamma_u}\equiv 0$,
we have
$\operatorname{div}_{\Gamma_u}X=\operatorname{div}_{\Gamma_u}W+f\operatorname{div}_{\Gamma_u}\nu_{\Gamma_u}=\operatorname{div}_{\Gamma_u}W$
pointwise on $\Gamma_u$, whence
\[
0=\delta V(X)=\int_{\Gamma_u}\theta\,\operatorname{div}_{\Gamma_u}W\,d\mathcal H^n
\]
for every $W\in C_c^\infty(\Gamma_u;T\Gamma_u)$, forcing $\theta$ to be
constant on $\Gamma_u$ across touching patches as well. (Note that this
local constancy argument, together with local mass domination,
\cite[Proposition~B.5]{BLPS26}, and $2$-capacity stability extension,
applies verbatim to any locally finite-mass embedded free-boundary
stationary integral varifold $V$ satisfying~(W1)--(W2) on a smooth
relatively open subset $W$ without requiring compact support of $V$ in
$W$, so its unit-weight support $|\operatorname{spt}\|V\||$ is locally
free-boundary stationary and satisfies~(W1)--(W2) on $W$.)
Let $\Gamma$ be one connected component of $\operatorname{reg}(V)$ with
unit weight. Its area in small balls centered at any point of
$\overline{\Gamma}$ is at most $C r^n$ by domination and the intrinsic
interior and boundary monotonicity formulas (Step~4 of
Theorem~\ref{exhaustion:blps_c}, cf.\ \cite{All72,GLZ20} for the
embedded Euclidean-ambient counterpart). Since $\mathcal H^{n-2}(\operatorname{Sing}(V))=0$,
\cite[Proposition~B.5]{BLPS26} shows that $|\Gamma|$ is free-boundary
stationary in $W$. Moreover, $\overline{\Gamma}$ satisfies~(W1)--(W2):
if $x\in\operatorname{reg}(\overline{\Gamma})\setminus\Gamma\subset\operatorname{Sing}(V)$,
then on a stability neighborhood $W_x$ of $x$ for $V$, every
$\varphi\in C_c^{0,1}(\operatorname{reg}(\overline{\Gamma})\cap W_x)$
is approximated in $W^{1,2}(\operatorname{reg}(\overline{\Gamma})\cap W_x)$
by $\varphi\chi_k\in C_c^{0,1}(\Gamma\cap W_x)$ using $2$-capacity
cutoffs $\chi_k$ vanishing near $\operatorname{Sing}(V)\cap\overline{\Gamma}$
($\mathcal H^{n-2}(\operatorname{Sing}(V))=0$), extending~\eqref{core:stab}
across any newly included regular points of $\overline{\Gamma}$.

For any two distinct connected components $\Gamma_1,\Gamma_2$ of
$\operatorname{reg}(V)$, we have $\Gamma_1\cap\Gamma_2=\emptyset$, and
moreover $\operatorname{reg}(\overline{\Gamma}_1)\cap\operatorname{reg}(\overline{\Gamma}_2)=\emptyset$.
Indeed, suppose $x\in\operatorname{Sing}(V)$ were regular for both
$\overline{\Gamma}_1$ and $\overline{\Gamma}_2$:
\begin{itemize}
\item if one closure (say $\overline{\Gamma}_1$) is boundary-orthogonal
at $x\in\partial M$ while the other ($\overline{\Gamma}_2$) is
interior-touching tangent to $\partial M$ at $x$, then extending
$\overline{\Gamma}_1$ smoothly across $\partial M$ in local Fermi
coordinates as $\{f=0\}$ with $df_x(\mathbf n)=0$ and
$df_x|_{T_x\partial M}\ne 0$ and restricting $f$ to the tangential
graph $\overline{\Gamma}_2=\{t=v(y)\ge 0\}$ gives
$d(f|_{\overline{\Gamma}_2})_x\ne 0$ (since
$T_x\overline{\Gamma}_2=T_x\partial M$). Thus
$\{f|_{\overline{\Gamma}_2}=0\}\subset\overline{\Gamma}_2\subset\{t\ge 0\}=M$
is a smooth $(n-1)$-dimensional intersection in $M$ through $x$, which
cannot lie in $\operatorname{Sing}(V)$ ($\dim_{\mathcal H}\le n-7<n-1$),
contradicting $\Gamma_1\cap\Gamma_2=\emptyset$;
\item otherwise, either $x$ is an interior/double-touching point or
both closures are boundary-orthogonal at $x\in\partial M$. If their
tangent planes at $x$ differ, transversality immediately yields an
$(n-1)$-dimensional intersection in $M$ (hitting $\Gamma_1\cap\Gamma_2$
outside $\operatorname{Sing}(V)$), impossible. If they share the same
tangent plane at $x$, their local graphical difference $u$ over a disk
$D_\rho$ in $\widehat M$ (or half-disk $D^+_\rho$ with homogeneous
Neumann condition $\partial_t u=0$ on $\{t=0\}$ when both are
boundary-orthogonal) solves a homogeneous linear elliptic minimal-graph
PDE $Lu=0$ with $u(0)=0$. Because $\Gamma_1\cap\Gamma_2=\emptyset$,
every zero of $u$ on $D_\rho$ (resp.\ $D^+_\rho$) must project into the
image $\pi(\operatorname{Sing}(V))$ of the singular set of $V$. Since
$\dim_{\mathcal H}(\pi(\operatorname{Sing}(V)))\le n-7$, its
complement $D_\rho\setminus\pi(\operatorname{Sing}(V))$ (resp.\
$D^+_\rho\setminus\pi(\operatorname{Sing}(V))$) is connected; hence $u$
does not vanish on that dense connected complement and therefore has a
definite sign there and, by continuity, on all of $D_\rho$ (resp.\
$D^+_\rho$). The smooth interior or oblique-Neumann strong maximum
principle then forces $u\equiv 0$ on $D_\rho$ (resp.\ $D^+_\rho$),
giving local coincidence of $\overline{\Gamma}_1$ and
$\overline{\Gamma}_2$ and contradicting $\Gamma_1\cap\Gamma_2=\emptyset$.
\end{itemize}
Theorem~\ref{core:maxp}(a)
immediately implies $\overline{\Gamma}_1\cap\overline{\Gamma}_2=\emptyset$.
Thus the closures of the regular components are pairwise disjoint walls
with connected regular parts. Each carries uniformly positive mass by
interior/boundary monotonicity at a regular point, so there are
finitely many, and they exhaust $\operatorname{spt}\|V\|$ since
$\mathcal H^n(\operatorname{Sing}(V))=0$. Finally, if two walls
$S_1,S_2$ lie mutually on one side of each other and meet, then
$\operatorname{reg}(S_1)\cap\operatorname{reg}(S_2)\ne\emptyset$ by
Theorem~\ref{core:maxp}(a) (and at every common regular point, the mutual
local one-sidedness condition prevents transverse orthogonal--tangential
contact and places the local graphical difference in the smooth strong
maximum principle). Removing the closed set
$\operatorname{Sing}(S_1)\cup\operatorname{Sing}(S_2)$ (codimension at
least $7$ in each $\operatorname{reg}(S_i)$) leaves connected smooth
manifolds $\operatorname{reg}(S_i)\setminus(\operatorname{Sing}(S_1)\cup\operatorname{Sing}(S_2))$
whose nonempty intersection is closed by continuity and open by the
smooth Hopf / free-boundary maximum principle, hence equal to both
connected remainders; taking closures yields $S_1=S_2$.
\end{proof}

\begin{lemma}[Crossing-parity finite cover with boundary]\label{core:cuts}
Cut $(M^{n+1},\partial M,g)$ along a finite disjoint collection of
walls $S_1,\dots,S_k$ (none of which is a boundary component of
$\partial M$). Let $(N,\partial N,g)$ be the compact connected
Riemannian finite cover of $(M,\partial M,g)$ associated to the
crossing homomorphism $\pi_1(M)\to(\mathbb Z/2\mathbb Z)^k$ defined by
mod-$2$ intersection with the regular interior
$\operatorname{reg}_i(S_i)\cap\operatorname{int}(M)$ ($1\le i\le k$).
Then:
\begin{enumerate}
\item[(a)] Every connected component $W$ of
$\operatorname{int}(M)\setminus\bigcup_{i=1}^k S_i$ lifts
isometrically to a connected open subset (still denoted $W$) of
$\operatorname{int}(N)$. Its closure $\widehat W\subset N$ has
relatively open free face
$\partial_0 W:=\partial N\cap(\widehat W\setminus\bigcup_l\widetilde S_l)$
such that $W\cup\partial_0 W=\widehat W\setminus\bigcup_l\widetilde S_l$
is relatively open in $N$, and its boundary in $N\setminus\partial_0 W$
is contained in finitely many disjoint lifted walls
$\widetilde S_1,\dots,\widetilde S_q$, each a connected two-sided wall
in $N$ covering some $S_i$ with degree $1$ (if $S_i$ is two-sided) or
$2$ (if $S_i$ is one-sided).
\item[(b)] At every regular point of $\widetilde S_l$ in
$\operatorname{int}(N)$ (i.e.\ away from $\operatorname{Touch}(\widetilde S_l)$)
and every regular boundary-orthogonal point
$x\in\operatorname{reg}_b(\widetilde S_l)$, $\widetilde S_l$ separates
a local neighborhood in $N$ into two sides. At every interior touching
point $q\in\operatorname{Touch}(\widetilde S_l)$ (smooth by
Lemma~\ref{core:notouchsing}, locally $t=u(y)\ge 0$ in Fermi
coordinates), the proper side $\{t>u(y)\}$ approaches every point of
$\widetilde S_l$ near $q$, while any chamber on the pinched side
$\{0<t<u(y)\}$ occupies one or more connected components of
$\{0<t<u(y)\}$ (which is empty if $u\equiv 0$ near $q$).
\end{enumerate}
\end{lemma}

\begin{proof}
Since $\operatorname{int}(M)\hookrightarrow M$ is a homotopy
equivalence and for every wall $S_i$ both $\operatorname{reg}_b(S_i)$
and $\operatorname{Touch}(S_i)$ lie in $\partial M$, the intersection
$S_i\cap\operatorname{int}(M)$ is a closed subset of $\operatorname{int}(M)$
whose regular part $\operatorname{reg}_i(S_i)\cap\operatorname{int}(M)$
is smooth outside $\operatorname{Sing}(S_i)\cap\operatorname{int}(M)$ of
codimension at least $8$. Every loop and homotopy of loops in $M$
retracts into $\operatorname{int}(M)$ along an inward boundary collar
and perturbs generically off $\bigcup_i\operatorname{Sing}(S_i)$ to
meet $\bigcup_i(\operatorname{reg}_i(S_i)\cap\operatorname{int}(M))$
transversely, yielding a well-defined crossing homomorphism
$\varphi:\pi_1(M)\to(\mathbb Z/2\mathbb Z)^k$.

Let $\pi:(N,\partial N,g)\to(M,\partial M,g)$ be the finite cover
corresponding to $\ker(\varphi)$. Every loop in
$W\subset\operatorname{int}(M)\setminus\bigcup_i S_i$ lies in
$\ker(\varphi)$, so $W$ lifts isometrically into $\operatorname{int}(N)$.
By Lemma~\ref{core:decompose}, the connected components of
$\pi^{-1}(S_i)$ are pairwise disjoint walls in $N$, each with connected
dense regular part. To evaluate $\varphi$ on a loop $\gamma$ in
$\operatorname{reg}(S_i)$, first move the loop slightly off the regular
edge. Apply the normal-section construction in Step~1 of
Theorem~\ref{core:maxp} along this loop. The push uses only a compact
regular patch and works in an arbitrary ambient manifold. The simple
zeros compute the normal orientation character of $\gamma$ in the
$i$-th crossing coordinate. All other coordinates vanish by compactness
and disjointness of the walls. Equivalently one can choose the inward
normal on touching charts and local unit normals on interior charts
along a finite subdivision of the loop. A change of label then requires
one crossing in an interior overlap. Hence for every component
$\widetilde S_l$ of $\pi^{-1}(S_i)$,
the restriction $\pi|_{\operatorname{reg}(\widetilde S_l)}:\operatorname{reg}(\widetilde S_l)\to\operatorname{reg}(S_i)$
is a covering map of degree $d\in\{1,2\}$ ($d=1$ if $S_i$ is two-sided,
$d=2$ if one-sided), and $\widetilde S_l$ is two-sided in $N$. To transfer the covering degree across $\operatorname{Sing}(S_i)$, take
any $p\in\operatorname{Sing}(S_i)$ and an evenly covered ball/half-ball
$B^+_\rho(p)\subset M$. Because $\pi^{-1}(S_i)$ has finitely many
pairwise disjoint compact components (Lemma~\ref{core:decompose}),
shrinking $\rho>0$ ensures that each lifted ball
$\widetilde B^+_\rho(\tilde p)$ centered at a preimage
$\tilde p\in\pi^{-1}(p)$ avoids all other lifted components of
$\pi^{-1}(S_i)$ and meets only the unique component containing
$\tilde p$. Since each component is the closure of its regular part,
$\widetilde B^+_\rho(\tilde p)$ meets $\widetilde S_l$ if and only if
$\widetilde B^+_\rho(\tilde p)\cap\operatorname{reg}(\widetilde S_l)\ne\emptyset$,
so exactly $d$ of the lifted balls belong to $\widetilde S_l$ (matching
the degree on $\operatorname{reg}(S_i)\cap B^+_\rho(p)$). Thus
$\pi|_{\widetilde S_l}:\widetilde S_l\to S_i$ has degree $d$
everywhere. The remaining assertions in~(a)--(b) follow from local
smoothness on $\operatorname{reg}(\widetilde S_l)$ and
Lemma~\ref{core:notouchsing}.
\end{proof}

Cutting $M$ along a further wall $\bar\Sigma\subset M$ disjoint from
the previous base cut walls $\bar S_1,\dots,\bar S_k$ appends one
crossing coordinate $\varphi_{\bar\Sigma}:\pi_1(M)\to\mathbb Z/2\mathbb Z$
to the base parity homomorphism $\pi_1(M)\to(\mathbb Z/2\mathbb Z)^k$,
producing a direct simultaneous base parity cover
$N_{\mathrm{base}}\to N\to M$ within the exact same family of
Lemma~\ref{core:cuts}. Over small neighborhoods of the old walls
disjoint from $\bar\Sigma$, the extra cover $N_{\mathrm{base}}\to N$
is trivial.

\subsection{Extended-manifold perimeter and pinched-side instability}\label{core:pinched:subsec}

Let $(N,\partial N,g)\subset(\widehat N,g)$ be a compact finite cover
from Lemma~\ref{core:cuts} embedded smoothly in its closed ambient
extension $(\widehat N,g)$, and let $U_{\mathrm{ch}}:=W\cup\partial_0 W\subset N$
be an open chamber bounded by finitely many disjoint two-sided walls
$S_1,\dots,S_q$, which may include any closed minimal components of
$\partial N$ designated as obstacle walls for a given comparison problem
(whether or not those components are inward minimizing, removing each
designated obstacle component from the free face $\partial_0 W$; in
Subsection~\ref{core:choice:subsec}, admissible chambers are
parameterized by pairs $(\mathcal C_{\mathrm{int}},\mathcal C_{\mathrm{bdry}})$
of pairwise disjoint walls in $M$ where $\mathcal C_{\mathrm{int}}$
consists of interior-entering walls and $\mathcal C_{\mathrm{bdry}}$
consists of closed minimal components of $\partial M$ disjoint from
$\bigcup_{\bar S\in\mathcal C_{\mathrm{int}}}\bar S$, while a
non-minimizing closed minimal component of $\partial_0 U$ may still be
temporarily designated as an obstacle wall for a comparison problem in
Lemma~\ref{core:separation} and Proposition~\ref{core:package}). A wall $S_j$ is
\emph{incident} to $W$ if $\overline W\cap S_j\ne\emptyset$.
Only incident walls are counted as boundary walls of $W$. A chamber
in a lower pocket can be incident to just part of a wall.

At $q\in\operatorname{Touch}(S_j)\cap\overline W$ write the wall in
a Fermi chart as $t=u(y)\ge0$ (Lemma~\ref{core:notouchsing}) and put
$L_q=\{0<t<u(y)\}$ in this chart. Call the incidence \emph{proper at
$q$} if $W\cap B_r(q)\cap L_q=\emptyset$ for some sufficiently small
$r>0$, and \emph{pinched at $q$} if this intersection is nonempty for
every sufficiently small $r>0$. An incident wall is \emph{pinched on
the $W$-side} if it has a pinched incidence. Otherwise it is
\emph{proper on the $W$-side}.

\emph{Full incidence in the absence of pinching.}
For the chambers in Lemma~\ref{core:cuts}, we show that every proper
incident wall satisfies $S_j\subset\overline W$ and $W$ occupies a
full local side at every regular point. This assertion requires no
minimizing hypothesis. First, in a small chart avoiding the other
walls, $W$ cannot occupy both local sides of a regular sheet. At an
interior point this would give a short transverse segment with both
endpoints in $W$. The same segment can be taken strictly inside $N$
near an orthogonal edge. At a touching point the upper region
$\{t>u(y)\}$ in a small product box is connected, and each lower pocket
over a component of $\{u>0\}$ is connected. If $W$ meets the upper
region and a lower pocket, it contains both, so we can take a vertical
segment through the sheet over that pocket. Closing the segment by
a path in $W$ gives a loop in $N$ whose projection crosses the
corresponding base wall exactly once, contrary to the covering
homomorphism. A designated boundary component has only the interior
side to begin with.

Now $I_j=\overline W\cap\operatorname{reg}(S_j)$ is nonempty.
Otherwise choose $p\in\overline W\cap\operatorname{Sing}(S_j)$ and
a small coordinate ball or half-ball about $p$ avoiding all other
walls. Its ambient interior minus $\operatorname{Sing}(S_j)$ is
connected by the dimension bound. The intersection of $W$ with this
punctured interior would be nonempty, open and closed there, since
the relative boundary of $W$ in $\operatorname{int}N$ lies on the
cut walls and no regular point of $S_j$ is incident. This is impossible
as regular points of $S_j$ in $\operatorname{int}N$ approach $p$.
Indeed for $p$ interior this follows from density of the regular set,
and for $p$ on $\partial N$ Lemma~\ref{core:notouchsing} places $p$
in the closure of the regular free edge, whose points are themselves
approached from the interior.

The set $I_j$ is relatively closed in the connected regular locus
(Lemma~\ref{core:decompose}). It is also relatively open if there is
no pinched incidence. At an interior or orthogonal point $W$ occupies
one connected side of a small chart, whose closure contains the whole
local sheet. At an incident touching point, shrink the box to exclude
the lower region from $W$. Then $W$ meets and contains the connected
upper region, with the same closure property. Thus $I_j$ equals the
whole regular locus. Its local sides agree on overlaps, and taking
closures gives full incidence. In particular at every touching point
of a proper wall the chamber occupies the upper side and
$\overline{\partial_0 W}$ misses that point.

To formulate perimeter minimization with exterior data $e_j\in\{0,1\}$
on each wall $S_j$ with guaranteed BV lower semicontinuity, zero trace
ambiguity, and an unconditionally smooth ambient manifold-with-boundary
even when a single wall exhibits mixed pinching or disconnected lower
pockets, we construct a \emph{local extended chamber manifold}
$N_{\mathrm{ext}}(W)\subset\widehat N$ as follows. Fix a small
two-sided Fermi collar $\partial N\times(-\tau_0,\tau_0)\subset\widehat N$
around $\partial N$ (with $t>0$ inside $N$) and pairwise disjoint open
neighborhoods $T_1,\dots,T_q\subset\widehat N$ of $S_1,\dots,S_q$.
Let $E_{\mathrm{prop}}\subset\partial N$ be the set of all boundary
points belonging either to a closed minimal boundary wall
$S_j\subset\partial N$ or to a proper touching point
$q\in\operatorname{Touch}(S_j)\cap\overline W$ where $W$ occupies the
upper side $\{t>u(y)\}$ in a neighborhood of $q$. Near every point $q\in E_{\mathrm{prop}}$, $W$ is separated from
$\partial N$ by $S_j$ (occupying $\{t>u(y)\}$ in a full neighborhood of
$q$ in $N$, or the interior side of a closed boundary component $S_j$),
so a neighborhood of $q$ in $\partial N$ is disjoint from $\partial_0 W$,
giving $\overline{\partial_0 W}\cap E_{\mathrm{prop}}=\emptyset$.
Similarly, every point $q\in E_{\mathrm{prop}}$ lies either in a closed
minimal component $S_j\subset\partial N$ (which has
$\operatorname{reg}_b(S_j)=\emptyset$ and is an open-and-closed
component of $\partial N$) or in a smooth interior-touching graph patch
$t=u(y)\ge 0$ of some $S_j$ disjoint from $\operatorname{reg}_b(S_j)$
and from all other walls $S_l$ ($l\ne j$); hence every
$q\in E_{\mathrm{prop}}$ possesses an open neighborhood
$B^n_{\delta_q}(q)\subset\partial N$ disjoint from
$\bigcup_{l=1}^q\operatorname{reg}_b(S_l)$. Conversely, if $E_{\mathrm{prop}}=\emptyset$, we simply take $\psi\equiv 0$
and set $U_{\mathrm{free}}:=\partial N$ (so $N_\psi=N$,
$C_{\mathrm{zero}}=\partial N$, and no exterior shift is needed). Otherwise ($E_{\mathrm{prop}}\ne\emptyset$), near any
regular free-boundary point $x\in\operatorname{reg}_b(S_j)$, $S_j$ is a
smooth embedded graph meeting $\partial N$ orthogonally (transversely)
and disjoint from all other compact walls $S_l$ ($l\ne j$), which
prevents points of $E_{\mathrm{prop}}$ from accumulating at $x$; hence
every $x\in\operatorname{reg}_b(S_j)$ has
$\operatorname{dist}(x,E_{\mathrm{prop}})>0$. Choosing a ball
$B^n_{\rho_x}(x)\subset\partial N$ of radius
$\rho_x<\frac{1}{2}\operatorname{dist}(x,E_{\mathrm{prop}})$ gives
$\operatorname{dist}(y,E_{\mathrm{prop}})>\frac{1}{2}\operatorname{dist}(x,E_{\mathrm{prop}})$
for all $y\in B^n_{\rho_x}(x)$. If a sequence $y_k\in B^n_{\rho_{x_k}}(x_k)$
converged to $q\in E_{\mathrm{prop}}$, then
$\operatorname{dist}(x_k,E_{\mathrm{prop}})<2\operatorname{dist}(y_k,E_{\mathrm{prop}})\to 0$
and hence $\rho_{x_k}\to 0$ and $x_k\to q$, contradicting
$B^n_{\delta_q}(q)\cap\bigcup_l\operatorname{reg}_b(S_l)=\emptyset$.
Thus no sequence in
$U_{\mathrm{free}}:=\bigcup_{j=1}^q\bigcup_{x\in\operatorname{reg}_b(S_j)}B^n_{\rho_x}(x)$
can accumulate on $E_{\mathrm{prop}}$ (even near $\operatorname{Sing}(S_j)$),
and the closed subset
$C_{\mathrm{zero}}:=\overline{\partial_0 W}\cup\overline{U_{\mathrm{free}}}\subset\partial N$
is disjoint from $E_{\mathrm{prop}}$. By Whitney's smooth function
theorem, choose $\psi\in C^\infty(\partial N)$ with
$0\le\psi<\tau_0/2$ and $\{\psi=0\}=C_{\mathrm{zero}}$, and define the
compact \emph{smooth} manifold-with-boundary
\[
N_\psi:=\big(N\setminus(\partial N\times[0,\tau_0))\big)
\cup\big\{(y,t)\in\partial N\times(-\tau_0,\tau_0):t\ge-\psi(y)\big\}
\subset\widehat N,
\]
whose boundary is the smooth hypersurface $\{t=-\psi(y)\}$. Now define
the open subset of $N_\psi$:
\[
N_{\mathrm{ext}}(W):=W\cup\partial_0 W\cup\bigcup_{j=1}^q\big(T_j\cap N_\psi\big)
\subset N_\psi.
\]
As an open subset of the smooth manifold-with-boundary $N_\psi$,
$N_{\mathrm{ext}}(W)$ is unconditionally a smooth manifold-with-boundary
with pairwise disjoint exterior neighborhoods
$C_j^{\mathrm{ext}}:=(T_j\cap N_\psi)\setminus\overline W$ (which
automatically include any unused lower pinched pockets inside $T_j\cap N$,
avoiding any non-smooth corner). Moreover:
\begin{itemize}
\item along $\overline{\partial_0 W}$ and on the open neighborhood
$U_{\mathrm{free}}$ of every $\operatorname{reg}_b(S_j)$, $\psi\equiv 0$
so $\partial N_{\mathrm{ext}}(W)$ coincides identically with $\partial N$;
\item every point $q\in E_{\mathrm{prop}}$ (every proper touching point
and every closed minimal boundary wall $S_j\subset\partial N$) satisfies
$\psi(q)>0$ and therefore lies strictly in the \emph{interior}
$\operatorname{int}(N_{\mathrm{ext}}(W))$;
\item every pinched touching point $q\in\operatorname{Touch}(S_j)\cap\overline W$
belongs to $\overline{\partial_0 W}\subset C_{\mathrm{zero}}$, so
$\psi(q)=0$ and $q\in\partial N_{\mathrm{ext}}(W)$ is a smooth boundary
point of $N_{\mathrm{ext}}(W)$, where $W$ has zero ambient density and
all unused lower pockets in $C_j^{\mathrm{ext}}$ carry the fixed
exterior datum $e_j$.
\end{itemize}
For any Caccioppoli set $F\subset W$ and prescribed exterior values
$e_j\in\{0,1\}$ on $S_j$, let $\widetilde F\subset N_{\mathrm{ext}}(W)$
be the extension equal to $F$ on $W$ and to $e_j$ on $C_j^{\mathrm{ext}}$,
and define the \emph{extended-manifold perimeter}
\begin{equation}\label{core:pext}
\mathcal P_W(F;\{e_j\}):=P\big(\widetilde F;N_{\mathrm{ext}}(W)\big),
\end{equation}
that is, the standard relative perimeter of $\widetilde F$ inside the
smooth manifold-with-boundary $N_{\mathrm{ext}}(W)$ (charging zero cost
only along its free boundary $\partial N_{\mathrm{ext}}(W)$, exact unit
area as a trace-mismatch jump $\mathcal H^n$-almost everywhere across
$E_{\mathrm{prop}}$ and across the regular interior points of
$S_j\cap\partial^* W$ where the interior BV trace of $F$ disagrees with
$e_j$ and zero where they agree---the free-boundary edge
$\operatorname{reg}_b(S_j)$ having zero $\mathcal H^n$-measure---and zero
cost on zero-density pinched touching points). Because \eqref{core:pext} is a
standard relative BV perimeter on an open subset of a fixed compact
smooth manifold-with-boundary $N_\psi$, BV compactness, lower
semicontinuity, and submodularity
$\mathcal P_W(A\cap B)+\mathcal P_W(A\cup B)\le\mathcal P_W(A)+\mathcal P_W(B)$
hold unconditionally \cite{Mag12}. Moreover, for $e_j\equiv 0$ on all
walls:
\begin{itemize}
\item if every wall $S_j$ is proper on the $W$-side, then
$\mathcal P_W(W;\{0\})=\sum_{j=1}^q |S_j|$ identically (by Gauss--Green
on $\operatorname{reg}(S_j)$ and $\mathcal H^{n-2}(\operatorname{Sing}(S_j))=0$);
\item in general (allowing pinched walls),
$\mathcal P_W(W;\{0\})=\sum_{j=1}^q\mathcal H^n\big(S_j\cap\partial^* W\big)\le\sum_{j=1}^q |S_j|$
(where $\partial^* W$ is the reduced boundary of $W$ inside $\operatorname{int}(N_{\mathrm{ext}}(W))$),
with exact contribution $|S_j|$ from every wall proper on the $W$-side.
\end{itemize}

We call a boundary wall $S_j$ \emph{inward minimizing} into $W$ if
there is a relatively open neighborhood $V_j\subset N_{\mathrm{ext}}(W)$
of $S_j$ disjoint from the other walls such that deleting any subset
$A\subset W$ compactly supported in $V_j$ cannot strictly reduce
$\mathcal P_W(W;\{0\})$.

\begin{lemma}[Pinched-side instability]\label{core:pinched}
Let $W\subset N$ be an open chamber cut out by lifted two-sided walls in
a base crossing-parity cover $\pi:N\to M$ from Lemma~\ref{core:cuts}
(more generally, any chamber $W\subset N$ that does not simultaneously
occupy both sides $\{0<t<u(y)\}$ and $\{t>u(y)\}$ of $S$ near $q$). If a
two-sided boundary wall $S$ of $W$ is pinched on the $W$-side at some
point $q\in\operatorname{Touch}(S)\cap\overline W$ (meaning $W$ meets
$\{0<t<u(y)\}$ in every neighborhood of $q$), then:
\begin{enumerate}
\item[(a)] $S$ is not inward minimizing into $W$; in fact, for every
$\varepsilon>0$ there is a subset $A\subset W\cap B_\varepsilon(q)$
such that $\mathcal P_W(W\setminus A;\{0\})<\mathcal P_W(W;\{0\})$.
\item[(b)] Any minimizer $F\subset W$ of
$\mathcal P_W(\cdot;\{e_j\})+c|\cdot|$ ($c\ge 0$) with exterior value
$e_S=0$ on $S$ vanishes on a neighborhood of $q$ in $W$; symmetrically,
for $e_S=1$ and $c=0$, $W\setminus F$ vanishes on a neighborhood of $q$
in $W$.
\end{enumerate}
\end{lemma}

\begin{proof}
By Lemma~\ref{core:notouchsing}, $q\in\operatorname{reg}_i(S)\cap\partial N$
is a smooth regular interior touching point of $S$. In Fermi
coordinates $(y,t)$ over $\partial N$ centered at $q$, near $q$ the
wall $S$ is the graph $t=u(y)$ of a smooth nonnegative minimal graph
function with $u(q)=0$ and $\nabla u(q)=0$.

By single-side occupancy proved above for crossing-parity chambers
(or assumed in the more general case), $W$ lies locally in the lower
region, and the connected upper region lies in $C_S^{\mathrm{ext}}$.
In a small product box take $U_W$ to be the base projection of
$W\cap\{0<t<u(y)\}$. Each lower pocket belongs entirely to one chamber,
so $U_W$ is a union of connected components of $\{u>0\}$ in the base
of the box. Pinched incidence means $q\in\overline{U_W}$ in base
coordinates. This closure is taken after forming the union, allowing
infinitely many distinct pockets to accumulate at $q$. Near $q$ we have
$\partial U_W\subset\{u=0\}$, and Taylor's theorem at the zeros of the
smooth nonnegative function $u$ gives
$u(y)\le C\operatorname{dist}(y,\{u=0\})^2$.

For~(a), pick a point $y_0\in U_W$ arbitrarily close to $q$ and set
$r_0:=\operatorname{dist}(y_0,\{u=0\})>0$, which can be taken
arbitrarily small. Put
$\phi(\rho):=\mathcal L^n(B^n_\rho(y_0)\cap U_W)$ for
$\rho\in[r_0,2r_0]$, where $\mathcal L^n$ denotes the Euclidean
$n$-dimensional Lebesgue measure in the Fermi base coordinates. On $B^n_{2r_0}(y_0)$ we have
$\max u\le C(3r_0)^2=9Cr_0^2$. Because the upper side $\{t>u(y)\}$ lies
entirely in $C_S^{\mathrm{ext}}$ (where the exterior datum is $0$) as
established above, deleting the local pinched wedge
$A_\rho:=W\cap\{(y,t):y\in B^n_\rho(y_0),\,0<t<u(y)\}$ removes area at least
$c_1\phi(\rho)$ along $S\cap(U_W\times(0,\infty))$ (with zero cost on
$\partial N\cap(U_W\times\{0\})\subset\partial_0 W$) and creates
vertical boundary area at most $C_1 r_0^2\phi'(\rho)$ for almost every
$\rho\in(r_0,2r_0)$ (where $c_1,C_1>0$ depend only on $C$ and uniform
metric comparability near $q$). If
$C_1 r_0^2\phi'(\rho)\ge c_1\phi(\rho)$ held for a.e.\
$\rho\in[r_0,2r_0]$, integration would yield
\[
\phi(2r_0)\ge\phi(r_0)\exp\!\left(\frac{c_1}{C_1 r_0}\right)
=\omega_n r_0^n\exp\!\left(\frac{c_1}{C_1 r_0}\right),
\]
impossible for small $r_0>0$ since $\phi(2r_0)\le\omega_n(2r_0)^n$.
Thus for some $\rho\in(r_0,2r_0)$, deleting $A_\rho$ strictly reduces
$\mathcal P_W(W;\{0\})$.

For~(b), by the single-side occupancy established above, near $q$ the
chamber $W$ lies solely in $\{0<t<u(y)\}$ and the upper side
$\{t>u(y)\}$ lies in $C_S^{\mathrm{ext}}$. Now if
$q\in\operatorname{spt}(\mathbf 1_F\,d\operatorname{vol}_g)$,
then comparing $\widetilde F$ with $\widetilde F\setminus B^+_s(q)$
inside $N_{\mathrm{ext}}(W)$ (note $\widetilde F=0$ on $C_S^{\mathrm{ext}}$
above $S$, so deleting $B^+_s(q)$ from $F$ removes all perimeter of
$\widetilde F$ in $B^+_s(q)$ and adds at most the spherical slice area
$\mathcal H^n_g(F\cap\partial^+ B^+_s(q))\le C_g v'(s)$ inside $W$ by
the coarea formula with uniform Fermi metric comparison factor
$C_g\ge 1$) gives
$\mathcal P_{B^+_s(q)}(\widetilde F)\le C_g v'(s)+c\,v(s)$ for a.e.\ small
$s>0$, where $v(s):=|F\cap B^+_s(q)|$. Extending the truncated phase
$F\cap B^+_s(q)$ by even reflection across $\{t=0\}$ in a local Fermi
chart around $q$ yields a bounded set
$\overline{F_s}\subset\overline{B_s(0)}\subset\mathbb R^{n+1}$ (supported
in the closed Euclidean ball $\overline{B_s(0)}$) with zero jump on
$\{t=0\}$, Euclidean volume $\asymp 2v(s)$, and Euclidean perimeter in
$\mathbb R^{n+1}$ bounded by
$C_0\bigl(\mathcal P_{B^+_s(q)}(\widetilde F)+\mathcal H^n_g(F\cap\partial^+ B^+_s(q))\bigr)\le C_0\bigl(2C_g v'(s)+c\,v(s)\bigr)$.
Applying the ambient Euclidean isoperimetric inequality in
$\mathbb R^{n+1}$ to $\overline{F_s}$ (with no half-ball volume cap)
yields $C^{-1}v(s)^{n/(n+1)}\le 2C_g v'(s)+c\,v(s)$, whence
$v(s)\ge c_0 s^{n+1}$ for all small $s>0$. On the other hand,
\[
v(s)\le|W\cap B^+_s(q)|\le C_2\int_{B^n_s(q)}u(y)\,dy
\le C_3\int_{B^n_s(q)}|y-q|^2\,dy\le C_4 s^{n+2},
\]
contradicting $v(s)\ge c_0 s^{n+1}$ for small $s>0$. The exterior-$1$
statement ($c=0$) follows by replacing $F$ with $W\setminus F$.
\end{proof}

\begin{remark}[No interior touching for unconstrained local minimizers]\label{core:unconstrained_notouch}
The wedge-deletion calculation in Lemma~\ref{core:pinched}(a) applies
verbatim to any unconstrained local free-boundary minimizer $E$ of
$P(\cdot;V)+c|\cdot|$ ($c\ge 0$) in an open subset $V$ of a smooth
manifold-with-boundary $(N,\partial N,g)$ without any one-sided wall
assumption: if $\operatorname{reg}_i(\partial^* E)$ had a smooth
interior touching point $q\in\partial N$ (locally $t=u(y)\ge 0$ with
$u(q)=0$, $\nabla u(q)=0$, and $u\not\equiv 0$ near $q$, since
$\operatorname{reg}_i(\partial^* E)\subset\operatorname{spt}|D\mathbf 1_E|$
cannot coincide identically with an open subset of the zero-cost free
boundary $\partial N$), then picking a point $y_0\in\{u>0\}$ arbitrarily close to $q$ and letting
$U_0$ be the connected component of $\{u>0\}$ containing $y_0$, whichever
phase ($E$ or $V\setminus E$) occupies $U_0$ is deleted on the
local wedge $A_\rho:=\{(y,t):y\in B^n_\rho(y_0)\cap U_0,\,0<t<u(y)\}$
with base area $\phi(\rho):=\mathcal L^n(B^n_\rho(y_0)\cap U_0)$
($r_0=\operatorname{dist}(y_0,\{u=0\})>0$ arbitrarily small), removing
area $\ge c_1\phi(\rho)$ along $\{t=u(y)\}$ while adding at most
$C_1 r_0^2\phi'(\rho)$ on the vertical boundary and changing the volume
term by at most $c\cdot C_{\mathrm{vol}}\cdot 9Cr_0^2\phi(\rho)\le\frac{1}{2}c_1\phi(\rho)$
for small $r_0$ (with uniform Fermi volume comparison factor $C_{\mathrm{vol}}\ge 1$,
even if replacing $E$ by $E\cup A_\rho$ when $V\setminus E$
occupies $U_0$); integrating
$C_1 r_0^2\phi'(\rho)\ge\frac{1}{2}c_1\phi(\rho)$ gives the same
exponential contradiction on $[r_0,2r_0]$. Hence unconstrained local
free-boundary $\mathcal F_c$-minimizers have zero interior touching
points on $\operatorname{reg}_i(\partial^* E)$.
\end{remark}

\begin{lemma}[Local mixed-boundary minimal and CMC foliation]\label{lem:mixed_foliation}
Let $p\in\operatorname{reg}_b(S)$ be a regular free-boundary point of a
smooth embedded minimal hypersurface patch $S$ in a smooth
Riemannian manifold-with-boundary $(N,\partial N,g)$ meeting
$\partial N$ orthogonally (cf.\ \cite[Proposition~A.2]{Wan24},
\cite[Section~3]{ACS18}). Fix Fermi coordinates $(y',y_n,t)$ centered
at $p$ with $\partial N=\{t=0\}$, $g=dt^2+h_t(y',y_n)$, $h_0(0)=\mathrm{Id}$,
and $T_p S=\{y_n=0\}$, so that locally $S=\{y_n=u_0(y',t)\}$ with
$u_0(0)=0$, $\nabla u_0(0)=0$, and $\partial_t u_0(y',0)\equiv 0$.
Write $D^+_\rho:=\{(y',t)\in\mathbb R^{n-1}\times(0,\infty):|(y',t)|<\rho\}$
with flat free face $\partial_0 D^+_\rho:=\{|(y',0)|<\rho,\,t=0\}$ and
curved artificial rim $\partial_1 D^+_\rho:=\{|(y',t)|=\rho,\,t>0\}$,
and fix any smooth perturbation profile
$\eta\in C_c^\infty(\operatorname{int}(\partial_1 D^+_1))$ supported
away from the corner $\{t=0\}$ (allowing $\eta\equiv 0$).
Then there exist $\rho_0>0$, $s_0>0$, $\theta_0>0$, $\mu_0>0$ such that
for every $\rho\in(0,\rho_0]$ there is a $C^\infty$ map
$(s,\theta,\mu)\in[-s_0,s_0]\times[-\theta_0,\theta_0]\times[-\mu_0,\mu_0]\mapsto v_{s,\theta,\mu}\in C^{2,\alpha}(\overline{D^+_\rho})$
satisfying:
\begin{enumerate}
\item[(i)] $v_{0,0,0}=u_0|_{\overline{D^+_\rho}}$;
\item[(ii)] the graph $G_{s,\theta,\mu}:=\{y_n=v_{s,\theta,\mu}(y',t)\}$
has constant scalar mean curvature $\mathcal H_g(v_{s,\theta,\mu})=\mu$
in $D^+_\rho$ (in particular minimal when $\mu=0$), meets $\partial N$
orthogonally along $\partial_0 D^+_\rho$
($\partial_t v_{s,\theta,\mu}(y',0)=0$), and satisfies the rim Dirichlet
condition $v_{s,\theta,\mu}(y',t)=u_0(y',t)+\rho(s+\theta\eta(y'/\rho,t/\rho))$
on $\partial_1 D^+_\rho$;
\item[(iii)] $\partial_s v_{s,\theta,\mu}(y',t)\ge\frac{1}{2}\rho>0$
uniformly on $\overline{D^+_\rho}$, so for each fixed $(\theta,\mu)$ the
family $\{G_{s,\theta,\mu}\}_{s\in[-s_0,s_0]}$ strictly foliates the
relative strip
$\{(y',t,y_n):(y',t)\in\overline{D^+_\rho},\;|y_n-u_0(y',t)|<\frac{1}{4}\rho s_0\}$
around $\operatorname{graph}(u_0|_{\overline{D^+_\rho}})$ inside the
Fermi graphical cylinder (and hence an ambient neighborhood of
$\operatorname{graph}(u_0|_{\overline{D^+_{\rho'}}})$ in $N$ for every
$\rho'\in(0,\rho)$);
\item[(iv)] on every compact subset of
$\overline{D^+_\rho}\setminus\overline{\partial_1 D^+_\rho}$ (subtracting
the closure of the artificial rim, in particular on the strictly smaller
half-ball $\overline{D^+_{3\rho/4}}$ away from the closed rim), the map
$(s,\theta,\mu,y',t)\mapsto v_{s,\theta,\mu}(y',t)$ is $C^\infty$ smooth
up to the free face $\partial_0 D^+_\rho$.
\end{enumerate}
\end{lemma}

\begin{proof}
Rescale by $\rho^{-1}$ to the unit half-ball $D^+:=D^+_1$ with rescaled
metric $g_\rho(z',\hat y_n,\tau):=d\tau^2+h_{\rho\tau}(\rho z',\rho\hat y_n)=g_{\mathrm{Euc}}+O_{C^k}(\rho)$
and rescaled reference graph
$\hat u_0(z',\tau):=\rho^{-1}u_0(\rho z',\rho\tau)$, which satisfies
$\|\hat u_0\|_{C^k(\overline{D^+})}=O(\rho)$ and
$\partial_\tau\hat u_0(z',0)\equiv 0$. On the smooth unit ball
$B^n_1\subset\mathbb R^n$ with coordinates $(z',\tau)$, define the
even-reflection H\"older Banach spaces
\[\begin{aligned}
X&:=\bigl\{w\in C^{2,\alpha}(\overline{B^n_1}):w(z',-\tau)=w(z',\tau),\;w|_{\partial B^n_1}=0\bigr\},\\
Y&:=\bigl\{f\in C^{0,\alpha}(\overline{B^n_1}):f(z',-\tau)=f(z',\tau)\bigr\}.
\end{aligned}\]
Restriction $w\mapsto w|_{\overline{D^+}}$ maps $X$ boundedly into
$\{v\in C^{2,\alpha}(\overline{D^+}):\partial_\tau v|_{\partial_0 D^+}=0,\;v|_{\partial_1 D^+}=0\}$,
while even reflection $\operatorname{even}(f)(z',\tau):=f(z',|\tau|)$
defines a bounded linear isometry $C^{0,\alpha}(\overline{D^+})\to Y$
because $||\tau_1|-|\tau_2||\le|\tau_1-\tau_2|$. Moreover, since
$\eta\in C_c^\infty(\operatorname{int}(\partial_1 D^+_1))$ vanishes near
$\{\tau=0\}$, its even reflection $\operatorname{even}(\eta)$ is smooth
on the sphere $\partial B^n_1$, so its unique Euclidean harmonic
extension $\tilde\eta\in C^\infty(\overline{B^n_1})$ is even in $\tau$
and satisfies $\partial_\tau\tilde\eta(z',0)\equiv 0$ on $\partial_0 D^+$
and $\tilde\eta=\eta$ on $\partial_1 D^+$. On a small neighborhood
$\mathcal U\subset X$ of $0$, define the smooth map
$\mathcal F_\rho:\mathbb R^3\times\mathcal U\to Y$ by
\[
\mathcal F_\rho(s,\theta,\tilde\mu,w)
:=\operatorname{even}\!\Bigl(\mathcal H_{g_\rho}\bigl((\hat u_0+s+\theta\tilde\eta+w)|_{\overline{D^+}}\bigr)-\tilde\mu\Bigr),
\]
where $\mathcal H_{g_\rho}$ is the scalar mean-curvature operator in
$g_\rho$ and $\tilde\mu:=\rho\mu$. Then $\mathcal F_\rho(0,0,0,0)=0$, and
at $\rho=0$ the linearization $D_w\mathcal F_0(0,0,0,0)=\Delta_{\mathrm{Euc}}:X\to Y$
is a Banach-space isomorphism: for every $f\in Y$, classical Dirichlet
Schauder theory on the smooth unit ball $B^n_1$ yields a unique
$w\in C^{2,\alpha}(\overline{B^n_1})$ with $\Delta_{\mathrm{Euc}}w=f$
and $w|_{\partial B^n_1}=0$, and uniqueness under reflection
$(z',\tau)\mapsto(z',-\tau)$ forces $w\in X$. Since
$\|D_w\mathcal F_\rho(0,0,0,0)-\Delta_{\mathrm{Euc}}\|_{\mathrm{op}}=O(\rho)$,
$D_w\mathcal F_\rho(0,0,0,0):X\to Y$ is invertible with uniformly bounded
inverse for all $\rho\in(0,\rho_0]$ with $\rho_0$ small. By the Banach
implicit function theorem, there exist uniform $s_0,\theta_0,\tilde\mu_0>0$
and a $C^\infty$ map $(s,\theta,\tilde\mu)\mapsto w_\rho(s,\theta,\tilde\mu)\in X$
solving $\mathcal F_\rho(s,\theta,\tilde\mu,w_\rho(s,\theta,\tilde\mu))=0$
with $w_\rho(0,0,0)=0$ (locally unique near $0$ in $X$). Because the
Euclidean minimal-surface graph operator is translation-invariant
($\mathcal H_{g_{\mathrm{Euc}}}(v+s)=\mathcal H_{g_{\mathrm{Euc}}}(v)$
for every nearby graph $v$), we have
$D_s\mathcal F_\rho(s,\theta,\tilde\mu,w)=O_Y(\rho)$ uniformly on a
fixed small neighborhood of $(0,0,0,0)$, so differentiating yields
$\|\partial_s w_\rho(s,\theta,\tilde\mu)\|_{C^{2,\alpha}(\overline{D^+})}=O(\rho)\le\frac{1}{2}$
uniformly after shrinking $\rho_0,s_0,\theta_0,\tilde\mu_0$. Setting $\mu_0:=\tilde\mu_0/\rho_0$ and
$v_{s,\theta,\mu}(y',t):=\rho\bigl(\hat u_0+s+\theta\tilde\eta+w_\rho(s,\theta,\rho\mu)\bigr)(y'/\rho,t/\rho)$
gives~(i)--(ii) immediately (with exact orthogonality
$\partial_t v_{s,\theta,\mu}(y',0)=0$ because $\partial_\tau\hat u_0=0$,
$\partial_\tau\tilde\eta=0$, and $w_\rho\in X$ is even in $\tau$, and rim
data $u_0+\rho(s+\theta\eta)$ on $\partial_1 D^+_\rho$ because
$w_\rho|_{\partial B^n_1}=0$); shrinking $\theta_0,\mu_0$ further
relative to $s_0$ ensures $|v_{0,\theta,\mu}-u_0|<\frac{1}{4}\rho s_0$
on $\overline{D^+_\rho}$, so that $\{G_{s,\theta,\mu}\}_{s\in[-s_0,s_0]}$
strictly covers the strip
$\{(y',t,y_n):(y',t)\in\overline{D^+_\rho},\;|y_n-u_0(y',t)|<\frac{1}{4}\rho s_0\}$
around $\operatorname{graph}(u_0|_{\overline{D^+_\rho}})$ inside the
Fermi graphical cylinder (and hence an ambient neighborhood of
$\operatorname{graph}(u_0|_{\overline{D^+_{\rho'}}})$ in $N$ for every
$\rho'\in(0,\rho)$), giving~(iii). Finally, away from the closed artificial
rim $\overline{\partial_1 D^+_\rho}$, differentiating the smooth
quasilinear elliptic equation $\mathcal H_g(v_{s,\theta,\mu})=\mu$ and
homogeneous oblique Neumann condition $\partial_t v_{s,\theta,\mu}=0$
along $\partial_0 D^+_\rho$ repeatedly in the parameters
$(s,\theta,\mu)$ (via the $C^\infty$ dependence of $w_\rho$ from the
Banach implicit function theorem) and applying standard interior and
oblique-boundary Schauder elliptic bootstrapping on every compact subset
of $\overline{D^+_\rho}\setminus\overline{\partial_1 D^+_\rho}$
establishes joint $C^\infty$ smoothness in $(s,\theta,\mu,y',t)$,
proving~(iv).
\end{proof}

\begin{lemma}\label{core:separation}
For any chamber $W\subset N$ cut out by lifted two-sided walls in a base
crossing-parity cover from Lemma~\ref{core:cuts} (possibly with additional
closed minimal boundary components designated as comparison obstacle walls
in Subsection~\ref{core:pinched:subsec}) and exterior values
$e_j\in\{0,1\}$ on its boundary walls $S_1,\dots,S_q$, a minimizer
$F\subset W$ of $\mathcal P_W(\cdot;\{e_j\})$ exists. Its perimeter varifold
$V:=|\partial^*\widetilde F|\llcorner N_{\mathrm{ext}}(W)$ is the
possibly empty sum of some entire proper boundary walls (no pinched
boundary wall contributes to $\operatorname{spt}\|V\|$) and finitely
many disjoint two-sided properly embedded interior walls in
$W\cup\partial_0 W$. Every interior wall minimizes relative perimeter
against all compactly supported variations on both sides in a
neighborhood of the whole wall in $N$.
\end{lemma}

\begin{proof}
Existence of a minimizer $F\subset W$ follows directly by BV
compactness and lower semicontinuity of the relative perimeter
$\mathcal P_W(\cdot;\{e_j\})=P(\cdot;N_{\mathrm{ext}}(W))$. By
Lemma~\ref{core:pinched}(b), near every pinched touching point
$q\in\operatorname{Touch}(S_j)\cap\overline W$, $F$ (if $e_j=0$) or
$W\setminus F$ (if $e_j=1$) vanishes identically on a neighborhood of
$q$ in $W$, so $\operatorname{spt}\|V\|$ is disjoint from all pinched
touching points.

Near any regular point $x\in\operatorname{reg}(S_j)\cap\overline W$
that is \emph{not} a pinched touching point (which covers all of
$\operatorname{reg}(S_j)\cap\operatorname{spt}\|V\|$ by
Lemma~\ref{core:pinched}(b)):
\begin{itemize}
\item if $x\in\operatorname{reg}_i(S_j)\cap\operatorname{int}(N)$ or
$x\in E_{\mathrm{prop}}$ (so $x\in\operatorname{int}(N_{\mathrm{ext}}(W))$,
disjoint from $\partial N_{\mathrm{ext}}(W)$), $S_j$ is locally
calibrated in a small interior ball $B_\rho(x)\Subset\operatorname{int}(N_{\mathrm{ext}}(W))$
by a smooth minimal foliation in $\widehat N$;
\item if $x\in\operatorname{reg}_b(S_j)$, then $\partial N_{\mathrm{ext}}(W)$
coincides with $\partial N$ on the open neighborhood $U_{\mathrm{free}}$
around $x$. Applying Lemma~\ref{lem:mixed_foliation} (with $\theta=0,\mu=0$; cf.\
\cite[Proposition~A.2]{Wan24}) at $x$ and restricting to the strictly
smaller half-ball $\overline{D^+_{3\rho/4}}$ away from the artificial
rim yields a smooth $C^\infty$ minimal foliation
$\{G_{s,0,0}\}_{s\in[-s_0,s_0]}$ up to $\partial N$ on a neighborhood
$B^+_{\rho'}(x)\Subset N_{\mathrm{ext}}(W)$ around $x$, with
$G_{0,0,0}=S_j\cap B^+_{\rho'}(x)$ and every leaf meeting $\partial N$
orthogonally; their smooth unit normal vector field locally calibrates
$S_j$ in $B^+_{\rho'}(x)$.
\end{itemize}
In both cases, choose the relatively open comparison ball $B$ ($B=B_\rho(x)$ or
$B=B^+_{\rho'}(x)$) strictly inside the exclusive neighborhood
$T_j\cap N_{\mathrm{ext}}(W)$ of $S_j$ (disjoint from all other walls
$S_l$ and exterior regions $C_l^{\mathrm{ext}}$, $l\ne j$, and from all
pinched touching points), and write $D:=(W\cup\partial_0 W)\cap B$ for the
relative chamber side in $B$ (so $B\setminus\overline D = C_j^{\mathrm{ext}}\cap B$,
and the minimal foliation above locally calibrates the interior interface
$\partial D\cap\operatorname{int}(N_{\mathrm{ext}}(W))\cap B = S_j\cap\operatorname{int}(N_{\mathrm{ext}}(W))\cap B$).
For any unconstrained local competitor $G\subset N_{\mathrm{ext}}(W)$
with $\operatorname{spt}(\mathbf 1_{G\triangle\widetilde F})\Subset B$
(compactly contained in the relatively open ball $B$, allowing contact
with the genuine free face $\partial_0 W\cap B$ while agreeing identically
with $\widetilde F$ on a neighborhood of the artificial spherical boundary
$\partial^+ B$ and outside $B$):
\begin{itemize}
\item when $e_j=0$, localize the truncation to $B$ by setting
$G_{\mathrm{loc}}:=(G\setminus B)\cup(G\cap D)$, which agrees with
$\widetilde F$ on a neighborhood of $\partial^+ B$ and outside $B$
(preserving all prescribed exterior data $e_l$ on every other wall $S_l$,
$l\ne j$) and vanishes on $C_j^{\mathrm{ext}}\cap B$, hence is admissible
for $\mathcal P_W(\cdot;\{e_l\})$. Moreover, since $\widetilde F\subset D$
on $B$ and $G=\widetilde F$ on a neighborhood of $\partial^+ B$, the union
$D\cup(G\cap B)$ agrees identically with $D$ on a neighborhood of
$\partial^+ B$ (so local calibration of $S_j\cap B$ applies with zero
uncharged jump on $\partial^+ B$ and gives
$P(D;B)\le P(D\cup(G\cap B);B)$). Submodularity on $B$ yields
$P(D\cap G;B)+P(D\cup(G\cap B);B)\le P(D;B)+P(G;B)$, whence
$P(G_{\mathrm{loc}};B)=P(D\cap G;B)\le P(G;B)$; because
$G_{\mathrm{loc}}=\widetilde F$ near $\partial^+ B$ and outside $B$,
global constrained minimality of $\widetilde F$ localizes to $B$ and
gives $P(\widetilde F;B)\le P(G_{\mathrm{loc}};B)\le P(G;B)$;
\item symmetrically, when $e_j=1$, localize the truncation to $B$ by
setting $G_{\mathrm{loc}}:=(G\setminus B)\cup((G\cup C_j^{\mathrm{ext}})\cap B)$
(the exact complementation of the $e_j=0$ argument: since
$\widetilde F\supset C_j^{\mathrm{ext}}$ on $B$ and $G=\widetilde F$ near
$\partial^+ B$, $C_j^{\mathrm{ext}}\cap G$ agrees with $C_j^{\mathrm{ext}}$
near $\partial^+ B$ and $G_{\mathrm{loc}}$ agrees with $\widetilde F$ near
$\partial^+ B$ and outside $B$, so local calibration yields
$P(C_j^{\mathrm{ext}};B)\le P(C_j^{\mathrm{ext}}\cap G;B)$, submodularity
on $B$ gives $P(G_{\mathrm{loc}};B)=P(C_j^{\mathrm{ext}}\cup G;B)\le P(G;B)$,
and global constrained minimality localizes to
$P(\widetilde F;B)\le P(G_{\mathrm{loc}};B)\le P(G;B)$).
\end{itemize}
Note also that because $\widetilde F\equiv e_j$
is constant outside $W$, $\operatorname{spt}\|V\|\subset\overline W\subset N$
never meets the shifted boundary $\partial N_{\mathrm{ext}}(W)\setminus\partial N$
(where $t=-\psi(y)<0$), so
$\operatorname{spt}\|V\|\cap\partial N_{\mathrm{ext}}(W)\subset\overline W\cap\partial N\cap\partial N_{\mathrm{ext}}(W)$
(which avoids $E_{\mathrm{prop}}\subset\operatorname{int}(N_{\mathrm{ext}}(W))$,
and away from $\bigcup_j\operatorname{Sing}(S_j)\cup\mathcal P_{\mathrm{pinch}}$
lies in $\partial_0 W\cup\bigcup_j\operatorname{reg}_b(S_j)$, where
$\partial N_{\mathrm{ext}}(W)$ coincides locally with $\partial N$).
Thus $\widetilde F$ is an unconstrained local free-boundary perimeter
minimizer everywhere in
$N_{\mathrm{ext}}(W)\setminus\big(\bigcup_j\operatorname{Sing}(S_j)\cup\mathcal P_{\mathrm{pinch}}\big)$,
where $\mathcal P_{\mathrm{pinch}}$ is the set of pinched touching
points, which is relatively closed in
$N_{\mathrm{ext}}(W)\setminus\bigcup_j\operatorname{Sing}(S_j)$ (so
$\bigcup_j\operatorname{Sing}(S_j)\cup\mathcal P_{\mathrm{pinch}}$ is
closed in $N_{\mathrm{ext}}(W)$) and disjoint from $\operatorname{spt}\|V\|$. By
Gr\"uter's free-boundary regularity theorem \cite{Gru87} (and the
curved-metric isotropic $\Lambda$-minimizer optimal singular-dimension
argument of Section~\ref{exhaustion:sec}, which is completely
independent of Section~\ref{core:sec}), on $N_{\mathrm{ext}}(W)\setminus\bigcup_j\operatorname{Sing}(S_j)$
the varifold $V$ is smoothly embedded up to $\partial_0 W$ outside a
closed set of Hausdorff dimension $\le n-7$ and satisfies~(W1) (with
zero interior touching points inside $W\cup\partial_0 W$ by
Remark~\ref{core:unconstrained_notouch}), and at every $x\in\operatorname{Sing}(S_j)$
filling or emptying $W\cap B^+_\rho(x)$ inside the smooth manifold
$N_\psi$ according to $e_j$ yields
$P(\widetilde F;B^+_\rho(x)\cap N_\psi)\le C\rho^n$. Since
$\mathcal H^{n-2}(\operatorname{Sing}(S_j))=0$,
\cite[Proposition~B.5]{BLPS26} extends free-boundary stationarity of
$V$ across $\bigcup_j\operatorname{Sing}(S_j)$.

To establish full scalar stability~(W2) on a uniform neighborhood of
every point $p\in\operatorname{Sing}(S_j)$ (not merely on tiny
coordinate patches), let $\Gamma$ be any connected component of
$\operatorname{reg}(V)\setminus\bigcup_l\operatorname{Sing}(S_l)$:
\begin{itemize}
\item if $\Gamma$ meets $\operatorname{reg}(S_j)$ for some $j$, then
because $V$ lies on one side of $S_j$ in $\overline W$ and both are
smooth minimal hypersurfaces meeting $\partial N$ orthogonally along
$\operatorname{reg}_b$, the smooth interior/free-boundary Hopf maximum
principle and connectedness of $\Gamma$ force
$\Gamma\subset\operatorname{reg}(S_j)\setminus\operatorname{Sing}(V)$.
Since $\dim_{\mathcal H}(\operatorname{Sing}(V)\cap\operatorname{reg}(S_j))\le n-7$
(by Gr\"uter's theorem away from $\bigcup_l\operatorname{Sing}(S_l)$),
deleting $\operatorname{Sing}(V)$ from the connected smooth
$n$-manifold $\operatorname{reg}(S_j)$ leaves a connected smooth
manifold $\operatorname{reg}(S_j)\setminus\operatorname{Sing}(V)$.
Moreover $\Gamma$ is nonempty, relatively open in
$\operatorname{reg}(S_j)\setminus\operatorname{Sing}(V)$, and
relatively closed there (any point
$x\in\overline{\Gamma}\cap(\operatorname{reg}(S_j)\setminus\operatorname{Sing}(V))$
lies in $\operatorname{reg}(V)\setminus\bigcup_l\operatorname{Sing}(S_l)$
and hence in the connected component $\Gamma$), so
$\Gamma=\operatorname{reg}(S_j)\setminus\operatorname{Sing}(V)$. In
particular $S_j=\overline{\Gamma}\subset\operatorname{spt}\|V\|$
misses every pinched touching point (so $S_j$ must be proper on the
$W$-side), and $\Gamma$ already inherits full scalar
stability~\eqref{core:stab} on the stability neighborhood $W_p$ of
$S_j$ around $p$;
\item if $\Gamma$ is disjoint from $\bigcup_l\operatorname{reg}(S_l)$,
then $\Gamma\subset W\cup\partial_0 W$ is completely disjoint from
$\bigcup_l C_l^{\mathrm{ext}}$; hence for \emph{every} compactly
supported $\varphi\in C_c^\infty(\Gamma)$ (with arbitrary compact
support in $\Gamma$), the smooth ambient flow $\phi_\tau$ extending
$\varphi\nu_{\widetilde F}$ stays strictly inside $W\cup\partial_0 W$
for small $|\tau|$, so $\phi_\tau(\widetilde F)$ is globally admissible
for $\mathcal P_W(\cdot;\{e_l\})$, yielding global scalar stability
$Q_\Gamma(\varphi)\ge 0$.
\end{itemize}
Thus every $\varphi\in C_c^{0,1}\big((\operatorname{reg}(V)\cap W_p)\setminus\bigcup_l\operatorname{Sing}(S_l)\big)$
satisfies~\eqref{core:stab} on the uniform neighborhood $W_p$ (noting
that $\int_{\operatorname{reg}_b(V)}\mathrm{II}_{\partial N_\psi}\varphi^2=\int_{\operatorname{reg}_b(V)}\mathrm{II}_{\partial N}\varphi^2$
because $\partial N_\psi$ agrees with $\partial N$ on
$\partial_0 W\cup U_{\mathrm{free}}$ away from $\bigcup_l\operatorname{Sing}(S_l)$
and $\mathcal H^{n-1}(\bigcup_l\operatorname{Sing}(S_l))=0$), and
vanishing relative $2$-capacity of $\bigcup_l\operatorname{Sing}(S_l)$
(\cite[Corollary~B.6]{BLPS26}) extends~\eqref{core:stab} across
$\bigcup_l\operatorname{Sing}(S_l)$. Applying the local compactness
Theorem~\ref{exhaustion:blps_c}(1) below to the constant sequence
$(V,\dots,V)$ on each precompact stability neighborhood
$W'_p\Subset W_p\Subset N_{\mathrm{ext}}(W)$ (where $V$ is already
unit-weight, embedded, two-sided by $\widetilde F$, free-boundary
minimal with $\dim_{\mathcal H}\bigl(\operatorname{Sing}(V)\cup\bigcup_l\operatorname{Sing}(S_l)\bigr)\le n-7$,
and scalar-stable) then gives optimal regularity
$\dim_{\mathcal H}(\operatorname{Sing}(V))\le n-7$ (discrete when $n=7$)
and~(W1)--(W2) everywhere in $N_{\mathrm{ext}}(W)$.

Now let $\Gamma$ be any connected component of $\operatorname{reg}(V)$.
By Lemma~\ref{core:decompose}, $\overline{\Gamma}$ is a connected wall
in $N_{\mathrm{ext}}(W)$. As shown above, if $\Gamma$ meets
$\operatorname{reg}(S_j)$ then the two walls $\overline{\Gamma}$ and
$S_j$ lie on one side of each other and share regular points, so
Lemma~\ref{core:decompose} forces $\overline{\Gamma}=S_j$ (which must
be proper on the $W$-side, since $\operatorname{spt}\|V\|$ misses every
pinched touching point by Lemma~\ref{core:pinched}(b)). Now suppose
$\Gamma$ is disjoint from $\bigcup_j\operatorname{reg}(S_j)$.
By Lemma~\ref{core:decompose} the component closures are finitely
many disjoint compact sets. Near $\overline{\Gamma}$ the support of
$V$ thus coincides with $\overline{\Gamma}$, so
$\operatorname{reg}(\overline{\Gamma})=\Gamma$. In particular the
regular loci of $\overline{\Gamma}$ and each $S_j$ are disjoint.
Theorem~\ref{core:maxp}(a)
applied in the smooth ambient manifold-with-boundary
$(N_{\mathrm{ext}}(W),g)$ (where each old wall $S_j$ retains genuine
geometric $H_{S_j}\equiv 0$ on $\operatorname{reg}_i(S_j)$ and
orthogonal contact along $\operatorname{reg}_b(S_j)\subset U_{\mathrm{free}}$,
where $\partial N_{\mathrm{ext}}(W)$ agrees identically with
$\partial N$) forces $\overline{\Gamma}\cap\bigcup_j S_j=\emptyset$. Hence
$\overline{\Gamma}\Subset W\cup\partial_0 W$ is compactly disjoint from
all boundary walls $S_j$ (and from $\partial N_{\mathrm{ext}}(W)\setminus\partial N$).
Choosing a relatively open neighborhood
$O_\Gamma\Subset W\cup\partial_0 W$ of the entire compact wall
$\overline{\Gamma}$ disjoint from all boundary walls $S_j$ and all other
components of $\operatorname{spt}\|V\|$, every finite-perimeter
competitor agreeing with $\widetilde F$ outside a compact subset of
$O_\Gamma$ is globally admissible for $\mathcal P_W(\cdot;\{e_j\})$, so
$\overline{\Gamma}$ minimizes relative perimeter in $(N,\partial N,g)$
against all compactly supported variations on both sides in the
neighborhood $O_\Gamma$ of the whole compact wall $\overline{\Gamma}$
(hence is two-sided, oriented by $\widetilde F$, and properly embedded
by Remark~\ref{core:unconstrained_notouch}), and there are finitely many
such disjoint interior walls by Lemma~\ref{core:decompose}.
\end{proof}

\subsection{Choice of the good core and the uncut alternative}\label{core:choice:subsec}

Consider all pairs $(\mathcal C_{\mathrm{int}},\mathcal C_{\mathrm{bdry}})$,
where $\mathcal C_{\mathrm{int}}$ is a (possibly empty) finite pairwise
disjoint collection of interior-entering walls in $M$ (defining the base
crossing-parity cover $\pi:N\to M$ via Lemma~\ref{core:cuts}), and
$\mathcal C_{\mathrm{bdry}}$ is a (possibly empty) collection of closed
minimal components of $\partial M$ \emph{disjoint from}
$\bigcup_{\bar S\in\mathcal C_{\mathrm{int}}}\bar S$, whose lifted
components in $\pi^{-1}(\mathcal C_{\mathrm{bdry}})\subset\partial N$
are designated as boundary walls (removing them from the free face
$\partial_0 W$). Notice that all lifted boundary walls in
$\pi^{-1}(\mathcal C_{\mathrm{int}}\cup\mathcal C_{\mathrm{bdry}})$ are
automatically pairwise disjoint. Call a chamber $U=W\cup\partial_0 W\subset N$
associated to such a pair $(\mathcal C_{\mathrm{int}},\mathcal C_{\mathrm{bdry}})$
\emph{admissible} if all of its boundary walls $S_1,\dots,S_q$
(meaning every lifted wall in $\pi^{-1}(\mathcal C_{\mathrm{int}}\cup\mathcal C_{\mathrm{bdry}})$
with $\overline W\cap S_j\ne\emptyset$)
are inward minimizing into $U$ (with respect to $\mathcal P_U(\cdot;\{0\})$).
For such a chamber Lemma~\ref{core:pinched}(a) excludes a pinched
incidence at any touching point. The full-incidence argument in
Subsection~\ref{core:pinched:subsec} therefore gives
$S_j\subset\overline W$ and a full proper-side collar along
$\operatorname{reg}(S_j)$ for every incident wall, whence
$\mathcal P_U(U;\{0\})=\sum_{j=1}^q |S_j|$. Moreover, the covering
projection $\pi:N\to M$ is injective on $W$ (Lemma~\ref{core:cuts}(a))
and extends injectively across the free face $\partial_0 W$: if two
distinct points $x_1,x_2\in\partial_0 W$ satisfied $\pi(x_1)=\pi(x_2)=y\in\partial M$,
then small evenly covered half-balls $B^+_\rho(x_1),B^+_\rho(x_2)\subset W\cup\partial_0 W$
would map their interiors $B^+_\rho(x_1)\cap W$ and $B^+_\rho(x_2)\cap W$
onto the same open half-ball $B^+_\rho(y)\cap\operatorname{int}(M)$,
contradicting injectivity of $\pi|_W$. Hence $\pi|_{U}:U\to M$ is an
isometric embedding, so every wall $S\subset U$ projects isometrically
and injectively to a wall in $M$ (and every boundary wall $S_j$ of $U$
covers a wall of $M$ by Lemma~\ref{core:cuts}(a)). Because our
finiteness hypothesis gives only finitely many walls in $M$ (say $K$
in total), there are at most $2^K$ pairs $(\mathcal C_{\mathrm{int}},\mathcal C_{\mathrm{bdry}})$
and hence only finitely many crossing-parity covers $N$
(each of degree $\le 2^K$), each containing only finitely many lifts of
those base walls. Crucially, even if a pinched wall can create infinitely many
non-admissible pinched complementary pockets, there are only
\emph{finitely many admissible chambers}: every admissible chamber with
$q\ge 1$ has a proper boundary wall $S_j$ whose connected regular part
$\operatorname{reg}(S_j)$ (Lemma~\ref{core:decompose}) has at most two
local sides, and $U$ is uniquely determined as the connected component
of $\operatorname{int}(N)\setminus\pi^{-1}(\bigcup_{\bar S\in\mathcal C_{\mathrm{int}}}\bar S)$
containing the full proper-side open collar of $\operatorname{reg}(S_j)$
(while for $q=0$ the uncut chamber is unique, with
$\mathcal C_{\mathrm{int}}=\mathcal C_{\mathrm{bdry}}=\emptyset$). Thus
the family of admissible chambers is finite and nonempty. Choose an
admissible chamber $U$ of least volume, and among ties one with the most
boundary walls. We call it the \emph{good core}. Denote its defining pair by
$(\mathcal C_{\mathrm{int}},\mathcal C_{\mathrm{bdry}})$, its closure in
$N$ by $\widehat U$, its free boundary by
$\partial_0 U:=\partial N\cap(\widehat U\setminus\bigcup_j S_j)$, and
its ambient finite cover by $(N,\partial N,g)$. Notice that
$\pi(U)=\pi(W\cup\partial_0 W)$ is disjoint from every base wall in
$\mathcal C_{\mathrm{int}}\cup\mathcal C_{\mathrm{bdry}}$.

Let $\Sigma_1,\dots,\Sigma_R$ be the finite (possibly empty) list of
all walls contained in $\widehat U\setminus\bigcup_{j=1}^q S_j=U$
(including any closed minimal component of $\partial_0 U$, which is not
inward minimizing by the choice of $U$ with the most boundary walls, as verified in step~(i)
below).

\begin{proposition}[Core data; cf.\ {\cite[Lemmas~2.11--2.12]{Wan24}}]\label{core:package}
Under the finiteness hypothesis, the chosen admissible chamber
$U\subset(N,\partial N,g)$ has nonempty boundary wall set
$\{S_1,\dots,S_q\}$ ($q\ge 1$), all disjoint, two-sided, proper on the
$U$-side, and inward minimizing into $U$ with
$\mathcal P_U(U;\{0\})=\sum_{j=1}^q |S_j|$. Put
$A_0:=\max_{1\le j\le q}|S_j|$. The finite list
$\Sigma_1,\dots,\Sigma_R$ of walls in $\widehat U\setminus\bigcup_j S_j$
has pairwise intersecting members and admits $\varepsilon_0>0$ such that
\[
d_i|\Sigma_i|>A_0+4\varepsilon_0,
\qquad
d_i=\begin{cases}1&\text{if }\Sigma_i\text{ is two-sided},\\
2&\text{if }\Sigma_i\text{ is one-sided}.\end{cases}
\]
No wall in $\widehat U\setminus\bigcup_j S_j$ is inward minimizing on
either side. There exist radii $0<\delta'<\delta/2<\delta$ such that
the closed ambient $\delta$-neighborhoods $\overline{N_\delta(S_j)}$ in
$N$ are pairwise disjoint, avoid all $\Sigma_i$, and lie in the
respective minimizing neighborhoods $V_j$ of the $S_j$; and there is a
compact connected smooth subdomain
$K_0\subset\widehat U\setminus\bigcup_j\overline{N_{\delta'}(S_j)}$
(meeting $\partial_0 U$ smoothly and orthogonally along
$\partial K_0\cap\partial_0 U$, with $\partial K_0\cap\operatorname{int}(U)$ smooth)
containing $\bigcup_i\Sigma_i$ and
$\widehat U\setminus\bigcup_j N_{\delta/2}(S_j)$ in its relative
interior in $\widehat U$.
\end{proposition}

\begin{proof}
We first record a global normal-label separation property in the
crossing-parity cover, then prove non-minimality and pairwise
intersection for any $q\ge 0$ (including the uncut case $q=0$), next
rule out $q=0$, and finally establish the area lower bound and
construct $K_0$.

\emph{Complete normal-label incidence in the direct base parity cover.}
Let $\mathcal C_{\mathrm{int}}=\{\bar S_1,\dots,\bar S_k\}\subset M$ be the base cut walls defining
the parity cover $\pi:N\to M$ for our chosen admissible chamber
$U$ (with designated boundary-wall set $\mathcal C_{\mathrm{bdry}}$ disjoint
from $\bigcup_{a=1}^k\bar S_a$), and let $\Sigma\subset\widehat U\setminus\bigcup_j S_j=U$ be any
wall not contained in $\partial_0 U$. Because $\pi|_U:U\to M$ is an
isometric embedding and $\pi(U)$ is disjoint from
$\bigcup_{\bar S\in\mathcal C_{\mathrm{int}}\cup\mathcal C_{\mathrm{bdry}}}\bar S$,
$\bar\Sigma:=\pi(\Sigma)\subset\pi(U)\subset M$ is
a single connected wall in $M$ isometric to $\Sigma$ (with the same
sidedness) and disjoint from $\bar S_1,\dots,\bar S_k$ and from every
component in $\mathcal C_{\mathrm{bdry}}$. Applying
Lemma~\ref{core:cuts} \emph{directly to $(M,\partial M,g)$} along the
enlarged base wall set $\{\bar S_1,\dots,\bar S_k,\bar\Sigma\}$ (keeping
the same disjoint boundary-wall set $\mathcal C_{\mathrm{bdry}}$) yields
the direct simultaneous base parity cover
$\pi':N'\to N\xrightarrow{\pi}M$ associated to
$\varphi'=(\varphi_{\bar S_1},\dots,\varphi_{\bar S_k},\varphi_{\bar\Sigma}):\pi_1(M)\to(\mathbb Z/2\mathbb Z)^{k+1}$,
which belongs to the \emph{exact same} finite family of admissible pairs
$(\mathcal C'_{\mathrm{int}},\mathcal C_{\mathrm{bdry}})$ (with cover
degree $\le 2^K$) over which $U$ was optimized.
Every connected component $W$ of $\operatorname{int}(U)\setminus\Sigma$
projects isometrically onto a connected component $\pi(W)$ of
$\operatorname{int}(M)\setminus(\bigcup_{a=1}^k\bar S_a\cup\bar\Sigma)$
and therefore lifts isometrically to a connected open chamber (still
denoted $W$) in $\operatorname{int}(N')$ of identical volume
$|W|\le|U|$. Crucially, because $\pi|_U$ is injective and
$\pi(U)\cap\bigcup_{a=1}^k\bar S_a=\emptyset$, every closed loop
$\gamma\subset\operatorname{int}(U)$ has zero crossing with all old
base cut walls $\bar S_1,\dots,\bar S_k$, and $\pi(\gamma)$ meets
$\bar\Sigma$ \emph{only} at the images of crossings of $\gamma$ with
$\Sigma$ inside $U$. In particular:
\begin{itemize}
\item Every old boundary wall $S_l\subset\overline W$ (which is two-sided, proper
on the $U$-side, connected with connected regular part, and disjoint
from $\Sigma$) lifts in $N'$ to a \emph{single} connected isometric
boundary wall bordering $W$ (covering $S_l$ with degree $1$ by
Lemma~\ref{core:cuts}(a), since any closed loop formed by an arc in $W$
and a pushed arc inside the proper-side collar of $\operatorname{reg}(S_l)$
in $U\setminus\Sigma$ avoids $\Sigma$ and all old walls, hence has base
crossing vector $0\in(\mathbb Z/2\mathbb Z)^{k+1}$), preserving
properness, inward minimality into $W$, and wall area identically.
\item If $\Sigma$ is one-sided, any loop reversing the normal line in
$\operatorname{reg}(\Sigma)$ pushed into $\operatorname{int}(U)$
projects to a loop with base crossing vector $(0,\dots,0,1)$, so the
component $\widetilde\Sigma\subset N'$ of $(\pi\circ\pi')^{-1}(\bar\Sigma)$
bordering $W$ is a connected two-sided double cover of $\Sigma$ of area
$2|\Sigma|$.
\item If $\Sigma$ is two-sided with a fixed global unit normal
$\nu_\Sigma$ on connected $\operatorname{reg}(\Sigma)$ (defining local
`$+$' and `$-$' normal sides; on a touching graph $t=u(y)\ge 0$, one
side is $\{t>u(y)\}$ and the other is $\{0<t<u(y)\}$), let
$(x_1,p_1)$ and $(x_2,p_2)$ be any two regular incidences of $W$ with
$\Sigma$: that is, $x_1,x_2\in\operatorname{reg}(\Sigma)$ and
$p_1,p_2\in W$ lie near $x_1,x_2$ on normal sides
$\sigma_1,\sigma_2\in\{+,-\}$ of $\nu_\Sigma$, respectively. Join $p_1$
to $p_2$ by a smooth arc $\alpha\subset W\subset\operatorname{int}(U)\setminus\Sigma$,
and join $x_2$ back to $x_1$ by a path $\beta\subset\operatorname{reg}(\Sigma)$
(which is connected by Lemma~\ref{core:decompose}). Push $\beta$ into
$\operatorname{int}(U)$ using the finite chart-transition construction
of Lemma~\ref{core:cuts}: on every touching chart take the canonical
upward push into $\{t>u(y)\}$ (if an endpoint $x_r$ lies in an open
touching patch $u\equiv 0$, its unique interior side $\{t>u(y)\}$ already
agrees with the side $\sigma_r$ of $p_r\in W$; if instead $x_r$ is a
touching point with $u(x_r)=0$ and $p_r\in W$ lies in an adjacent pinched
lower pocket $\{0<t<u(y)\}$, first move $x_r$ inside that chart to a
nearby positive-height regular point
$x'_r=(y'_r,u(y'_r))\in\operatorname{reg}_i(\Sigma)\cap\operatorname{int}(U)$
over the same pocket so $p_r$ connects to the lower side of $x'_r$ inside
the pocket without crossing $\Sigma$, and perform the normal-side
transition strictly inside $\operatorname{int}(U)$ at $x'_r$),
connect the pushed path to $p_2$ and $p_1$ on their prescribed sides
$\sigma_2$ and $\sigma_1$, and make one transverse crossing of
$\operatorname{reg}_i(\Sigma)\cap\operatorname{int}(U)$ strictly inside
an interior overlap chart (away from touching patches) at each chart
transition where the pushed side reverses relative to $\nu_\Sigma$.
Since $\Sigma$ is two-sided, the parity of the total number of
normal-side sign reversals along $\tilde\beta$ from $\sigma_2$ to
$\sigma_1$ equals $\mathbf 1_{\{\sigma_1\ne\sigma_2\}}\pmod 2$; hence
the projected closed loop $\pi(\alpha*\tilde\beta)$ in $\pi(\operatorname{int}(U))$
has base crossing vector $(0,\dots,0,\mathbf 1_{\{\sigma_1\ne\sigma_2\}})\in(\mathbb Z/2\mathbb Z)^{k+1}$,
giving the exact incidence-label formula
\[
\varphi_{\bar\Sigma}\bigl(\pi(\alpha*\tilde\beta)\bigr)
=\mathbf 1_{\{\sigma_1\ne\sigma_2\}}\in\mathbb Z/2\mathbb Z.
\]
Consequently, lifting $\alpha$ inside $W\subset N'$ connects the lift
$\tilde p_1$ (adjacent to a lifted wall $\widetilde\Sigma_1$) to
$\tilde p_2$ (adjacent to a lifted wall $\widetilde\Sigma_2$), while
lifting $\tilde\beta$ inside $N'$ connects $\tilde p_2$ back to the
\emph{same} preimage $\tilde p_1$ when $\sigma_1=\sigma_2$ (so
$\widetilde\Sigma_1=\widetilde\Sigma_2$ is a \emph{single} connected
lifted wall of $(\pi\circ\pi')^{-1}(\bar\Sigma)$) and to the
\emph{opposite} preimage of $p_1$ in $N'$ when $\sigma_1\ne\sigma_2$ (so
$\widetilde\Sigma_1\ne\widetilde\Sigma_2$ are \emph{two distinct}
connected lifted walls of $(\pi\circ\pi')^{-1}(\bar\Sigma)$ both
bounding $W$). Both implications hold independently of all other
pinched pockets of $\operatorname{int}(U)\setminus\Sigma$. The ambient
cover $N'$ belongs to our original finite family of covers, and we compare
a resulting chamber $W\subset N'$ with $U$ in the optimization only after
verifying that every incident boundary wall of $W$ is inward minimizing.
\end{itemize}

\emph{No interior wall minimizes on any side (all $q\ge 0$).} (For a
one-sided interior wall $\Sigma\subset\widehat U\setminus\bigcup_j S_j$,
we say that $\Sigma$ is \emph{inward minimizing on a side} if its
connected two-sided normal double-cover lift $\widetilde\Sigma$ in the
direct base parity cover $N'$ obtained by cutting $M$ along
$\{\bar S_1,\dots,\bar S_k,\bar\Sigma\}$ via Lemma~\ref{core:cuts} is
inward minimizing into the lifted chamber $W$ in the sense of the
extended-manifold perimeter $\mathcal P_W(\cdot;\{0\})$.)
Suppose a wall $\Sigma\subset\widehat U\setminus\bigcup_j S_j$ were inward
minimizing on a side $S^+$ (hence proper on that side by
Lemma~\ref{core:pinched}(a), so the $S^+$-side collar of the connected
manifold $\operatorname{reg}(\Sigma)$ is connected and lies in a unique
connected component $W$ of $\operatorname{int}(U)\setminus\Sigma$).
\begin{enumerate}
\item[(i)] If $\Sigma\subset\partial_0 U$ is a closed minimal component
of $\partial_0 U$, then $\pi(\Sigma)\subset\pi(\partial_0 U)\subset\pi(U)$
is disjoint from $\bigcup_{\bar S\in\mathcal C_{\mathrm{int}}\cup\mathcal C_{\mathrm{bdry}}}\bar S$,
so replacing $(\mathcal C_{\mathrm{int}},\mathcal C_{\mathrm{bdry}})$ by
$(\mathcal C_{\mathrm{int}},\mathcal C_{\mathrm{bdry}}\cup\{\pi(\Sigma)\})$
on the same cover $N$ designates $\Sigma$ as an inward-minimizing
boundary wall disjoint from all existing walls and produces an admissible
chamber of the same volume with $q+1$ boundary walls, contradicting our
choice of $U$.
\item[(ii)] If $\Sigma$ is one-sided (hence not a component of
$\partial_0 U$, so $\operatorname{reg}_i(\Sigma)\setminus\operatorname{Touch}(\Sigma)\ne\emptyset$),
cut $M$ along $\{\bar S_1,\dots,\bar S_k,\bar\Sigma\}$ via Lemma~\ref{core:cuts} to form the direct base parity cover $N'$ containing the connected normal double
cover $\widetilde\Sigma\subset N'$. By the global full-incidence
property proved above, the lifted chamber $W$ containing the
inward-minimizing side collar of $\operatorname{reg}(\Sigma)$ contains
a full proper-side open collar along the connected two-sided lifted
wall $\widetilde\Sigma$. If $\operatorname{Touch}(\Sigma)\ne\emptyset$,
then because $\operatorname{Touch}(\Sigma)=\operatorname{reg}_i(\Sigma)\cap\partial N$
(Lemma~\ref{core:notouchsing}) is nonempty and relatively closed in the
connected smooth manifold $\operatorname{reg}_i(\Sigma)$ with
$\operatorname{reg}_i(\Sigma)\setminus\operatorname{Touch}(\Sigma)\ne\emptyset$,
it possesses a frontier point
$q\in\partial_{\operatorname{reg}_i(\Sigma)}\operatorname{Touch}(\Sigma)\subset\operatorname{Touch}(\Sigma)$
at which the Fermi graph height $t=u(y)\ge 0$ satisfies $u(q)=0$ while
$\{u>0\}$ meets every neighborhood of $q$. The two preimages
$q_+,q_-\in\operatorname{Touch}(\widetilde\Sigma)$ of $q$ in the normal
double cover carry opposite normal-side labels of the two-sided lift
$\widetilde\Sigma$; since $W$ lies globally on a single normal side of
connected $\widetilde\Sigma$, at one of $q_+,q_-$ the chamber $W$
occupies the upper side $\{t>u(y)\}$ while at the other it meets the
lower pinched side $\{0<t<u(y)\}$ arbitrarily close to $q_\pm$ (over
points of $\{u>0\}$), contradicting properness of $\widetilde\Sigma$ on
the $W$-side (Lemma~\ref{core:pinched}(a)). Thus
$\operatorname{Touch}(\Sigma)=\emptyset$, $\operatorname{int}(U)\setminus\Sigma$
is connected (any two local sides of $\operatorname{reg}(\Sigma)$ are
joined by following a continuous unit normal along a loop in
$\operatorname{reg}_i(\Sigma)$ reversing the normal line and pushing
the path slightly along this normal into the complement), and $W$ is
an admissible chamber of the same volume with $q+1$ boundary walls (the
double-sheeted lift $\widetilde\Sigma$ and one copy of each $S_j$).
\item[(iii)] If $\Sigma$ is two-sided and the unique chamber $W$
containing the $S^+$-side collar of $\operatorname{reg}(\Sigma)$ does
not also meet the opposite normal side $S^-$ of $\Sigma$ (this covers
both topologically separating walls and any splitting caused by
pinching), then by the same-label half of the complete incidence-label
formula proved above, in $N'$ the chamber $W$ is bounded solely by the
single connected lifted wall $S^+$ and the old walls $S_l\subset\overline W$
(all proper and inward minimizing into $W\subset U$), giving an
admissible chamber of strictly smaller volume $|W|<|U|$.
\item[(iv)] If $\Sigma$ is two-sided and $W$ meets both normal sides
$S^+$ and $S^-$ of $\Sigma$, then by the opposite-label half of the
complete incidence-label formula proved above, $W$ lifts isometrically to $N'$ bounded by two
distinct lifted walls $\widetilde\Sigma_+$ (corresponding to $S^+$) and
$\widetilde\Sigma_-$ (corresponding to $S^-$) together with the old
walls $S_l\subset\overline W$ (with volume $|W|\le|U|$). If
$\widetilde\Sigma_-$ is also inward minimizing into $W$, then by global
full proper-side incidence $W$ is an admissible chamber with either
$|W|<|U|$ (if extra pinched pockets split off) or $|W|=|U|$ and $q+2$
boundary walls, contradicting our choice of $U$.
\item[(v)] If $\Sigma$ is two-sided, $W$ meets both normal sides $S^+$
and $S^-$ (hence distinct lifted walls $\widetilde\Sigma_+,\widetilde\Sigma_-$
in $N'$), and $\widetilde\Sigma_-$ is not inward minimizing into $W$,
apply Lemma~\ref{core:separation} on $W\subset N'$ with exterior $0$ on
$\widetilde\Sigma_-$ and $1$ on $\widetilde\Sigma_+$ and all
$S_l\subset\overline W$. Because $\widetilde\Sigma_-$ is not inward
minimizing into $W$ (by Lemma~\ref{core:pinched}(a) if pinched, or by
non-minimality if proper), there is a local competitor $F'\subset W$
strictly improving $F=W$:
\[
\mathcal P_W(F')<\mathcal P_W(W)=\mathcal H^n(\widetilde\Sigma_-\cap\partial^* W)
\le|\Sigma|=|\widetilde\Sigma_+|\le|\widetilde\Sigma_+|+\sum_{S_l\subset\overline W}|S_l|=\mathcal P_W(\emptyset),
\]
which holds for all $q\ge 0$ (including $q=0$). Thus neither $F=W$ nor
$F=\emptyset$ minimizes $\mathcal P_W$, so Lemma~\ref{core:separation}
produces a two-sided properly embedded interior wall
$\Sigma'\Subset W\cup\partial_0 W\subset U$ minimizing on both sides
(with $\operatorname{Touch}(\Sigma')=\emptyset$ by
Lemma~\ref{core:pinched}(a)), which is already excluded by~(iii)--(iv)
applied directly to $\Sigma'\subset U$.
\end{enumerate}
Thus for every $q\ge 0$, no wall $\Sigma_i$ minimizes on any side, and
in particular no interior two-sided properly embedded wall minimizes on
both sides.

\emph{Pairwise intersection and single-side incidence (all $q\ge 0$).}
If two walls $\Sigma_1,\Sigma_2\subset\widehat U\setminus\bigcup_j S_j$
were disjoint, cut $M$ directly along $\{\bar S_1,\dots,\bar S_k,\pi(\Sigma_1),\pi(\Sigma_2)\}$ (for any
$\Sigma_\alpha\subset\partial_0 U$, temporarily designate it as a
comparison obstacle wall in the sense of
Subsection~\ref{core:pinched:subsec}). Join regular points of the two
walls by an arc whose open part lies in $\operatorname{int}(U)$.
Choose the endpoints in the ambient interior whenever possible,
and use short inward segments at designated boundary components.
By the dimension bound we can avoid both singular sets and be
transverse to both walls, with just finitely many crossings. Include
the endpoints among the hits. Since the endpoint labels differ, some
consecutive pair has different wall labels. Lifting the intervening open
arc to the simultaneous cover
gives a chamber $W$ incident to a lift of each wall. Prescribe exterior
$0$ on one incident lift $\widetilde\Sigma_1$ of $\Sigma_1$ and $1$ on
one incident lift $\widetilde\Sigma_2$ of $\Sigma_2$
(arbitrary on all other boundary walls). At this stage we know only
$\overline W\cap\widetilde\Sigma_\alpha\ne\emptyset$ for $\alpha=1,2$.
We rule out the constant competitor $F=W$ using $\alpha=1$ and
$F=\emptyset$ using $\alpha=2$.

If $\widetilde\Sigma_\alpha$ has a pinched incidence at
$q\in\operatorname{Touch}(\widetilde\Sigma_\alpha)\cap\overline W$,
apply Lemma~\ref{core:pinched}(a) at that point in a ball disjoint
from the other walls. The deletion strictly improves $F=W$ for
$e_\alpha=0$. For $e_\alpha=1$ the complementary change in the same
ball strictly improves $F=\emptyset$. Only the datum on that wall
enters the local perimeter difference.

Otherwise the full-incidence argument of
Subsection~\ref{core:pinched:subsec} gives
$\widetilde\Sigma_\alpha\subset\overline W$ with a full proper-side
collar along its regular locus. Factor the simultaneous base parity
cover as $N_{12}\xrightarrow{p_\alpha}N_\alpha\to M$, where $N_\alpha$
is the single-cut cover along
$\{\bar S_1,\dots,\bar S_k,\pi(\Sigma_\alpha)\}$ (take $N_\alpha=N$
if $\Sigma_\alpha\subset\partial_0 U$ is a designated obstacle).
Let $W_0$ be the single-cut chamber containing $p_\alpha(W)$ and put
$S_\alpha^0=p_\alpha(\widetilde\Sigma_\alpha)$. Then
$S_\alpha^0\subset\overline{W_0}$ by continuity. This is a two-sided
wall with connected regular locus, a single sheet for a two-sided wall
and the connected normal double cover for a one-sided wall by
Lemma~\ref{core:cuts}. Choose a connected open
neighborhood $V_\alpha^0\subset N_\alpha$ of the compact wall $S_\alpha^0$
disjoint from all lifts of $\pi(\Sigma_\beta)$ ($\beta\ne\alpha$)
and from the remaining walls. Every closed loop in $V_\alpha^0$ has
zero additional crossing coordinate with $\pi(\Sigma_\beta)$ if that
wall is cut. For a designated obstacle there is no extra coordinate.
Thus $p_\alpha$ restricts to a bijective Riemannian
isometry from the connected component
$\widetilde V_\alpha\subset p_\alpha^{-1}(V_\alpha^0)$ containing
$\widetilde\Sigma_\alpha$ onto $V_\alpha^0$, mapping
$\widetilde\Sigma_\alpha$ bijectively onto $S_\alpha^0$ (covering both
two-sided and one-sided $\Sigma_\alpha$). Write
$W_\alpha=p_\alpha(W\cap\widetilde V_\alpha)\subset W_0\cap V_\alpha^0$.
At each regular point of $S_\alpha^0$ the transported chamber contains
one entire local side, the upper side at a touching point. By the
single-side argument in Subsection~\ref{core:pinched:subsec} the
single-cut chamber cannot add the other side, even a single lower
pocket. Thus the two chambers agree near every regular point.
In the ambient interior of $V_\alpha^0$ off $S_\alpha^0$ both
membership functions are locally constant, since no other wall is
present. Hence $(W_0\cap V_\alpha^0)\setminus W_\alpha$ is open and
closed in $\operatorname{int}(V_\alpha^0)\setminus
\operatorname{Sing}(S_\alpha^0)$. This set of ambient points is
connected by connectedness of the open manifold-with-boundary
$V_\alpha^0$ and the dimension bound on the singular locus.
The difference misses $W_\alpha\ne\emptyset$, so it is empty.
Choose an open neighborhood $V_\alpha'\Subset V_\alpha^0$ of the
compact wall $S_\alpha^0$. Then $p_\alpha$ identifies
$W\cap\widetilde V_\alpha\cap p_\alpha^{-1}(V_\alpha')$ identically with
$W_0\cap V_\alpha'$. Take a relatively open neighborhood
$O\Subset N_{\mathrm{ext}}(W_0)$ of $S_\alpha^0$ with
$\overline O\cap N_\alpha\subset V_\alpha'$, possible by compactness
and the relative openness of $V_\alpha'$ in $N_\alpha$. Since
$S_\alpha^0$ fails inward minimality into $W_0$, there is a deletion
$A\subset W_0$ compactly supported in $O$, hence also in $V_\alpha'$,
with
$\mathcal P_{W_0}(W_0\setminus A;\{0\})<\mathcal P_{W_0}(W_0;\{0\})$.
Pulling $A$ back via the chosen inverse branch of $p_\alpha$ on $V_\alpha'$ to
$\widetilde A\subset W\cap\widetilde V_\alpha$, the $\mathcal H^n$-a.e.\
trace-mismatch formula for \eqref{core:pext} depends only on the
interior relative perimeter and the trace-mismatch set along
$\widetilde\Sigma_\alpha\cap\partial^* W$ (independently of the choice
of smooth exterior shift function $\psi$), so
$\mathcal P_W(W\setminus\widetilde A;\{e_j\})-\mathcal P_W(W;\{e_j\})=\mathcal P_{W_0}(W_0\setminus A;\{0\})-\mathcal P_{W_0}(W_0;\{0\})<0$
for $\alpha=1$ ($e_1=0$), and by $0\leftrightarrow 1$ phase symmetry
$\mathcal P_W(\widetilde A;\{e_j\})-\mathcal P_W(\emptyset;\{e_j\})=\mathcal P_{W_0}(W_0\setminus A;\{0\})-\mathcal P_{W_0}(W_0;\{0\})<0$
for $\alpha=2$ ($e_2=1$). Thus neither $F=W$ nor
$F=\emptyset$ can minimize, so Lemma~\ref{core:separation} produces a
two-sided properly embedded interior wall $\Sigma'\Subset W\cup\partial_0 W\subset U$
minimizing on both sides, a contradiction. By the exact same exterior-$0/1$
argument applied to the two distinct lifted walls
$\widetilde\Sigma_+\ne\widetilde\Sigma_-$ produced by the
opposite-normal-side lifting property above (independently of any other
pinched pockets), \emph{no} connected component $W$ of
$\operatorname{int}(U)\setminus\Sigma$ can meet both normal sides of
any two-sided wall $\Sigma\subset\widehat U\setminus\bigcup_j S_j$
(for all $q\ge 0$).

\emph{Exclusion of the uncut case ($q=0$).} Suppose $q=0$, so
$\widehat U=M$ has no cut walls and every two walls in $(M,\partial M,g)$
intersect (as just proved for $q=0$). Write $\omega_p(M,\partial M)$
for the Almgren--Pitts relative mod-$2$ $p$-width of $(M,\partial M,g)$
\cite{LMN18}. Restricting any finite cubical $p$-sweepout domain $X$ to
its $p$-skeleton $X^{(p)}$ preserves $\lambda^p\ne 0$ without increasing
maximum mass (as $H^p(X;\mathbb Z_2)\to H^p(X^{(p)};\mathbb Z_2)$ is
injective because the relative cellular cochain complex vanishes through
degree $p$), and $X^{(p)}$ embeds piecewise linearly in $[0,1]^{2p+1}$.
Using Lemma~\ref{collar:selection} applied directly to $(M,\partial M,g)$
(with $\zeta\equiv 0$ and parameter dimension $2p+1$, combining the
general $m$-parameter relative min-max framework of
\cite[Section~4]{LZ21b} with the $p$-widths of \cite{LMN18} and the
$(2p+1)$-parameter construction of \cite[Proposition~3.2]{Li23})
together with Lemma~\ref{collar:interior}(a)
below (both purely local to $(M,\partial M,g)$ and independent of the
core choice), every
$\omega_p(M,\partial M)$ is realized by a positive integer multiple
$m_p|\Sigma|$ of a single wall (by Lemma~\ref{core:decompose} and
pairwise intersection).

We claim $\omega_p(M,\partial M)<\omega_{p+1}(M,\partial M)$ for every
$p\ge 1$. Suppose $\omega_p=\omega_{p+1}=w$. Let $\mathcal T$ be the
set of relative mod-$2$ $n$-cycles $T\in\mathcal Z_n(M,\partial M;\mathbb Z_2)$
(where, as defined in Section~\ref{collar:sec}, $\mathcal Z_n(M,\partial M;\mathbb Z_2)$
denotes the zero relative homology component---the space of relative
boundaries $\partial[\![\widetilde E]\!]$ of Caccioppoli phases $E\in\mathcal C(M)$---including $0$)
supported on a single wall of $(M,\partial M,g)$ with $\mathbf M(T)\le w$. For each wall $\Sigma_i$ in our finite list, let $I_i$ (possibly empty,
finite, or countably infinite) index the connected components
$\{C_{i,m}\}_{m\in I_i}$ of $\operatorname{reg}(\Sigma_i)\setminus\partial M$,
with $\sum_{m\in I_i}\mathcal H^n(C_{i,m})\le|\Sigma_i|<\infty$ (in
particular, $I_i=\emptyset$ if $\Sigma_i\subset\partial M$, which
carries no nonzero relative cycle). Because distinct walls
$\Sigma_i\ne\Sigma_j$ satisfy $\mathcal H^n(\Sigma_i\cap\Sigma_j)=0$
(if $\mathcal H^n(\operatorname{reg}(\Sigma_i)\cap\operatorname{reg}(\Sigma_j))>0$,
Lebesgue density gives a point where the two smooth minimal
hypersurfaces agree to infinite order, elliptic strong unique
continuation for their linear minimal-graph difference PDE forces local
coincidence, and open-closed propagation along
$\operatorname{reg}(\Sigma_i)\setminus(\operatorname{Sing}(\Sigma_i)\cup\operatorname{Sing}(\Sigma_j))$
followed by taking closures yields $\Sigma_i=\Sigma_j$), every nonzero
$T\in\mathcal T$ is supported on a \emph{unique} wall $\Sigma_i$ (with
$I_i\ne\emptyset$) and, by constancy on each $C_{i,m}$ and
$\mathcal H^n(\operatorname{Sing}(\Sigma_i))=0$, is uniquely determined
by its mod-$2$ coefficient vector in $\{0,1\}^{I_i}$ on
$\{C_{i,m}\}_{m\in I_i}$. Let $\mathcal K\subset\mathcal X:=\prod_{i=1}^R\{0,1\}^{I_i}$ (with
$\{0,1\}^{\emptyset}:=\{0\}$) be the subset of tuples $a=(a_1,\dots,a_R)$
having at most one nonzero factor $a_i$ and such that the canonical
interior rectifiable mod-$2$ chain
$R(a):=\sum_{m\in I_i}a_{i,m}[\![C_{i,m}]\!]$ on $\operatorname{int}M$
is the interior restriction $\partial[\![E]\!]\llcorner\operatorname{int}M$
of a unique relative-boundary class
$\Phi(a)=[\partial[\![\widetilde E]\!]]\in\mathcal Z_n(M,\partial M;\mathbb Z_2)$
(cf.\ Section~\ref{collar:sec}, using the zero-extension integral
relative cycle $\partial[\![\widetilde E]\!]$) with
$\mathbf M(\Phi(a))=\mathbf M(R(a))\le w$ (with $\Phi(0):=0$). By what
we just showed, $\Phi:\mathcal K\to\mathcal T$ is a bijection. If
$a^{(k)}\in\mathcal K$ converges to $a\in\mathcal X$, passing to a
subsequence either $a^{(k)}=0$ eventually (so $a=0\in\mathcal K$ and
$\Phi(a^{(k)})\to 0$) or all $a^{(k)}$ have support in a single fixed
factor $i$; then tail summability of
$\sum_{m\in I_i}\mathcal H^n(C_{i,m})<\infty$ yields interior mass
convergence $\mathbf M(R(a^{(k)})-R(a))\to 0$. Choosing Caccioppoli
phase representatives $E_k\in\mathcal C(M)$ with
$\Phi(a^{(k)})=[\partial[\![\widetilde E_k]\!]]$ and
$\operatorname{Per}_g(E_k;\operatorname{int}M)=\mathbf M(R(a^{(k)}))\le w$,
BV compactness yields an $L^1$-convergent subsequence
$E_k\to E\in\mathcal C(M)$ with $\operatorname{Per}_g(E;\operatorname{int}M)\le w$,
whose interior boundary restriction $\partial[\![E]\!]\llcorner\operatorname{int}M$
equals the mass limit $R(a)$ (hence $a\in\mathcal K$,
$\Phi(a)=[\partial[\![\widetilde E]\!]]\in\mathcal Z_n(M,\partial M;\mathbb Z_2)$,
and $\mathcal F(\Phi(a^{(k)})-\Phi(a))\le|E_k\triangle E|_g\to 0$).
This proves both that $\mathcal K$ is closed in the compact totally
disconnected space $\mathcal X$ and that
$\Phi:\mathcal K\to(\mathcal T,\mathcal F)$ is continuous. Since
$\mathcal K$ is compact and $(\mathcal T,\mathcal F)$ is a Hausdorff
metric space, $\Phi:\mathcal K\to\mathcal T$ is a homeomorphism, so
$\mathcal T$ is compact and totally disconnected in the flat topology. By the small-loop theorem for
relative cycle spaces \cite{MN17,GLWZ21} (or directly via the
unique small-volume phase-lift construction of Section~\ref{collar:sec}
below, which trivializes the complementary-phase double cover on every
flat ball of radius $<\eta_0(M,g)/2$), there exists
$\varepsilon_0>0$ such that the fundamental cohomology class $\lambda$
vanishes on every flat ball of radius $\varepsilon_0$. Covering the
compact totally disconnected space $\mathcal T$ by finitely many
pairwise disjoint compact-open subsets $C_1,\dots,C_m\subset\mathcal T$
of flat diameter $<\varepsilon_0/2$ and taking sufficiently small
pairwise disjoint flat neighborhoods $\mathcal U_\varepsilon(C_a)$ in
$\mathcal Z_n(M,\partial M;\mathbb Z_2)$, each contained in a flat ball
of radius $<\varepsilon_0$, produces an open flat neighborhood
$\mathcal U_\varepsilon(\mathcal T):=\bigcup_{a=1}^m\mathcal U_\varepsilon(C_a)$
(containing the flat $\varepsilon$-neighborhood of $\mathcal T$) on
which $\lambda$ vanishes.

Starting from an $\mathbf F$-continuous pulled-tight minimizing sequence
$\Psi_i:X_i\to\mathcal Z_n(M,\partial M;\mathbb Z_2)$ for
$\omega_{p+1}$ on cubical subcomplexes $X_i\subset I(m,k_i)$ of
dimension $m:=2p+3$ (obtained from flat-continuous sweepouts with no
concentration of mass via interpolation and pull-tight as in
Lemma~\ref{collar:selection}), subdivide $X_i$ sufficiently finely in
$I(m,k_i')$ (by flat continuity of $\Psi_i$ on the compact complex
$X_i$) so that every closed cell $\alpha$ of $X_i$ has cellwise flat
diameter $\operatorname{diam}_{\mathcal F}(\Psi_i(\alpha))<\varepsilon/6$.
Let $Y_i\subset X_i$ be the subcomplex \emph{generated by} all closed
cells $\alpha$ of $X_i$ having at least one vertex at flat distance
$\ge\varepsilon/2$ from $\mathcal T$, and let $Z_i\subset X_i$ be the
subcomplex generated by all remaining closed cells of $X_i$ (so
$X_i=Y_i\cup Z_i$). Every point $x\in Z_i$ lies in a cell whose
vertices all lie within flat distance $<\varepsilon/2$ of $\mathcal T$,
so $\operatorname{diam}_{\mathcal F}(\Psi_i(\alpha))<\varepsilon/6$
gives $\operatorname{dist}_{\mathcal F}(\Psi_i(x),\mathcal T)<\varepsilon/2+\varepsilon/6<\varepsilon$,
hence $\Psi_i(Z_i)\subset\mathcal U_\varepsilon(\mathcal T)$ and
$(\Psi_i^*\lambda)|_{Z_i}=0$. Meanwhile, every point (and every vertex)
of $Y_i$ lies in a cell having a vertex at flat distance $\ge\varepsilon/2$
from $\mathcal T$, so every point of $\Psi_i(Y_i)$ lies at flat
distance $\ge\varepsilon/2-\varepsilon/6=\varepsilon/3$ from $\mathcal T$.
By the relative cup product on $(X_i;Y_i,Z_i)$,
$(\Psi_i^*\lambda)^p|_{Y_i}\ne 0$, so $\Psi_i|_{Y_i}$ is a $p$-sweepout
of parameter dimension $\le m=2p+3$ minimizing for
$\omega_p=\omega_{p+1}=w$ with all critical vertex limits free-boundary
stationary. Applying the sequence-specific fixed-metric part of
Lemma~\ref{collar:selection} (with parameter dimension $m=2p+3$) and
Lemma~\ref{collar:interior}(a) to $\Psi_i|_{Y_i}$ produces vertices
$y_i$ of refinements of $Y_i$ (still lying in the polyhedron $Y_i$) and
nearby discretizations $\tau_i$ with $\mathcal F(\tau_i,\Psi_i(y_i))\to 0$
converging as varifolds to a critical limit $m_p|\Sigma|$ of mass $w$
supported on one wall; passing to a flat-convergent subsequence of
$\{\tau_i\}$ produces a relative cycle limit
$T_\infty\in\mathcal Z_n(M,\partial M;\mathbb Z_2)$ supported on
$\Sigma$ with $\mathbf M(T_\infty)\le w$, hence $T_\infty\in\mathcal T$,
contradicting $\operatorname{dist}_{\mathcal F}(\tau_i,\mathcal T)\ge\varepsilon/3-o(1)$.
Thus $\omega_1<\omega_2<\cdots$. Yet only $O(1+L)$ integer multiples of
our finite list of wall areas lie below $L$, contradicting the
free-boundary Weyl upper bound
$\omega_p(M,\partial M)\le C p^{1/(n+1)}$ of \cite{LMN18}. Hence
$q\ge 1$.

\emph{Area lower bound ($q\ge 1$).} Fix an old boundary wall $S_{j_*}$
attaining the maximum area $A_0=|S_{j_*}|=\max_{1\le j\le q}|S_j|$.
For any wall $\Sigma_i\subset\widehat U\setminus\bigcup_j S_j$ (whether
two-sided, one-sided, or a closed minimal component of $\partial_0 U$,
and regardless of whether interior touching splits
$\operatorname{int}(U)\setminus\Sigma_i$ into multiple components),
every old wall $S_l$ is proper on the $U$-side, connected with
connected regular part (Lemma~\ref{core:decompose}), and disjoint from
$\Sigma_i$; hence the open collar of $\operatorname{reg}(S_l)$ on its
$U$-side is connected and disjoint from $\Sigma_i$, so each $S_l$ lies
in full in the closure of a unique connected component of
$\operatorname{int}(U)\setminus\Sigma_i$. Let $W$ be the unique
connected component of $\operatorname{int}(U)\setminus\Sigma_i$ whose
closure contains $S_{j_*}$ (in full), and lift $W$ isometrically to
the direct simultaneous base parity cover $N'$ obtained by cutting $M$
along $\{\bar S_1,\dots,\bar S_k,\pi(\Sigma_i)\}$ via
Lemma~\ref{core:cuts} (taking $N'=N$ and temporarily designating
$\Sigma_i$ as a comparison obstacle wall in the sense of
Subsection~\ref{core:pinched:subsec} if $\Sigma_i\subset\partial_0 U$),
which lies in our original finite optimization family of base parity
covers of $M$.
Because by the single-side incidence property proved above no connected
component of $\operatorname{int}(U)\setminus\Sigma_i$ meets both normal
sides of any two-sided wall $\Sigma_i\subset\widehat U\setminus\bigcup_j S_j$
(even if interior touching splits $\operatorname{int}(U)\setminus\Sigma_i$
into arbitrarily many pinched pockets), when $\Sigma_i$ is two-sided
all regular incidences of $W$ with $\Sigma_i$ carry the same normal-side
label, so by the same-label half of the complete incidence-label formula
proved above they all lie on a \emph{single} connected two-sided lifted
wall $\widetilde\Sigma_i$ of $(\pi\circ\pi')^{-1}(\pi(\Sigma_i))$ in $N'$; when
$\Sigma_i$ is one-sided, $\widetilde\Sigma_i$ is its single connected
normal double cover in $N'$ (and when
$\Sigma_i\subset\partial_0 U$, $\widetilde\Sigma_i=\Sigma_i$). Thus in
every case the lifted interface $\widetilde\Sigma_i$ in $N'$ is a single
connected two-sided lifted wall of area $d_i|\Sigma_i|$ (with $d_i=1$ if
$\Sigma_i$ is two-sided or in $\partial_0 U$, and $d_i=2$ if one-sided)
forming a nonempty boundary interface of $W$ in $N'$ (if
$\Sigma_i\subset\partial_0 U$ then $\Sigma_i\subset\partial_0 U\subset\overline W$
directly; otherwise $\operatorname{int}(U)\setminus\operatorname{Sing}(\Sigma_i)$
is connected and meets $\operatorname{reg}_i(\Sigma_i)$, so taking the
first hit on $\Sigma_i$ along a smooth path in
$\operatorname{int}(U)\setminus\operatorname{Sing}(\Sigma_i)$ from a
point of $W$ to a point of $\operatorname{reg}_i(\Sigma_i)$ yields a
regular incidence of $W$ with $\widetilde\Sigma_i$). Prescribe exterior $0$ on
$\widetilde\Sigma_i$ and $1$ on all old walls $S_l\subset\overline W$:
since every $S_l\subset\overline W$ is proper on the $U$-side and lies
in $\overline W$ in full,
$\mathcal P_W(\emptyset)=\sum_{S_l\subset\overline W}|S_l|\ge|S_{j_*}|=A_0$,
whereas $\mathcal P_W(W)=\mathcal H^n(\widetilde\Sigma_i\cap\partial^* W)\le|\widetilde\Sigma_i|=d_i|\Sigma_i|$.
Moreover, $F=W$ cannot minimize $\mathcal P_W$: if $F=W$ minimized,
then $\widetilde\Sigma_i$ would be inward minimizing into $W$, so the
global full-incidence property proved above would make
$\widetilde\Sigma_i$ proper on the $W$-side with
$\widetilde\Sigma_i\subset\overline W$ in full, making $W$ an
admissible chamber with either $|W|<|U|$ (if
$\operatorname{int}(U)\setminus\Sigma_i$ had multiple components) or
$|W|=|U|$ and strictly more boundary walls, contradicting our choice of
$U$. Neither can a nonconstant $F$ minimize
$\mathcal P_W$, since Lemma~\ref{core:separation} would yield a
two-sided properly embedded interior wall $\Sigma'\Subset W\cup\partial_0 W\subset U$
minimizing on both sides, already ruled out. Hence $F=\emptyset$
minimizes strictly, giving
\[
d_i|\Sigma_i|=|\widetilde\Sigma_i|\ge\mathcal P_W(W)>\mathcal P_W(\emptyset)
=\sum_{S_l\subset\overline W}|S_l|\ge|S_{j_*}|=A_0.
\]
Since the list $\Sigma_1,\dots,\Sigma_R$ is finite, there exists
$\varepsilon_0>0$ with $d_i|\Sigma_i|>A_0+4\varepsilon_0$ for all $i$.

\emph{Choice of $\delta$, $\delta'$, and $K_0$.} Compactness and
disjointness of the $S_j$ and $\Sigma_i$ give $\delta>0$ so that
$\overline{N_\delta(S_j)}$ are pairwise disjoint, avoid $\bigcup_i\Sigma_i$,
and lie in $V_j$. Cover the compact subset
$K_{\mathrm{core}}:=\bigcup_i\Sigma_i\cup(\widehat U\setminus\bigcup_j N_{\delta/2}(S_j))\Subset U\cup\partial_0 U$
by finitely many precompact connected coordinate balls/half-balls
$B_1,\dots,B_L\Subset U\cup\partial_0 U$. Since the open chamber
$U\cup\partial_0 U$ is connected, pick an interior point
$x_a\in B_a\cap\operatorname{int}(U)$ in each $B_a$ and join
$x_1,\dots,x_L$ by finitely many smooth embedded arcs in
$\operatorname{int}(U)$, and let $K_1\Subset U\cup\partial_0 U$ be the
compact connected union of $\bigcup_{a=1}^L\overline{B_a}$ and these
arcs (requiring no finiteness
assumption on the connected components of $K_{\mathrm{core}}$). Choose
$\delta'\in(0,\delta/2)$ strictly smaller than
$\frac{1}{2}\operatorname{dist}_N(K_1,\bigcup_j S_j)$. Using Fermi
coordinates $(y,t)$ near $\partial_0 U$ to construct a smooth function
$\eta\ge 0$ on $U\cup\partial_0 U$ with $\partial_t\eta=0$ on
$\partial_0 U$, $\eta\equiv 1$ on a neighborhood of $K_1$, and
$\operatorname{supp}(\eta)\subset\widehat U\setminus\bigcup_j\overline{N_{\delta'}(S_j)}$,
let $K_0$ be the connected component containing $K_1$ of a
superlevel set $\{\eta\ge\tau\}$ where $\tau\in(0,1)$ is chosen by
Sard's theorem to be a simultaneous regular value of both $\eta$ and
$\eta|_{\partial_0 U}$. Then $K_0$ is compact, connected, smooth
(with $\partial K_0\cap\operatorname{int}(U)$ smooth and meeting
$\partial_0 U$ orthogonally along $\partial K_0\cap\partial_0 U$),
contained in $\widehat U\setminus\bigcup_j\overline{N_{\delta'}(S_j)}$,
and contains $\bigcup_i\Sigma_i\cup(\widehat U\setminus\bigcup_j N_{\delta/2}(S_j))$
in its relative interior in $\widehat U$.
\end{proof}

\section{Constant-mean-curvature compactness and free-boundary exhaustion}\label{exhaustion:sec}

We emphasize the logical scope of the results in this section:
Theorem~\ref{exhaustion:blps_c} (together with its local regularity
preliminaries), the local curved-metric free-boundary
$\Lambda$-minimizer regularity argument below, and
Lemma~\ref{exhaustion:calib} are purely local, unconditional results on
arbitrary smooth Riemannian manifolds-with-boundary, completely
independent of the standing finiteness assumption and of the good core
construction of Proposition~\ref{core:package}. For
Theorem~\ref{exhaustion:package}, Remark~\ref{exhaustion:conformal_shift},
the Almgren--Taylor--Wang exhaustion construction, and
Proposition~\ref{exhaustion:avoidance}, we work under the finiteness
assumption and the notation of Proposition~\ref{core:package}. Let
$(N^{n+1},\partial N,g)$ ($n\ge 7$,
$\partial N\neq\emptyset$ from the original hypothesis
$\partial M\neq\emptyset$ and the covering construction of
Lemma~\ref{core:cuts}) be the compact
Riemannian manifold-with-boundary embedded smoothly in its closed ambient
extension $(\widehat N,g)$, and let $U\subset N$ be the connected
relatively open good core chamber with free boundary
$\partial_0 U:=U\cap\partial N$ and disjoint minimal boundary walls
$S_1,\dots,S_q$ forming $\partial_N U:=\overline{U}\setminus U$, each
inward minimizing and proper on the $U$-side. Throughout this section,
relative compactness $A\Subset U$ means $\overline{A}\subset U$ in the
subspace topology of $N$, so $A$ may meet $\partial_0 U$ while staying at
positive distance from $\bigcup_{j=1}^q S_j$.

Write $|E|$ for the $(n+1)$-volume of a measurable set $E\subset U$, and
let $N_{\mathrm{ext}}(U)\subset\widehat N$ be the smooth local extended
chamber manifold from Section~\ref{core:pinched:subsec} (attaching local
exterior domains along each wall $S_j$). Throughout this section we
measure perimeter of subsets $E\subset U$ by the \emph{extended-manifold
perimeter} \eqref{core:pext} with zero exterior data on all boundary
walls:
\[
 \mathcal{P}_U(E):=\mathcal{P}_U(E;\{0\})=P\bigl(\widetilde E;N_{\mathrm{ext}}(U)\bigr),
 \qquad
 \mathcal{F}_c(E):=\mathcal{P}_U(E)+c|E|,
\]
where $\widetilde E\subset N_{\mathrm{ext}}(U)$ extends $E$ by $0$ on
$N_{\mathrm{ext}}(U)\setminus U$. As established in
Section~\ref{core:pinched:subsec}, $\mathcal{P}_U$ is a standard relative
BV perimeter on $N_{\mathrm{ext}}(U)$: it is lower semicontinuous in
$L^1(U)$, submodular
($\mathcal{P}_U(A\cap B)+\mathcal{P}_U(A\cup B)\le\mathcal{P}_U(A)+\mathcal{P}_U(B)$),
charges zero weight on $\partial_0 U$, satisfies
$\mathcal{P}_U(U)=\sum_{j=1}^q\mathcal{H}^n(S_j)$ identically (because
every wall $S_j$ is proper on the $U$-side), and agrees with the ordinary
relative perimeter $P(E;U)$ whenever $[E]\Subset U$. Set inclusions and
equalities of finite-perimeter sets are understood modulo null sets, and
we write $[E]:=\operatorname{spt}(\mathbf{1}_E\,d\operatorname{vol}_g)\subset N$.

Let $\mathfrak{X}^{\mathrm{tan}}(V)$ denote the space of smooth vector
fields supported compactly in a relatively open subset $V$ of a
manifold-with-boundary that are tangent to its free boundary. We write
$\mathbf{n}$ for the inward unit normal to $\partial N$ into $N$,
$\mathrm{II}_{\partial N}(X,Y):=g(\nabla^g_X Y,\mathbf{n})=-g(\nabla^g_X\mathbf{n},Y)$
for the second fundamental form of $\partial N$, and
$H^{\mathrm{in}}_{\partial N}:=\operatorname{tr}_{\partial N}\mathrm{II}_{\partial N}$
for its inward scalar mean curvature. A boundary $\partial^* E$ in $U$
has \emph{geometric outward mean curvature} $H^{\mathrm{out}}=c$ when on
its regular interior $\operatorname{reg}_i(\partial^* E)$ (including any
boundary-parallel touching points, viewed in the smooth extension
$\widehat N$) its mean curvature vector is $\vec{H}=c\nu_{\mathrm{out}}$,
i.e.\ $\operatorname{div}_{\partial^* E}\nu_{\mathrm{out}}=-c$, it meets
$\partial_0 U$ orthogonally along $\operatorname{reg}_b(\partial^* E)$,
and it satisfies the tangential first-variation identity
\[
 \delta|\partial^* E|(X)=-c\int_E\operatorname{div}_g X\,d\operatorname{vol}_g
 =-c\int_{\partial^* E}g(X,\nu_{\mathrm{out}})\,d\mathcal{H}^n
 \qquad\text{for all }X\in\mathfrak{X}^{\mathrm{tan}}(U).
\]
An \emph{embedded boundary of optimal regularity} in $U$ is a relatively
closed hypersurface $\Gamma=\partial\Omega\cap U=\operatorname{spt}|D\mathbf{1}_\Omega|\cap U$
bounding a relatively open finite-perimeter set $\Omega\subset U$ which,
away from its genuine closed singular set $\operatorname{Sing}\Gamma\subset\Gamma$
with $\dim_{\mathcal{H}}(\operatorname{Sing}\Gamma)\le n-7$ (discrete if
$n=7$), is smoothly embedded up to $\partial_0 U$ (with
$\operatorname{reg}\Gamma=\operatorname{reg}_i\Gamma\sqcup\operatorname{reg}_b\Gamma$,
where $\operatorname{reg}_b\Gamma=\partial(\operatorname{reg}\Gamma)\subset\partial_0 U$
meets $\partial_0 U$ orthogonally and smooth boundary-parallel touching
points belong to $\operatorname{reg}_i\Gamma\cap\partial_0 U$), with
$\Omega$ lying strictly on a single side (genuine phase switching,
viewed in the smooth ambient extension $\widehat N$ at boundary-parallel
touching points) at every point of $\operatorname{reg}\Gamma$.
\emph{Strong free-boundary scalar stability}~(W2) of $\Gamma$ for
constant mean curvature $c$ means that the scalar Jacobi quadratic form
(the second variation of $\mathcal{F}_c$ on regular normal variations) is
nonnegative on all compactly supported Lipschitz scalar functions
$\zeta\in C_c^{0,1}(\operatorname{reg}\Gamma)$ (understood as an analytic
inequality across any boundary-parallel touching points, with no volume
constraint):
\begin{equation}\label{exhaustion:stability}
 \int_{\operatorname{reg}\Gamma}
  \bigl(|\nabla_\Gamma\zeta|^2-(|A_\Gamma|^2+\operatorname{Ric}_g(\nu,\nu))\zeta^2\bigr)\,d\mathcal{H}^n
 -\int_{\operatorname{reg}_b\Gamma}\mathrm{II}_{\partial N}(\nu,\nu)\zeta^2\,d\mathcal{H}^{n-1}
 \ge 0.
\end{equation}
Notice that for constant mean curvature $H^{\mathrm{out}}=c$, the $H^2$
and normal-acceleration terms in the second variation of area cancel
identically against the second variation of $c|E|$, leaving the same
quadratic form as in the minimal case \cite[eq.~(1.1)]{BLPS26}.

Fix once and for all a smooth collar function
$\phi_\partial(x):=\chi(d_{\partial N}(x))\,d_{\partial N}(x)\in C^\infty(N)$,
where $\chi\in C^\infty([0,\infty))$ equals $1$ on $[0,\rho_\partial/2]$
and vanishes on $[\rho_\partial,\infty)$ for $\rho_\partial>0$ smaller
than half the normal injectivity radius of $\partial N$ in $(N,g)$ (so
$d_{\partial N}$ is smooth on $\{d_{\partial N}\le\rho_\partial\}$ and
$\partial N\times[0,\rho_\partial]\hookrightarrow N$ is an embedded
collar). Then $\phi_\partial=0$ and $\partial_{\mathbf{n}}\phi_\partial=1$
everywhere on $\partial N$, and
$M_\partial:=\sup_N|\nabla\phi_\partial|_g\in[1,\infty)$. Define the at
most countable exceptional set
\begin{equation}\label{exhaustion:exceptional}
 \mathcal{E}_\partial
 :=\left\{c>0 : \mathcal{H}^n\!\left(\left\{y\in\partial_0 U :
   H^{\mathrm{in}}_{\partial N}(y)\in\left\{\pm c,\,-\frac{c}{8M_\partial}\right\}
 \right\}\right)>0\right\}.
\end{equation}

\begin{theorem}\label{exhaustion:package}
There exist $c_0>0$, a connected relatively open set $E_0\Subset U$ with
$K_0\Subset E_0$, and connected relatively open sets $\Omega_c\Subset U$
defined for every $c\in(0,c_0)\setminus\mathcal{E}_\partial$, such that
for every $c\in(0,c_0)\setminus\mathcal{E}_\partial$ that is a continuity
point of the monotone function $s\mapsto|\Omega_s|$ on its dense domain
$(0,c_0)\setminus\mathcal{E}_\partial$ (hereafter called an
\emph{admissible} parameter, excluding at most countably many values in
$(0,c_0)$ and hence containing sequences $c\downarrow 0$), the following
properties hold.
\begin{enumerate}
\item $E_0\Subset\Omega_c\Subset U$. The regions $\Omega_c$ increase as
$c$ decreases and exhaust $U$ (every compact subset of $U$ is contained in
$\Omega_c$ for all sufficiently small $c$). The relative boundaries
$\Gamma_0=\partial E_0\cap U$ and $\Gamma_c=\partial\Omega_c\cap U$ are
embedded boundaries of optimal regularity, of geometric constant outward
mean curvature $c_0$ and $c$ respectively, strongly free-boundary scalar
stable on their regular parts, and equal to the supports of their
perimeter measures in $U$. The local graphical sheets of each boundary
are strictly separated. A single sheet of $\Gamma_c$ may still be
tangent to $\partial_0 U$, but
$\|\Gamma_0\|(\partial_0 U)=\|\Gamma_c\|(\partial_0 U)=0$.
\item $\Omega_c$ minimizes $\mathcal{F}_c$ against all finite-perimeter
competitors $K_0\subset F\subset\Omega_c$ (note $\mathcal{F}_c(F)=P(F;U)+c|F|$
for all such $F$, since $[\Omega_c]\Subset U$). In each disjoint wall
collar $N_\delta(S_j)$ of Proposition~\ref{core:package},
\[
 \mathcal{H}^n(\Gamma_c\cap N_\delta(S_j))
 \le\mathcal{H}^n(\Gamma_0\cap N_\delta(S_j))
 \le\mathcal{H}^n(S_j)+\varepsilon_0.
\]
\item \emph{(Parity-Cover Avoidance.)} Let $f\in C^\infty(\Omega_c)$ be
smooth up to $\partial_0\Omega_c:=\Omega_c\cap\partial_0 U$ and satisfy
\begin{equation}\label{exhaustion:avoid_hyp}
 n|\nabla f|_g\le\frac{c}{2}\quad\text{on }\Omega_c,
 \qquad
 \mathcal{H}^n\!\left(\left\{y\in\partial_0\Omega_c :
   H^{\mathrm{in}}_{\partial_0\Omega_c,\,e^{2f}g}(y)=0\right\}\right)=0.
\end{equation}
Let $Z=\operatorname{spt}\|V_Z\|$ be the support, relative to $\Omega_c$,
of a nonzero integral $n$-varifold $V_Z$ in $\Omega_c$ which is
free-boundary stationary in $(\Omega_c,e^{2f}g)$, smoothly embedded up to
$\partial_0\Omega_c$ away from a relatively closed singular set
$\operatorname{Sing}Z\subset\Omega_c$ with
$\dim_{\mathcal{H}}(\operatorname{Sing}Z)\le n-7$, satisfies geometric
minimality~(W1) in $(\Omega_c,e^{2f}g)$ (zero mean curvature
$H_{e^{2f}g}\equiv 0$ everywhere on $\operatorname{reg}_i(Z)$, including
any boundary-parallel touching points, and orthogonal contact with
$\partial_0\Omega_c$ along $\operatorname{reg}_b(Z)$), and is locally
free-boundary scalar stable on $\operatorname{reg}Z$ in
$(\Omega_c,e^{2f}g)$. Then $Z\cap\overline{E}_0\neq\emptyset$.
\end{enumerate}
\end{theorem}

\begin{remark}\label{exhaustion:conformal_shift}
For every $c\in(0,c_0)\setminus\mathcal{E}_\partial$, set
$\alpha_c:=\frac{c}{8nM_\partial}$ and define the shifted conformal metric
$g^{(c)}:=e^{-2\alpha_c\phi_\partial}g$. Then $g^{(c)}\to g$ in
$C^\infty(N)$ as $c\downarrow 0$. If $\zeta\in C^\infty(\Omega_c)$
satisfies $\partial_{\mathbf{n}}\zeta=0$ on $\partial_0\Omega_c$ and
$nt|\nabla\zeta|_g\le c/4$ for $t\ge 0$, then the combined conformal
exponent $f:=t\zeta-\alpha_c\phi_\partial$ satisfies
$n|\nabla f|_g\le\frac{c}{4}+\frac{c}{8}<\frac{c}{2}$ and, along
$\partial_0\Omega_c$ (where $\phi_\partial=0$,
$\partial_{\mathbf{n}}\phi_\partial=1$, and $\partial_{\mathbf{n}}\zeta=0$),
\[
 H^{\mathrm{in}}_{\partial_0\Omega_c,\,e^{2f}g}
 =e^{-t\zeta}\!\left(H^{\mathrm{in}}_{\partial N}-n\partial_{\mathbf{n}}(-\alpha_c\phi_\partial)\right)
 =e^{-t\zeta}\!\left(H^{\mathrm{in}}_{\partial N}+\frac{c}{8M_\partial}\right),
\]
so \eqref{exhaustion:avoid_hyp} holds automatically by
\eqref{exhaustion:exceptional}. This shift removes any minimal patch of
$\partial_0 U$ on which a geometric minimal hypersurface could otherwise
concentrate $n$-dimensional mass without meeting $\overline{E}_0$.
\end{remark}

\subsection{Constant-mean-curvature free-boundary compactness}\label{exhaustion:subsec_blps}

Passing from fixed-step minimizers to the terminal limits $\Omega_c$ at
positive $c>0$, and from $\Omega_c$ to minimal limits as $c\downarrow 0$,
requires a free-boundary compactness and sheeting theory for strongly
stable hypersurfaces of \emph{constant} mean curvature $a_k\to a\ge 0$.
We verify directly that the intrinsic De Giorgi tilt-sheeting, scalar
stability, and $(n-1)$-stratum slicing machinery of
Bellettini--Li--Parise--Sarnataro \cite{BLPS26} (building on Bellettini's
interior De Giorgi approach \cite{Bel25}) extends to constant
mean curvature, because $\nabla_\Sigma H\equiv 0$ and all lower-order
$O(a_k)$ terms absorb into the ambient geometry bound $\Lambda$. Note that for general $a>0$ without
a phase-density condition, two oppositely oriented constant-$a$ CMC sheets
can converge to a tangentially touching pair along an $(n-1)$-dimensional
locus; accordingly, part~(1) below treats the zero-limiting-curvature
regime $a_k\to 0$, while part~(2) treats the positive-curvature phase
boundary regime $a_k\to a>0$ needed for our exhaustion. Both parts are
unconditional local results on an arbitrary smooth Riemannian
manifold-with-boundary $(M^{n+1},\partial M)$, independent of the
standing finiteness assumption and of Proposition~\ref{core:package}.

\begin{theorem}[Constant-$H$ free-boundary Schoen--Simon compactness]\label{exhaustion:blps_c}
Let $(M^{n+1},\partial M)$ ($n\ge 7$) be a smooth manifold-with-boundary
equipped with smooth metrics $g_k\to g$ in $C^\infty_{\mathrm{loc}}(M)$.
For each $k$, let $\Sigma_k\subset M$ be a singular properly embedded
two-sided hypersurface with free boundary on $\partial M$, smoothly
embedded up to $\partial M$ outside a closed set
$\mathcal{S}_k\subset\overline{\Sigma}_k$ with
$\dim_{\mathcal{H}}(\mathcal{S}_k)\le n-7$, having constant mean
curvature magnitude $|\vec{H}_{g_k}|=a_k\in[0,A_0]$ on
$\Sigma_k\setminus\mathcal{S}_k$ (including
any boundary-parallel touching points, and meeting $\partial M$
orthogonally along $\partial(\Sigma_k\setminus\mathcal{S}_k)$) with
respect to $g_k$, locally uniformly bounded mass
$\sup_k\mathcal{H}^n_{g_k}(\Sigma_k\cap K)<\infty$ for every $K\Subset M$,
and satisfying the strong free-boundary scalar stability inequality
\eqref{exhaustion:stability} on $\Sigma_k\setminus\mathcal{S}_k$ with
respect to $g_k$.
\begin{enumerate}
\item \emph{(Zero limiting curvature.)} Suppose $a_k\to 0$. Up to a
subsequence, the multiplicity-one varifolds $V_k:=|\Sigma_k|_{g_k}$
converge in the varifold sense (and locally in Hausdorff distance of
supports) to a free-boundary stationary integral $n$-varifold $V$ in
$(M,g)$ whose support is smoothly embedded up to $\partial M$ outside a
closed singular locus $\operatorname{Sing}V$ with
$\dim_{\mathcal{H}}(\operatorname{Sing}V)\le n-7$ (discrete if $n=7$),
satisfying geometric minimality~(W1) ($H_g\equiv 0$ on
$\operatorname{reg}_i(V)$ and orthogonal contact along
$\operatorname{reg}_b(V)$), with $\Sigma_k\to\operatorname{reg}V$ locally
smoothly in $C^{2,\alpha}$ on each individual weakly ordered graphical
sheet of uniformly bounded second fundamental form off
$\operatorname{Sing}V$, and with $\operatorname{reg}V$ satisfying
the full free-boundary scalar stability inequality
\eqref{exhaustion:stability} (as in \cite[Section~5.6]{BLPS26}).
\item \emph{(Positive limiting curvature for phase boundaries.)} Suppose
$a_k\to a>0$, $g_k=g$ is fixed on $M$, each
$\Sigma_k=\partial T_k\cap M=\operatorname{spt}|D\mathbf{1}_{T_k}|\cap M$
is the reduced-boundary support of a finite-perimeter set $T_k\subset M$
lying strictly on a single side at every point of
$\Sigma_k\setminus\mathcal{S}_k$ (genuine phase switching across every
regular sheet) with geometric constant outward mean curvature $a_k$,
$T_k\to T$ in $L^1_{\mathrm{loc}}(M)$, there exist uniform constants
$c_K,r_K>0$ on each $K\Subset M$ with
\begin{equation}\label{exhaustion:vol_density}
 |T_k\cap B_r(x)|_g\ge c_K r^{n+1}
 \qquad\text{for all }x\in\overline{\Sigma}_k\cap K,\ 0<r<r_K,
\end{equation}
and $\mathcal{H}^n(\{y\in\partial M : H^{\mathrm{in}}_{\partial M}(y)=\pm a\})=0$.
Then up to a subsequence, $V_k:=|\Sigma_k|_g$ converges in the varifold
and local Hausdorff sense to $V=|\partial^* T|$, satisfying
$\|V\|(\partial M)=0$, multiplicity one, smooth
embeddedness up to $\partial M$ outside a closed singular locus
$\operatorname{Sing}V$ with $\dim_{\mathcal{H}}(\operatorname{Sing}V)\le n-7$
(discrete if $n=7$), geometric constant outward mean curvature $a$ on
$\operatorname{reg}_i(V)$ and orthogonal contact along
$\operatorname{reg}_b(V)$, local smooth $C^{2,\alpha}$ single-sheet
convergence $\Sigma_k\to\operatorname{reg}V$, and strong free-boundary
scalar stability \eqref{exhaustion:stability} on $\operatorname{reg}V$.
In each graphical chart the limiting sheets are strictly ordered,
excluding both coincidence and mutual contact. A single sheet may
touch $\partial M$ tangentially on a set of zero $\mathcal H^n$-measure.
\end{enumerate}
\end{theorem}

\begin{proof}
We first establish the bounded-mean-curvature extension of stationarity
and vanishing $2$-capacity across $\mathcal{S}_k$ directly from locally
finite mass (without any prior monotonicity or area-growth bound), and
then verify every step of \cite[Sections~2--5]{BLPS26} tracking the
uniform constant $a_k\in[0,A_0]$.

\medskip
\noindent\textit{Step 0: Noncircular bounded-$H$ capacity cutoffs and global first variation.}
Fix $k$ and drop the index; we are given $\mathcal{H}^{n-2}(\mathcal{S}\cap K)=0$,
locally finite mass $\|V\|(K)<\infty$, and
$\delta_g V(X)=-\int_\Sigma\langle\vec{H},X\rangle\,d\|V\|$ (with
$|\vec{H}|=a\le A_0$) for all $X\in\mathfrak{X}^{\mathrm{tan}}(M\setminus\mathcal{S})$.
We remove interior and boundary singularities in two stages so that the
frozen-metric boundary kernel of \cite[Lemma~B.4(b)]{BLPS26} is applied
exclusively to poles in $\partial M$ (where $t_a\equiv 0$ and $|t|\le\hat r_a$
holds identically).

\smallskip
\noindent\textit{Stage 0a (Interior singularities).} Let
$M^\circ:=M\setminus\partial M$, and let $K'\Subset M^\circ$ be any
compact interior subset. Cover $K'$ by finitely many small balls
$B_{r_0}(x_\alpha)$ such that each $B_{2r_0}(x_\alpha)\Subset M^\circ$
is strongly $g$-convex and the true metric distance
$r_a(\cdot):=\operatorname{dist}_g(\cdot,a)$ is smooth off $a$ on
$B_{2r_0}(x_\alpha)$ for all $a\in\overline{B_{7r_0/4}(x_\alpha)}$, with
$|\nabla^g r_a|_g=1$ and
$|\nabla^2_g r_a-r_a^{-1}(g-dr_a\otimes dr_a)|\le C r_a$. On each ball,
$E_\alpha:=\mathcal{S}\cap\overline{B_{7r_0/4}(x_\alpha)}$ is compact
with $\mathcal{H}^{n-2}(E_\alpha)=0<\infty$; let $\mu_\alpha$ be the
finite positive measure supported on $E_\alpha$ constructed in the proof
of \cite[Lemma~B.1, pp.~51--52]{BLPS26} whose Euclidean Riesz
$(n-2)$-potential diverges
to $+\infty$ at every point of $E_\alpha$. For the modified Riesz kernel
$K_\lambda(r):=\int_r^{r_*}s^{1-n}e^{\lambda s}\,ds$, the interior trace
estimate \cite[Lemma~B.4(a), eq.~(B.2), p.~53]{BLPS26} and $|\nabla^g K_\lambda(r_a)|_g=|K'_\lambda(r_a)|$
give
\[
 \operatorname{tr}_P\nabla^2_g K_\lambda(r_a)+A_0|\nabla^g K_\lambda(r_a)|_g
 \le(-\lambda+A_0+C r_a)|K'_\lambda(r_a)|
 \le 0
\]
for every $P\in G(n,n+1)$, provided we choose $\lambda>A_0+1$ and
$r_0>0$ with $4r_0<r_*$, $\lambda r_*<n$, and $C r_*\le 1$ (so that
every pole $a\in E_\alpha\subset\overline{B_{7r_0/4}(x_\alpha)}$ and
every $x\in B_{2r_0}(x_\alpha)$ satisfy
$r_a=\operatorname{dist}_g(x,a)\le\frac{15}{4}r_0<r_*$, whence
$K_\lambda(r_a)>0$). Defining
$v_\alpha(x):=1+\int_{E_\alpha}K_\lambda(\operatorname{dist}_g(x,a))\,d\mu_\alpha(a)$
yields $v_\alpha\in C^\infty(B_{2r_0}(x_\alpha)\setminus E_\alpha)$ with
$v_\alpha\ge 1$, $v_\alpha(x)\to+\infty$ as $x\to E_\alpha$ (extending
by $+\infty$ on $E_\alpha$ gives a lower semicontinuous function by
Fatou's lemma), and
$\operatorname{tr}_P\nabla^2_g v_\alpha+A_0|\nabla^g v_\alpha|_g\le 0$.
Choose smooth nondecreasing approximations $\phi_\epsilon\in C^\infty(\mathbb{R})$
($\epsilon\downarrow 0$) of the positive part $s\mapsto s_+$ satisfying
$\phi_\epsilon\equiv 0$ on $(-\infty,\epsilon/2]$, $0\le\phi_\epsilon'\le 1$,
$\phi_\epsilon(s)\to s_+$ uniformly, and $\phi_\epsilon'(s)\to\mathbf{1}_{\{s>0\}}$
pointwise, and set $q_{\ell,\epsilon}(v):=\phi_\epsilon(v^{-1}-\ell^{-1})\in C^\infty([1,\infty))$
(vanishing on $\{v\ge\ell\}$, hence near $E_\alpha$). Testing the first
variation on $M^\circ\setminus\mathcal{S}$ with the smooth compactly
supported field
$Y_{\ell,\epsilon}:=\eta_\alpha^2 q_{\ell,\epsilon}(v_\alpha)\nabla^g v_\alpha\in\mathfrak{X}_c(M^\circ\setminus\mathcal{S})$
($\eta_\alpha\in C_c^\infty(B_{7r_0/4}(x_\alpha))$,
$\eta_\alpha\equiv 1$ on $B_{3r_0/2}(x_\alpha)$) exactly as in
\cite[Proposition~B.5]{BLPS26} gives
\[
 0
 =\int\eta_\alpha^2 q_{\ell,\epsilon}(v_\alpha)\bigl(\operatorname{tr}_P\nabla^2_g v_\alpha+\langle\vec{H},\nabla^g v_\alpha\rangle\bigr)\,dV
  +\int\langle\nabla_P(\eta_\alpha^2 q_{\ell,\epsilon}(v_\alpha)),\nabla_P v_\alpha\rangle\,dV.
\]
Since the first integral is nonpositive, dropping it, letting
$\epsilon\downarrow 0$ by dominated convergence (on the compact set
$\{v_\alpha\le\ell\}\cap\operatorname{spt}\eta_\alpha$, where $v_\alpha$
and $|\nabla^g v_\alpha|$ are bounded), and applying the logarithmic
Caccioppoli rearrangement as $\ell\to\infty$ gives
\[
 \int_{B_{3r_0/2}(x_\alpha)}|\nabla_P\log v_\alpha|^2\,dV
 \le 4\|D\eta_\alpha\|_\infty^2\|V\|(\operatorname{spt}\eta_\alpha)<\infty.
\]
With $\vartheta\in C^\infty(\mathbb{R})$ satisfying $0\le\vartheta\le 1$,
$\vartheta\equiv 1$ on $(-\infty,1]$, and $\vartheta\equiv 0$ on $[2,\infty)$,
and smooth cutoffs $\rho_\alpha\in C_c^\infty(B_{3r_0/2}(x_\alpha))$ with
$0\le\rho_\alpha\le 1$ and $\rho_\alpha\equiv 1$ on $B_{r_0}(x_\alpha)$,
define
$\chi_{j,\alpha}:=1-\rho_\alpha\bigl(1-\vartheta(j^{-1}\log v_\alpha)\bigr)\in C^\infty(M)$
(extended identically by $1$ outside $B_{3r_0/2}(x_\alpha)$) and set
$\chi_j^{\mathrm{int}}:=\prod_\alpha\chi_{j,\alpha}\in C^\infty(M)$.
Then $0\le\chi_j^{\mathrm{int}}\le 1$, $\chi_j^{\mathrm{int}}\equiv 0$
on an open neighborhood of $\mathcal{S}\cap K'$, $\chi_j^{\mathrm{int}}\equiv 1$
near $\partial M$, $\chi_j^{\mathrm{int}}\equiv 1$ on every compact
subset of $M\setminus\mathcal{S}$ for all large $j$ (since each $v_\alpha$
is bounded away from $E_\alpha\subset\mathcal{S}$), and
$\int_{\Sigma\cap M}|\nabla_\Sigma\chi_j^{\mathrm{int}}|^2\to 0$ by the
product rule and dominated convergence. For any
$X\in\mathfrak{X}^{\mathrm{tan}}(M\setminus\mathcal{S}_\partial)$, where
$\mathcal{S}_\partial:=\mathcal{S}\cap\partial M$, the compact set
$\mathcal{S}\cap\operatorname{spt}X$ lies in $M^\circ$; choosing
$K'\Subset M^\circ$ containing $\mathcal{S}\cap\operatorname{spt}X$ and
passing $j\to\infty$ in
$\delta_g V(\chi_j^{\mathrm{int}}X)=-\int_\Sigma\chi_j^{\mathrm{int}}\langle\vec{H},X\rangle\,d\|V\|$
by Cauchy--Schwarz and dominated convergence yields
\begin{equation}\label{exhaustion:stage0a_fv}
 \delta_g V(X)=-\int_\Sigma\langle\vec{H},X\rangle\,d\|V\|
 \qquad\text{for all }X\in\mathfrak{X}^{\mathrm{tan}}(M\setminus\mathcal{S}_\partial).
\end{equation}

\smallskip
\noindent\textit{Stage 0b (Boundary singularities and diagonal cutoffs).}
Now every pole of $\mathcal{S}_\partial=\mathcal{S}\cap\partial M$ lies
in $\partial M$. Cover $\mathcal{S}_\partial\cap K$ by finitely many
small Fermi half-cylinders $C_{r_0,\beta}=B^n_{r_0}(0)\times[0,r_0)$
inside charts $C_{2r_0,\beta}=B^n_{2r_0}(0)\times[0,2r_0)$ in which
$g=dt^2+h_t(y)$, $\hat g=dt^2+h_0(y)$, and the base ball $B^n_{2r_0}(0)$
is strongly $h_0$-convex (matching Stage~0a so that
$\operatorname{dist}_{h_0}(\cdot,a')$ is smooth off $a'$ on
$B^n_{2r_0}(0)$ for every $a'\in\overline{B}^n_{7r_0/4}(0)$). On each chart, the compact set
$E_{\partial,\beta}:=\mathcal{S}_\partial\cap\overline{C_{7r_0/4,\beta}}$
lies entirely in the base plane $\overline{B}^n_{7r_0/4}(0)\times\{0\}$
with $\mathcal{H}^{n-2}(E_{\partial,\beta})=0$, so for every
$a=(a',0)\in E_{\partial,\beta}$ the product distance
$\hat r_a(y,t)=(\operatorname{dist}_{h_0}(y,a')^2+t^2)^{1/2}$ satisfies
$|t|\le\hat r_a$ and $\partial_t\hat r_a(y,0)=0$ for $y\neq a'$. Hence
the pointwise kernel calculation in the proof of
\cite[Lemma~B.4(b), eq.~(B.3)]{BLPS26} (applied on the enlarged pole
footprint verified immediately below, where
$\hat r_a\le\frac{17}{4}r_0<6r_0<r_*$) yields:
$\operatorname{tr}_P\nabla^2_g K_\lambda(\hat r_a)\le(-\lambda+C_0+C_1\hat r_a)|K'_\lambda(\hat r_a)|$
while $|\nabla^g K_\lambda(\hat r_a)|_g\le C_2|K'_\lambda(\hat r_a)|$.
Choosing $\lambda>2(C_0+C_2 A_0)+1$ and $r_0>0$ so small that
$6r_0<r_*$, $\lambda r_*<n/2$, and $C_1 r_*\le 1$ (so that every
$x=(y,t)\in C_{2r_0,\beta}$ and $a=(a',0)\in E_{\partial,\beta}\subset\overline{B}^n_{7r_0/4}(0)\times\{0\}$
satisfy $\hat r_a(x)\le((15r_0/4)^2+(2r_0)^2)^{1/2}=\frac{17}{4}r_0<6r_0<r_*$, whence
$K_\lambda(\hat r_a)>0$) gives
\[
 \operatorname{tr}_P\nabla^2_g K_\lambda(\hat r_a)
 +A_0|\nabla^g K_\lambda(\hat r_a)|_g
 \le(-\lambda+C_0+C_2 A_0+C_1\hat r_a)|K'_\lambda(\hat r_a)|
 \le 0.
\]
Defining
$v_{\partial,\beta}(x):=1+\int_{E_{\partial,\beta}}K_\lambda(\hat r_a(x))\,d\mu_{\partial,\beta}(a)$
with the divergent-potential measure $\mu_{\partial,\beta}$ constructed
in the proof of \cite[Lemma~B.1, pp.~51--52]{BLPS26} on $E_{\partial,\beta}$ yields
$v_{\partial,\beta}\in C^\infty(C_{2r_0,\beta}\setminus E_{\partial,\beta})$
with $v_{\partial,\beta}\ge 1$, $v_{\partial,\beta}(x)\to+\infty$ as
$x\to E_{\partial,\beta}$, $\partial_t v_{\partial,\beta}=0$ on
$\partial_0 C_{2r_0,\beta}\setminus E_{\partial,\beta}$, and
$\operatorname{tr}_P\nabla^2_g v_{\partial,\beta}+A_0|\nabla^g v_{\partial,\beta}|_g\le 0$.
Testing \eqref{exhaustion:stage0a_fv} (which already holds on
$M\setminus\mathcal{S}_\partial$) with the smooth tangential field
$Y_{\ell,\epsilon}:=\eta_\beta^2 q_{\ell,\epsilon}(v_{\partial,\beta})\nabla^g v_{\partial,\beta}\in\mathfrak{X}^{\mathrm{tan}}(M\setminus\mathcal{S}_\partial)$
($\eta_\beta\in C_c^\infty(C_{7r_0/4,\beta})$, $\eta_\beta\equiv 1$ on
$C_{3r_0/2,\beta}$), letting $\epsilon\downarrow 0$ and then $\ell\to\infty$,
gives the identical logarithmic Caccioppoli bound
$\int_{C_{3r_0/2,\beta}}|\nabla_P\log v_{\partial,\beta}|^2\,dV<\infty$.
Forming the global product
$\chi_m^\partial:=\prod_\beta\bigl(1-\rho_\beta(1-\vartheta(m^{-1}\log v_{\partial,\beta}))\bigr)\in C^\infty(M)$
(with $\rho_\beta\in C_c^\infty(C_{3r_0/2,\beta})$, $\rho_\beta\equiv 1$
on $C_{r_0,\beta}$) produces smooth cutoffs $0\le\chi_m^\partial\le 1$
vanishing near $\mathcal{S}_\partial\cap K$, converging pointwise to $1$
everywhere on $K\setminus\mathcal{S}_\partial$, and satisfying
$\int_{\Sigma\cap K}|\nabla_\Sigma\chi_m^\partial|^2\to 0$. Passing
$m\to\infty$ in \eqref{exhaustion:stage0a_fv} tested with
$\chi_m^\partial X$ establishes the global tangential first-variation
identity
\begin{equation}\label{exhaustion:global_fv}
 \delta_g V(X)=-\int_\Sigma\langle\vec{H},X\rangle\,d\|V\|
 \qquad\text{for all }X\in\mathfrak{X}^{\mathrm{tan}}(M).
\end{equation}
Finally, to obtain combined scalar cutoffs
supported away from \emph{all} of $\mathcal{S}\cap K$, note that for each
$m\ge 1$ the set $K_m:=K\cap\operatorname{spt}\chi_m^\partial$ is a
compact subset of $M\setminus\mathcal{S}_\partial$, so
$\mathcal{S}\cap K_m\Subset M^\circ$. Applying Stage~0a on a compact
interior neighborhood of $\mathcal{S}\cap K_m$, pick $j(m)$ so large that
the interior cutoff $\chi_{j(m)}^{\mathrm{int}}\in C^\infty(M)$ vanishes
near $\mathcal{S}\cap K_m$, equals $1$ identically on
$\{x\in K_m:\operatorname{dist}_g(x,\mathcal{S})\ge 1/m\}$, and
satisfies
$\int_{\Sigma\cap K_m}|\nabla_\Sigma\chi_{j(m)}^{\mathrm{int}}|^2<2^{-m}$.
The diagonal product $\chi_m:=\chi_m^\partial\chi_{j(m)}^{\mathrm{int}}\in C^\infty(M)$
satisfies $0\le\chi_m\le 1$, vanishes on an open neighborhood of
$\mathcal{S}\cap K$, satisfies $\chi_m(x)\to 1$ at every point
$x\in K\setminus\mathcal{S}$ (since once $1/m<\operatorname{dist}_g(x,\mathcal{S})$
and $\chi_m^\partial(x)>0$ we have $\chi_{j(m)}^{\mathrm{int}}(x)=1$),
and has
$\int_{\Sigma\cap K}|\nabla_\Sigma\chi_m|^2\le 2\int_{\Sigma\cap K}|\nabla_\Sigma\chi_m^\partial|^2+2\int_{\Sigma\cap K_m}|\nabla_\Sigma\chi_{j(m)}^{\mathrm{int}}|^2\to 0$
(vanishing $2$-capacity across all of $\mathcal{S}$).

\medskip
\noindent\textit{Step 1: Trace, absorbed stability, and uniform curved-metric Sobolev inequalities.}
Drop the index $k$ and work on a relatively compact coordinate chart
$W\Subset M$ where $d_{\partial M}$ is smooth and the metric satisfies
the geometric bounds of \cite[(3.1) or (4.4)]{BLPS26} with parameter
$\Lambda$, including uniform comparability
$\frac{1}{2}g_{\mathrm{Euc}}\le g\le 2g_{\mathrm{Euc}}$ and
$|\partial g|+|\operatorname{Ric}_g|+|\nabla^2_g d_{\partial M}|\le\Lambda$
(which hold uniformly along $g_k\to g$ in $C^\infty_{\mathrm{loc}}(M)$
and under blow-up rescalings). Write $\Sigma_{\mathrm{reg}}:=\Sigma\setminus\mathcal{S}$
for the smooth embedded regular part. For any nonnegative
$f\in C_c^{0,1}(\Sigma_{\mathrm{reg}}\cap W)$ (supported compactly in
the smooth regular hypersurface away from $\mathcal{S}$, with no ambient
extension required), the intrinsic divergence theorem on
$\Sigma_{\mathrm{reg}}$ with inward unit conormal $\eta=\mathbf{n}$ along
$\partial\Sigma_{\mathrm{reg}}$ and
$\operatorname{div}_\Sigma Y=\operatorname{div}_\Sigma(Y^T)-\langle Y,\vec{H}\rangle$
gives
\[
 \int_{\partial\Sigma_{\mathrm{reg}}}f
 =\int_{\partial\Sigma_{\mathrm{reg}}}\langle f\nabla^g d_{\partial M},\eta\rangle
 =-\int_{\Sigma_{\mathrm{reg}}}\langle\nabla_\Sigma f,\nabla^g d_{\partial M}\rangle
  -\int_{\Sigma_{\mathrm{reg}}}f\bigl(\operatorname{tr}_\Sigma\nabla^2_g d_{\partial M}+\langle\vec{H},\nabla^g d_{\partial M}\rangle\bigr).
\]
Since $|\vec{H}|=a$ and $|\nabla^g d_{\partial M}|=1$, this yields the
intrinsic trace inequality \cite[Lemma~2.14]{BLPS26} for all
$f\in C_c^{0,1}(\Sigma_{\mathrm{reg}}\cap W)$ with
$C_{\mathrm{tr}}(n,W,a):=\sqrt{n}\sup_W|\nabla^2_g d_{\partial M}|+a$.
Testing \eqref{exhaustion:stability} with
$\zeta\in C_c^{0,1}(\Sigma_{\mathrm{reg}}\cap W)$, applying the
intrinsic trace inequality above to $f=\zeta^2$, and absorbing the
resulting gradient term by Young's inequality reproduces the intrinsic
absorbed stability estimate \cite[Lemma~2.16]{BLPS26}: for every
$\alpha>0$ and every $\zeta\in C_c^{0,1}(\Sigma_{\mathrm{reg}}\cap W)$,
\[
 \int_{\Sigma_{\mathrm{reg}}}|A_g|_g^2\zeta^2\,d\mathcal{H}^n_g
 \le(1+\alpha)\int_{\Sigma_{\mathrm{reg}}}|\nabla_\Sigma\zeta|_g^2\,d\mathcal{H}^n_g
    +C_{\mathrm{stab}}(n,\alpha,\Lambda,a)\int_{\Sigma_{\mathrm{reg}}}\zeta^2\,d\mathcal{H}^n_g.
\]
To obtain a \emph{uniform curved-metric} free-boundary Sobolev inequality
on $W$ (accounting explicitly for the difference between Euclidean and
Riemannian mean curvature in the chart $W$), choose at any
$x\in\Sigma_{\mathrm{reg}}\cap W$ a $g_{\mathrm{Euc}}$-orthonormal basis
$\{e_1,\dots,e_n\}$ of $T_x\Sigma$. Writing
$\nabla^{\mathrm{Euc}}_{e_i}e_i=(\nabla^g_{e_i}e_i)^{T\Sigma}+A_g(e_i,e_i)\nu_g-\Gamma(e_i,e_i)$
and noting that the tangential component $(\nabla^g_{e_i}e_i)^{T\Sigma}$
is $g_{\mathrm{Euc}}$-orthogonal to the Euclidean normal $\nu_{\mathrm{Euc}}$,
we have
\[
 \vec{H}_{\mathrm{Euc}}
 =\left(\sum_{i=1}^n A_g(e_i,e_i)\right)\langle\nu_g,\nu_{\mathrm{Euc}}\rangle_{\mathrm{Euc}}\nu_{\mathrm{Euc}}
  -\sum_{i=1}^n\bigl(\Gamma(e_i,e_i)\bigr)^{\perp_{\mathrm{Euc}}}.
\]
Because $\frac{1}{2}g_{\mathrm{Euc}}\le g\le 2g_{\mathrm{Euc}}$ and
$|\partial g|\le\Lambda$, this gives $|H_{\mathrm{Euc}}|\le C_1(n)|A_g|_g+C_2(n)\Lambda$
with purely dimensional $C_1(n)$, as well as purely dimensional
comparability of $d\mathcal{H}^n_g$, $d\mathcal{H}^{n-1}_g$, and
$|\nabla_\Sigma\cdot|_g$ with their Euclidean counterparts on $W$.

On $S:=\Sigma_{\mathrm{reg}}\cap W$ in Euclidean coordinates we use
the Michael--Simon inequality with the boundary term as in
Edelen \cite[Theorem~2.2]{Ede16}. For $0\le f\in C_c^{0,1}(S)$,
writing $d\mu_E,d\sigma_E$ for Euclidean area on $S,\partial S$ and
$\nabla^S_E$ for the Euclidean tangential gradient, we have
\[
 \|f\|_{L^{n/(n-1)}(S,d\mu_E)}
 \le C(n)\left(
 \int_S \bigl(|\nabla^S_E f|+|H_{\mathrm{Euc}}|f\bigr)\,d\mu_E
 +\int_{\partial S} f\,d\sigma_E\right).
\]
The $C^1$ statement extends to these tests by smooth approximation
up to the edge. No Euclidean contact angle is prescribed. For
$\zeta\in C_c^{0,1}(S)$ and $p^*:=\frac{2n}{n-2}$, take
$f=|\zeta|^{\frac{2(n-1)}{n-2}}$. Comparing the measures and gradients
as above and applying the intrinsic constant-$a$ trace inequality to
the boundary integral in the metric $g$ gives
\[
 \|\zeta\|_{L^{p^*}}^{\frac{2(n-1)}{n-2}}
 \le C(n)\left(
   \int_{\Sigma_{\mathrm{reg}}}|\zeta|^{\frac{n}{n-2}}|\nabla_\Sigma\zeta|_g
   +\int_{\Sigma_{\mathrm{reg}}}|A_g|_g|\zeta|^{\frac{2(n-1)}{n-2}}
   +(C_{\mathrm{tr}}+\Lambda)\int_{\Sigma_{\mathrm{reg}}}|\zeta|^{\frac{2(n-1)}{n-2}}
 \right).
\]
Writing $|\zeta|^{\frac{2(n-1)}{n-2}}=|\zeta|\cdot|\zeta|^{\frac{n}{n-2}}$
and applying Cauchy--Schwarz to each integral on the right-hand side gives
\[
 \|\zeta\|_{L^{p^*}}^{\frac{2(n-1)}{n-2}}
 \le C(n)\Bigl(\|\nabla_\Sigma\zeta\|_{L^2}+\|A_g\zeta\|_{L^2}+(C_{\mathrm{tr}}+\Lambda)\|\zeta\|_{L^2}\Bigr)
    \|\zeta\|_{L^{p^*}}^{\frac{n}{n-2}}.
\]
Dividing by $\|\zeta\|_{L^{p^*}}^{\frac{n}{n-2}}$ (using
$\frac{2(n-1)}{n-2}-\frac{n}{n-2}=1$), squaring both sides, and inserting
intrinsic absorbed scalar stability with $\alpha=1$ to bound
$\|A_g\zeta\|_{L^2}^2\le 2\|\nabla_\Sigma\zeta\|_{L^2}^2+C_{\mathrm{stab}}(n,1,\Lambda,a)\|\zeta\|_{L^2}^2$
yields the uniform curved-metric intrinsic free-boundary Sobolev
inequality \cite[Lemma~2.17]{BLPS26}:
\begin{align*}
 \left(\int_{\Sigma_{\mathrm{reg}}}|\zeta|^{\frac{2n}{n-2}}\,d\mathcal{H}^n_g\right)^{\frac{n-2}{n}}
 &\le C_{\mathrm{Sob}}(n)\biggl(\int_{\Sigma_{\mathrm{reg}}}|\nabla_\Sigma\zeta|_g^2\,d\mathcal{H}^n_g \\
 &\qquad\qquad\quad +K_{\mathrm{Sob}}(n,\Lambda,a)^2\int_{\Sigma_{\mathrm{reg}}}\zeta^2\,d\mathcal{H}^n_g\biggr)
\end{align*}
for all $\zeta\in C_c^{0,1}(\Sigma_{\mathrm{reg}}\cap W)$, with purely
dimensional $C_{\mathrm{Sob}}(n)$ and uniform geometric constant
$K_{\mathrm{Sob}}(n,\Lambda,a)$ along $g_k\to g$ and under blow-up
rescalings.

We now pass all three intrinsic inequalities across $\mathcal{S}$ to the
exact class of bounded intrinsic test functions used in De~Giorgi
iteration: let $\zeta\in C^{0,1}_{\mathrm{loc}}(\Sigma_{\mathrm{reg}}\cap W)\cap L^\infty(\Sigma_{\mathrm{reg}}\cap W)$
have closure of support contained in a compact set $K\Subset W$ (which
may intersect $\mathcal{S}$) and satisfy
$\int_{\Sigma_{\mathrm{reg}}\cap K}|\nabla_\Sigma\zeta|_g^2\,d\mathcal{H}^n_g<\infty$.
Applying the intrinsic trace, absorbed stability, and Sobolev
inequalities to $\zeta_j:=\chi_j\zeta\in C_c^{0,1}(\Sigma_{\mathrm{reg}}\cap W)$
(where $\chi_j$ are the Step~0 combined $2$-capacity cutoffs on $K$ with
$0\le\chi_j\le 1$, $\chi_j\equiv 0$ near $\mathcal{S}\cap K$,
$\chi_j\to 1$ on $\Sigma_{\mathrm{reg}}\cap K$, and
$\int_{\Sigma_{\mathrm{reg}}\cap K}|\nabla_\Sigma\chi_j|_g^2\,d\mathcal{H}^n_g\to 0$),
Minkowski's inequality gives
\begin{align*}
 \|\nabla_\Sigma(\chi_j\zeta)\|_{L^2(\Sigma_{\mathrm{reg}})}
 &\le\|\chi_j\nabla_\Sigma\zeta\|_{L^2(\Sigma_{\mathrm{reg}})}
   +\|\zeta\|_{L^\infty}\|\nabla_\Sigma\chi_j\|_{L^2(\Sigma_{\mathrm{reg}}\cap K)} \\
 &\longrightarrow\|\nabla_\Sigma\zeta\|_{L^2(\Sigma_{\mathrm{reg}})},
\end{align*}
while $\int_{\Sigma_{\mathrm{reg}}\cap K}|\nabla_\Sigma\chi_j|_g\le\mathcal{H}^n_g(\Sigma_{\mathrm{reg}}\cap K)^{1/2}\|\nabla_\Sigma\chi_j\|_{L^2(\Sigma_{\mathrm{reg}}\cap K)}\to 0$.
Passing $j\to\infty$ by Fatou's lemma on the left and dominated
convergence on the right establishes the trace inequality, absorbed
stability, and the uniform curved-metric Sobolev inequality for every
such $\zeta$. In particular:
\begin{enumerate}
\item[(a)] Taking $\zeta=\varphi\in C_c^{0,1}(W)$ (with $K:=\operatorname{spt}\varphi\Subset W$)
yields the local $L^2$-curvature bound
$\int_{\Sigma_{\mathrm{reg}}\cap K}|A_g|_g^2\varphi^2\,d\mathcal{H}^n_g<\infty$
and the local boundary trace bound
$\int_{\partial\Sigma_{\mathrm{reg}}\cap K}\varphi^2\,d\mathcal{H}^{n-1}_g<\infty$.
\item[(b)] For any ambient cutoff $\varphi\in C_c^{0,1}(W)$ and any
bounded locally Lipschitz intrinsic tilt function
$u:\Sigma_{\mathrm{reg}}\cap W\to[0,1]$ satisfying
$|\nabla_\Sigma u|_g\le|A_g|_g+C(n)\Lambda$ a.e.\ (as holds for $g_{\mathrm{t}}$
and $\tau$ in Step~2 below) and any $k\in[0,1]$, the intrinsic truncation
$\zeta:=\varphi(u-k)_+$ satisfies $\|\zeta\|_{L^\infty}\le\|\varphi\|_{L^\infty}$,
$\overline{\operatorname{spt}\zeta}\subset K\Subset W$, and
$\int_{\Sigma_{\mathrm{reg}}\cap K}|\nabla_\Sigma\zeta|_g^2\,d\mathcal{H}^n_g<\infty$
by~(a), so the uniform curved-metric Sobolev inequality above holds
directly for $\varphi(u-k)_+$ (without requiring $\varphi(u-k)_+$ to
extend as an ambient Lipschitz function across approaching sheets).
\end{enumerate}

\medskip
\noindent\textit{Step 2: Boundary-parallel and boundary-orthogonal tilt inequalities and Caccioppoli estimates.}
Set $\Lambda_a:=(\Lambda^2+a^2)^{1/2}$. First decompose the second
fundamental form $A=\mathring{A}+\frac{a}{n}g_\Sigma$ into its trace-free
and trace parts, so $|\mathring{A}|^2=|A|^2-\frac{a^2}{n}\le|A|^2$. For
any unit vector $v\in T\Sigma$ and any $\gamma>0$, the trace-free Kato
inequality $|\mathring{A}(\cdot,v)|^2\le\frac{n-1}{n}|\mathring{A}|^2$
and Young's inequality give
\begin{equation}\label{exhaustion:kato_c}
 |A(\cdot,v)|^2
 =\left|\mathring{A}(\cdot,v)+\frac{a}{n}v^\flat\right|^2
 \le(1+\gamma)\frac{n-1}{n}|A|^2+C(\gamma)a^2.
\end{equation}

In the boundary-parallel setup (\cite[Definition~3.1, Lemma~3.2]{BLPS26},
$X=\nabla_\Sigma d_{\partial M}$, $g_{\mathrm{t}}:=|X|_g$,
$\theta:=\langle\nu,\nabla^g d_{\partial M}\rangle$, $g_{\mathrm{t}}^2+\theta^2=1$,
$B:=\nabla^2_g d_{\partial M}|_{T\Sigma}$), the contracted Gauss equation
acquires the single additional term $+aA(X,X)$:
\[
 \operatorname{Ric}_\Sigma(X,X)
 =\operatorname{Ric}_g(X,X)-\operatorname{Rm}_g(X,\nu,X,\nu)
  +aA(X,X)-|A(\cdot,X)|^2.
\]
Moreover, $\Delta_\Sigma d_{\partial M}=\operatorname{tr}_\Sigma B+a\theta$.
Crucially, because $a$ is \emph{constant}, $\nabla_\Sigma(a\theta)=a\nabla_\Sigma\theta$,
where for every $Y\in T\Sigma$,
\[
 Y\theta
 =\langle\nabla^g_Y\nu,\nabla^g d_{\partial M}\rangle+\nabla^2_g d_{\partial M}(Y,\nu)
 =-A(Y,X)+\nabla^2_g d_{\partial M}(Y,\nu).
\]
Consequently, in the Bochner identity of \cite[Lemma~3.2]{BLPS26} the two
leading $aA$-terms $+aA(X,X)$ and $-aA(X,X)$ \emph{cancel identically},
leaving only the zero-order ambient error
$|a\,\nabla^2_g d_{\partial M}(X,\nu)|\le\Lambda_a^2$. For the Kato term,
for any $\gamma\in(0,1]$, combining
$|\nabla_\Sigma g_{\mathrm{t}}|^2+|A(\cdot,X)|^2\le(1+\gamma(1-g_{\mathrm{t}}^2))|A(\cdot,v)|^2+C(\gamma)|B|^2$
with \eqref{exhaustion:kato_c} and
$(1+\gamma(1-g_{\mathrm{t}}^2))(1+\gamma)\frac{n-1}{n}\le(1+\gamma)^2\frac{n-1}{n}\le\frac{n-1}{n}+3\gamma$
yields the explicit constant-$a$ tilt inequality
\[
 g_{\mathrm{t}}\Delta_\Sigma g_{\mathrm{t}}
 \ge(1-\gamma)(1-g_{\mathrm{t}}^2)|A|^2
    -\left(\frac{n-1}{n}+3\gamma\right)|A|^2
    -\gamma g_{\mathrm{t}}^2|A|^2
    -C(n,\gamma)\Lambda_a^2.
\]
Since \cite[Lemma~3.3]{BLPS26} ($g_{\mathrm{t}}=1$ and
$\partial_\eta g_{\mathrm{t}}=0$ on $\partial\Sigma$) uses only
orthogonality at $\partial\Sigma$ and not minimality, inserting this into
the Caccioppoli identity of \cite[Lemma~3.4]{BLPS26} (noting
$(1-\gamma)(1-g_{\mathrm{t}}^2)-\frac{n-1}{n}-3\gamma-\gamma g_{\mathrm{t}}^2=\frac{1}{n}-g_{\mathrm{t}}^2-4\gamma$
identically) yields the exact $|A|^2$-coefficient
\[
 \mathcal{Q}^{\mathrm{CMC}}_{\alpha,\gamma}
 =\left(1-\frac{k}{g_{\mathrm{t}}}\right)
    \left(\frac{1+\alpha}{n}-k g_{\mathrm{t}}-\alpha g_{\mathrm{t}}^2-4(1+\alpha)\gamma\right).
\]
Choosing $\alpha=\alpha_n:=\frac{1}{8n}$ and
$\gamma=\gamma_n:=\frac{1}{32n(1+\alpha_n)}\in(0,1]$ (for
$k\in[0,\frac{1}{4n}]$ and $g_{\mathrm{t}}\in[0,1]$) gives
\[
 \frac{1+\alpha_n}{n}-k g_{\mathrm{t}}-\alpha_n g_{\mathrm{t}}^2-4(1+\alpha_n)\gamma_n
 \ge\frac{1}{n}+\frac{1}{8n^2}-\frac{1}{4n}-\frac{1}{8n}-\frac{1}{8n}
 =\frac{1}{2n}+\frac{1}{8n^2}>\frac{1}{2n},
\]
retaining the exact positive margin of \cite[Lemma~3.4]{BLPS26} and hence
reproducing the boundary-parallel Caccioppoli estimate with $\Lambda_a$.

In the boundary-orthogonal setup (\cite[Definition~4.7, Lemma~4.8]{BLPS26},
$\mathcal{X}:=\operatorname{proj}^{T\Sigma}_g(Z)$, $\tau:=|\mathcal{X}|_g$,
$\vartheta:=\langle\nu,Z\rangle$, $\tau^2+\vartheta^2=1$,
$\mathcal{B}:=\nabla^g Z|_{T\Sigma}$), the symmetry of $A$ means the
skew-symmetric tensor $\mathcal{K}(V,W)=\mathcal{B}(V,W)-\mathcal{B}(W,V)$
is independent of $a$, while $\operatorname{div}_\Sigma\mathcal{X}=\operatorname{tr}_\Sigma\mathcal{B}+a\vartheta$.
Again since $a$ is constant, $\nabla_\Sigma(a\vartheta)=a\nabla_\Sigma\vartheta$
with $Y\vartheta=-A(Y,\mathcal{X})+\langle\nu,\nabla^g_Y Z\rangle$, so
the terms $+aA(\mathcal{X},\mathcal{X})$ (from $\operatorname{Ric}_\Sigma(\mathcal{X},\mathcal{X})$)
and $-aA(\mathcal{X},\mathcal{X})$ (from $\langle\mathcal{X},\nabla_\Sigma(a\vartheta)\rangle$)
cancel identically. Moreover, expanding
$\langle\mathcal{X},\operatorname{div}_\Sigma\mathcal{K}\rangle=\sum_{i=1}^n(\nabla^\Sigma_{e_i}\mathcal{K})(e_i,\mathcal{X})$
in a local orthonormal frame $\{e_i\}$ with $\nabla^\Sigma_{e_i}e_i=0$
(hence $\sum_i\nabla^g_{e_i}e_i=\vec{H}=a\nu$) produces the $a$-dependent
terms $+a\langle\nabla^g_\nu Z,\mathcal{X}\rangle-a\langle\nabla^g_{\mathcal{X}}Z,\nu\rangle$
(in addition to the $a$-independent $|\nabla^2_g Z|$ and $|A||\nabla^g Z|$
terms of \cite[Lemma~4.8]{BLPS26}), and $-a\langle\nabla^g_{\mathcal{X}}Z,\nu\rangle$
cancels $+a\langle\nu,\nabla^g_{\mathcal{X}}Z\rangle$ from
$\langle\mathcal{X},\nabla_\Sigma(a\vartheta)\rangle$, leaving the sole
surviving $a$-dependent lower-order term
$|a\langle\nabla^g_\nu Z,\mathcal{X}\rangle|\le a|\nabla^g Z|\,\tau\le\Lambda_a^2$.
Together with \eqref{exhaustion:kato_c} and $(1+\gamma)^2\frac{n-1}{n}\le\frac{n-1}{n}+3\gamma$,
the exact same parameter choice $\alpha_n=\frac{1}{8n}$ and
$\gamma_n=\frac{1}{32n(1+\alpha_n)}$ preserves the full lower bound
$\frac{1}{2n}+\frac{1}{8n^2}$ in \cite[Lemma~4.10]{BLPS26}. Note that \cite[Lemma~4.9, p.~32]{BLPS26}
($|\partial_\eta\tau|\le|\mathrm{II}_{\partial M}|+|\nabla^g Z|$ along
the open positivity set $\partial\Sigma\cap\{\tau>0\}$ where
$\tau=|\mathcal{X}|_g$ is smooth) uses only the free-boundary condition
and not minimality; in the boundary integral
$B_k=\int_{\partial\Sigma\cap\{\tau>k\}}(\tau-k)_+\partial_\eta\tau\,\varphi^2$
for $k\ge 0$, the integrand is evaluated strictly on the open positivity
set $\{\tau>k\}\subset\{\tau>0\}$ (equivalently proved first for $k>0$
and passed to $k\downarrow 0$, since $(\tau-k)_+$ vanishes identically on
$\{\tau=0\}$). In the boundary absorption of
\cite[Lemma~4.10, eqs.~(4.17)--(4.22), pp.~32--34]{BLPS26}
(where the boundary term $|B_k|$ enters multiplied by $1+\alpha_n$),
applying Step~1's trace inequality and weighted Young's inequality with
free parameter $\lambda\in(0,1/4)$ yields
$|B_k|\le 2\lambda J+C(n,\lambda,\Lambda_a)\mathcal{R}_k$ (where
$\mathcal{R}_k:=\int_\Sigma(\tau-k)_+^2|\nabla_\Sigma\varphi|^2+C(n,\Lambda_a)\int_{\Omega_k}\varphi^2$
collects all $\Lambda_a$-dependent lower-order terms), while integrating
$J=\int_\Sigma|\nabla_\Sigma((\tau-k)_+\varphi)|^2$ by parts gives
$J\le C_*(n)\int_{\Omega_k}(1-k/\tau)|A|^2\varphi^2+C_*(n)\mathcal{R}_k+|B_k|$
with a purely \emph{dimensional} constant $C_*(n)$ independent of
$\Lambda_a$ and $\lambda$, hence
$(1+\alpha_n)|B_k|\le\frac{2(1+\alpha_n)\lambda C_*(n)}{1-2\lambda}\int_{\Omega_k}(1-k/\tau)|A|^2\varphi^2+C(n,\lambda,\Lambda_a)\mathcal{R}_k$.
Fixing $\lambda=\lambda(n)\in(0,1/4)$ purely from $n$ so that
$\frac{2(1+\alpha_n)\lambda C_*(n)}{1-2\lambda}<\frac{1}{8n^2}$ then
absorbs $(1+\alpha_n)|B_k|$ into the $\frac{1}{8n^2}$ margin, yielding
$K_{\mathrm{Cac}}=K_{\mathrm{Cac}}(n,\Lambda_a)$.

In an \emph{interior} signed-normal coordinate ball
$B_{2R}(x_0)\Subset M^\circ$ (disjoint from $\partial M$, equipped with
Fermi/signed-distance coordinates $(y,z)$ adapted to the flat reference
hyperplane $P=\{z=0\}$, so $g=dz^2+h_z(y)$ and the unit normal field
$Z:=\nabla^g z=\partial_z$ satisfies $|Z|_g\equiv 1$ and $Z|_P=\partial_z$),
the exact same variables
$\mathcal{X}:=\operatorname{proj}^{T\Sigma}_g(Z)$, $\tau:=|\mathcal{X}|_g$,
$\vartheta:=\langle\nu,Z\rangle$, $\mathcal{B}:=\nabla^g Z|_{T\Sigma}$
satisfy the identical Bochner cancellation
$+aA(\mathcal{X},\mathcal{X})-aA(\mathcal{X},\mathcal{X})=0$, the
identical Kato--Young inequality with $\alpha_n=\frac{1}{8n}$ and
$\gamma_n=\frac{1}{32n(1+\alpha_n)}$, and the identical positive
$|A|^2$-margin $\frac{1}{2n}+\frac{1}{8n^2}$, now with \emph{zero}
boundary terms ($B_k\equiv 0$ since $\partial\Sigma\cap B_{2R}(x_0)=\emptyset$).
This yields the interior constant-$a$ tilt Caccioppoli estimate with
constant $K_{\mathrm{Cac}}(n,\Lambda_a)$.

In all three geometries (boundary-parallel $u=g_{\mathrm{t}}$,
boundary-orthogonal $u=\tau$, and interior $u=\tau$), each Caccioppoli
estimate above is derived first for compactly supported intrinsic test
functions $\tilde\varphi\in C_c^{0,1}(\Sigma_{\mathrm{reg}}\cap W)$
(supported away from $\mathcal{S}$). For any ambient cutoff
$\varphi\in C_c^{0,1}(W)$ (with $K:=\operatorname{spt}\varphi\Subset W$,
which may intersect $\mathcal{S}$), substitute
$\tilde\varphi_j:=\chi_j\varphi\in C_c^{0,1}(\Sigma_{\mathrm{reg}}\cap W)$
using the Step~0 combined $2$-capacity cutoffs $\chi_j$ on $K$: since
$0\le(u-k)_+\le 1$, for every $\epsilon>0$ Young's inequality bounds the
right-hand gradient term by
\begin{align*}
 \int_{\Sigma_{\mathrm{reg}}}(u-k)_+^2|\nabla_\Sigma(\chi_j\varphi)|_g^2
 &\le(1+\epsilon)\int_{\Sigma_{\mathrm{reg}}}(u-k)_+^2\chi_j^2|\nabla_\Sigma\varphi|_g^2 \\
 &\quad +C_\epsilon\|\varphi\|_{L^\infty}^2\int_{\Sigma_{\mathrm{reg}}\cap K}|\nabla_\Sigma\chi_j|_g^2.
\end{align*}
Letting $j\to\infty$ (using
$\int_{\Sigma_{\mathrm{reg}}\cap K}|\nabla_\Sigma\chi_j|_g^2\to 0$,
Fatou's lemma on the left, and dominated convergence on the right) and
then $\epsilon\downarrow 0$ establishes the Caccioppoli inequality
\cite[(2.5)]{BLPS26} for every ambient cutoff $\varphi\in C_c^{0,1}(W)$
(and in particular for every nested cylinder cutoff $\phi_{r,r'}$ of
\cite[\S 2.3.1]{BLPS26}). Moreover, since
$|\nabla_\Sigma g_{\mathrm{t}}|_g\le|A_g|_g+|B|_g$ and
$|\nabla_\Sigma\tau|_g\le|A_g|_g+|\mathcal{B}|_g$ a.e.\ on
$\Sigma_{\mathrm{reg}}\cap W$, Step~1(b) guarantees that the uniform
curved-metric Sobolev inequality of Step~1 holds directly for every
intrinsic truncation $\phi_\ell(u-k_{\ell+1})_+$ entering the iteration
(via the same $\chi_j\phi_\ell(u-k_{\ell+1})_+$ capacity passage).

\medskip
\noindent\textit{Step 3: Constant-$H$ sheeting theorems.}
Set $K_*:=\max\{1,\Lambda_a,K_{\mathrm{Sob}}(n,\Lambda,a),K_{\mathrm{Cac}}(n,\Lambda_a)\}$
and impose the scale condition $K_* R\le 1$ (shrinking the sheeting
radius $R_0=R_0(n,\Lambda,a)>0$ accordingly, so in particular
$R a_k\le\Lambda_a R\le 1$). Consider a buffered chart
cylinder $C_R$ of lateral radius $R$ and vertical half-height
$\rho_0 R$ --- specifically $C_R=P_R\times(-\rho_0 R,\rho_0 R)$ in the
interior case ($P_R=B^n_R$), $C_R=P_R\times[0,\rho_0 R)$ in the
boundary-parallel case ($P_R=B^n_R\subset\partial M$), and
$C_R=P_R\times(-\rho_0 R,\rho_0 R)$ in the boundary-orthogonal case
($P_R=B^{n,+}_R$) --- on which the closed support $\overline{\Sigma}_k\cap C_R$
satisfies the uniform mass bound, the small tilt-excess hypothesis, and
the \emph{strict vertical confinement} hypothesis
$\overline{\Sigma}_k\cap C_R\subset P_R\times[-\delta R,\delta R]$
(respectively $P_R\times[0,\delta R]$ in the boundary-parallel case)
for heights $0<\delta<\delta'<\rho_0/2$ (matching
\cite[Theorem~1.11, p.~7; Theorem~1.12, pp.~7--8 and \S 3.4 Step~2, p.~26; Theorem~1.15, p.~9 and \S 4.4 Step~2, p.~35]{BLPS26}).
With the intrinsic Caccioppoli inequality for ambient cylinder cutoffs
$\phi_{r,r'}$ and the intrinsic Sobolev inequality for
$\phi_\ell(u-k_{\ell+1})_+$ established in Steps~1--2 above, De~Giorgi
iteration (\cite[Lemma~2.18, Corollary~2.19]{BLPS26}) uses only those
two inequalities and $K_* R\le 1$, so the boundary-parallel and
boundary-orthogonal $\varepsilon$-regularity theorems
\cite[Theorems~1.11 and~1.14]{BLPS26} --- as well as their interior
counterpart on $B_{2R}(x_0)\Subset M^\circ$ (identical iteration with
$\partial\Sigma=\emptyset$, cf.\ \cite{SS81,BLPS26}) --- hold with
constants depending on $(n,\Lambda_a)$, giving a uniform small-tilt
bound on $C_{7R/8}$ (and hence on $P_{3R/4}\times[-\delta' R,\delta' R]$).
In all three geometries (interior, boundary-parallel, and
boundary-orthogonal; \cite[Sections~3.4 and~4.4]{BLPS26}, embedded
case~(ii)), let $\pi$ denote the chart projection on
$P_{3R/4}\times[-\delta' R,\delta' R]$ (respectively
$P_{3R/4}\times[0,\delta' R]$ in the boundary-parallel case, and the
adapted projection along $Z$ in the boundary-orthogonal case), set
$\Gamma:=\pi\bigl(\mathcal{S}_k\cap(P_{3R/4}\times[-\delta' R,\delta' R])\bigr)$
(respectively $[0,\delta' R]$ in the boundary-parallel case), and set
$B:=P_{3R/4}\setminus\Gamma$. Because $\mathcal{S}_k\subset\overline{\Sigma}_k$
is closed in $M$ and $[-\delta' R,\delta' R]$ is compact, $\Gamma$ is
\emph{relatively closed} in $P_{3R/4}$ with $\mathcal{H}^{n-1}(\Gamma)=0$,
so $B$ is open and path-connected in the $n$-dimensional base $P_{3R/4}$.
Restrict the domain of $\pi$ to the regular preimage
\[
 \Sigma_k^{\mathrm{reg},B}
 :=(\Sigma_k\setminus\mathcal{S}_k)\cap\bigl(P_{3R/4}\times(-\delta' R,\delta' R)\bigr)\cap\pi^{-1}(B)
\]
(respectively $[0,\delta' R)$ in the boundary-parallel case, deleting
the full preimage $\pi^{-1}(\Gamma)$ across all sheets, exactly as in
\cite[\S 3.4 Step~2, p.~26 and \S 4.4 Step~2, p.~35]{BLPS26}).
By the uniform small-tilt bound (together with Steps~0--1 of those proofs
excluding unit tilt along the boundary), $\pi:\Sigma_k^{\mathrm{reg},B}\to B$
is a local diffeomorphism. Moreover, for every compact subset $K\Subset B$,
strict vertical confinement places the entire preimage
$\Sigma_k^{\mathrm{reg},B}\cap\pi^{-1}(K)$ inside the compact vertical
subcylinder $K\times[-\delta R,\delta R]\Subset C_{7R/8}$ (resp.\
$K\times[0,\delta R]$); any sequence in
$\Sigma_k^{\mathrm{reg},B}\cap\pi^{-1}(K)$ therefore has a convergent
subsequence in $\overline{\Sigma}_k\cap(K\times[-\delta R,\delta R])$,
and its limit cannot belong to $\mathcal{S}_k$ because its projection
lies in $K\subset B=P_{3R/4}\setminus\Gamma$, so the limit lies in
$\Sigma_k^{\mathrm{reg},B}$. Hence $\pi:\Sigma_k^{\mathrm{reg},B}\to B$
is \emph{proper} and therefore a finite-sheeted covering map onto the
path-connected base $B$ (surjective whenever
$\Sigma_k^{\mathrm{reg},B}\neq\emptyset$). Ordering the finite fibers
$\Sigma_k^{\mathrm{reg},B}\cap\pi^{-1}(y)$ by vertical height
trivializes this covering into $Q_k$ disjoint smooth strictly ordered
graphs $u_{k,1}<\dots<u_{k,Q_k}$ over $B$, and Lipschitz extension across
$\Gamma$ as in \cite[Sections~3.4 and~4.4]{BLPS26} produces $Q_k$
ordered Lipschitz graphs $u_{k,1}\le\dots\le u_{k,Q_k}$ on $P_{3R/4}$
that are smooth and strictly ordered over $B$. On each connected smooth sheet
$\operatorname{graph}(u_{k,j}|_B)$, we choose the continuous unit normal
$\nu_k$ consistently with the signed constant-mean-curvature equation
$\vec{H}_{\Sigma_k}=a_k\nu_k$ (when $a_k>0$, this uniquely determines
$\nu_k$ on $\Sigma_k\setminus\mathcal{S}_k$, coinciding in part~(2) with
the outward unit normal of $T_k$; when $a_k=0$, either continuous
orientation on the two-sided sheet gives $\sigma_{k,j}a_k=0$). Since
$\operatorname{graph}(u_{k,j}|_B)$ is connected and has bounded slope
over $B$, the scalar product $\langle\nu_k,\partial_z\rangle$ has a
\emph{fixed} constant sign $\sigma_{k,j}\in\{+1,-1\}$ on the entire
sheet. Hence on all of $B$, $u_{k,j}$ solves the single
Euler--Lagrange equation of the smooth shifted Lagrangian
\[
 \mathcal{L}_{\sigma_{k,j}a_k}(y,z,q)
 :=\mathcal{L}_0(y,z,q)+\sigma_{k,j}a_k\int_0^z J(y,s)\,ds,
\]
where $\mathcal{L}_0$ is the smooth uniformly elliptic area integrand in
the interior normal, Fermi ($F_{\partial M}$), or adapted ($F_Z$)
coordinates and $J(y,s)>0$ is the smooth volume Jacobian. Adding the
$q$-independent term leaves $D_q\mathcal{L}_{\sigma_{k,j}a_k}=D_q\mathcal{L}_0$,
uniform ellipticity, and (in the boundary-orthogonal case) the oblique
free-boundary operator $D_q\mathcal{L}_{\sigma_{k,j}a_k}\cdot\eta_D=0$
completely unchanged (in the boundary-parallel case, extending $g_k$
smoothly across $\{t=0\}$ so that $\mathcal{L}_{\sigma_{k,j}a_k}$ is
smooth on $P_{3R/4}\times(-\rho_0 R,\rho_0 R)$). Since
$\mathcal{H}^{n-1}(\Gamma)=0$ (in fact $\mathcal{H}^{n-2}(\Gamma)=0$ from
$\dim_{\mathcal{H}}(\mathcal{S}_k)\le n-7$),
\cite[Lemma~A.2]{BLPS26} (which assumes only $\mathcal{H}^{n-1}(\Gamma)=0$
and covers the interior case $E=\emptyset$ directly) applies verbatim
across $\Gamma$. Rescaling each graph to
the rescaled base $P_{3/4}\subset P_1$ via $\tilde u_{k,j}(\tilde y):=R^{-1}u_{k,j}(R\tilde y)$
(under $K_* R\le 1$, rescaled vertical height $|\tilde u_{k,j}|\le\delta<\delta'<\rho_0/2$,
uniformly small slope $\|D\tilde u_{k,j}\|_\infty=\|Du_{k,j}\|_\infty$,
and rescaled mean curvature $R a_k\le\Lambda_a R\le 1$), interior and
oblique-boundary De~Giorgi--Nash--Moser and Schauder estimates for the
smooth uniformly elliptic Euler--Lagrange equation of
$\mathcal{L}_{\sigma_{k,j}a_k}$ on $P_{3/4}$ (as in
\cite[Sections~3.4 and~4.4]{BLPS26}) extend each $u_{k,j}$ to a smooth
CMC graph on $P_{3R/4}$ satisfying the scale-invariant bound
\[
 R^{-1}\|u_{k,j}\|_{C^0(P_{R/2})}
 +\|Du_{k,j}\|_{C^0(P_{R/2})}
 +R\|D^2 u_{k,j}\|_{C^0(P_{R/2})}
 +R^{1+\alpha}[D^2 u_{k,j}]_{\alpha;P_{R/2}}
 \le C,
\]
with $C$ depending only on $(n,\Lambda_a)$, the rescaled chart $C^3$
geometry on $C_R$, and the uniform Lipschitz bound (and higher interior
and oblique-boundary Schauder bootstrapping on the smooth varying-metric
CMC equation yields uniform $C^{3,\alpha}(P_{R/3})$ bounds for any fixed
radius $R>0$ and $C^4$-bounded chart geometry, ensuring subsequential
compactness in $C^{2,\alpha}(P_{R/4})$). This gives smooth weakly ordered
graphs $u_{k,1}\le\dots\le u_{k,Q_k}$ on $P_{R/2}$ in all three geometries.

\medskip
\noindent\textit{Step 4: Monotonicity, tilt--height excess, and compactness.}
In boundary normal Fermi coordinates $(y^1,\dots,y^n,t)$ centered at
$y\in\partial M$ (with $g_k=dt^2+h_{k,t}(y)$, $h_{k,0}(0)=\delta_{ab}$,
$\partial_{y^c}h_{k,0}(0)=0$), let $\rho^{\mathrm{F}}:=\sqrt{|y|^2+t^2}$,
$B_s^{\mathrm{F}}(y):=\{\rho^{\mathrm{F}}<s\}$, and consider the Fermi
radial field
$R^{\mathrm{F}}:=\sum_{j=1}^n y^j\partial_{y^j}+t\partial_t\in\mathfrak{X}^{\mathrm{tan}}(M)$
(whose $\partial_t$-component $t$ vanishes along $\partial M=\{t=0\}$).
Since $\nabla^{g_k} R^{\mathrm{F}}=\operatorname{Id}+O_K(\rho^{\mathrm{F}})$
on $B_s^{\mathrm{F}}(y)$, every $n$-plane $T$ (including boundary-orthogonal
planes containing $\partial_t$) satisfies
$\operatorname{div}_T R^{\mathrm{F}}=n+O_K(\rho^{\mathrm{F}})$ and
$\langle\nabla^T\rho^{\mathrm{F}},R^{\mathrm{F}}\rangle_{g_k}\le\rho^{\mathrm{F}}(1+C_K\rho^{\mathrm{F}})$.
Testing the global constant-$a_k$ tangential first variation
\eqref{exhaustion:global_fv} with $X=\chi(\rho^{\mathrm{F}}/s)R^{\mathrm{F}}$
(for nonincreasing smooth cutoffs $\chi\uparrow\mathbf{1}_{[0,1)}$) gives
\[
 (n-C_K s)\|V_k\|(B_s^{\mathrm{F}}(y))
 \le s(1+C_K s)\frac{d}{ds}\|V_k\|(B_s^{\mathrm{F}}(y))
    +A_0 s(1+C_K s)\|V_k\|(B_s^{\mathrm{F}}(y))
\]
for a.e.\ $s\in(0,r_K)$, whence
$s\mapsto e^{(C'_K+2A_0)s}s^{-n}\|V_k\|(B_s^{\mathrm{F}}(y))$ is
nondecreasing, and
$B_{(1-C_K s)s}^{\mathrm{F}}(y)\subset B_s(y)\subset B_{(1+C_K s)s}^{\mathrm{F}}(y)$
ensures $\lim_{s\downarrow 0}\omega_n^{-1}s^{-n}\|V\|(B_s^{\mathrm{F}}(y))=\Theta^n(\|V\|,y)$.
Moreover, because each $V_k$ (whose orthogonal boundary conormal along
$\partial\Sigma_k$ equals the outward unit normal $-\mathbf{n}$ of
$\partial M$, and hence any limit $V$ below) is a free-boundary varifold
with bounded tangential generalized mean curvature
$\|H_{V_k}^{\mathrm{tan}}\|_{L^\infty}\le A_0$,
\cite[Lemma~3.14]{LPS26} (cf.\ \cite[Theorem~3.4]{GLZ20} in the
embedded Euclidean-ambient stationary setting, and
\cite[Lemma~5.8]{BLPS26} for the stationary boundary-centered case
$a_k=0$) also yields exact monotonicity of
$s\mapsto e^{C_5 s}s^{-n}\|V_k\|(B_s(y))$ directly on true Riemannian
geodesic balls $B_s(y)$ for $y\in\partial M$ (taken in a fixed smooth
ambient Riemannian extension $\widetilde M\supset M$, as in
\cite[\S 2.1, Lemma~3.14]{LPS26}, with $C_5=C_5(K,A_0)$).
Together with interior monotonicity \cite[\S 17]{Sim83} (combining
interior monotonicity on $B_{\delta/2}(x)$ with boundary monotonicity at
the nearest boundary point $\hat x\in\partial M$ from $2\delta$ to $r/2$
whenever $0<\delta:=\operatorname{dist}_{g_k}(x,\partial M)<r/4$, as in
\cite[Lemma~5.8]{BLPS26}), this yields uniform two-sided density bounds
$c_K r^n\le\|V_k\|(B_r(x))\le C_K r^n$ for $x\in\overline{\Sigma}_k\cap K$,
$0<r<r_K$. To establish uniform total
first-variation bounds in the \emph{fixed} limit metric $g$ (accounting
for the change-of-metric curvature error), cover an arbitrary compact
subset $K\Subset M$ by finitely many Step~1 coordinate charts
$W_\alpha\Subset M$ and choose nonnegative smooth cutoffs
$\varphi_\alpha\in C_c^\infty(W_\alpha)$ ($\varphi_\alpha\ge 0$) with
$\sum_\alpha\varphi_\alpha\equiv 1$ on $K$. On each chart $W_\alpha$,
testing Step~1's absorbed scalar stability inequality with
$\chi_m\varphi_\alpha$ (using Step~0's cutoffs $\chi_m$) and Step~1's
trace inequality with the nonnegative function $\chi_m\varphi_\alpha\ge 0$,
then summing over $\alpha$, gives uniform bounds
$\sup_k\int_{\Sigma_k\cap K}|A_{g_k}|_{g_k}^2\,d\mathcal{H}^n_{g_k}\le C(K,A_0)$
and $\sup_k\mathcal{H}^{n-1}_{g_k}(\partial\Sigma_k\cap K)\le C(K,A_0)$.
Because $g_k\to g$ in $C^\infty_{\mathrm{loc}}(M)$, the metrics $g_k$ and
$g$ are uniformly equivalent on $K$ with uniformly bounded connection
difference $\nabla^g-\nabla^{g_k}$, so the $g$-mean curvature vector of
$\Sigma_k\setminus\mathcal{S}_k$ satisfies
$|\vec{H}_g|_g\le C(A_0+|A_{g_k}|_{g_k}+1)$ on $\Sigma_k\cap K$. Passing
through the Step~0 cutoffs $\chi_m$ (whose $g$-gradients remain uniformly
controlled by their $g_k$-gradients) and applying Cauchy--Schwarz yields
for every $X\in\mathfrak{X}_c(K)$ (not necessarily tangent to $\partial M$)
\[
 \bigl|\delta_g(|\Sigma_k|_g)(X)\bigr|
 \le\int_{\Sigma_k\cap K}|\vec{H}_g|_g|X|_g\,d\mathcal{H}^n_g
    +\int_{\partial\Sigma_k\cap K}|X|_g\,d\mathcal{H}^{n-1}_g
 \le C'(K,A_0)\|X\|_{C^0}.
\]
Applying Allard's integral compactness theorem \cite{All72} in the fixed
manifold $(M,g)$ (generalizing \cite[Proposition~5.7]{BLPS26} and the
varying-metric remark \cite[Remark~5.10]{BLPS26} directly to the
constant-mean-curvature regime $a_k\to a\ge 0$) extracts a subsequential
integral
$n$-varifold limit $V$ of $|\Sigma_k|_g$ in $(M,g)$; since $g_k\to g$ in
$C^\infty_{\mathrm{loc}}(M)$, the varifolds $V_k=|\Sigma_k|_{g_k}$
likewise converge to $V$, and passing $k\to\infty$ in
\eqref{exhaustion:global_fv} yields
\begin{equation}\label{exhaustion:blps_fbvar}
 |\delta_g V(X)|\le a\int_M|X|_g\,d\|V\|
 \qquad\text{for all }X\in\mathfrak{X}^{\mathrm{tan}}(M),
\end{equation}
together with local Hausdorff convergence of supports (from the uniform
lower density bound $c_K r^n$).

For the tilt--height excess estimates \cite[Propositions~5.1 and~5.2]{BLPS26},
testing \eqref{exhaustion:global_fv} with
$X=d_{\partial M}\varphi^2\nabla^{g_k}d_{\partial M}$ (boundary-parallel)
and $Y=\varphi^2 z_P|\nabla^{g_k}z_P|^{-1}Z$ (boundary-orthogonal) adds
only the linear-in-height terms $|a_k|\int\varphi^2 d_{\partial M}$ and
$2|a_k|\int\varphi^2|z_P|$, giving
\[
 r^{-n}\int_{\Sigma_k\cap C_r}g_{\mathrm{t}}^2
 \le\frac{C(n,\Lambda)}{r^{n+2}}\int_{\Sigma_k\cap C_{2r}}\bigl(d_{\partial M}^2+(1+a_k)r^2 d_{\partial M}\bigr)
\]
and the identical estimate for $\tau^2$ with $|z_P|$.

\medskip
\noindent\textit{Step 5: Bounded-$H$ stratification, flat stratum, slicing, and discreteness.}
Because $V$ is an integral $n$-varifold (by Allard's integral compactness
theorem \cite{All72} in Step~4) satisfying \eqref{exhaustion:blps_fbvar}
(locally bounded tangential generalized mean curvature), for every
boundary point $x\in\operatorname{spt}\|V\|\cap\partial M$ the
integral-varifold case of \cite[Proposition~3.17]{LPS26} (for which the
rectifiability and unit lower-density hypotheses hold automatically on
$V\in IV_n$) directly establishes that $\operatorname{VarTan}(V,x)$ is
nonempty and compact and that every tangent varifold
$\mathbf{C}\in\operatorname{VarTan}(V,x)$ is a free-boundary stationary
($H=0$) integral varifold cone in $(T_x^+ M,g_{\mathrm{Euc}})$ (both
conicality of $\|\mathbf{C}\|$ and varifold conicality, as well as
integrality of $\mathbf{C}$, follow directly from
\cite[Proposition~3.17]{LPS26}); at every interior point
$x\in\operatorname{spt}\|V\|\cap\operatorname{int}M$, the standard
interior monotonicity and varifold compactness theorem
\cite{All72,Sim83} yields the identical conclusion in
$(T_x M,g_{\mathrm{Euc}})$. Consequently, setting
$\overline{\mathbf{C}}:=\mathbf{C}+\theta_\#\mathbf{C}$ at a boundary
point $x\in\partial M$ (the reflection across $T_x\partial M$, which is a
stationary integral cone in $T_x M$ by \cite[Lemma~2.2]{LZ21b},
\cite[Proposition~5.11, Lemma~C.2]{BLPS26}) and
$\overline{\mathbf{C}}:=\mathbf{C}$ at an interior point
$x\in\operatorname{int}M$, we verify directly that the Almgren
stratification bound $\dim_{\mathcal{H}}(\mathscr{S}_j)\le j$
($0\le j\le n$, where $\mathscr{S}_j:=\{x\in\operatorname{spt}\|V\| : \dim S(\overline{\mathbf{C}})\le j\ \forall\,\mathbf{C}\in\operatorname{VarTan}(V,x)\}$;
cf.\ \cite[Proposition~3.30]{LPS26} and \cite[Proposition~C.7]{BLPS26} for
the stationary integral $a=0$ case) extends to bounded constant mean curvature $a\ge 0$: fix a compact coordinate
region $K_0\Subset M$ (local notation for this stratification argument)
with uniform metric and monotonicity constants, and
split $\mathscr{S}_j\cap K_0=(\mathscr{S}_j\cap K_0\cap\operatorname{int}M)\cup(\mathscr{S}_j\cap K_0\cap\partial M)$.
By Step~4's geodesic-ball monotonicity
$s\mapsto e^{C_5 s}s^{-n}\|V\|(B_s(x))$ (\cite[Lemma~3.14]{LPS26};
equivalently via Fermi balls $B_s^{\mathrm{F}}(x)$ at boundary points), the
density $\Theta^n(\|V\|,\cdot)$ exists everywhere and is upper
semicontinuous separately on $K_0\cap\operatorname{int}M$ and on
$K_0\cap\partial M$. Suppose for contradiction that
$\mathcal{H}^{j+\delta}(\mathscr{S}_j\cap K_0\cap\partial M)>0$
for some $\delta>0$ (we give the interior modifications below), and set
$s:=j+\delta$. By countable
additivity, fix $\varepsilon,\rho_0,\Lambda_0>0$ so that the set $E$ of
points $x\in\mathscr{S}_j\cap K_0\cap\partial M$ with $\Theta^n(\|V\|,x)\le\Lambda_0$
and $d_{\mathrm{var}}(\eta_{x,r\#}V,\mathcal{C}_{j+1})\ge\varepsilon$ for
all $r\in(0,\rho_0)$ (where $\eta_{x,r}(z):=r^{-1}(z-x)$ denotes
Fermi-coordinate rescaling at $x\in\partial M$, or normal-coordinate
rescaling at $x\in\operatorname{int}M$, and $\mathcal{C}_{j+1}$ is the closed class of
free-boundary stationary integral cones $\mathbf{C}$ in $T_x^+ M$ with
$\Theta^n(\|\mathbf{C}\|,0)\le\Lambda_0$ whose reflection
$\overline{\mathbf{C}}$ has spine dimension \emph{at least} $j+1$ --- closed
under varifold convergence since the spine condition
$\Theta^n(\|\overline{\mathbf{C}}\|,v)=\Theta^n(\|\overline{\mathbf{C}}\|,0)$
is preserved by upper semicontinuity of density and monotonicity)
satisfies $\mathcal{H}^s_\infty(E)>0$. By the standard Hausdorff-content
upper-density bound (cf.\ \cite[\S 3]{Sim83}: if a bounded subset $F$
with $\mathcal{H}^s_\infty(F)>0$ had
$\mathcal{H}^s_\infty(F\cap B_r(x))<\alpha\omega_s r^s$ for all
$r<1/k$ on a subset $F'_k$ with $\mathcal{H}^s_\infty(F'_k)>0$ and
$\alpha<2^{-s}$, then intersecting $F'_k$ with a covering ball $B$ of
diameter $<1/(2k)$ carrying $\mathcal{H}^s_\infty(E')>0$, where
$E':=F'_k\cap B$, makes every cover $\{A_j\}$ of $E'$ satisfy
$\operatorname{diam}(A_j\cap E')\le 1/(2k)$ and yields the contradiction
$\mathcal{H}^s_\infty(E')\le 2^s\alpha\,\mathcal{H}^s_\infty(E')$),
there exists a positive dimensional constant $c(s):=2^{-s}\omega_s>0$
(under the standard normalized Hausdorff-content convention) such that
every bounded subset $F$ with $\mathcal{H}^s_\infty(F)>0$ obeys
$\limsup_{r\downarrow 0}r^{-s}\mathcal{H}^s_\infty(F\cap B_r(x))\ge c(s)$
for $\mathcal{H}^s$-a.e.\ $x\in F$. Choose
$\rho_*=\rho_*(n,j,\delta)>0$ so small that any subset of the
$\rho_*$-neighborhood of a $j$-plane in $\overline{B}_1\subset\mathbb{R}^n$
has $\mathcal{H}^s_\infty<c(s)/4$. By compactness of
bounded-density stationary integral cones in $T_x^+ M$ and cone
monotonicity rigidity (using the full-ball normalization
$\Theta^n(\|\mu\|,y):=\lim_{r\downarrow 0}\omega_n^{-1}r^{-n}\|\mu\|(B_r(y))$
on both $\mathbf{C}$ and $\overline{\mathbf{C}}=\mathbf{C}+\theta_\#\mathbf{C}$,
so that $\|\overline{\mathbf{C}}\|(B_r(v))=2\|\mathbf{C}\|(B_r(v))$ and
hence $\Theta^n(\|\overline{\mathbf{C}}\|,v)=2\Theta^n(\|\mathbf{C}\|,v)$
for every $v\in T_x\partial M$; thus any $v\in T_x\partial M$ with
$\Theta^n(\|\mathbf{C}\|,v)=\Theta^n(\|\mathbf{C}\|,0)$ satisfies
$\Theta^n(\|\overline{\mathbf{C}}\|,v)=\Theta^n(\|\overline{\mathbf{C}}\|,0)$
and is therefore translation-invariant along $v$, so
$v\in S(\overline{\mathbf{C}})$), choose
$\eta=\eta(n,j,\delta,\varepsilon,\Lambda_0)>0$ so small that any
stationary integral cone $\mathbf{C}$ with $\Theta^n(\|\mathbf{C}\|,0)\le\Lambda_0$
admitting $v_1,\dots,v_{j+1}\in\overline{B}_1\cap T_x\partial M$ with
$\operatorname{dist}(v_m,\operatorname{span}\{v_1,\dots,v_{m-1}\})\ge\rho_*$
and $\Theta^n(\|\mathbf{C}\|,v_m)\ge\Theta^n(\|\mathbf{C}\|,0)-\eta$
satisfies $d_{\mathrm{var}}(\mathbf{C},\mathcal{C}_{j+1})<\varepsilon/2$.
Partitioning $E$ into countably many density bands
$E_\ell:=\{x\in E:\Theta^n(\|V\|,x)\in[\ell\eta,(\ell+1)\eta)\}$, pick
$\ell$ with $\mathcal{H}^s_\infty(E_\ell)>0$ and choose
$x\in E_\ell$ with
$\limsup_{r\downarrow 0}r^{-s}\mathcal{H}^s_\infty(E_\ell\cap B_r(x))\ge c(s)$.
Blowing up along scales $r_i\downarrow 0$ attaining
$r_i^{-s}\mathcal{H}^s_\infty(E_\ell\cap B_{r_i}(x))\ge c(s)/2$,
$\eta_{x,r_i\#}V\to\mathbf{C}$ (stationary since
$r_i a\to 0$) and the compact closures
$\overline{r_i^{-1}(E_\ell-x)\cap\overline{B}_1}$ converge in Hausdorff
distance to a compact set $K_\infty\subset\overline{B}_1\cap T_x\partial M$
with $\mathcal{H}^s_\infty(K_\infty)\ge c(s)/2>c(s)/4$
(by upper semicontinuity of $\mathcal{H}^s_\infty$ on compact
sets). By choice of $\rho_*$, $K_\infty$ contains $v_1,\dots,v_{j+1}$
with $\operatorname{dist}(v_m,\operatorname{span}\{v_1,\dots,v_{m-1}\})\ge\rho_*$;
by upper semicontinuity of $\Theta^n$ under varifold convergence with
uniform monotonicity $e^{C_5 r}$, every $v\in K_\infty$ satisfies
$\Theta^n(\|\mathbf{C}\|,v)\ge\ell\eta\ge\Theta^n(\|\mathbf{C}\|,0)-\eta$,
whence $d_{\mathrm{var}}(\mathbf{C},\mathcal{C}_{j+1})<\varepsilon/2$,
contradicting $d_{\mathrm{var}}(\eta_{x,r_i\#}V,\mathcal{C}_{j+1})\ge\varepsilon$
for large $i$.

For the interior piece, exhaust $\operatorname{int}M$ by compact
subsets and use normal coordinates. The comparison cones are stationary
in $T_xM$, with $\overline{\mathbf C}=\mathbf C$ and no density doubling.
Both the estimate for a neighborhood of a $j$-plane and the selection
of $v_1,\dots,v_{j+1}$ from $K_\infty$ now take place in
$T_xM\simeq\mathbb R^{n+1}$ in place of $T_x\partial M\simeq\mathbb R^n$.
In either space the unit portion of a $j$-plane is covered by
$O(\rho_*^{-j})$ balls of radius $\rho_*$, so the $\rho_*$-neighborhood of this portion
has $s$-content $O(\rho_*^{s-j})\to0$. The same contradiction follows.
Hence $\dim_{\mathcal{H}}(\mathscr{S}_j)\le j$.

At any flat-cone point $x\in\operatorname{spt}\|V\|$ where
$\dim S(\overline{\mathbf{C}})=n$, fix a small rescaling $r_*=r_{i_0}$
as in \cite[Proposition~5.12]{BLPS26} (with rescaled curvatures
$r_* a_k\le 1$ absorbed into $\Lambda=1$) and choose a buffered chart
cylinder $C_{2R}$ with a fixed small radius $R>0$ satisfying $K_* R\le 1$
and vertical half-height $\rho_0 R$. Because $\operatorname{spt}\|\mathbf{C}\|$
is flat on $B_4$ and the rescaled supports converge locally in Hausdorff
distance (established in Step~4), for all sufficiently large $k$ the
rescaled closed supports $\overline{\Sigma}_k\cap C_R$ lie inside the
confined vertical slab $P_R\times[-\delta R,\delta R]$ with
$0<\delta<\delta'<\rho_0/2$ (respectively $P_R\times[0,\delta R]$ in the
boundary-parallel case), while Step~4's tilt--height estimate on $C_{2R}$
supplies the small tilt-excess hypothesis on $C_R$. Applying Step~3 at
this fixed radius $R$ therefore decomposes the rescaled $\Sigma_k$ over
$P_{R/2}$ into
$Q_k\le\hat Q$ smooth ordered graphs $u_{k,1}\le\dots\le u_{k,Q_k}$ with
uniform $C^{2,\alpha}(P_{R/2})$ and bootstrapped $C^{3,\alpha}(P_{R/3})$
bounds (for the fixed radius $R$ and smooth varying metrics $g_k\to g$)
solving the constant-$r_* a_k$ CMC equation (each with fixed sign
$\sigma_{k,j}\in\{\pm 1\}$); passing to a subsequence with constant sheet
count $Q_k\equiv Q\le\hat Q$, Arzel\`a--Ascoli yields convergence in
$C^{2,\alpha}(P_{R/4})$ to smooth ordered graphs $u_1\le\dots\le u_Q$
solving the constant-$r_* a$ CMC equation. In case~(1) ($a_k\to 0$), this already establishes local
smooth $C^{2,\alpha}$ convergence on each individual weakly ordered
graphical sheet; in case~(2) ($a_k\to a>0$), the elementary
sheet-separation and Stampacchia verification below (which uses only the
ordered smooth sheets $u_1\le\dots\le u_Q$ on $P_{R/4}$, the uniform
lower volume density \eqref{exhaustion:vol_density}, and
$\mathcal{H}^n(\{H_{\partial M}^{\mathrm{in}}=\pm a\})=0$, without
invoking stratification) shows directly that $u_1<\dots<u_Q$ are strictly
separated with zero boundary weight and multiplicity one. Having
established these local flat-cone conclusions directly from Steps~3--4,
we now deduce the common regularity, $(n-1)$-stratum exclusion, stability
passage, and dimension reduction for both regimes:
\begin{itemize}
\item \textit{Passage of unrestricted scalar stability through weakly ordered CMC sheets (tangent cones and minimal limits).}
Let $\Gamma$ be a connected component of the regular locus of a
zero-limiting-curvature varifold limit $W$ (either $\operatorname{reg}\mathbf{C}$
for a tangent cone $\mathbf{C}\in\operatorname{VarTan}(V,x)$ realized by
a diagonal rescaled sequence $\Sigma'_j=\Phi_{x,r_j}(\Sigma_{k_j})$ in
metrics $h_j\to g_{\mathrm{Euc}}$ with rescaled curvatures
$r_j a_{k_j}\to 0$, or $\operatorname{reg}V$ itself in part~(1) realized
by $\Sigma'_j=\Sigma_j$ in metrics $h_j=g_j\to g$ with $a_j\to 0$).
By constancy of density on the connected regular minimal component
$\Gamma$, $W\llcorner\Gamma$ carries constant positive integer
multiplicity $Q\in\mathbb{N}_{>0}$. First let $\varphi\in C_c^\infty(\Gamma)$
be any smooth compactly supported test function. Since $\Gamma$ is
smoothly embedded, choose a relatively open neighborhood $W_0$ of
$\operatorname{spt}\varphi$ disjoint from $\operatorname{Sing}W$ and
from all other components of $\operatorname{reg}W$, covered by finitely
many small adapted graphical flat-cone sheeting charts
$\{B_\alpha\}_{\alpha=1}^N$ of $\Gamma$ with a subordinate smooth
partition of unity $\{\psi_\alpha\}_{\alpha=1}^N$ on $W_0$, and extend
$\varphi$ to a \emph{smooth} compactly supported ambient function
$\hat\varphi\in C_c^\infty(W_0)$ (constructed via local smooth
extensions past $\partial\Gamma$ and a smooth partition of unity) with
compact support $K_0:=\operatorname{spt}\hat\varphi\Subset W_0$
(here $K_0$ denotes only the support of this extension). Applying the
zero-limiting-curvature flat-cone sheeting above on each $B_\alpha$, for
all sufficiently large $j$ the support $\overline{\Sigma'_j}\cap B_\alpha$
decomposes into $Q$ weakly ordered smooth $C^{2,\alpha}$-bounded CMC
graphs $u_{j,1}^{(\alpha)}\le\dots\le u_{j,Q}^{(\alpha)}$ converging in
$C^{2,\alpha}$ to $\Gamma\cap B_\alpha$ (with uniformly bounded second
fundamental form $|A_{\Sigma'_j}|_{h_j}\le C$ on
$\operatorname{reg}\Sigma'_j\cap W_0$). Although oppositely oriented
approximating CMC sheets may touch on a closed subset of the base, each
$\Sigma'_j$ is multiplicity-one and smoothly embedded outside its closed
singular set $\mathcal{S}'_j$ ($\dim_{\mathcal{H}}(\mathcal{S}'_j)\le n-7$),
so every sheet-collision point belongs to $\mathcal{S}'_j$; in particular,
the projected singular/contact set $\pi_\alpha(\mathcal{S}'_j\cap B_\alpha)$
has $\mathcal{H}^n=\mathcal{H}^{n-1}=0$. For each fixed large $j$,
multiply $\hat\varphi|_{\operatorname{reg}\Sigma'_j}$ by the Step~0
combined $2$-capacity cutoffs $\chi_{j,m}$ for $\mathcal{S}'_j$ on $K_0$
(which vanish on a neighborhood of $\mathcal{S}'_j\cap K_0$, including
all sheet collisions) to obtain admissible compactly supported intrinsic
tests $\hat\varphi_{j,m}:=\chi_{j,m}\hat\varphi\in C_c^{0,1}(\operatorname{reg}\Sigma'_j\cap W_0)$.
Inserting $\hat\varphi_{j,m}$ into the full scalar stability inequality
\eqref{exhaustion:stability} for the two-sided hypersurface
$\operatorname{reg}\Sigma'_j$ gives $Q_{\Sigma'_j}(\hat\varphi_{j,m},\hat\varphi_{j,m})\ge 0$.
Letting $m\to\infty$ at fixed $j$, using
$\int_{\Sigma'_j\cap K_0}|\nabla_{\Sigma'_j}\chi_{j,m}|_{h_j}^2\to 0$
(Step~0), the uniform graphical curvature bound
$|A_{\Sigma'_j}|_{h_j}\le C$ on $\operatorname{reg}\Sigma'_j\cap K_0$,
and the finite boundary trace bound
$\mathcal{H}^{n-1}_{h_j}(\partial\operatorname{reg}\Sigma'_j\cap K_0)<\infty$
(Step~1(a)), dominated convergence removes the cutoffs $\chi_{j,m}$ and
yields
\[
 0\le\int_{\operatorname{reg}\Sigma'_j\cap W_0}\mathcal{I}_j(\hat\varphi)\,d\mathcal{H}^n_{h_j}
    -\int_{\partial\operatorname{reg}\Sigma'_j\cap W_0}\mathcal{B}_j(\hat\varphi)\,d\mathcal{H}^{n-1}_{h_j},
\]
where
$\mathcal{I}_j(\hat\varphi):=|\nabla_{\Sigma'_j}\hat\varphi|_{h_j}^2-(|A_{\Sigma'_j}|_{h_j}^2+\operatorname{Ric}_{h_j}(\nu_{\Sigma'_j},\nu_{\Sigma'_j}))\hat\varphi^2$
and
$\mathcal{B}_j(\hat\varphi):=\mathrm{II}_{\partial M,h_j}(\nu_{\Sigma'_j},\nu_{\Sigma'_j})\hat\varphi^2$
(both invariant under $\nu_{\Sigma'_j}\mapsto -\nu_{\Sigma'_j}$). Because
$\mathcal{H}^n(\pi_\alpha(\mathcal{S}'_j\cap B_\alpha))=\mathcal{H}^{n-1}(\pi_\alpha(\mathcal{S}'_j\cap B_\alpha))=0$,
inserting $1=\sum_{\alpha=1}^N\psi_\alpha$ rewrites this inequality as
the finite sum over the $Q$ individual smooth graphs
\begin{align*}
 0\le\sum_{\alpha=1}^N\sum_{q=1}^Q\biggl(
   &\int_{\operatorname{graph}(u_{j,q}^{(\alpha)})}\psi_\alpha\,\mathcal{I}_j(\hat\varphi)\,d\mathcal{H}^n_{h_j} \\
  &-\int_{\partial\operatorname{graph}(u_{j,q}^{(\alpha)})}\psi_\alpha\,\mathcal{B}_j(\hat\varphi)\,d\mathcal{H}^{n-1}_{h_j}
 \biggr).
\end{align*}
Because $\hat\varphi\in C_c^\infty(W_0)$ is smooth, $C^{2,\alpha}$
convergence $u_{j,q}^{(\alpha)}\to\Gamma\cap B_\alpha$ on each sheet
(together with $h_j\to g_{\mathrm{Euc}}$ and vanishing rescaled curvature
terms $r_j^2\operatorname{Ric}$, $r_j\mathrm{II}_{\partial M}$ in the
tangent-cone blow-up \cite[eq.~(5.20)]{BLPS26}, resp.\ $h_j=g_j\to g$ in
$C^\infty_{\mathrm{loc}}$ in part~(1)) gives uniform convergence of the
tangential gradient energy
$|\nabla_{\operatorname{graph}(u_{j,q}^{(\alpha)})}\hat\varphi|_{h_j}^2\to|\nabla_\Gamma\varphi|^2$
and of all remaining interior and boundary integrands as $j\to\infty$,
yielding $0\le Q\,Q_\Gamma(\varphi,\varphi)$, where
\begin{align*}
 Q_\Gamma(\varphi,\varphi)
 &:=\int_\Gamma\bigl(|\nabla_\Gamma\varphi|^2-(|A_\Gamma|^2+\operatorname{Ric}(\nu,\nu))\varphi^2\bigr)\,d\mathcal{H}^n \\
 &\quad -\int_{\partial\Gamma}\mathrm{II}_{\partial M}(\nu,\nu)\varphi^2\,d\mathcal{H}^{n-1}
\end{align*}
(with ambient curvature terms absent in the Euclidean tangent-cone case).
Dividing by $Q>0$ gives $Q_\Gamma(\varphi,\varphi)\ge 0$ for every
$\varphi\in C_c^\infty(\Gamma)$. For an arbitrary compactly supported
Lipschitz function $\varphi\in C_c^{0,1}(\Gamma)$, fix a compact collar
neighborhood $K'\Subset\Gamma$ of $\operatorname{spt}\varphi$ (on which
$|A_\Gamma|^2+\operatorname{Ric}(\nu,\nu)$ and $\mathrm{II}_{\partial M}(\nu,\nu)$
are smooth and bounded); standard intrinsic mollification on $K'$
produces $\varphi_\ell\in C_c^\infty(\Gamma)$ supported in $K'$ with
$\varphi_\ell\to\varphi$ in $W^{1,2}(\Gamma)$ and uniformly on $K'$ (in
particular in $L^2(\partial\Gamma)$ along the smooth boundary trace),
passing $Q_\Gamma(\varphi_\ell,\varphi_\ell)\ge 0$ to
$Q_\Gamma(\varphi,\varphi)\ge 0$ for every $\varphi\in C_c^{0,1}(\Gamma)$. If $\Gamma$ is two-sided, this directly
establishes full scalar stability \eqref{exhaustion:stability} on
$\Gamma$. If $\Gamma$ is one-sided, lift to its unit normal double
cover $\widetilde{\Gamma}:=\{(z,v):z\in\Gamma,\ v\in N_z\Gamma,\ |v|=1\}$
with global unit normal $\tilde\nu(z,v)=v$ and split any
$\phi\in C_c^{0,1}(\widetilde{\Gamma})$ into its even and odd parts
$\phi=\phi_e+\phi_o$ under $(z,v)\mapsto(z,-v)$, giving
$Q_{\widetilde{\Gamma}}(\phi_e,\phi_o)=0$,
$Q_{\widetilde{\Gamma}}(\phi_e,\phi_e)=2Q_\Gamma(\varphi_e,\varphi_e)\ge 0$
(where $\phi_e$ descends to $\varphi_e\in C_c^{0,1}(\Gamma)$), and
$Q_{\widetilde{\Gamma}}(\phi_o,\phi_o)=Q_{\widetilde{\Gamma}}(|\phi_o|,|\phi_o|)\ge 0$
(since $|\phi_o|$ is even and $|\nabla_{\widetilde{\Gamma}}|\phi_o||=|\nabla_{\widetilde{\Gamma}}\phi_o|$
a.e.), so $\widetilde{\Gamma}$ is stable (as in
\cite[Section~5.6]{BLPS26}). In particular, every tangent cone
$\mathbf{C}\in\operatorname{VarTan}(V,x)$ is a Euclidean stable
free-boundary minimal cone on $\operatorname{reg}\mathbf{C}$ (and on its
unit normal double cover if one-sided).
\item \textit{Exclusion of $\mathscr{S}_{n-1}\setminus\mathscr{S}_{n-2}$
(including the interior varying-metric CMC slicing and the mixed case $pq>0$).} Let
$x\in\mathscr{S}_{n-1}\setminus\mathscr{S}_{n-2}$ and let
$\mathbf{C}\in\operatorname{VarTan}(V,x)$ have reflected spine $L$ of
dimension $n-1$, realized by a diagonal blow-up
$\Sigma_j=\Phi_{x,r_j}(\Sigma_{k_j})$ with $g_j\to g_{\mathrm{Euc}}$ in
$C^\infty_{\mathrm{loc}}$, $r_j a_{k_j}\to 0$, and uniform curvature
bound $\int_{\Sigma_j\cap B_{3/2}}|A_j|^2\le C$ (from Step~1).
We first verify directly that no non-planar stationary integral cone
$\mathbf{C}=\mathbb{R}^{n-1}\times\mathbf{C}_0$ with $(n-1)$-dimensional
spine $L=\mathbb{R}^{n-1}\times\{0\}$ can occur in the interior (which
handles both $x\in\operatorname{int}M$ and the case
$x\in\partial M$ with $\mathbf{n}_x\in L$, after moving to an interior
spine point $z\in L\cap H_+^\circ$ and rescaling a small interior ball
$B_\rho(z)\Subset H_+^\circ$ to $B_{3/2}(0)$ where $\partial\Sigma_j=\emptyset$
and $\mathbf{C}=\overline{\mathbf{C}}$). Indeed, write
$\mathbf{C}_0=\sum_{\alpha=1}^N m_\alpha|R_\alpha|$ in the transverse
plane $P_2:=\operatorname{span}\{e_1,e_{n+1}\}$, where
$R_\alpha=\{t u_\alpha:t\ge 0\}$ ($|u_\alpha|=1$, $m_\alpha\in\mathbb{Z}_{\ge 1}$)
are distinct rays with $\sum_{\alpha=1}^N m_\alpha u_\alpha=0$. Since
$\operatorname{spt}\|\mathbf{C}_0\|$ is not a single line through the
origin, $N\ge 3$ and there exist at least two rays with linearly
independent directions; set
$\theta_{\min}:=\min_{\alpha\neq\beta}\angle(u_\alpha,u_\beta)>0$ and
$\theta_{\mathrm{line}}:=\min_{[u_\alpha]\neq[u_\beta]}d_{\mathbb{RP}^1}([u_\alpha],[u_\beta])>0$,
and fix $\beta_0\in(0,\frac{1}{20})$ so small that
$4\beta_0<\frac{1}{4}\min(\theta_{\min},\theta_{\mathrm{line}})$ and
$8\beta_0<\frac{1}{2}\sin\theta_{\mathrm{line}}$ (hence also
$\sin(\beta_0/4)+2\tan(3\beta_0/2)<\sin(4\beta_0)<4\beta_0$ and
$\cos(4\beta_0)>1/2$). Because $r_j a_{k_j}\to 0$, flat-cone
sheeting gives smooth graphical convergence $\Sigma_j\to\mathbf{C}$ off
$L$, and monotonicity plus Cauchy--Schwarz give
$\int_{\Sigma_j\cap\mathcal{L}_\tau}|A_j|\,d\mathcal{H}^n_{g_j}\le C\tau^{1/2}$
on $\mathcal{L}_\tau:=\{x_1^2+x_{n+1}^2<\tau^2,|y|<1\}$. For any regular
value $y\in B^{n-1}_{1/2}$ of $\pi|_{\Sigma_j\setminus\mathcal{S}_j}$
missing $\pi(\mathcal{S}_j)$, $\Gamma_{j,y}:=\Sigma_j\cap D_{\tau,y}$
($D_{\tau,y}=\{x_1^2+x_{n+1}^2\le\tau^2\}$) is a compact smooth embedded
$1$-manifold with boundary on $\partial D_{\tau,y}$. For all large $j$
(depending on $\tau$), every endpoint of $\Gamma_{j,y}$ lies within
angular distance $\beta_0/4$ of some $\tau u_\alpha$ with
$d_{\mathbb{RP}^n}([N_j],[n_\alpha])<\beta_0/2$ (where $N_j$ denotes the
unit Euclidean ambient normal of $\Sigma_j$ in the rescaled chart and
$n_\alpha\in P_2$ is unit normal to $R_\alpha$), and each $\tau u_\alpha$
has $m_\alpha\ge 1$
nearby endpoints. Suppose $\operatorname{osc}_\gamma[N_j]<\beta_0$ on
every component $\gamma$ of $\Gamma_{j,y}$. For any ray $R_\alpha$ and
endpoint $a$ near $\tau u_\alpha$, its component $\gamma$ satisfies
$d_{\mathbb{RP}^n}([N_j],[n_\alpha])<\frac{3}{2}\beta_0$ throughout; in
orthonormal coordinates $(s,w)=(\langle x,u_\alpha\rangle,\langle x,n_\alpha\rangle)$
on $P_2$, $T_\gamma\perp N_j$ forces $|dw/ds|\le\tan(3\beta_0/2)$ and
$|\langle T_\gamma,u_\alpha\rangle|>1/2$, so $s$ decreases strictly along
$\gamma$ from $a$ to its exit point $b\in\partial D_{\tau,y}$, $\gamma$
is a smooth graph $w=f_\gamma(s)$ inside
$\{|w|<\tau\sin(4\beta_0)\}\subset\{|w|<4\beta_0\tau\}$, and
$s(b)<-\tau\cos(4\beta_0)$ places $b$ strictly within angle $4\beta_0$ of
$-\tau u_\alpha$. If some ray $R_\alpha$ has no antipodal ray
$-R_\alpha$ in $\mathbf{C}_0$, then by projective line separation every
ray $u_\beta$ of $\mathbf{C}_0$ satisfies
$\angle(-u_\alpha,u_\beta)\ge\theta_{\mathrm{line}}>16\beta_0>4\beta_0+\beta_0/4$
(with $\angle(-u_\alpha,u_\alpha)=\pi$), so no endpoint lies within angle
$4\beta_0$ of $-\tau u_\alpha$, a contradiction. Otherwise $\mathbf{C}_0$
contains two distinct lines $\mathbb{R}u_1,\mathbb{R}u_2$ with
$\angle(\mathbb{R}u_1,\mathbb{R}u_2)\ge\theta_{\mathrm{line}}$. Orient
$n_1$ so $\langle u_2,n_1\rangle\ge\sin\theta_{\mathrm{line}}>16\beta_0$;
the arc $\gamma_1$ near $\mathbb{R}u_1$ is a graph $w_1=f_1(s_1)$ over
$[s_1(b_1),s_1(a_1)]\supset[-\tau/2,\tau/2]$ with $|f_1|<4\beta_0\tau$,
while the arc $\gamma_2$ near $\mathbb{R}u_2$ stays inside
$\{|w_2|<4\beta_0\tau\}$ and runs from $w_1(a_2)>4\beta_0\tau$ to
$w_1(b_2)<-4\beta_0\tau$. Choosing a minimal sub-arc of $\gamma_2$ from
$\{w_1=+4\beta_0\tau\}$ to $\{w_1=-4\beta_0\tau\}$ inside
$\{|w_1|\le 4\beta_0\tau\}$, every point $p$ on this sub-arc has
transverse $P_2$-coordinate $p_\perp=(x_1(p),x_{n+1}(p))$ (relative to
the slice center $y$) satisfying
$|s_1(p)|\le|p_\perp|\le(|w_1(p)|+|w_2(p)|)/\sin\theta_{\mathrm{line}}\le 8\beta_0\tau/\sin\theta_{\mathrm{line}}<\tau/2$,
so $w_1-f_1(s_1)$ is continuous along this sub-arc and changes sign from
$>0$ to $<0$, giving a point of $\gamma_1\cap\gamma_2$ by the
intermediate value theorem and contradicting embeddedness of
$\Sigma_j\setminus\mathcal{S}_j$. Hence $\operatorname{osc}_\gamma[N_j]\ge\beta_0$
on some component for a.e.\ $y\in B^{n-1}_{1/2}$; because
$g_j\to g_{\mathrm{Euc}}$ in $C^2_{\mathrm{loc}}$ gives
$|\partial_s N_j|\le C(|A_j|+\varepsilon_j)$ with $\varepsilon_j\to 0$
(absorbing the $O(\|g_j-g_{\mathrm{Euc}}\|_{C^1})$ metric-to-Euclidean
normal conversion error into $\varepsilon_j$),
integrating over $B^{n-1}_{1/2}$ by coarea yields
$\beta_0\mathcal{L}^{n-1}(B^{n-1}_{1/2})\le C\tau^{1/2}+C\varepsilon_j\tau$,
contradicting $j\to\infty$ followed by $\tau\downarrow 0$.

Assume therefore that $x\in\partial M$ with $H_+=T_x^+ M=\{x_1\ge 0\}$,
$T=T_x\partial M=\{x_1=0\}$, and $L=\{x_1=x_{n+1}=0\}\subset T$ (since
$\theta_0$-invariance of $L$ leaves only $\mathbf{n}_x\in L$, just ruled
out above, or $L\subset T$). Because $r_j a_{k_j}\to 0$, every point
of $\operatorname{spt}\|\mathbf{C}\|\setminus L$ has a flat tangent cone,
so flat-cone sheeting gives local smooth graphical convergence
$\Sigma_j\to\mathbf{C}$ off $L$, and the uniform $L^2$ curvature and
monotonicity bounds give
$\int_{\Sigma_j\cap\mathcal{L}_\tau}|A_j|\,d\mathcal{H}^n_{g_j}\le C\tau^{1/2}$
in the $\tau$-tube $\mathcal{L}_\tau=\{(x_1,y,x_{n+1})\in B_{3/2}^+:x_1^2+x_{n+1}^2<\tau^2,|y|<1\}$.
Write $\mathbf{C}=q_0|H_0^+|+\sum_{i=1}^m p_i|H_{\alpha_i}^+|+q_\pi|H_\pi^+|$
($0<\alpha_1<\dots<\alpha_m<\pi$, $p_i\in\mathbb{N}$,
$q_0,q_\pi\in\mathbb{N}\cup\{0\}$), where
$H_\alpha^+=\{(r\sin\alpha,y,-r\cos\alpha):r\ge 0,y\in\mathbb{R}^{n-1}\}$
has ray direction $\omega_\alpha=\sin\alpha\,e_1-\cos\alpha\,e_{n+1}$
and unit normal $\nu_\alpha=\cos\alpha\,e_1+\sin\alpha\,e_{n+1}$.
We adapt the oblique-ray slicing proof of
\cite[Proposition~5.14, pp.~45--48]{BLPS26} directly to our
varying-metric small-CMC sequence ($g_j\to g_{\mathrm{Euc}}$ in
$C^\infty_{\mathrm{loc}}$, $r_j a_{k_j}\to 0$): suppose for
contradiction that some ray has $\alpha_{i_0}\notin\{0,\pi/2,\pi\}$, and
set $\mathcal{A}_{\mathbf{C}}:=\{\alpha_1,\dots,\alpha_m\}\cup\{0:q_0>0\}\cup\{\pi:q_\pi>0\}$
and
\[
 \delta_{\mathbf{C}}
 :=\min\Bigl\{d_{\mathbb{RP}^n}\bigl([\nu_{\alpha_{i_0}}],\,\mathbb{P}(e_1^\perp)\bigr),\;
   d_{\mathbb{RP}^n}\bigl([\nu_{\alpha_{i_0}}],\,[\nu_\alpha]\bigr)
   : \alpha\in\mathcal{A}_{\mathbf{C}}\setminus\{\alpha_{i_0}\}\Bigr\}>0
\]
(as $d_{\mathbb{RP}^n}([\nu_{\alpha_{i_0}}],\mathbb{P}(e_1^\perp))=|\alpha_{i_0}-\pi/2|>0$).
For a.e.\ regular slice $y\in B_{1/2}^{n-1}\setminus\pi(\mathcal{S}_j)$,
let $\gamma_{j,y}\subset\Gamma_{j,y}:=\Sigma_j\cap D^+_{\tau,y}$ be the
smooth embedded arc starting at an outer endpoint
$a_{j,y}\in\Sigma_j\cap\Lambda_{\tau,y}$ along $H^+_{\alpha_{i_0}}$
(where smooth sheetwise convergence gives
$[N_j(a_{j,y})]\to[\nu_{\alpha_{i_0}}]$) and terminating at its second
endpoint $b_{j,y}$:
(i)~if $b_{j,y}\in\partial\Sigma_j$, the $g_j$-free-boundary orthogonality
condition incurs only a vanishing $O(\|g_j-g_{\mathrm{Euc}}\|_{C^0})$
metric error, so
$d_{\mathbb{RP}^n}([N_j(b_{j,y})],\mathbb{P}(e_1^\perp))=o_j(1)$ and hence
$\operatorname{osc}_{\gamma_{j,y}}[N_j]\ge\delta_{\mathbf{C}}/2$ for
large $j$;
(ii)~if $b_{j,y}\in\Lambda_{\tau,y}$ lies on a distinct ray
$\alpha\neq\alpha_{i_0}$, smooth convergence gives
$[N_j(b_{j,y})]\to[\nu_\alpha]$ and again
$\operatorname{osc}_{\gamma_{j,y}}[N_j]\ge\delta_{\mathbf{C}}/2$;
(iii)~if $b_{j,y}\in\Lambda_{\tau,y}$ returns to the same outer ray
$H^+_{\alpha_{i_0}}$, orienting $\gamma_{j,y}$ from $a_{j,y}$ to
$b_{j,y}$ with unit Euclidean tangent
$T_{j,y}\in P_2=\operatorname{span}\{e_1,e_{n+1}\}$ gives
$\langle T_{j,y}(a_{j,y}),\omega_{\alpha_{i_0}}\rangle<-1/2$ and
$\langle T_{j,y}(b_{j,y}),\omega_{\alpha_{i_0}}\rangle>1/2$ for large
$j$, whereas if $\operatorname{osc}_{\gamma_{j,y}}[N_j]<\delta_{\mathrm{turn}}$
were sufficiently small then $[N_j]$ (and its nonzero $P_2$-projection
normal to $\gamma_{j,y}$) would remain close to $[\nu_{\alpha_{i_0}}]$
and keep $|\langle T_{j,y},\omega_{\alpha_{i_0}}\rangle|\ge c>0$ along
$\gamma_{j,y}$, contradicting the intermediate value theorem. Thus
$\operatorname{osc}_{\gamma_{j,y}}[N_j]\ge\beta:=\min\{\delta_{\mathbf{C}}/2,\delta_{\mathrm{turn}}\}>0$
for a.e.\ $y\in B_{1/2}^{n-1}$ and large $j$. Because
$g_j\to g_{\mathrm{Euc}}$ in $C^2_{\mathrm{loc}}$ gives
$|\partial_s N_j|\le C(|A_j|+\varepsilon_j)$ with $\varepsilon_j\to 0$
(absorbing the vanishing connection and metric-to-Euclidean normal
conversion error), integrating over $B_{1/2}^{n-1}$ by coarea yields
$\beta\mathcal{L}^{n-1}(B_{1/2}^{n-1})\le C\tau^{1/2}+C\varepsilon_j\tau$,
contradicting $j\to\infty$ followed by $\tau\downarrow 0$. Hence no
oblique ray $\alpha_i\notin\{0,\pi/2,\pi\}$ can occur, and tangential
$e_{n+1}$-balancing reduces $\mathbf{C}$ to
$\mathbf{C}=p|H^+_{\pi/2}|+q|T|$ ($p,q\in\mathbb{N}\cup\{0\}$), where
$H^+_{\pi/2}=\{x_{n+1}=0,x_1\ge 0\}$ and $T=H^+_0\cup H^+_\pi$
($H^+_0=\{x_1=0,x_{n+1}\le 0\}$, $H^+_\pi=\{x_1=0,x_{n+1}\ge 0\}$).

To rule out the mixed case $p\ge 1$, $q\ge 1$, let $y\in B^{n-1}_{1/2}$
be a regular value of $\pi|_{\Sigma_j\setminus\mathcal{S}_j}$ and
$\pi|_{\partial\Sigma_j}$ missing $\pi(\mathcal{S}_j)$, where
$\pi(x_1,y,x_{n+1})=y$, so the slice
$\Gamma_{j,y}:=\Sigma_j\cap D^+_{\tau,y}$ in the half-disk
$D^+_{\tau,y}=\{x_1\ge 0,\,x_1^2+x_{n+1}^2\le\tau^2\}$ is a smooth
embedded $1$-manifold with boundary on
$\Lambda_{\tau,y}\cup(\partial\Sigma_j\cap D^+_{\tau,y})$
($\Lambda_{\tau,y}=\{x_1\ge 0,\,x_1^2+x_{n+1}^2=\tau^2\}$), whose unit
Euclidean tangent $T_\gamma\in P_2:=\operatorname{span}\{e_1,e_{n+1}\}$
at every point is orthogonal to the Euclidean ambient normal $N_j$ of
$\Sigma_j$ (so
$|\langle T_\gamma,e_1\rangle|\,|\langle N_j,e_1\rangle|=|\langle T_\gamma,e_{n+1}\rangle|\,|\langle N_j,e_{n+1}\rangle|$).
Fix $\beta_0\in(0,\frac{1}{20})$ so that $\tan(2\beta_0)<\frac{1}{8}$.
Then along any connected arc $\gamma\subset\Gamma_{j,y}$ with unoriented
ambient Gauss-map oscillation $\operatorname{osc}_\gamma[N_j]<\beta_0$:
if its starting endpoint satisfies $d_{\mathbb{RP}^n}([N_j],[e_1])<\beta_0$,
then $d_{\mathbb{RP}^n}([N_j],[e_1])<2\beta_0$ everywhere on $\gamma$,
forcing the projection of $N_j$ onto $P_2$ to be bounded below
($|\langle N_j,e_1\rangle|>\cos(2\beta_0)>7/8$) and hence
$|dx_1/dx_{n+1}|=|\langle N_j,e_{n+1}\rangle|/|\langle N_j,e_1\rangle|\le\tan(2\beta_0)<\frac{1}{8}$
(and $|\langle T_\gamma,e_{n+1}\rangle|>1/2$) everywhere on $\gamma$;
symmetrically, if its starting endpoint satisfies
$d_{\mathbb{RP}^n}([N_j],[e_{n+1}])<\beta_0$, then
$d_{\mathbb{RP}^n}([N_j],[e_{n+1}])<2\beta_0$ everywhere on $\gamma$,
forcing $|\langle N_j,e_{n+1}\rangle|>\cos(2\beta_0)>7/8$ and hence
$|dx_{n+1}/dx_1|=|\langle N_j,e_1\rangle|/|\langle N_j,e_{n+1}\rangle|\le\tan(2\beta_0)<\frac{1}{8}$
(and $|\langle T_\gamma,e_1\rangle|>1/2$) everywhere on $\gamma$. We
claim that for all large $j$ (depending on $\tau$) and every regular
$y\in B^{n-1}_{1/2}$, some connected component $\gamma\subset\Gamma_{j,y}$
satisfies $\operatorname{osc}_\gamma[N_j]\ge\beta_0$. Indeed, suppose
$\operatorname{osc}_\gamma[N_j]<\beta_0$ on every component of
$\Gamma_{j,y}$. Since $q\ge 1$ and $\Sigma_j\to\mathbf{C}$ smoothly near
$\Lambda_{\tau,y}\cap H^+_0$, pick an endpoint
$a^h_{j,y}\in\Gamma_{j,y}\cap\Lambda_{\tau,y}$ near $H^+_0$ (with
$x_{n+1}<-3\tau/4$, $x_1<\tau/8$, $d_{\mathbb{RP}^n}([N_j(a^h_{j,y})],[e_1])<\beta_0$)
and let $\gamma^h_{j,y}$ be its component in $\Gamma_{j,y}$, oriented
inward from $a^h_{j,y}$ to its other endpoint $b^h_{j,y}$. By the bound
above, $|\langle T^h_{j,y},e_{n+1}\rangle|>1/2$ everywhere along
$\gamma^h_{j,y}$; since $\gamma^h_{j,y}$ enters $D^+_{\tau,y}$ at
$a^h_{j,y}$ ($x_{n+1}<-3\tau/4$) with $\langle T^h_{j,y}(a^h_{j,y}),e_{n+1}\rangle>0$,
continuity forces $\langle T^h_{j,y},e_{n+1}\rangle>1/2$ throughout
$\gamma^h_{j,y}$, so $x_{n+1}$ is strictly increasing along
$\gamma^h_{j,y}$. Hence $b^h_{j,y}$ cannot return to $H^+_0$ on
$\Lambda_{\tau,y}$ (where exiting $D^+_{\tau,y}$ requires
$\langle T^h_{j,y},e_{n+1}\rangle<0$), cannot lie on $\partial\Sigma_j$
(where $d_{\mathbb{RP}^n}([N_j],\mathbb{P}(e_1^\perp))=o_j(1)$,
contradicting $d_{\mathbb{RP}^n}([N_j],[e_1])<2\beta_0$), and cannot lie
near $H^+_{\pi/2}$ on $\Lambda_{\tau,y}$ (where
$[N_j]\to[e_{n+1}]\perp[e_1]$). Thus $b^h_{j,y}$ lies on
$\Lambda_{\tau,y}$ near $H^+_\pi$ ($x_{n+1}>3\tau/4$, $x_1<\tau/8$), and
$|dx_1/dx_{n+1}|<1/8$ shows that $\gamma^h_{j,y}$ is a smooth graph
$x_1=f(x_{n+1})\in[0,3\tau/8)$ over
$[x_{n+1}(a^h_{j,y}),x_{n+1}(b^h_{j,y})]\supset[-3\tau/4,3\tau/4]$.
Now since $p\ge 1$, pick an endpoint
$a^v_{j,y}\in\Gamma_{j,y}\cap\Lambda_{\tau,y}$ near $H^+_{\pi/2}$ (with
$x_1(a^v_{j,y})>3\tau/4$, $|x_{n+1}(a^v_{j,y})|<\tau/8$,
$d_{\mathbb{RP}^n}([N_j(a^v_{j,y})],[e_{n+1}])<\beta_0$)
and let $\gamma^v_{j,y}$ be its component in $\Gamma_{j,y}$, oriented
inward from $a^v_{j,y}$ to its other endpoint $b^v_{j,y}$. By the
symmetric bound above, $|\langle T^v_{j,y},e_1\rangle|>1/2$ and
$|dx_{n+1}/dx_1|<1/8$ everywhere along $\gamma^v_{j,y}$; entering
$D^+_{\tau,y}$ at $a^v_{j,y}$ ($x_1>3\tau/4$) forces
$\langle T^v_{j,y}(a^v_{j,y}),e_1\rangle<0$, so continuity gives
$\langle T^v_{j,y},e_1\rangle<-1/2$ throughout $\gamma^v_{j,y}$ and $x_1$
is strictly decreasing along $\gamma^v_{j,y}$ (by total variation at most
$\tau$). Hence $|dx_{n+1}/dx_1|<1/8$ and $|x_{n+1}(a^v_{j,y})|<\tau/8$
confine $\gamma^v_{j,y}$ to the central strip
$\{|x_{n+1}|<\tau/4\}\subset(x_{n+1}(a^h_{j,y}),x_{n+1}(b^h_{j,y}))$, on
which $f(x_{n+1})\in[0,3\tau/8)$ is well-defined and smooth. The
continuous function $x_1-f(x_{n+1})$ along $\gamma^v_{j,y}$ satisfies
$x_1(a^v_{j,y})-f(x_{n+1}(a^v_{j,y}))>3\tau/4-3\tau/8>0$; if $b^v_{j,y}$
lay on $\partial\Sigma_j\subset\{x_1=0\}$, then
$x_1(b^v_{j,y})-f(x_{n+1}(b^v_{j,y}))=-f(x_{n+1}(b^v_{j,y}))\le 0$, so
by the intermediate value theorem $x_1-f(x_{n+1})$ would vanish at some
point of $\gamma^v_{j,y}$, yielding an intersection point of
$\gamma^v_{j,y}$ and $\gamma^h_{j,y}$ and contradicting embeddedness of
$\Sigma_j\setminus\mathcal{S}_j$. Likewise, $b^v_{j,y}$ cannot lie near
$H^+_0$ or $H^+_\pi$ (where $[N_j]\to[e_1]\perp[e_{n+1}]$), and cannot
return to $H^+_{\pi/2}$ on $\Lambda_{\tau,y}$ (where exiting
$D^+_{\tau,y}$ requires $\langle T^v_{j,y},e_1\rangle>0$), a
contradiction. This proves the
claim. Because $g_j\to g_{\mathrm{Euc}}$ in
$C^2_{\mathrm{loc}}$, along every $g_j$-unit-speed curve in $\Sigma_j$ we
have $|\partial_s N_j|\le C(|A_j|+\varepsilon_j)$ with $\varepsilon_j\to 0$,
so $\beta_0\le C\int_{\Gamma_{j,y}}(|A_j|+\varepsilon_j)\,d\mathcal{H}^1_{g_j}$
for a.e.\ $y\in B^{n-1}_{1/2}$. Integrating over $B^{n-1}_{1/2}$ by
coarea gives
$\beta_0\mathcal{L}^{n-1}(B^{n-1}_{1/2})\le C\tau^{1/2}+C\varepsilon_j\tau$;
letting $j\to\infty$ and then $\tau\downarrow 0$ yields a contradiction.
Hence $pq=0$, so $\dim S(\overline{\mathbf{C}})=n$, proving
$\mathscr{S}_{n-1}\setminus\mathscr{S}_{n-2}=\emptyset$.
\item \textit{Dimension reduction via Simons' theorem.} If $\mathbf{C}$
is any stationary tangent cone to $V$ (realized as the limit of a
diagonal rescaled sequence $\Sigma_j=\Phi_{x,r_j}(\Sigma_{k_j})$ with
$r_j a_{k_j}\to 0$) and
$y\in\operatorname{spt}\|\mathbf{C}\|\setminus S(\overline{\mathbf{C}})$,
then every $\mathbf{D}\in\operatorname{VarTan}(\mathbf{C},y)$ is likewise
a limit of a further diagonal rescaled sequence of $\Sigma_k$ with
vanishing rescaled mean curvature (hence inherits stability on
$\operatorname{reg}\mathbf{D}$ and the exclusion of $(n-1)$-stratum
cones) and satisfies
$S(\overline{\mathbf{C}})+\operatorname{span}\{y\}\subset S(\overline{\mathbf{D}})$
(by cone monotonicity rigidity for $\overline{\mathbf{C}}$), strictly
increasing the spine dimension. Iterating tangent cones at singular
points off the spine, if $\operatorname{Sing}V$ had any tangent cone with
$\dim S(\overline{\mathbf{C}})\ge n-6$ (which would occur if
$\dim_{\mathcal{H}}(\operatorname{Sing}V)>n-7$, since
$\operatorname{Sing}V\subset\mathscr{S}_{n-2}$), we would obtain a
non-flat stable minimal cone $\mathbf{C}_*$ in $\mathbb{R}^{n+1}$ or
$\mathbb{R}^{n+1}_+$ with maximal reflected spine $L:=S(\overline{\mathbf{C}}_*)$
of dimension $d\ge n-6$ and $\operatorname{Sing}\mathbf{C}_*\subset L$
(every point off $L$ is regular, else blowing up there would strictly
increase $d$). In the half-space case, since $L$ is $\theta_0$-invariant,
either $\mathbf{n}_x\in L$ or $L\subset\partial\mathbb{R}^{n+1}_+$:
if $\mathbf{n}_x\in L$, move to an interior spine point
$z\in L\cap\operatorname{int}(\mathbb{R}^{n+1}_+)$ (where $\mathbf{C}_*$
agrees with the full stationary cone $\overline{\mathbf{C}}_*$ on a small
interior ball disjoint from $\partial\mathbb{R}^{n+1}_+$) and take the
tangent cone at $z$ to pass to the full interior stable cone
$\overline{\mathbf{C}}_*=\mathbb{R}^d\times\mathbf{C}_0$ in
$\mathbb{R}^{n+1}$ with $\operatorname{Sing}\mathbf{C}_0=\{0\}$
($m:=n-d\le 6$). Otherwise, in the interior case or when
$L\subset\partial\mathbb{R}^{n+1}_+$, splitting off the Euclidean factor
$L\cong\mathbb{R}^d$ gives $\mathbf{C}_*=\mathbb{R}^d\times\mathbf{C}_0$
with $\operatorname{Sing}\mathbf{C}_0=\{0\}$ in $\mathbb{R}^{m+1}$ or
$\mathbb{R}^{m+1}_+$ ($m:=n-d\le 6$). In every case, stability passes
directly to the transverse factor $\mathbf{C}_0$: for any
$\varphi\in C_c^{0,1}(\operatorname{reg}\mathbf{C}_0\setminus\{0\})$
(or on its unit normal double cover if one-sided) and radial spine cutoffs
$\psi_R\in C_c^\infty(B^d_{2R}(0))$ with $\psi_R\equiv 1$ on $B^d_R(0)$
and $|\nabla\psi_R|\le 2/R$, testing stability of the product cone with
$\Psi_R(y,w):=\psi_R(y)\varphi(w)$ (using
$|\nabla\Psi_R|^2=|\nabla\psi_R(y)|^2\varphi(w)^2+\psi_R(y)^2|\nabla_{\mathbf{C}_0}\varphi(w)|^2$
and $|A(y,w)|^2=|A_{\mathbf{C}_0}(w)|^2$), dividing by
$\int_{\mathbb{R}^d}\psi_R^2\,dy\asymp R^d$ (while
$\int_{\mathbb{R}^d}|\nabla\psi_R|^2\,dy=O(R^{d-2})=o(R^d)$), and
letting $R\to\infty$ yields $Q_{\mathbf{C}_0}(\varphi,\varphi)\ge 0$.
In the interior case $\mathbb{R}^{m+1}$ (including the normal-spine
reduction above), Simons' classification \cite{Sim68} immediately rules
out $m\le 6$. In the half-space case
$\mathbb{R}^{m+1}_+=\{x_{m+1}\ge 0\}$, $\mathbf{C}_0\setminus\{0\}$
cannot touch the flat hyperplane $\partial\mathbb{R}^{m+1}_+$
tangentially: if it did, smooth Hopf and connectedness of
$\partial\mathbb{R}^{m+1}_+\setminus\{0\}$ ($m=n-d\ge 2$ since
$\mathscr{S}_{n-1}\setminus\mathscr{S}_{n-2}=\emptyset$ forces
$d\le n-2$) would give $\mathbf{C}_0\ge m_0|\partial\mathbb{R}^{m+1}_+|$
for some integer $m_0\ge 1$ with no orthogonal boundary points on
$\partial\mathbb{R}^{m+1}_+\setminus\{0\}$ (as
$\operatorname{Sing}\mathbf{C}_0=\{0\}$); the nonnegative residual
stationary cone
$\mathbf{R}:=\mathbf{C}_0-m_0|\partial\mathbb{R}^{m+1}_+|$ would then
satisfy $\operatorname{spt}\|\mathbf{R}\|\cap\partial\mathbb{R}^{m+1}_+\subset\{0\}$.
If $\mathbf{R}\neq 0$, then $\operatorname{spt}\|\mathbf{R}\|\cap\{1/2\le|x|\le 2\}\Subset\{x_{m+1}>0\}$,
so multiplying the spherical gradient field
$X(x):=\eta(|x|)(e_{m+1}-|x|^{-2}x_{m+1}x)$ ($\eta\in C_c^\infty((1/2,2))$,
$\eta\ge 0$, $\eta\equiv 1$ on $[3/4,3/2]$) by a smooth cutoff in $x_{m+1}$
equal to $1$ on $\operatorname{spt}\|\mathbf{R}\|\cap\{1/2\le|x|\le 2\}$
and $0$ near $\{x_{m+1}=0\}$ gives an admissible compactly supported
interior test field for $\mathbf{R}$ with
$\operatorname{div}_{T_x\mathbf{R}}X=-(m-1)\eta(|x|)|x|^{-2}x_{m+1}\le 0$
everywhere on $\operatorname{spt}\|\mathbf{R}\|$ (since
$\hat x\in T_x\mathbf{R}$ by conicality) and strictly negative at
$\|\mathbf{R}\|$-a.e.\ $x\in\operatorname{spt}\|\mathbf{R}\|\cap\{3/4\le|x|\le 3/2\}$
(a set of positive $\|\mathbf{R}\|$-measure since $\mathbf{R}\neq 0$ is a
cone), contradicting $\delta\mathbf{R}=0$. Hence $\mathbf{R}=0$ and
$\mathbf{C}_0=m_0|\partial\mathbb{R}^{m+1}_+|$, contradicting
non-flatness of $\mathbf{C}_*$. Therefore $\mathbf{C}_0$ meets
$\partial\mathbb{R}^{m+1}_+$ purely orthogonally and its reflection
$\overline{\mathbf{C}}_0$ is a smooth non-flat minimal cone in
$\mathbb{R}^{m+1}\setminus\{0\}$; splitting any
$\phi\in C_c^{0,1}(\overline{\mathbf{C}}_0\setminus\{0\})$ into even and
odd parts under $\theta_0$ shows $\overline{\mathbf{C}}_0$ is stable
($Q(\phi_e,\phi_o)=0$, $Q(\phi_e,\phi_e)=2Q_{\mathbf{C}_0}(\phi_e,\phi_e)\ge 0$,
and $Q(\phi_o,\phi_o)=2Q_{\mathbf{C}_0}(\phi_o,\phi_o)\ge 0$),
contradicting Simons' classification \cite{Sim68} for $m\le 6$. Hence
$\dim_{\mathcal{H}}(\operatorname{Sing}V)\le n-7$.
\end{itemize}

We now complete parts~(1) and~(2) separately at flat tangent cones and
for $n=7$ discreteness.
\begin{itemize}
\item \textit{Proof of~(1) ($a_k\to 0$).} At any flat-cone point $x$,
every limit graph $u_j$ solves the identical minimal surface equation
($H_g=0$) with uniformly oblique free-boundary condition (in the
orthogonal case), so any two touching graphs coincide by the interior and
boundary strong maximum principles. Shrinking the ball shows
$x\in\operatorname{reg}V$ with geometric minimality~(W1) and smooth
$C^{2,\alpha}$ graphical convergence $\Sigma_k\to\operatorname{reg}V$.
The general argument above then gives
$\dim_{\mathcal{H}}(\operatorname{Sing}V)\le n-7$, while the
weakly-ordered CMC stability passage proved above (combining Step~0
capacity cutoffs $\chi_{k,m}$ across any sheet-collision points with
uniform graphical curvature bounds, trace bounds, and the unit
normal double cover on any one-sided component) passes full scalar
stability \eqref{exhaustion:stability} to $\operatorname{reg}V$. When $n=7$,
$\operatorname{Sing}V$ is discrete: if $x_m\in\operatorname{Sing}V$
accumulated at $x\in\operatorname{Sing}V$, blowing up $V$ at
$r_m:=\operatorname{dist}_g(x_m,x)\downarrow 0$ yields a stationary
tangent cone $\mathbf{C}$ (realized by a diagonal sequence
$\Sigma'_m=\Phi_{x,r_m}(\Sigma_{k_m})$ with $r_m a_{k_m}\to 0$) and a
point $y_\infty\in\partial B_1^+$ for $x\in\partial M$ (resp.\
$y_\infty\in\partial B_1$ when $x\in\operatorname{int}M$; limit of the
rescaled points $\tilde x_m$). If $y_\infty\in\operatorname{reg}\mathbf{C}$, then
although $\mathbf{C}$ may be curved near $y_\infty$, choosing a second
small scale $\delta>0$ makes $\mathbf{C}$ arbitrarily close to its flat
tangent plane/half-plane $Q|T_{y_\infty}\mathbf{C}|$ on
$B_{4\delta}(y_\infty)$ (strictly avoiding $0$). For each fixed
sufficiently large $m$, the rescaled hypersurfaces
$\Phi_{x,r_m}(\Sigma_k)$ ($k\to\infty$ at fixed $m$, converging to
$\Phi_{x,r_m\#}V$ with rescaled curvatures $r_m a_k\to 0$) satisfy the
strict vertical slab confinement (by local Hausdorff support convergence
near the flat limit $Q|T_{y_\infty}\mathbf{C}|$) and small tilt--height
excess on a buffered cylinder inside $B_{2\delta}(y_\infty)$ for all
sufficiently large $k$; hence Steps~3--4 sheeting (centered at $y_\infty$
at the fixed scale $\delta$) expresses $\Phi_{x,r_m\#}V$ on
$B_{\delta/2}(y_\infty)$ as a finite union
of ordered $C^{2,\alpha}$ minimal graphs whose distinct sheets are
pairwise disjoint by the interior and free-boundary Hopf maximum
principles. Thus $\tilde x_m\in B_{\delta/4}(y_\infty)$ lies on a single
smooth embedded minimal sheet (after shrinking a small ball around
$\tilde x_m$ to avoid the other disjoint sheets), forcing
$\tilde x_m\in\operatorname{reg}(\Phi_{x,r_m\#}V)$, contradiction. Hence
$\mathbb{R}_+ y_\infty\subset\operatorname{Sing}\mathbf{C}$, giving
$\dim_{\mathcal{H}}(\operatorname{Sing}\mathbf{C})\ge 1>0=n-7$, impossible.
\item \textit{Proof of~(2) ($a_k\to a>0$).} On each
$\Sigma_k=\partial T_k\cap M=\operatorname{spt}|D\mathbf{1}_{T_k}|\cap M$,
the phase $T_k$ switches across every smooth sheet $u_{k,j}$ over $B$, so
the outward normal alternates sign between consecutive sheets; hence
adjacent limit graphs $u_j\le u_{j+1}$ solve the upward-normal quasilinear
CMC equation
$\mathcal{H}_{\uparrow}(u):=a^{pq}(y,u,\nabla u)D^2_{pq}u+b(y,u,\nabla u)=\pm r_* a$
(where $a^{pq}$ is symmetric positive definite) with \emph{opposite} signs
$\pm r_* a\neq 0$. In particular, no two adjacent limit graphs can
coincide on any open set (else $+r_* a=-r_* a$). Suppose two consecutive
sheets $u_j\le u_{j+1}$ touch at a point $y_0\in P_{R/4}$ (interior or on
$\partial_0 P_{R/4}$). If the complement $T^c$ lies between $u_j$ and
$u_{j+1}$, then $T$ lies below $u_j$ (upward outward normal, so
$\mathcal{H}_{\uparrow}(u_j)=+r_* a$) and above $u_{j+1}$ (downward
outward normal, so $\mathcal{H}_{\uparrow}(u_{j+1})=-r_* a$). At $y_0$,
$w:=u_{j+1}-u_j\ge 0$ satisfies $w(y_0)=0$ and $\nabla w(y_0)=0$ (at
$y_0\in\partial_0 P_{R/4}$, both graphs meet $\partial M$ orthogonally at
the same point and remain ordered along $\partial M$, hence share the same
tangent hyperplane). Subtracting the two CMC equations at $y_0$ yields
\[
 a^{pq}\bigl(y_0,u_j(y_0),\nabla u_j(y_0)\bigr)D^2_{pq}w(y_0)
 =\mathcal{H}_{\uparrow}(u_{j+1})(y_0)-\mathcal{H}_{\uparrow}(u_j)(y_0)
 =-2r_* a<0.
\]
Yet a $C^2$ nonnegative function on a half-space vanishing to first order
at $y_0$ has positive semidefinite Hessian $D^2 w(y_0)\succeq 0$, forcing
$a^{pq}(y_0)D^2_{pq}w(y_0)\ge 0$, a contradiction. Thus \emph{no} adjacent
pair enclosing $T^c$ can touch. Consequently, at most two sheets can pass
through any point $(y_0,z_0)$ (three consecutive sheets would contain a
pair enclosing $T^c$), and if two sheets $u_j\le u_{j+1}$ touch at
$(y_0,z_0)$ they must enclose a pinched cusp of $T$ strictly separated from
all other sheets in a small ball $B_s(x_0)$, giving
$|T\cap B_s(x_0)|=O(s^{n+2})$. Passing \eqref{exhaustion:vol_density} to
the $L^1$ limit $T$ along $\Sigma_k\ni x_k\to x_0$ gives
$|T\cap B_s(x_0)|\ge c_K(s/2)^{n+1}$, a contradiction. Hence $u_1<\dots<u_Q$ are strictly separated on $P_{R/4}$, and shrinking
the ball isolates a single smooth multiplicity-one constant-$a$ sheet with
local $C^{2,\alpha}$ convergence $\Sigma_k\to\operatorname{reg}V$.

In the boundary-parallel case ($0\le u_1<\dots<u_Q$ over
$P_{R/4}\subset\partial M$), shrinking the ball isolates the single
multiplicity-one smooth sheet $u_1\ge 0$ through $x$. If $T$ lay in
$\{0<t<u_1(y)\}$, then $u_1(0)=0$ and $\nabla u_1(0)=0$ would give
$|T\cap B_s(x)|=O(s^{n+2})$, contradicting \eqref{exhaustion:vol_density}.
Thus $T$ lies above $u_1$, and $u_1$ solves the unconstrained geometric
constant-$a$ CMC equation on $P_{R/4}$. By Stampacchia's lemma,
$\nabla u_1=0$ and $\nabla^2 u_1=0$ a.e.\ on $\{u_1=0\}$, forcing
$H^{\mathrm{in}}_{\partial M}=\pm a$ a.e.\ on $\{u_1=0\}$; by hypothesis,
$\mathcal{H}^n(\{u_1=0\})=0$. Thus $\|V\|(\partial M)=0$ at every regular
boundary-parallel point, and trivially at every regular orthogonal point
(dimension $n-1$) and singular point (dimension $\le n-7$ by the general
argument above).

When $n=7$, discreteness of $\operatorname{Sing}V$ follows by the same
two-scale blow-up persistence argument as in~(1): if
$x_m\in\operatorname{Sing}V$ accumulated at $x\in\operatorname{Sing}V$,
rescaling at $r_m=\operatorname{dist}_g(x_m,x)\downarrow 0$ sends
$r_m a\to 0$ and produces a stationary tangent cone $\mathbf{C}$ with a
limit point $y_\infty\in\partial B_1^+$ for $x\in\partial M$ (resp.\
$y_\infty\in\partial B_1$ when $x\in\operatorname{int}M$) of the
rescaled singular points $\tilde x_m$. If $y_\infty\in\operatorname{reg}\mathbf{C}$, choose a
second small scale $\delta>0$ so that $\mathbf{C}$ is arbitrarily close
to $Q|T_{y_\infty}\mathbf{C}|$ on $B_{4\delta}(y_\infty)$. For each
large $m$, the rescaled hypersurfaces $\Phi_{x,r_m}(\Sigma_k)$
($k\to\infty$ at fixed $m$) satisfy the exact same scale-invariant lower
volume density bound \eqref{exhaustion:vol_density} with constant $c_K$,
strict vertical slab confinement (by local Hausdorff support
convergence), and small tilt--height excess on a buffered cylinder inside
$B_{2\delta}(y_\infty)$ for all large $k$; hence Steps~3--4 sheeting
centered at $y_\infty$ at the fixed scale $\delta$, together with the
preceding strict sheet separation for
constant nonzero curvature $r_m a>0$, expresses $\Phi_{x,r_m\#}V$ on
$B_{\delta/2}(y_\infty)$ as a union of strictly separated smooth
multiplicity-one CMC sheets, forcing $\tilde x_m\in B_{\delta/4}(y_\infty)$
to lie on a single smooth sheet (contradicting $x_m\in\operatorname{Sing}V$).
Hence $\mathbb{R}_+ y_\infty\subset\operatorname{Sing}\mathbf{C}$,
contradicting $\dim_{\mathcal{H}}(\operatorname{Sing}\mathbf{C})\le 0$.

Finally, passing $k\to\infty$ in
$\delta_g V_k(X)=-a_k\int_{T_k}\operatorname{div}_g X$ for all
interior vector fields $X\in C_c^1(M\setminus\partial M,TM)$ yields
$\delta_g V(X)=-a\int_T\operatorname{div}_g X$ on the open interior
$M\setminus\partial M$. Restricted to $M\setminus\partial M$,
\eqref{exhaustion:blps_fbvar} gives $\delta_g V\ll\|V\|$, while
$\|V\|(\operatorname{Sing}V\setminus\partial M)=0$ (as
$\dim_{\mathcal{H}}(\operatorname{Sing}V)\le n-7$) and $V$ is a
multiplicity-one smooth hypersurface of mean-curvature magnitude $a$ on
$\operatorname{reg}_i(V)\setminus\partial M$; hence the restricted
interior first-variation measure $\delta_g V\llcorner(M\setminus\partial M)$
has no singular part on $\operatorname{Sing}V\setminus\partial M$ and has
total variation $a\|V\|\llcorner(M\setminus\partial M)$. Equating its
total variation with that of the interior distributional gradient
$-a\int_T\operatorname{div}_g X$ gives
$a\|V\|\llcorner(M\setminus\partial M)=a|D\mathbf{1}_T|\llcorner(M\setminus\partial M)$,
whence $\|V\|\llcorner(M\setminus\partial M)=|D\mathbf{1}_T|\llcorner(M\setminus\partial M)$.
Extending both mass measures by zero across $\partial M$ (using
$\|V\|(\partial M)=0$ established above and $|D\mathbf{1}_T|(\partial M)=0$
for relative perimeter) yields $V=|\partial^* T|$. Strong scalar stability \eqref{exhaustion:stability}
passes to $\operatorname{reg}V$ by local smooth $C^{2,\alpha}$
single-sheet convergence. \qedhere
\end{itemize}
\end{proof}

\subsection{Initial minimizer, ordered ATW scheme, and limits}\label{exhaustion:subsec_atw}

We now construct the initial region $E_0$ and the one-sided
Almgren--Taylor--Wang exhaustion $\Omega_c$ in the good core
$(U,\partial_0 U,g)$, adapting \cite{ATW93} to the free-boundary setting
using the extended-manifold perimeter $\mathcal{P}_U$. Because
$\partial_0 U$ may be arbitrarily curved (and in particular concave, where
the signed distance to a free-boundary wall need not remain smooth or
maintain controlled Laplacian near $\partial_0 U$), we bypass
distance-Laplacian cutting arguments and rely instead on an exact
Fermi-coordinate inward calibration combined with Theorem~\ref{core:maxp}.

First recall the local regularity of free-boundary $\Lambda$-minimizers
\cite{Gru87,DPM15,Fed70,Sim83,Mag12}; the argument below is purely local
and holds on any relatively open subset $W$ of an arbitrary smooth
Riemannian manifold-with-boundary (independent of the standing finiteness
assumption and of Proposition~\ref{core:package}), written in the
notation $(U,\partial_0 U,g)$ for immediate use in the exhaustion
construction. If $E\subset U$ minimizes
$F\mapsto P(F;W)+\int_F\psi\,d\operatorname{vol}_g$ on a relatively open
subset $W\Subset U$ for a bounded Lipschitz function $\psi$, then in
local Fermi charts around any boundary interface point
$x\in\overline{\partial^* E\cap\operatorname{int}U}\cap W\cap\partial_0 U$,
$E$ is a $(\Lambda,r_0)$-minimizer (in the sense of
\cite[Definition~1.8]{DPM15}, on the flattened half-space $\{t>0\}$) of
the smooth uniformly elliptic Riemannian area integrand
$\Phi(y,\nu):=\sqrt{\det g(y)}\,\sqrt{\nu^T g(y)^{-1}\nu}$ with zero
wetting energy $\sigma\equiv 0$ (whose anisotropic Young's law
$\nabla_\nu\Phi(y,\nu)\cdot e_{n+1}=0$ in Fermi coordinates $g=dt^2+h_t$
reduces to $\nu_{n+1}=0$, i.e.\ $g$-orthogonality along $\partial_0 U$),
integrand Lipschitz bound
$\ell:=\sup_{y,\nu\in S^n}\bigl(|\nabla_y\Phi(y,\nu)|+|\nabla_y\nabla_\nu\Phi(y,\nu)|\bigr)\le C_g$
(satisfying \cite[Definition~1.1, (1.8)]{DPM15}), and exact
symmetric-difference volume-error bound $\Lambda|E\triangle F|$
(\cite[Definition~1.8, (1.12)]{DPM15}, with $\Lambda=C_g\|\psi\|_\infty$,
yielding $\omega_{n+1}\Lambda r^{n+1}$ on balls of radius $r$). Define the scale-$r$ tilt excess at a
boundary interface center
$x\in\overline{\partial^* E\cap\operatorname{int}U}\cap W\cap\partial_0 U$
by
\[
 \mathbf{e}(E,x,r)
 :=\inf_{\nu_0\in S^{n-1}\cap T_x\partial_0 U}
   r^{-n}\int_{\partial^* E\cap B_r^+(x)}\frac{1}{2}|\nu_E-\nu_0|^2\,d\mathcal{H}^n
\]
(taking admissible unit directions $\nu_0\in T_x\partial_0 U$ orthogonal
to $e_{n+1}$ in the Fermi chart, which dominates the spherical excess
$\operatorname{exc}^H(E,x,r)$ of \cite[Theorem~3.1]{DPM15}, and
$\inf_{\nu_0\in S^n}$ over $B_r(x)$ at interior centers
$x\in\overline{\partial^* E}\cap W\cap\operatorname{int}U$).
By the curved-metric $\varepsilon$-regularity theory of \cite{DPM15} for
variable regular elliptic integrands (extending \cite[Theorem~4.8]{Gru87}
to smooth curved boundaries and bounded potentials $\psi$ with
$\sigma\equiv 0$): on every compact subregion $K\Subset W$, choosing
boundary normal Fermi charts (at $x\in K\cap\partial_0 U$) and Riemannian
normal charts (at $x\in K\cap\operatorname{int}U$) small enough that
$\frac{1}{2}g_{\mathrm{Euc}}\le g\le 2g_{\mathrm{Euc}}$ normalizes the
integrand ellipticity constant $\lambda=\lambda_0(n)$ to a purely
dimensional bound, yielding uniform thresholds $\varepsilon_0,r_0>0$
(depending on the $C^2$ chart geometry on $K$, $\ell$, and $\Lambda$) and
a purely dimensional shrinking factor $c_0=c_0(n):=1/256$
(local to this regularity argument, independent of the curvature
parameter of Theorem~\ref{exhaustion:package}) such that
whenever $x\in\overline{\partial^* E\cap\operatorname{int}U}\cap K$ lies
on the relative perimeter support, $0<r<r_0$, and
$\mathbf{e}(E,x,r)+(\Lambda+\ell)r<\varepsilon_0$:
\begin{itemize}
\item if $x\in\partial_0 U$ and the enlarged Fermi chart half-ball
$B_{2r}^+(x)\Subset W$ lies inside $W$, relabel the Fermi normal
coordinate $t$ as the first coordinate $z_1$ (so $\partial_t=e_1$ and
$H=\{z_1>0\}$, matching the convention of \cite{DPM15}) and rotate
within $\partial_0 U=\{z_1=0\}$ so a minimizing tangential direction
$\nu_0\in S^{n-1}\cap T_x\partial_0 U$ for $\mathbf{e}(E,x,r)$ equals
the last axis $e_{n+1}$. Setting $R:=r/128$ gives $64R=r/2<r_0$,
$C_{128R}\cap H\subset B_{2r}^+(x)\Subset W$ (since
$\sqrt{2}\,r<2r$), and $C_{64R}\cap H\subset B_r^+(x)$ (since
$\frac{\sqrt{2}}{2}r<r$), so
$\operatorname{exc}^H_{e_{n+1}}(E,x,64R)\le 2^n\mathbf{e}(E,x,r)$;
moreover, by the Fermi block structure $g=dt^2+h_t$ the frozen Young
term vanishes identically, $\nabla_\nu\Phi(0,e_{n+1})\cdot e_1=0$.
Shrinking $\varepsilon_0$ so that
$2^n\varepsilon_0<\varepsilon_{\mathrm{reg}}(n+1,\lambda_0(n))$,
\cite[Lemma~3.4, (3.6)--(3.7)]{DPM15} yields a $C^{1,1/2}$ graph over
$\overline{D_R\cap H}$ giving $\partial E\cap C_R^+$ meeting
$\partial_0 U$ orthogonally; restricting to
$B_{c_0 r}^+(x)=B_{r/256}^+(x)\subset C_R^+$ shows that the open
density-one representative has boundary
$\partial E\cap B_{c_0 r}(x)=\operatorname{spt}|D\mathbf{1}_E|\cap B_{c_0 r}(x)$
equal to a single $C^{1,1/2}$-embedded hypersurface with boundary meeting
$\partial_0 U$ orthogonally, with phase switching across the sheet;
\item if $x\in\operatorname{int}U$ and the enlarged interior normal ball
$B_{2r}(x)\Subset W\cap\operatorname{int}U$ stays strictly away from
$\partial_0 U$, rotate normal coordinates at $x$ so a minimizing
direction $\nu_0\in S^n$ for $\mathbf{e}(E,x,r)$ equals $e_{n+1}$, set
$\tilde r:=r/128$, and rescale to $\widetilde{E}:=\tilde r^{-1}(E-x)$
with integrand $\widetilde{\Phi}(z,\nu):=\Phi(x+\tilde r z,\nu)\in\mathcal{E}(C_{128},\lambda_0(n),\tilde\ell)$,
$\tilde\ell:=\tilde r\ell$, $\widetilde{\Lambda}:=\tilde r\Lambda$, and
$\tilde r_0:=r_0/\tilde r>128$ (since $C_{128}\subset B_{256}(0)=\tilde r^{-1}(B_{2r}(x)-x)$).
Choose the auxiliary half-space $H:=\{z_1>-256\}$, so $C_{128}\Subset H$
and $\operatorname{dist}(y,\partial H)>240$ for every
$y\in\partial\widetilde{E}\cap C_{16}$. Since
$C_{y,32}\subset B_{128}(0)=\tilde r^{-1}(B_r(x)-x)$, every
$y\in\partial\widetilde{E}\cap C_{16}$ obeys
$\operatorname{exc}^H_{e_{n+1}}(\widetilde{E},y,32)\le 4^n\mathbf{e}(E,x,r)$
and hence
$\varepsilon(y):=\operatorname{exc}^H_{e_{n+1}}(\widetilde{E},y,32)+(\widetilde{\Lambda}+\tilde\ell)\le 4^n\varepsilon_0$.
At each $y\in\partial\widetilde{E}\cap C_{16}$, run the adapted interior
tilt iteration of \cite[Lemma~4.6, (4.91) and rescaled unit-scale step~(4.96), p.~52]{DPM15} following
\cite[\S 4.5, Step~one, (4.139)--(4.157)]{DPM15} (always selecting the
interior alternative \cite[(4.91)]{DPM15}, rather than substituting into
the boundary-distance scale \cite[(4.158)]{DPM15}), working throughout
with the \emph{directional cylindrical excess}
$E_k:=\operatorname{exc}^H_{e_{n+1}}(L_k(\widetilde{E}),y,8R_k)$
(denoted $\operatorname{exc}^H_n$ in \cite[Lemma~4.6]{DPM15} with last
axis $e_{n+1}$): initialize with
$L_0=\mathrm{Id}$, $\lambda_0=\lambda_0(n)$, $\ell_0=\tilde\ell$,
$\tilde r_{0,0}=\tilde r_0>128$, and initial tilt radius $R_0:=4$ (i.e.\
$4\tilde r$ in unrescaled units, so $8R_0=32$, $16R_0=64$, and
$C_{y,16R_0}=C_{y,64}\subset B_{128}(0)\subset C_{128}\Subset H$ fits
even after the center shift $y\in C_{16}$). Writing
$C_4:=\max\{1,C_4(n+1,2\lambda_0(n))\}$ for the constant of
\cite[Lemma~4.6]{DPM15}, choose purely dimensional parameters
$\beta_*\in(0,\min\{\frac{1}{512},\frac{1}{128 C_4}\})$,
$\beta:=8\beta_*\in(0,1/64)$, $K_2:=\max\{1,128 C_4\}$, and
$K_1:=3C_4\sqrt{K_2+8}/\sqrt{\beta_*}$, and choose $\varepsilon_0$ small
enough that $(K_2+8)4^n\varepsilon_0<\varepsilon_{\mathrm{tilt}}(n+1,2\lambda_0(n),8\beta_*)$,
that $C(n)\varepsilon_0$ lies below both the Lipschitz-approximation
threshold $\varepsilon_{\mathrm{lip}}$ of \cite[Lemma~4.3]{DPM15} and
the Campanato threshold $\delta_1$ of \cite[\S 4.5, Step~four]{DPM15},
and that geometric summation of $K_1\sqrt{\beta_*^{k+1}4^n\varepsilon_0}$ keeps
$\lambda_k\le 2\lambda_0(n)$, $\ell_k\le 2\tilde\ell$,
$\tilde r_{0,k}\ge\tilde r_0/2>64$, $\|\nabla L_k\|\le 3$, and all
cylinder inclusions valid. Iterating $R_k:=4\beta_*^k$ ($k\ge 0$, so
$R_{k+1}=\beta R_k/8$ and $16R_{k+1}=2\beta R_k$), we have
$E_0\le\varepsilon(y)\le K_2\varepsilon(y)$ at $k=0$, and if
$E_k\le K_2\beta_*^k\varepsilon(y)$ then
$E_k+(\widetilde{\Lambda}+\ell_k)R_k\le(K_2+8)\beta_*^k\varepsilon(y)<\varepsilon_{\mathrm{tilt}}$,
$8R_k\le 32<\tilde r_{0,k}$, and $\operatorname{dist}(y,\partial H)>240>R_k$,
so \cite[Lemma~4.6, (4.91) and unit-scale step~(4.96)]{DPM15} at scale $R_k$ yields an
affine map $\widetilde{L}$ fixing $y$ and $H$ such that
$L_{k+1}:=\widetilde{L}\circ L_k$ satisfies
$\widetilde{\Phi}^{L_{k+1}}\in\mathcal{E}(C_{y,16R_{k+1}},\lambda_{k+1},\ell_{k+1})$,
\begin{align*}
 E_{k+1}
 &=\operatorname{exc}^H_{e_{n+1}}\bigl(L_{k+1}(\widetilde{E}),y,8R_{k+1}\bigr)
  \le C_4\bigl[\beta^2 E_k+\beta(\widetilde{\Lambda}+\ell_k)R_k\bigr] \\
 &\le C_4(64\beta_* K_2+64)\beta_*^{k+1}\varepsilon(y)
  \le K_2\beta_*^{k+1}\varepsilon(y),
\end{align*}
and $\|\nabla L_{k+1}-\nabla L_k\|\le\|\nabla L_k\|\,\|\nabla\widetilde{L}-\mathrm{Id}\|\le K_1\sqrt{\beta_*^{k+1}\varepsilon(y)}$.
Passing to the limit $L_y:=\lim_{k\to\infty}L_k$ (via
$L_y=(L_y\circ L_k^{-1})\circ L_k$ as in \cite[(4.176)--(4.177)]{DPM15})
gives $\|\nabla L_y-\mathrm{Id}\|^2\le C(n)\varepsilon_0$ and uniform
linear directional excess decay
$\operatorname{exc}^H_{e_{n+1}}(L_y(\widetilde{E}),y,\rho)\le C(n)\varepsilon_0\rho$
for all $\rho\in(0,16]$. Lipschitz approximation and Campanato's
criterion (\cite[\S 4.5, Step~four, (4.178)--(4.180)]{DPM15}) therefore
show that in the unrescaled cylinder $C_{x,\tilde r}$,
$\partial E\cap C_{x,\tilde r}=\operatorname{spt}|D\mathbf{1}_E|\cap C_{x,\tilde r}$
is a single $C^{1,1/2}$-embedded graph over the full disk $D_{x,\tilde r}$
with phase switching across the sheet; in particular, its restriction
$\partial E\cap B_{c_0 r}(x)=(\partial E\cap C_{x,\tilde r})\cap B_{c_0 r}(x)$
(since $B_{c_0 r}(x)=B_{r/256}(x)\subset C_{x,\tilde r}$)
is a single $C^{1,1/2}$-embedded hypersurface in $B_{c_0 r}(x)$.
\end{itemize}
(Note that \cite{DPM15} alone supplies only a weaker singular-set bound
in the general anisotropic capillary setting; here the sharp isotropic
bound $\dim_{\mathcal{H}}\le n-7$ in curved metrics follows directly from
fixed-center tangent cones, blow-up regularity persistence, and
reflection:)

Fix any center $x\in\overline{\partial^* E\cap\operatorname{int}U}\cap W$
and consider blow-ups $E_k:=r_k^{-1}(E-x)$ ($r_k\downarrow 0$) at the
\emph{fixed} center $x$, using fixed Fermi coordinates centered at $x$ if
$x\in\partial_0 U$ (or fixed normal coordinates at $x$ if
$x\in\operatorname{int}U$). The rescaled metrics
$g_k(y):=g(x+r_k y)\to g_{\mathrm{Euc}}$ in $C^\infty_{\mathrm{loc}}$,
the rescaled boundary is the fixed flat wall $\{t=0\}$ in Fermi
coordinates, and the rescaled integrands
$\Phi_k(y,\nu):=\sqrt{\det g_k(y)}\,\sqrt{\nu^T g_k(y)^{-1}\nu}$ retain
uniform ellipticity with vanishing Lipschitz constant
$\ell_k=r_k\ell\to 0$ and volume-error constant $\Lambda_k=r_k\Lambda\to 0$.
By uniform local perimeter bounds and $\mathrm{BV}$ compactness, a
subsequence converges in $L^1_{\mathrm{loc}}$ to a \emph{locally}
finite-perimeter set $C\subset T_x^+ M$ (resp.\ $T_x M$). To obtain weak Radon-measure
convergence of the perimeter measures
$|D\mathbf{1}_{E_k}|\rightharpoonup|D\mathbf{1}_C|$ up to the flattened
free face $\{t=0\}$ (with strict local $\mathrm{BV}$ convergence on every
good half-ball) and minimality of $C$, observe
that lower semicontinuity under $g_k\to g_{\mathrm{Euc}}$ gives
$\liminf_{k\to\infty}P_{g_k}(E_k;B_r^+)\ge P_{\mathrm{Euc}}(C;B_r^+)$
for every $r>0$; conversely, for any $r>0$ with
$|D\mathbf{1}_C|(\partial^+ B_r^+)=0$
($\partial^+ B_r^+:=\partial B_r(0)\cap\{t>0\}$) and any $\eta\in(0,1)$,
coarea on the thin half-shell $B_{r+\eta}^+\setminus B_r^+$ selects
generic radii $\rho_k\in(r,r+\eta)$ carrying zero perimeter of $E_k,C$
with $\mathcal{H}^n((E_k\triangle C)\cap\partial^+ B_{\rho_k}^+)\le\eta^{-1}|(E_k\triangle C)\cap(B_{r+\eta}^+\setminus B_r^+)|\to 0$.
Testing $(\Lambda_k,r_0/r_k)$-minimality of $E_k$ against the glued
competitor $F_k:=(C\cap B_{\rho_k}^+)\cup(E_k\setminus B_{\rho_k}^+)$
(which differs compactly from $E_k$ inside $\overline{B_{r+\eta}^+}$ and
adds zero relative perimeter on $\{t=0\}$) gives
\[
 P_{g_k}(E_k;B_{\rho_k}^+)
 \le P_{g_k}(C;B_{\rho_k}^+)
    +\mathcal{H}^n_{g_k}\bigl((E_k\triangle C)\cap\partial^+ B_{\rho_k}^+\bigr)
    +\Lambda_k\omega_{n+1}(r+\eta)^{n+1}.
\]
Letting $k\to\infty$ and then $\eta\downarrow 0$ yields
$\limsup_{k\to\infty}P_{g_k}(E_k;B_r^+)\le P_{\mathrm{Euc}}(C;\overline{B_r^+})=P_{\mathrm{Euc}}(C;B_r^+)$
(with the identical gluing on good balls around any interior or boundary
point, and against any compact perturbation of $C$), proving both that
$C$ is a global free-boundary perimeter minimizer in $T_x^+ M$ (resp.\
perimeter minimizer in $T_x M$) and that
$|D\mathbf{1}_{E_k}|\rightharpoonup|D\mathbf{1}_C|$ weakly as Radon
measures up to $\{t=0\}$ (with strict local $\mathrm{BV}$ convergence on
every good half-ball). At a boundary center $x\in\partial_0 U$,
extending $g$ evenly across $\{t=0\}$ in the fixed Fermi chart as the
Lipschitz metric $\bar g(y,t):=g(y,|t|)$ and reflecting $E$ to
$\overline{E}:=E\cup\theta_0(E)$ (whose traces on $\{t=0\}$ agree from
both sides, so $|D\mathbf{1}_{\overline{E}}|(\{t=0\})=0$), splitting any
compact competitor $F$ in $B_r(0)$ into $F^+:=F\cap\{t>0\}$ and
$F^-:=\theta_0(F\cap\{t<0\})$ yields
$P_{\bar g}(\overline{E};B_r)=2P_g(E;B_r^+)\le P_g(F^+;B_r^+)+P_g(F^-;B_r^+)+\Lambda|\overline{E}\triangle F|\le P_{\bar g}(F;B_r)+\Lambda\omega_{n+1}r^{n+1}$.
Set $P(r):=P_{\mathrm{Euc}}(\overline{E};B_r(0))$ and
$Y(r):=r^{-n}P(r)$. By the uniform lower perimeter density bound
\cite[Lemma~2.8, (2.50)]{DPM15} at the interface center
$x\in\overline{\partial^* E\cap\operatorname{int}U}\cap W\cap\partial_0 U$,
we have $Y(r)=2r^{-n}P_{\mathrm{Euc}}(E;B_r^+(0))\ge 2c_1>0$ for all
$0<r<r_x$. For a.e.\ $r\in(0,r_x)$ (with
$|D\mathbf{1}_{\overline{E}}|(\partial B_r(0))=0$), let $F_r$ be the
radial cone over $\overline{E}\cap\partial B_r(0)$ (whose Euclidean
perimeter satisfies
$P_{\mathrm{Euc}}(F_r;B_r(0))=\frac{r}{n}\mathcal{H}^{n-1}(\partial^*\overline{E}\cap\partial B_r(0))\le\frac{r}{n}P'(r)$
by coarea) and test minimality on a slightly larger ball $B_{r+\delta}(0)$
against the compactly supported glued competitor
$F_{r,\delta}:=(F_r\cap B_r(0))\cup(\overline{E}\setminus B_r(0))$
(whose inner and outer traces agree on $\partial B_r(0)$, so the outer
shell $B_{r+\delta}(0)\setminus B_r(0)$ cancels identically, then let
$\delta\downarrow 0$). Using
$(1-C_0 r)P_{\mathrm{Euc}}\le P_{\bar g}\le(1+C_0 r)P_{\mathrm{Euc}}$ on
$B_r(0)$ yields
$(1-C_0 r)P(r)\le(1+C_0 r)\frac{r}{n}P'(r)+\Lambda\omega_{n+1}r^{n+1}$,
whence
$Y'(r)=r^{-n}P'(r)-nr^{-n-1}P(r)\ge -C_1 Y(r)-C_2\Lambda\ge-(C_1+C_2\Lambda/c_1)Y(r)=-C'Y(r)$
for a.e.\ $r\in(0,r_x)$ (absorbing $C_2\Lambda$ via $Y(r)\ge c_1$;
equivalently $r\mapsto e^{C_1 r}(Y(r)+C_2\Lambda/C_1)$ is nondecreasing).
Because $P(r)$ is nondecreasing, its distributional derivative
$dP=P'(r)\,dr+dP_{\mathrm{sing}}$ has nonnegative singular part
$dP_{\mathrm{sing}}\ge 0$, so
$d(e^{C'r}Y)=e^{C'r}(Y'+C'Y)\,dr+e^{C'r}r^{-n}dP_{\mathrm{sing}}\ge 0$
distributionally; thus $r\mapsto e^{C'r}r^{-n}P_{\mathrm{Euc}}(\overline{E};B_r(0))$ is
nondecreasing on $(0,r_x)$ (cf.\ \cite{Gru87}, \cite[Chapter~28]{Mag12}).
By the same half-space split for any compact competitor
$F\triangle\overline{C}\Subset B_R(0)$,
$P(\overline{C};B_R)=P(C;B_R^+)+P(\theta_0(C);B_R^-)\le P(F;B_R^+)+P(F;B_R^-)\le P(F;B_R)$,
so $\overline{C}:=C\cup\theta_0(C)$ is a global perimeter minimizer in
$T_x M$; since its perimeter ratio
$r^{-n}P_{\mathrm{Euc}}(\overline{C};B_r(0))$ is constant in $r>0$,
standard monotonicity rigidity for global perimeter minimizers implies
that $\overline{C}$ is a global perimeter-minimizing \emph{cone}
centered at $0$ in $T_x M$, and hence its half
$C=\overline{C}\cap T_x^+ M$ is a free-boundary perimeter-minimizing
\emph{cone} centered at $0$ in the half-space $T_x^+ M$
(and at an interior center $x\in\operatorname{int}U$, the identical
radial-cone calculation with interior lower perimeter density
\cite[Lemma~2.8, (2.50)]{DPM15} in an auxiliary distant half-space $H'$
strictly containing the blow-up ball, cf.\ \cite[Theorem~21.11]{Mag12},
directly yields fixed-center almost monotonicity and makes $C$ a global
perimeter-minimizing cone in $T_x M$).

Next, regularity persists under fixed-center blow-ups $E_k\to C$: let
$z\in\partial C$ be a regular point of $C$, so the excess
$\mathbf{e}(C,z,\rho)$ \emph{tends to zero} as $\rho\downarrow 0$. If $z$
is an interior point of $T_x^+ M$ (or lies in $T_x M$), choose a good
radius $\rho>0$ with $B_{2\rho}(z)\Subset\operatorname{int}(T_x^+ M)$,
$|D\mathbf{1}_C|(\partial B_\rho(z))=0$, and
$\mathbf{e}(C,z,\rho)<\varepsilon_0/4^{n+2}$; by $L^1_{\mathrm{loc}}$ and
perimeter convergence together with $\Lambda_k,\ell_k\to 0$, for all
sufficiently large $k$ every interface point
$w_k\in\operatorname{spt}|D\mathbf{1}_{E_k}|\cap B_{c_0\rho/4}(z)$ has
$B_{\rho}(w_k)\subset B_{2\rho}(z)\Subset\operatorname{int}(T_x^+ M)\cap r_k^{-1}(W-x)$
and satisfies
$\mathbf{e}(E_k,w_k,\rho/2)+(\Lambda_k+\ell_k)(\rho/2)<\varepsilon_0$,
so the interior variable-integrand $\varepsilon$-regularity criterion
above (\cite[Lemma~4.6, \S 4.5]{DPM15}) at $(w_k,\rho/2)$ forces
$\operatorname{Sing}(\partial E_k)\cap B_{c_0\rho/4}(z)=\emptyset$. If
$z\in\partial C\cap\{t=0\}$ is a boundary regular point of $C$ (where
$\partial C$ meets $\{t=0\}$ orthogonally and transversely), choose a
good radius $\rho>0$ so small that
$\mathbf{e}(C,z,\rho)<\varepsilon_0/4^{n+2}$ and
$|D\mathbf{1}_C|(\partial^+ B_\rho^+(z))=0$ (giving strict $\mathrm{BV}$
convergence $E_k\to C$ on $B_\rho^+(z)$); on the connected boundary disk
$D_{c_0\rho/4}(z)\subset\{t=0\}$, the boundary trace
$\operatorname{Tr}_{\{t=0\}}(\mathbf{1}_C)$ takes both values $0$ and $1$
on subsets of positive $\mathcal{H}^n$-measure. By continuity of the
$\mathrm{BV}$ boundary trace under strict $\mathrm{BV}$ convergence on
$B_\rho^+(z)$, for all sufficiently large $k$ the trace
$\operatorname{Tr}_{\{t=0\}}(\mathbf{1}_{E_k})$ likewise takes both
values $0$ and $1$ on subsets of positive $\mathcal{H}^n$-measure in the
connected disk $D_{c_0\rho/4}(z)$, forcing the existence of a boundary
interface center
$w_k\in\overline{\partial^* E_k\cap\{t>0\}}\cap D_{c_0\rho/4}(z)$ (else
$E_k$ would have constant trace on $D_{c_0\rho/4}(z)$). Since $B_{\rho/2}^+(w_k)\subset B_\rho^+(z)$, the enlarged chart
half-ball $B_\rho^+(w_k)\Subset r_k^{-1}(W-x)$ lies inside the rescaled
Fermi chart for all sufficiently large $k$, and $\Lambda_k,\ell_k\to 0$,
recentering at $w_k$ at radius $\rho/2$ yields
$\mathbf{e}(E_k,w_k,\rho/2)+(\Lambda_k+\ell_k)(\rho/2)<\varepsilon_0$ for
all sufficiently large $k$; applying the boundary criterion above
(\cite[Lemma~3.4, (3.6)--(3.7)]{DPM15}) at $(w_k,\rho/2)$ then gives
$C^{1,1/2}$-regularity of $\partial E_k$ on
$B_{c_0\rho/2}(w_k)\supset B_{c_0\rho/4}(z)$ (with $c_0=1/256$),
so $\operatorname{Sing}(\partial E_k)\cap B_{c_0\rho/4}(z)=\emptyset$.
To verify that every limit $z$ of singular points
$z_k\in\operatorname{Sing}(\partial E_k)$ lies in $\partial C$, we
distinguish the two blow-up geometries. When the original blow-up center
$x$ lies on $\partial_0 U$ (so the blow-up takes place in the fixed
flattened half-space $H:=T_x^+ M=\{t>0\}$), on any fixed ball $B_R(0)$
inside the rescaled chart domain we apply the half-space uniform lower
perimeter-density bound \cite[Lemma~2.8, (2.50), p.~17]{DPM15} --- which
holds at \emph{every} point of
$B_R(0)\cap\overline{H\cap\operatorname{spt}|D\mathbf{1}_{E_k}|}$,
explicitly covering the transition case of interior singular points
$z_k\in\operatorname{int}H$ drifting to a boundary limit $z\in\partial H$
where a purely interior ball radius would shrink to zero --- together with
the half-space support-persistence theorem
\cite[Theorem~2.9, (2.61), pp.~19--20]{DPM15} uniformly to all $z_k$,
yielding $z\in\partial C$ (while whenever $z$ stays at a positive
distance from $\partial H$, the purely interior version likewise
applies). When $x\in\operatorname{int}U$ is an interior blow-up center,
placing any fixed convergence ball $B_R(0)\Subset T_x M$ strictly inside
an auxiliary distant half-space $H'$ (as introduced above) supplies the
literal hypotheses of \cite[Lemma~2.8, (2.50) and Theorem~2.9, (2.61)]{DPM15},
again forcing $z\in\partial C$. Hence in every case $z\in\partial C$,
and by the regularity persistence proved above
$z\in\operatorname{Sing}(\partial C)$.
We deduce $\dim_{\mathcal{H}}(\operatorname{Sing}(\partial E\cap W))\le n-7$
by Federer dimension reduction \cite{Fed70,Sim83,Mag12}: suppose
$\mathcal{H}^{s'}(\operatorname{Sing}(\partial E\cap W))>0$ for some
$s'>n-7$, and set $s:=n-7+\alpha$ with
$\alpha:=\frac{1}{2}\min(1,s'-(n-7))\in(0,1)$, so
$\mathcal{H}^s(\operatorname{Sing}(\partial E\cap W))>0$ and hence
$\mathcal{H}^s_\infty(\operatorname{Sing}(\partial E\cap W))>0$. By the
Hausdorff-content upper-density bound recorded in Step~5 of
Theorem~\ref{exhaustion:blps_c} (cf.\ \cite[\S 3]{Sim83}) there exists
$x\in\operatorname{Sing}(\partial E\cap W)$ with positive upper $s$-density
$\limsup_{r\downarrow 0}r^{-s}\mathcal{H}^s_\infty(\operatorname{Sing}(\partial E\cap W)\cap B_r(x))\ge c(s)>0$
(for $c(s):=2^{-s}\omega_s>0$).
Blowing up at the fixed center $x$ along scales $r_k\downarrow 0$
satisfying
$r_k^{-s}\mathcal{H}^s_\infty(\operatorname{Sing}(\partial E\cap W)\cap B_{r_k}(x))\ge c(s)/2$
yields a Euclidean perimeter-minimizing cone
$C^{(0)}\subset\mathbb{R}^{n+1}$ (taking $C^{(0)}:=\overline{C}=C\cup\theta_0(C)$
if $x\in\partial_0 U$, and $C^{(0)}:=C$ if $x\in\operatorname{int}U$);
upper semicontinuity of $\mathcal{H}^s_\infty$ on compact sets together
with singular-set persistence ($\lim z_k\in\operatorname{Sing}(\partial C)$)
transfers positive content to the cone,
$\mathcal{H}^s_\infty(\operatorname{Sing}(\partial C^{(0)})\cap\overline{B}_1^{n+1})\ge c(s)/2>0$.
Inductively, for each $k=0,1,\dots,n-8$ (so $s-k=(n-7-k)+\alpha>1$),
since $s-k>0$ gives $\mathcal{H}^{s-k}_\infty(\{0\})=0$,
the same Hausdorff-content upper-density bound yields a nonzero singular point
$z_k\in\operatorname{Sing}(\partial C^{(k)})\setminus\{0\}$ with upper
$(s-k)$-density $\ge c(s-k)>0$ for $\operatorname{Sing}(\partial C^{(k)})$.
Blowing up $C^{(k)}$ at $z_k$ along scales realizing content density
$\ge c(s-k)/2$ produces a Euclidean perimeter-minimizing
cone invariant under translations along $\mathbb{R}z_k$, hence after an
orthogonal rotation $\mathbb{R}\times C^{(k+1)}$ where
$C^{(k+1)}\subset\mathbb{R}^{n-k}$ is a Euclidean perimeter-minimizing
cone with
$\operatorname{Sing}(\partial(\mathbb{R}\times C^{(k+1)}))=\mathbb{R}\times\operatorname{Sing}(\partial C^{(k+1)})$
and
$\mathcal{H}^{s-k}_\infty((\mathbb{R}\times\operatorname{Sing}(\partial C^{(k+1)}))\cap\overline{B}_1^{n+1-k})\ge c(s-k)/2>0$.
For any countable cover of
$\operatorname{Sing}(\partial C^{(k+1)})\cap\overline{B}_1^{n-k}$ by
balls $B_{\rho_j}^{n-k}(w_j)$ of radii $\rho_j\le 1$, covering each
product $[-1,1]\times B_{\rho_j}^{n-k}(w_j)$ by at most
$\lceil 2/\rho_j\rceil\le 3/\rho_j$ balls of radius $\sqrt{2}\rho_j$ in
$\mathbb{R}^{n+1-k}$ yields
\[
 0<\mathcal{H}^{s-k}_\infty\bigl((\mathbb{R}\times\operatorname{Sing}(\partial C^{(k+1)}))\cap\overline{B}_1^{n+1-k}\bigr)
 \le C(n)\sum_j \rho_j^{-1}(\sqrt{2}\rho_j)^{s-k}
 = C'(n)\sum_j \rho_j^{s-(k+1)},
\]
so taking the infimum over covers forces
$\mathcal{H}^{s-(k+1)}_\infty(\operatorname{Sing}(\partial C^{(k+1)})\cap\overline{B}_1^{n-k})>0$
with $s-(k+1)>0$. After $n-7$ splittings we obtain a Euclidean
perimeter-minimizing cone $C^{(n-7)}\subset\mathbb{R}^8$ satisfying
$\mathcal{H}^\alpha_\infty(\operatorname{Sing}(\partial C^{(n-7)})\cap\overline{B}_1^8)>0$
($\alpha>0$). At this terminal step, $\alpha>0$ guarantees the existence
of a nonzero singular point
$z_{n-7}\in\operatorname{Sing}(\partial C^{(n-7)})\setminus\{0\}$;
blowing up $C^{(n-7)}$ at $z_{n-7}$ splits off a line
$\mathbb{R}\times C^{(n-6)}$ where $C^{(n-6)}\subset\mathbb{R}^7$ is a
singular (non-flat) Euclidean perimeter-minimizing cone (since
$0\in\operatorname{Sing}(\partial(\mathbb{R}\times C^{(n-6)}))$ by
singular-set persistence at $z_{n-7}$). Iteratively blowing up at any
nonzero singular point drops the ambient dimension by $1$ while
preserving singularity at the origin, so taking the smallest ambient
dimension $m\le 7$ admitting a non-flat Euclidean perimeter-minimizing
cone $C_{\min}\subset\mathbb{R}^m$ yields $m\ge 3$ (every minimizing cone
in $\mathbb{R}^2$ is a half-plane) with
$\operatorname{Sing}(\partial C_{\min})=\{0\}$, i.e.\ $C_{\min}$ has a
smooth minimal link in $S^{m-1}$, contradicting Simons' theorem
\cite{Sim68}.
Moreover, when $n=7$, $\operatorname{Sing}(\partial E\cap W)$ is
discrete: if distinct singular points
$x_k\in\operatorname{Sing}(\partial E\cap W)\setminus\{x\}$ accumulated
at $x\in\operatorname{Sing}(\partial E\cap W)$, taking fixed-center
blow-ups $E_k=r_k^{-1}(E-x)$ at scales $r_k:=\operatorname{dist}_g(x_k,x)\downarrow 0$
produces a limiting cone $C$ whose reflection $\overline{C}\subset\mathbb{R}^8$
is smooth on $\mathbb{R}^8\setminus\{0\}$ by the just-established
dimension reduction ($\dim_{\mathcal{H}}(\operatorname{Sing}(\overline{C}))\le 0$)
combined with homogeneity (any singularity $z\neq 0$ would generate a
singular ray $\mathbb{R}_+ z$ of dimension $1$, or equivalently split a
line $\mathbb{R}\times C_0$ with a minimizing cone $C_0\subset\mathbb{R}^7$,
contradicting \cite{Sim68}), while a subsequence of
$z_k=r_k^{-1}(x_k-x)\in\operatorname{Sing}(\partial E_k)$ converges to a
unit-sphere point $z\in\partial C\cap S^7\subset\operatorname{reg}(\partial C)$,
contradicting regularity persistence at $z$. Whereas a $(\Lambda,r_0)$-minimizer of the smooth Riemannian area
integrands $\Phi(y,\nu)=\sqrt{\det g(y)}\,\sqrt{\nu^T g(y)^{-1}\nu}$
considered above enjoys the $C^{1,1/2}$ graphical regularity and optimal
singular-set dimension bound $\dim_{\mathcal{H}}\le n-7$ (discrete when
$n=7$) proved above, for our variational minimizers $E$ of
$F\mapsto P(F;W)+\int_F\psi\,d\operatorname{vol}_g$ with bounded
Lipschitz potential $\psi$, we first exclude boundary-parallel touching
points directly on the $C^{1,1/2}$ regular set: if a $C^{1,1/2}$ sheet
of $\partial E\cap W$ touched $\partial_0 U$ tangentially at $q$ as a
graph $t=u(y)\ge 0$ with $u(q)=0$ and $\nabla u(q)=0$, then for any
$y_0\in\{u>0\}$ near $q$ with $r_0:=\operatorname{dist}(y_0,\{u=0\})>0$
(attained at $z_0\in\{u=0\}$ where $\nabla u(z_0)=0$), the $C^{1,1/2}$
bound gives $u(y)\le C|y-z_0|^{3/2}\le C'(3r_0)^{3/2}$ on $B_{2r_0}(y_0)$,
so the wedge $W_\rho:=(\{0<t<u(y)\}\cap(B_\rho(y_0)\times[0,\infty)))$
has graph area at least $c_1\phi(\rho)$ (where
$\phi(\rho):=\mathcal{H}^n(B_\rho(y_0)\cap\{u>0\})$), vertical area at
most $C_1 r_0^{3/2}\phi'(\rho)$ on $[r_0,2r_0]$, zero relative perimeter
on $\partial_0 U$, and volume at most $C_1 r_0^{3/2}\phi(\rho)$.
Deleting $W_\rho$ from $E$ (if $E$ lies below $u$) or adding $W_\rho$ to
$E$ (if $E^c$ lies below $u$) changes the functional by at most
$-(c_1-C_1\|\psi\|_\infty r_0^{3/2})\phi(\rho)+C_1 r_0^{3/2}\phi'(\rho)$,
which must be negative for some $\rho\in(r_0,2r_0)$ (else integrating
over $[r_0,2r_0]$ gives
$\phi(2r_0)\ge\omega_n r_0^n e^{c'/r_0^{1/2}}\gg\omega_n(2r_0)^n$ for
small $r_0$). Thus $\operatorname{reg}(\partial E\cap W)$ has \emph{no}
boundary-parallel touching points and meets $\partial_0 U$ orthogonally
along its free boundary. Now Reynolds' transport formula implies that
the first variation of $\int_F\psi\,d\operatorname{vol}_g$ along
$X\in\mathfrak{X}^{\mathrm{tan}}(W)$ depends only on $\psi|_{\partial E}$,
so $\operatorname{reg}(\partial E\cap W)$ solves the weak
prescribed-mean-curvature equation $\mathcal{H}(u)=\psi|_{\partial E}$
with homogeneous oblique Neumann condition along $\partial_0 U$; standard
interior and oblique-boundary Schauder bootstrapping therefore upgrades
$\operatorname{reg}(\partial E\cap W)$ to $C^{2,\alpha}$ (and $C^\infty$
wherever $\psi$ restricts to a constant on $\partial E\cap W$). Thus
every such variational minimizer in $W\Subset U$ is
\emph{properly embedded} on its regular part in $W$ (with $C^{2,\alpha}$
regularity, and $C^\infty$ wherever $\psi$ is constant).

Next we record an exact inward-calibration lemma (using Fermi-coordinate
orthogonal lenses so orthogonality along $\partial N$ holds identically
regardless of $\mathrm{II}_{\partial N}$, and retaining the full reduced
boundary including the base face $\Sigma$).

\begin{lemma}[Inward barrier calibration]\label{exhaustion:calib}
Let $(V,\partial_0 V,g)$ be a relatively open subset of a smooth
Riemannian manifold-with-boundary, let $D\subset V$ be open, and let
$q\in\partial_V D:=\overline{D}\cap V\setminus D$. Assume that in a small
neighborhood $B\subset V$ of $q$, $\partial_V D\cap B$ is a smooth
embedded hypersurface $\Sigma$ with $D\cap B$ lying strictly on one side
of $\Sigma$, geometric outward mean curvature $H^{\mathrm{out}}_\Sigma\le b$
with respect to $D$, and falling into one of three cases:
\begin{enumerate}
\item[(i)] $q\notin\partial_0 V$ (so shrinking $B$ gives $B\cap\partial_0 V=\emptyset$);
\item[(ii)] $q\in\partial\Sigma\subset\partial_0 V$ and $\Sigma$ meets
$\partial_0 V$ orthogonally along $\partial\Sigma$;
\item[(iii)] $q\in(\Sigma\setminus\partial\Sigma)\cap\partial_0 V$,
$\mathcal{H}^n(\Sigma\cap\partial_0 V)=0$, and $D\cap B$ lies on the
non-pinched (upper) side $\{t>u(y)\}$ in Fermi coordinates over
$\partial_0 V$.
\end{enumerate}
If $E\subset D$ is a finite-perimeter set satisfying
$P(E;V)+c|E\setminus F|\le P(F;V)$ for all $F\subset E$ differing from $E$
inside $B$, with $c>b$, then $q\notin[E]$.
\end{lemma}

\begin{proof}
Shrinking $B$ around $q$, we construct a smooth inward foliation
$\{\Sigma_\tau\}_{\tau\in[0,\varepsilon]}$ sweeping out a relatively open
lens $L_\varepsilon\subset D\cap B$ between $\Sigma=\Sigma_0$ and
$\Sigma_\varepsilon$, with unit normal $X$ pointing out of
$D\setminus L_\varepsilon$ (toward $\Sigma$):
\begin{itemize}
\item In cases~(i) and~(iii), flow $\Sigma\cap B$ inward into $D$ along
its unit inward normal $-\nu_\Sigma$ by $\Sigma_\tau:=\{\exp_y(-\tau\eta(y)\nu_\Sigma(y))\}$,
where $\eta\in C_c^\infty(\Sigma\cap B)$ is nonnegative with $\eta(q)>0$.
\item In case~(ii), choose Fermi coordinates $(y',y_n,t)$ over
$\partial_0 V=\{t=0\}$ centered at $q=(0,0,0)$, in which the metric takes
the block-diagonal form $g=dt^2+h_t(y',y_n)$ (no $dt\odot dy$ cross term,
with $\mathbf{n}=\partial_t$ everywhere on $\{t=0\}$). Because $\Sigma$
meets $\{t=0\}$ orthogonally along $\partial\Sigma$, near $q$ we may write
$\Sigma=\{y_n=u(y',t)\}$ with $D\cap B=\{y_n>u(y',t)\}$ and
$\partial_t u(y',0)\equiv 0$. Choose a smooth nonnegative bump function
$\eta(y',t):=\chi(|y'|^2+t^2)$ supported in $B$ with $\eta(0,0)>0$, so
that $\partial_t\eta(y',0)\equiv 0$ identically. Define
\[
 \Sigma_\tau:=\bigl\{y_n=u(y',t)+\tau\eta(y',t)\bigr\},
 \qquad\tau\in[0,\varepsilon].
\]
For every $\tau\in[0,\varepsilon]$, the defining function
$\Phi_\tau:=y_n-u(y',t)-\tau\eta(y',t)$ satisfies
\[
 g(\nabla\Phi_\tau,\partial_t)\big|_{t=0}
 =-\partial_t u(y',0)-\tau\partial_t\eta(y',0)\equiv 0.
\]
Hence \emph{every} leaf $\Sigma_\tau$ meets $\partial_0 V$
\emph{identically orthogonally} regardless of $\mathrm{II}_{\partial_0 V}$,
so its unit normal $X=-\nabla\Phi_\tau/|\nabla\Phi_\tau|_g$ is identically
tangent to $\partial_0 V$ everywhere on $\partial_0 V\cap\overline{L_\varepsilon}$.
\end{itemize}
In all three cases, because $|X|_g\equiv 1$ implies
$\langle\nabla^g_X X,X\rangle\equiv 0$, at every point of
$L_\varepsilon\cap\{\eta>0\}$ the ambient divergence
$\operatorname{div}_g X=\operatorname{div}_{\Sigma_\tau}X=-H^{\mathrm{out}}_{\Sigma_\tau}$
depends only on the geometry of the individual smooth leaf $\Sigma_\tau$,
whose $C^2$ deviation from $\Sigma_0=\Sigma$ is bounded by
$C\tau\|\eta\|_{C^2}\le C\varepsilon$ \emph{uniformly} over the entire
lens. Fix $\varepsilon>0$ small enough that $b+C\varepsilon<c$; since the
leaves $\Sigma_\tau\cap\{\eta>0\}$ are pairwise disjoint for
$\tau\in(0,\varepsilon_0)$ and $\mathcal{H}^n(\partial^* E\cap B)<\infty$,
we may choose $\varepsilon$ generically so that
$\mathcal{H}^n(\partial^* E\cap\Sigma_\varepsilon\cap\{\eta>0\})=0$.

To stay away from the zero-thickness rim $\{\eta=0\}$ (where $\nabla\tau$
may blow up), truncate to
$L_{\varepsilon,\delta}:=L_\varepsilon\cap\{\eta>\delta\}$ for regular
values $\delta>0$ of $\eta$ (with lateral rim
$\partial_{\mathrm{lat}}L_{\varepsilon,\delta}:=\overline{L_\varepsilon}\cap\{\eta=\delta\}$,
of $\mathcal{H}^n$-area at most
$C_0\varepsilon\,\delta\,\mathcal{H}^{n-1}(\{\eta=\delta\})$). By the
coarea formula, $\int_0^{\delta_0}\mathcal{H}^{n-1}(\{\eta=s\})\,ds=\int_{\{0<\eta<\delta_0\}}|\nabla\eta|<\infty$,
so we may choose a sequence of regular values $\delta_k\downarrow 0$ with
$\delta_k\,\mathcal{H}^{n-1}(\{\eta=\delta_k\})\to 0$ and
$\mathcal{H}^n(\partial^* E\cap\partial_{\mathrm{lat}}L_{\varepsilon,\delta_k})=0$
(again by pairwise disjointness of the level cylinders). For each $k$,
$\eta\ge\delta_k>0$ on $\overline{L_{\varepsilon,\delta_k}}$, so $X$ is
genuinely smooth up to $\partial L_{\varepsilon,\delta_k}$. Set
$F_k:=E\setminus L_{\varepsilon,\delta_k}\subset E$ and
$D_k:=E\cap L_{\varepsilon,\delta_k}=E\setminus F_k$. Partitioning the full reduced boundary $\partial^* D_k$ (in a smooth
ambient extension of $V$, up to $\mathcal{H}^n$-null sets, using the
generic choices of $\varepsilon$ and $\delta_k$) into its pairwise
disjoint faces:
\begin{itemize}
\item on $\Gamma_{1,k}:=\partial^* D_k\cap L_{\varepsilon,\delta_k}\cap\operatorname{int}V=\partial^* E\cap L_{\varepsilon,\delta_k}\cap\operatorname{int}V$,
$\langle X,\nu_{D_k}\rangle\le 1$;
\item on the active base face
$\Gamma_{2,k}:=\partial^* D_k\cap\Sigma\cap\{\eta>\delta_k\}\cap\operatorname{int}V=\partial^* E\cap\Sigma\cap\{\eta>\delta_k\}\cap\operatorname{int}V$,
the outward normal of $D_k\subset L_{\varepsilon,\delta_k}$ is
$\nu_{D_k}=X$, so $\langle X,\nu_{D_k}\rangle=+1$;
\item on the upper lens face
$\Gamma_{3,k}:=\partial^* D_k\cap\Sigma_\varepsilon\cap\{\eta>\delta_k\}\cap\operatorname{int}V$,
the outward normal of $D_k$ is $\nu_{D_k}=-X$, so
$\langle X,\nu_{D_k}\rangle=-1$;
\item on the lateral rim face
$\Gamma_{\mathrm{rim},k}:=\partial^* D_k\cap\partial_{\mathrm{lat}}L_{\varepsilon,\delta_k}\cap\operatorname{int}V$,
$|\langle X,\nu_{D_k}\rangle|\le 1$ and
$\mathcal{H}^n(\Gamma_{\mathrm{rim},k})\le C_0\varepsilon\,\delta_k\,\mathcal{H}^{n-1}(\{\eta=\delta_k\})$;
\item on $\Gamma_{4,k}:=\partial^* D_k\cap\partial_0 V$, either
$\Gamma_{4,k}=\emptyset$ (case~(i)), or $X$ is identically tangent to
$\partial_0 V$ so $\langle X,-\mathbf{n}\rangle\equiv 0$ (case~(ii)), or
$\Gamma_{4,k}\subset\Sigma\cap\partial_0 V$ has
$\mathcal{H}^n(\Gamma_{4,k})=0$ (case~(iii)).
\end{itemize}
Applying the Gauss--Green formula to the smooth field $X$ on $D_k$ yields
\begin{align*}
 -(b+C\varepsilon)|D_k|
 &\le\int_{D_k}\operatorname{div}_g X\,d\operatorname{vol}_g
  =\int_{\partial^* D_k}\langle X,\nu_{D_k}\rangle\,d\mathcal{H}^n\\
 &\le\mathcal{H}^n(\Gamma_{1,k})+\mathcal{H}^n(\Gamma_{2,k})
     -\mathcal{H}^n(\Gamma_{3,k})+\mathcal{H}^n(\Gamma_{\mathrm{rim},k}).
\end{align*}
Meanwhile, passing from $E$ to the admissible inward competitor
$F_k=E\setminus L_{\varepsilon,\delta_k}$ removes $\Gamma_{1,k}\sqcup\Gamma_{2,k}$
from $\partial^* E\setminus\partial_0 V$ and adds at most
$\Gamma_{3,k}\sqcup\Gamma_{\mathrm{rim},k}$ (using
$\mathcal{H}^n(\partial^* E\cap(\Sigma_\varepsilon\cup\partial_{\mathrm{lat}}L_{\varepsilon,\delta_k})\cap\{\eta\ge\delta_k\})=0$),
so
\[
 P(F_k;V)-P(E;V)
 \le\mathcal{H}^n(\Gamma_{3,k})+\mathcal{H}^n(\Gamma_{\mathrm{rim},k})
   -\mathcal{H}^n(\Gamma_{1,k})-\mathcal{H}^n(\Gamma_{2,k}).
\]
Combining these two inequalities with the inward comparison
$c|D_k|\le P(F_k;V)-P(E;V)$ gives
\[
 (c-b-C\varepsilon)|D_k|
 \le 2\mathcal{H}^n(\Gamma_{\mathrm{rim},k})
 \le 2C_0\varepsilon\,\delta_k\,\mathcal{H}^{n-1}(\{\eta=\delta_k\})\longrightarrow 0
 \qquad\text{as }k\to\infty.
\]
Since $D_k\uparrow E\cap L_\varepsilon$ and $c-b-C\varepsilon>0$, we
obtain $|E\cap L_\varepsilon|=0$. As $L_\varepsilon$ contains a relative
neighborhood of $q$ in $D$, we conclude $q\notin[E]$.
\end{proof}

\noindent\textbf{Initial minimizer $E_0$ and constant-$c$ barriers $\widehat E(c)$.}
For any $a>0$, let $E(a)$ be the maximal-volume minimizer of
$\mathcal{F}_a(F)=\mathcal{P}_U(F)+a|F|$ among all finite-perimeter sets
$K_0\subset F\subset U$; existence and maximality follow from BV
compactness, lower semicontinuity, and submodularity of $\mathcal{P}_U$.
Comparing $E(a)$ with $U$ separately in each disjoint local extended wall
collar $N_\delta^{\mathrm{ext}}(S_j)\subset N_{\mathrm{ext}}(U)$
(intersecting $U$ in $N_\delta(S_j)\cap U$ and extending strictly across
$S_j$ into $N_{\mathrm{ext}}(U)\setminus\overline{U}$, with
$\overline{\partial_0 U}$ absent near $\operatorname{reg}_i(S_j)$), since
all competitors contain $K_0$ and hence agree with $U$ outside
$\bigcup_j N_{\delta/2}(S_j)$ by Proposition~\ref{core:package}, the
inward minimality of $S_j$ and
$\mathcal{P}_U(U)=\sum_{j=1}^q\mathcal{H}^n(S_j)$ give
\begin{equation}\label{exhaustion:collar_area}
 \mathcal{H}^n(S_j)
 \le P\bigl(\widetilde{E}(a);N_\delta^{\mathrm{ext}}(S_j)\bigr)
 \le\mathcal{H}^n(S_j)+a|U\cap N_\delta(S_j)|.
\end{equation}
Any $L^1$ accumulation point $E_*$ of $E(a)$ as $a\downarrow 0$ satisfies
$\mathcal{P}_U(E_*)=\sum_j\mathcal{H}^n(S_j)$ (with exact collar equality
$P(\widetilde{E}_*;N_\delta^{\mathrm{ext}}(S_j))=\mathcal{H}^n(S_j)=P(\widetilde{U};N_\delta^{\mathrm{ext}}(S_j))$
in every collar by \eqref{exhaustion:collar_area} and lower
semicontinuity) and agrees with $U$ on the inner collar zone
$U\setminus\bigcup_j N_{\delta/2}(S_j)$. Consequently, $\widetilde{E}_*$
minimizes $F\mapsto P(\widetilde F;N_\delta^{\mathrm{ext}}(S_j))$ against
\emph{every} competitor $G\subset U$ differing from $E_*$ on a compact
subset of $N_\delta(S_j)\cap\overline{U}$ --- even one reaching across
$\partial N_{\delta/2}(S_j)$ into the fixed inner zone
$N_\delta(S_j)\setminus N_{\delta/2}(S_j)$: because $E_*=U$ near
$\partial_U N_\delta(S_j)$, the spliced set
$G':=(U\setminus N_\delta(S_j))\cup(G\cap N_\delta(S_j))\subset U$
differs from $U$ only on a compact subset of $N_\delta(S_j)\cap\overline{U}\Subset V_j$,
so inward minimality of $S_j$ on $V_j$ and equality of collar energies
give
$P(\widetilde G;N_\delta^{\mathrm{ext}}(S_j))=P(\widetilde G';N_\delta^{\mathrm{ext}}(S_j))\ge P(\widetilde U;N_\delta^{\mathrm{ext}}(S_j))=P(\widetilde{E}_*;N_\delta^{\mathrm{ext}}(S_j))$.
Applying the proof of Lemma~\ref{core:separation} locally in each collar
$N_\delta^{\mathrm{ext}}(S_j)$ (noting that since $E_*=U$ identically on
the overlapping open inner collar zone
$N_\delta(S_j)\setminus\overline{N_{\delta/2}(S_j)}$, its reduced boundary
$\partial^*\widetilde{E}_*$ stays strictly inside
$\overline{N_{\delta/2}(S_j)}$ and cannot reach the artificial inner edge
$\partial_U N_\delta(S_j)$) and using the absence of interior walls in
$N_\delta(S_j)$ (Proposition~\ref{core:package}), $\mathbf{1}_{E_*}$ is
constant in $U$ and equals $1$ on $K_0$, so $|U\setminus E(a)|\to 0$ as
$a\downarrow 0$.

Furthermore, every compact subset $K\Subset U$ (possibly meeting
$\partial_0 U$) lies in the essential interior of $E(a)$ for all
sufficiently small $a$: if $x\in[U\setminus E(a)]\cap K$ and $s<r_K$ is
small enough that $B_s(x)\cap N\Subset U$ and
$|B_s(x)\cap N|\le\frac{1}{2}|N|$, filling $B_s(x)\cap U$ yields
an admissible competitor $E(a)\cup(B_s(x)\cap U)$ (preserving $K_0\subset F\subset U$
even when $B_s(x)$ meets $K_0$) and gives
$P(E(a);B_s(x)\cap U)\le V'(s)+aV(s)$ for a.e.\ $s$, where
$V(s):=|(U\setminus E(a))\cap B_s(x)|$. Applying the ambient relative
isoperimetric inequality on $(N,\partial N,g)$ to the truncated phase
$G_s:=(U\setminus E(a))\cap B_s(x)$ (which satisfies $|G_s|=V(s)\le\frac{1}{2}|N|$
and $P(G_s;\operatorname{int}N)\le P(E(a);B_s(x)\cap U)+V'(s)$ for a.e.\ $s$,
since $B_s(x)\cap N\Subset U$) yields
$C_N^{-1}V(s)^{n/(n+1)}\le P(G_s;\operatorname{int}N)\le 2V'(s)+aV(s)$;
absorbing $aV(s)$ for small $s$ (using $V(s)\le C_0 s^{n+1}$) and
integrating gives $V(s)\ge c_K s^{n+1}$, contradicting
$|U\setminus E(a)|\to 0$. In particular, $K_0\Subset E(a)$ for all small
$a>0$.

We next show that for \emph{every} $a>0$ with $K_0\Subset E(a)$, we have
$[E(a)]\Subset U$, i.e.\ $[E(a)]\cap\bigcup_{j=1}^q S_j=\emptyset$. View
$\widetilde{E}(a)\subset U\subset N_{\mathrm{ext}}(U)$ inside the smooth
local extended chamber manifold $V:=N_{\mathrm{ext}}(U)$. Because every
wall $S_j$ is proper on the $U$-side, at every regular interior point
$q\in\operatorname{reg}_i(S_j)$ (including proper-side touching points
$q\in\operatorname{Touch}(S_j)$ and every point of a closed minimal
boundary wall $S_j\subset\partial N$), $\overline{\partial_0 U}$ is
absent in a small ball $B\subset N_{\mathrm{ext}}(U)$ around $q$, so
case~(i) of Lemma~\ref{exhaustion:calib} applies with $D=U$ and $b=0<a$;
and at every $q\in\operatorname{reg}_b(S_j)$, $S_j$ meets $\partial_0 V$
orthogonally, so case~(ii) of Lemma~\ref{exhaustion:calib} applies with
$D=U$ and $b=0<a$. Hence $[E(a)]$ misses $\operatorname{reg}(S_j)$
completely, so the compact contact set $K_a:=[E(a)]\cap\partial_N U$ is
contained in $\bigcup_{j=1}^q\operatorname{Sing}(S_j)$, whence
$\dim_{\mathcal{H}}(K_a)\le n-7$ and $\mathcal{H}^{n-2}(K_a)=0$. Set $U_{\mathrm{amb}}:=N_{\mathrm{ext}}(U)\setminus K_0$, and define
the canonical relatively open representative of $\widetilde{E}(a)$ in
$U_{\mathrm{amb}}$ (exactly as in the definition of $\Omega_c$ below) by
\[
 F_1:=U_{\mathrm{amb}}\setminus\operatorname{spt}\bigl(\mathbf{1}_{U_{\mathrm{amb}}\setminus\widetilde{E}(a)}\,d\operatorname{vol}_g\bigr).
\]
Away from $K_a$, $\widetilde{E}(a)$ is an unconstrained local
$\mathcal{F}_a$-minimizer in $U_{\mathrm{amb}}$, so its open density-one
representative has boundary of optimal regularity, zero interior touching
points ($\operatorname{Touch}=\emptyset$ by the wedge deletion above),
and geometric constant outward mean curvature $a$, and coincides with
$F_1$ on $U_{\mathrm{amb}}\setminus K_a$; since $\mathcal{H}^n(K_a)=0$,
we have $|F_1\triangle\widetilde{E}(a)|=0$ in $U_{\mathrm{amb}}$.
Moreover, for every $a>0$ with $K_0\Subset E(a)$ and every $q\in K_a$
(which lies at strictly positive distance from $K_0$), working in the
smooth extended ambient manifold $N_{\mathrm{ext}}(U)\subset N_\psi$ with small
geodesic balls $B_s(q)\Subset N_{\mathrm{ext}}(U)\setminus K_0$
($0<s<s_0$ with $|B_s(q)|\le\frac{1}{2}|N_\psi|$), deleting
$B_s(q)\cap U$ from $E(a)$ yields an admissible competitor
$F_s:=E(a)\setminus B_s(q)$ ($K_0\subset F_s\subset U$) with smaller
positive volume term $a|F_s|\le a|E(a)|$. Minimality of
$\mathcal{F}_a(E(a))=P(\widetilde{E}(a);N_{\mathrm{ext}}(U))+a|E(a)|$
therefore gives $P(\widetilde{E}(a);B_s(q))\le v'(s)$ for a.e.\
$s\in(0,s_0)$, where $v(s):=|\widetilde{E}(a)\cap B_s(q)|>0$ (since
$q\in\overline{[E(a)]}$). Extending the truncated phase
$G_s:=\widetilde{E}(a)\cap B_s(q)$ by zero into the compact smooth
manifold-with-boundary $(N_\psi,\partial N_\psi,g)$ (since
$B_s(q)\Subset N_{\mathrm{ext}}(U)\subset N_\psi$, we have
$|G_s|\le\frac{1}{2}|N_\psi|$ and
$P(G_s;N_\psi)=P(G_s;N_{\mathrm{ext}}(U))\le P(\widetilde{E}(a);B_s(q))+v'(s)\le 2v'(s)$)
and applying the relative isoperimetric inequality on the compact
manifold $(N_\psi,\partial N_\psi,g)$
yields $c_{\mathrm{iso}}v(s)^{n/(n+1)}\le 2v'(s)$, and integrating gives
the uniform lower volume density bound
$|F_1\cap B_s(q)|=|\widetilde{E}(a)\cap B_s(q)|\ge c_{\mathrm{vol}} s^{n+1}>0$
directly for every $a>0$ (prior to strict separation $[E(a)]\Subset U$),
while every neighborhood
of $q\in S_j$ meets the nonempty open exterior region
$N_{\mathrm{ext}}(U)\setminus\overline{U}$ where $\widetilde{E}(a)$
vanishes; hence $S_j\subset U_{\mathrm{amb}}\setminus F_1$,
$S_1:=\partial F_1\cap U_{\mathrm{amb}}=\operatorname{spt}|D\mathbf{1}_{F_1}|\cap U_{\mathrm{amb}}$
holds identically (just as for $\Gamma_c$ below), and $K_a\subset S_1$.
Adjoining the closed null set $K_a$ to the singular locus outside $K_a$
gives the enlarged closed exceptional set
$\mathcal{S}_1:=\operatorname{Sing}(S_1\setminus K_a)\cup K_a\subset S_1$
with $\dim_{\mathcal{H}}(\mathcal{S}_1)\le n-7$ and
$\mathcal{H}^{n-2}(\mathcal{S}_1)=0$. On
$\Sigma_1:=S_1\setminus\mathcal{S}_1$, strong free-boundary scalar
stability \eqref{exhaustion:stability} holds for \emph{every} compactly
supported $\zeta\in C_c^\infty(\Sigma_1)$ (even supported across multiple
coordinate patches): because $\operatorname{Touch}(\Sigma_1)=\emptyset$
and $\operatorname{supp}\zeta\Subset U\setminus(K_0\cup\mathcal{S}_1)$
stays at strictly positive distance from $K_0\cup\partial_N U$, extending
$\zeta\nu_{\mathrm{out}}$ to a smooth tangential field
$X\in\mathfrak{X}^{\mathrm{tan}}(U\setminus K_0)$ supported in a thin
tubular neighborhood of $\operatorname{supp}\zeta$ disjoint from
$K_0\cup\partial_N U$ produces globally admissible competitors
$K_0\subset\phi_\tau(E(a))\subset U$ for all sufficiently small $|\tau|$,
whence $\frac{d^2}{d\tau^2}\big|_{\tau=0}\mathcal{F}_a(\phi_\tau(E(a)))\ge 0$.
Step~0 of Theorem~\ref{exhaustion:blps_c} then extends global constant-$a$
tangential first variation \eqref{exhaustion:global_fv} and, on every
compact $K'\Subset U_{\mathrm{amb}}$, produces smooth $2$-capacity
cutoffs $\chi_m$ vanishing near $\mathcal{S}_1\cap K'$ with $\chi_m\to 1$
pointwise on $\Sigma_1\cap K'$ and
$\int_{\Sigma_1\cap K'}|\nabla_{\Sigma_1}\chi_m|^2\to 0$. We now pass
from $\mathcal{S}_1$ to the \emph{genuine} closed singular set
$\operatorname{Sing}(S_1)\subset\mathcal{S}_1$ (so
$\dim_{\mathcal{H}}(\operatorname{Sing}(S_1))\le n-7$ and
$\operatorname{reg}(S_1)=S_1\setminus\operatorname{Sing}(S_1)\supset\Sigma_1$):
near any newly smooth point $q\in\operatorname{reg}(S_1)\cap K_a$, on a
small coordinate ball/half-ball $B\subset U_{\mathrm{amb}}$ where
$S_1\cap B$ is a connected smooth embedded hypersurface (up to
$\partial U_{\mathrm{amb}}$), the open subset
$\Sigma_1\cap B=(S_1\cap B)\setminus K_a$ is dense in $S_1\cap B$ (since
$\mathcal{H}^{n-2}(K_a)=0$), so: (i) on an interior or orthogonal
free-boundary chart, $B\setminus S_1$ has two connected components and
phase switching across $\Sigma_1\cap B$ forces $\mathbf{1}_{F_1}$ to take
opposite constant values $0,1$ on them; on a boundary-touching chart
where $S_1\cap B$ is a smooth graph $\{t=u(y)\ge 0\}$ over
$\partial U_{\mathrm{amb}}$, the upper epigraph $B^+:=\{t>u(y)\}$ is
connected so $\mathbf{1}_{F_1}\equiv\sigma\in\{0,1\}$ on $B^+$, while
every connected component (lower pocket) $P$ of $B^-:=\{0<t<u(y)\}$ meets
the dense set $\Sigma_1\cap B$ along a nonempty open subset of its upper
graph boundary $\partial P\cap S_1$, forcing $\mathbf{1}_{F_1}\equiv 1-\sigma$
on every pocket $P$ and hence phase switching across all of $S_1\cap B$;
(ii) continuity of geometric mean curvature on
$S_1\cap B$ passes $H^{\mathrm{out}}_{S_1}=a$ from the dense subset
$\Sigma_1\cap B$ to all of $S_1\cap B$; (iii) if $q\in\operatorname{reg}_b(S_1)\cap K_a$,
density of $\partial(\Sigma_1\cap B)=\partial(S_1\cap B)\setminus K_a$ in
the $(n-1)$-dimensional boundary $\partial(S_1\cap B)$ (since
$\dim_{\mathcal{H}}(K_a)\le n-7<n-1$; and likewise the global tangential
first-variation identity \eqref{exhaustion:global_fv}) forces orthogonal
contact along all of $\partial(S_1\cap B)$; and (iv) for every
$\varphi\in C_c^{0,1}(\operatorname{reg}(S_1))$, testing
\eqref{exhaustion:stability} with $\varphi\chi_m\in C_c^{0,1}(\Sigma_1)$
and sending $m\to\infty$ extends strong free-boundary scalar stability
across $K_a\cap\operatorname{reg}(S_1)$ to all of $\operatorname{reg}(S_1)$.
Moreover, $F_1\subset U_{\mathrm{amb}}$ is a local inward
$\mathcal{F}_a$-minimizer in $U_{\mathrm{amb}}=N_{\mathrm{ext}}(U)\setminus K_0$:
for every relatively compact open $D\Subset U_{\mathrm{amb}}$ and every
finite-perimeter subset $G\subset F_1$ with
$\operatorname{spt}(\mathbf{1}_{F_1\setminus G})\Subset D$, the global
competitor $\widetilde{G}:=(G\cap U)\cup K_0$ satisfies
$K_0\subset\widetilde{G}\subset E(a)\subset U$ and differs from $E(a)$
compactly inside $D$, so
$P_g(F_1;D)+a|F_1\setminus G|_g\le P_g(G;D)$.
Thus $F_1$ and $S_1$ satisfy all hypotheses of
Theorem~\ref{core:maxp}(b)(i) inside $U_{\mathrm{amb}}=N_{\mathrm{ext}}(U)\setminus K_0$;
applying it against each minimal wall
$S_j\subset U_{\mathrm{amb}}\setminus F_1$ ($b=0<a$) forces
$K_a=\emptyset$, hence $[E(a)]\Subset U$.

Choose $c_0\in(0,1)\setminus\mathcal{E}_\partial$ so small that
$c_0|U|<\varepsilon_0$ and $K_0\Subset E(a)$ for all $a\in(0,c_0]$, and
set $E_0:=E(c_0)$ and $\widehat E(c):=E(c)$ for each $c\in(0,c_0]$. By
the preceding paragraph, $K_0\Subset E_0\subset\widehat E(c)\Subset U$ for
every $c\in(0,c_0]$ (with $E_0\subset\widehat E(c)$ by submodularity and
$c\le c_0$). Since neither constraint ($K_0$ or $\partial_N U$) is active
on $\Gamma_0:=\partial E_0\cap U$, $E_0$ is an unconstrained local
$\mathcal{F}_{c_0}$-minimizer against all compactly supported
perturbations in $U\setminus K_0$ (and in particular on a sufficiently
small relatively open neighborhood $W_0\Subset U\setminus K_0$ of
$\Gamma_0$ disjoint from $K_0$ and $\bigcup_{j=1}^q S_j$); hence
$\Gamma_0$ is an embedded boundary of optimal regularity, properly
embedded on
$\operatorname{reg}\Gamma_0$ (no boundary-parallel touching points), of
geometric constant outward mean curvature $c_0$, with
$\|\Gamma_0\|(\partial_0 U)=0$. Inward minimality implies strong
free-boundary scalar stability \eqref{exhaustion:stability}: since
$\operatorname{reg}\Gamma_0$ has no interior touching points, for any
$\zeta\in C_c^{0,1}(\operatorname{reg}\Gamma_0)$ we approximate
$|\zeta|\ge 0$ in $W^{1,2}(\operatorname{reg}\Gamma_0)$ by smooth
nonnegative functions $\varphi_m\in C_c^\infty(\operatorname{reg}\Gamma_0)$;
pushing $\Gamma_0$ inward along an adapted tangential field extending
$-\varphi_m\nu_{\mathrm{out}}$ produces admissible inward competitors, so
$\delta^2\mathcal{F}_{c_0}(\varphi_m,\varphi_m)\ge 0$, and letting
$m\to\infty$ uses $|\nabla|\zeta||^2=|\nabla\zeta|^2$ a.e. Finally, every
connected component of any inward $\mathcal{F}_c$-minimizer with $c>0$ and
embedded optimal-regularity boundary must meet $K_0$: deleting a component
missing $K_0$ adds no perimeter at its regular boundary (single inside
phase) nor at its compact singular set (cover by balls with
$\sum r_\ell^n\to 0$ and use lower semicontinuity), strictly reducing
$c|E|$. Since $K_0\Subset E_0$ is connected, $E_0$ is connected.

\medskip
\noindent\textbf{Ordered free-boundary ATW scheme.}
Fix $c\in(0,c_0)$ and a step size $h>0$. Set $E^0:=E_0$, and inductively
define $E^{i+1}$ to be the maximal-volume minimizer among all
finite-perimeter sets $K_0\subset F\subset U$ of
\begin{equation}\label{exhaustion:step}
 F\longmapsto\mathcal{P}_U(F)+\int_F\bigl(c+h^{-1}\operatorname{dist}_N(x,[E^i])\bigr)\,d\operatorname{vol}_g(x).
\end{equation}
Maximal minimizers exist by BV compactness and dominate all others by
submodularity of $\mathcal{P}_U$; reverse monotonicity in the integrand
implies inductively that $E^i$ increases in $i$ (comparing $E_0\cap E^1$
in $\mathcal{F}_{c_0}$ with $E_0\cup E^1$ in \eqref{exhaustion:step}
yields $(c_0-c)|E_0\setminus E^1|\le 0$), increases in $h$, and decreases
in $c$. Moreover, comparing $\widehat E(c)\cup E^{i+1}$ against
$\widehat E(c)$ in $\mathcal{F}_c$ and $\widehat E(c)\cap E^{i+1}$ against
$E^{i+1}$ in \eqref{exhaustion:step} (using
$c+h^{-1}\operatorname{dist}_N(\cdot,[E^i])\ge c$ and maximality of
$\widehat E(c)$) immediately yields the uniform compact barrier
\begin{equation}\label{exhaustion:barrier}
 E^{i+1}\subset\widehat E(c)\Subset U
 \qquad\text{for all }i\ge 0\text{ and all }h>0,
\end{equation}
without ever applying Theorem~\ref{core:maxp} to the variable-curvature
finite steps $E^{i+1}$. In particular, $\mathcal{P}_U(E^{i+1})=P(E^{i+1};U)$
for every $i\ge 0$.

Furthermore, we obtain a uniform step-size bound: there exist
$C_1,h_0>0$ depending only on $(N,g)$ such that
\begin{equation}\label{exhaustion:advance}
 [E^{i+1}]\subset\bigl\{x\in U : \operatorname{dist}_N(x,[E^i])\le C_1\sqrt{h}\bigr\}
 \qquad(0<h<h_0).
\end{equation}
Indeed, for $x\in[E^{i+1}]$ at distance $R:=\operatorname{dist}_N(x,[E^i])>0$
and $0<s\le s_0:=\min(R/2,r_0)$ (choosing $r_0>0$ smaller than half the
injectivity radius of the fixed smooth closed ambient extension
$(\widehat{N},g)$ and small enough that
$|B_{r_0}^{\widehat{N}}(y)|\le\min(\frac{1}{2}|N|,C_0 r_0^{n+1})$ for all
$y\in N$, and taking the intrinsic metric ball
$B_s(x):=\{y\in N : \operatorname{dist}_N(y,x)<s\}\subset B_s^{\widehat{N}}(x)$,
so $|B_s(x)|\le|B_s^{\widehat{N}}(x)|\le C_0 s^{n+1}$,
$B_s(x)\cap K_0=\emptyset$, $B_s(x)\cap[E^i]=\emptyset$, and the
$1$-Lipschitz function $\operatorname{dist}_N(\cdot,x)$ obeys the
coarea bound $\mathcal{H}^n(E^{i+1}\cap\partial B_s(x)\cap\operatorname{int}N)\le v'(s)$
for a.e.\ $s\in(0,s_0)$), deleting $B_s(x)\cap U$ from $E^{i+1}$
gives
\[
 P(E^{i+1};B_s(x)\cap\operatorname{int}N)+\frac{R}{2h}v(s)
 \le\mathcal{P}_U(E^{i+1};B_s(x))+\frac{R}{2h}v(s)
 \le\mathcal{H}^n(E^{i+1}\cap\partial B_s(x)\cap\operatorname{int}N)
 \le v'(s)
\]
for a.e.\ $s\in(0,s_0)$, where $v(s):=|E^{i+1}\cap B_s(x)|$. Applying
the ambient relative isoperimetric inequality on $(N,\partial N,g)$ to
the truncated phase $G_s:=E^{i+1}\cap B_s(x)$ (which satisfies
$|G_s|=v(s)\le\frac{1}{2}|N|$ and, since $E^{i+1}\Subset U$,
$P(G_s;\operatorname{int}N)\le P(E^{i+1};B_s(x)\cap\operatorname{int}N)+\mathcal{H}^n(E^{i+1}\cap\partial B_s(x)\cap\operatorname{int}N)\le 2v'(s)$
for a.e.\ $s$) gives
$C_N^{-1}v(s)^{n/(n+1)}\le P(G_s;\operatorname{int}N)\le 2v'(s)$, whence
integrating $(v(s)^{1/(n+1)})'\ge\frac{1}{2(n+1)C_N}$ yields
$v(s)\ge c_{\mathrm{vol}} s^{n+1}$ for all $s\in(0,s_0]$ (for a geometric
constant $c_{\mathrm{vol}}>0$ depending only on $(N,g)$). Integrating
$\frac{R}{2h}v(s)\le v'(s)$ over $[s_0/2,s_0]$ and using the ambient
ball-volume bound $v(s_0)\le|B_{s_0}(x)\cap N|\le C_0 s_0^{n+1}$ (avoiding
any pointwise surface-area bound on $\partial B_s(x)\cap N$) yields
\[
 \frac{R}{2h}\cdot\frac{s_0}{2}\cdot c_{\mathrm{vol}}\!\left(\frac{s_0}{2}\right)^{n+1}
 \le\frac{R}{2h}\int_{s_0/2}^{s_0}v(s)\,ds
 \le v(s_0)
 \le C_0 s_0^{n+1},
\]
so $R s_0\le C' h$ with $C':=2^{n+3}C_0/c_{\mathrm{vol}}$, proving
\eqref{exhaustion:advance} for $0<h<h_0:=r_0^2/C'$. The identical
truncated-phase deletion without the penalty (noting deletion reduces
$+c|E|$ by $cv(s)\ge 0$, so
$P(E;B_s(x)\cap\operatorname{int}N)\le v'(s)$) gives the uniform lower
volume density bound
\begin{equation}\label{exhaustion:lower_vol}
 |E\cap B_s(x)|\ge c_{\mathrm{vol}} s^{n+1}
 \qquad(x\in[E]\setminus K_0,\ 0<s<\min(\operatorname{dist}_N(x,K_0),r_0))
\end{equation}
for every inward $\mathcal{F}_c$-minimizer $E\subset U$ with
$c\in(0,c_0]$.

Let $T_{c,h}:=\bigcup_{i\ge 0}E^i$. By \eqref{exhaustion:barrier},
$E_0\subset T_{c,h}\subset\widehat E(c)\Subset U$. The compact supports
$[E^i]$ are nested and converge in Hausdorff distance to
$[T_{c,h}]=\overline{\bigcup_i[E^i]}\Subset U$. Indeed, an open ball meets
$T_{c,h}$ in positive volume exactly when it meets some $E^i$ in
positive volume. For every $\varepsilon>0$, a finite $\varepsilon$-net
for $[T_{c,h}]$ drawn from $\bigcup_i[E^i]$ lies in a single $[E^i]$ by
nesting. Hence $\operatorname{dist}_N(\cdot,[E^i])$ converges uniformly
to $\operatorname{dist}_N(\cdot,[T_{c,h}])$. Since $E^{i+1}\to T_{c,h}$
in $L^1$, lower semicontinuity and comparison with each fixed
competitor in \eqref{exhaustion:step} show that $T_{c,h}$ minimizes
\eqref{exhaustion:step} with penalty formed from
$[T_{c,h}]$. In particular, $T_{c,h}$ is inward $\mathcal{F}_c$-minimizing
above $K_0$, its boundary $\partial T_{c,h}\cap U$ stays strictly away
from both $K_0$ and $\partial_N U$, and it minimizes a bounded Lipschitz
bulk functional locally near $\partial T_{c,h}\cap U$ whose integrand
restricts to the \emph{constant} $c$ on $\partial T_{c,h}\cap U$. By free-boundary $\Lambda$-minimizer
regularity \cite{Gru87,DPM15} and the no-touching argument above, its open
density-one representative (still denoted $T_{c,h}$) is connected,
properly embedded on its regular boundary with optimal regularity
($\dim_{\mathcal{H}}\le n-7$, discrete if $n=7$), has geometric constant
outward mean curvature $c$ with
\begin{equation}\label{exhaustion:variation}
 \delta_g|\partial^* T_{c,h}|(X)=-c\int_{T_{c,h}}\operatorname{div}_g X\,d\operatorname{vol}_g
 \qquad\text{for all }X\in\mathfrak{X}^{\mathrm{tan}}(U),
\end{equation}
and is strongly free-boundary scalar stable \eqref{exhaustion:stability}
by inward minimality (since $\operatorname{reg}(\partial T_{c,h}\cap U)$
has no interior touching points).

\medskip
\noindent\textbf{Positive-forcing and zero-forcing limits.}
Fix $c\in(0,c_0)\setminus\mathcal{E}_\partial$ and let $h\downarrow 0$.
The sets $T_{c,h}$ decrease as $h\downarrow 0$ (being nondecreasing in $h$), contain $E_0$, stay inside the fixed
compact barrier $[\widehat E(c)]\Subset U$, and have uniformly bounded
perimeter $P(T_{c,h};U)\le P(E_0;U)$ --- and separately in each disjoint
collar $N_\delta(S_j)$, $P(T_{c,h};N_\delta(S_j))\le P(E_0;N_\delta(S_j))$
(since both $E_0$ and $T_{c,h}$ contain $K_0\supset U\setminus\bigcup_j N_{\delta/2}(S_j)$,
replacing $T_{c,h}$ by $E_0$ inside $N_\delta(S_j)$ gives an admissible
inward competitor with smaller volume and inward $\mathcal{F}_c$-minimality
drops the nonnegative term $c|T_{c,h}\setminus E_0|\ge 0$). Let
$T_c\subset[\widehat E(c)]\Subset U$ be their decreasing $L^1$ limit.
Since each $T_{c,h}$ is inward $\mathcal{F}_c$-minimizing above $K_0$ and
satisfies \eqref{exhaustion:lower_vol}, $T_c$ is also inward
$\mathcal{F}_c$-minimizing above $K_0$ (every $K_0\subset F\subset T_c$
lies in every $T_{c,h}$). Choose a relatively open neighborhood
$W\Subset U$ of $[\widehat E(c)]$. Applying Theorem~\ref{exhaustion:blps_c}(2)
to $|\partial^* T_{c,h}|$ on $W$ (using $c\notin\mathcal{E}_\partial$,
\eqref{exhaustion:lower_vol}, and genuine phase switching of the properly
embedded $\Lambda$-minimizers $T_{c,h}$) shows that
$|\partial^* T_{c,h}|\to V=|\partial^* T_c|$ in the varifold and Hausdorff
sense, with $\|V\|(\partial_0 U)=0$, multiplicity one, strict separation
of the limiting graphical sheets,
optimal regularity $\dim_{\mathcal{H}}(\operatorname{Sing}V)\le n-7$
(discrete if $n=7$), geometric constant outward mean curvature $c$, and
full strong free-boundary scalar stability \eqref{exhaustion:stability} on
all of $\operatorname{reg}V$ (including across any smooth non-pinched
boundary-parallel touching points, inherited via smooth $C^{2,\alpha}$
convergence of the properly embedded $T_{c,h}$). Define the canonical
open representative of $T_c$ by
\[
 \Omega_c:=U\setminus\operatorname{spt}\bigl(\mathbf{1}_{U\setminus T_c}\,d\operatorname{vol}_g\bigr)
 =\bigl\{x\in U : \exists\,r>0\text{ with }|(U\setminus T_c)\cap B_r(x)|_g=0\bigr\}.
\]
By definition, $\Omega_c$ is relatively open in $U$ and monotonically
decreasing in $c$ (since $c_1>c_2\Rightarrow T_{c_1}\subset T_{c_2}$ a.e.,
hence $U\setminus T_{c_2}\subset U\setminus T_{c_1}$ a.e.). Because
$\operatorname{spt}\|V\|=\operatorname{spt}|D\mathbf{1}_{T_c}|$ has
$(n+1)$-volume zero and $\mathbf{1}_{T_c}$ is locally a.e.\ constant on
$U\setminus\operatorname{spt}\|V\|$, we have $|\Omega_c\triangle T_c|=0$
and $\partial_U\Omega_c\subset\operatorname{spt}\|V\|$. Conversely, at
every $x\in\operatorname{spt}\|V\|=\operatorname{spt}|D\mathbf{1}_{T_c}|$,
$\mathbf{1}_{T_c}$ is nonconstant on every ball $B_r(x)\cap U$, so both
$|(U\setminus T_c)\cap B_r(x)|_g>0$ (giving $x\notin\Omega_c$) and
$|\Omega_c\cap B_r(x)|_g=|T_c\cap B_r(x)|_g>0$ (giving
$x\in\overline{\Omega_c}\cap U$). Thus
$\Gamma_c:=\partial_U\Omega_c=\operatorname{spt}\|V\|$ holds
\emph{identically} (retaining every non-pinched boundary-parallel touching
point, where the missing cusp $\{0<t<u(y)\}$ has positive volume in every
neighborhood, and admitting no extra singular slits), with compact
closure $[\Omega_c]=\overline{\Omega_c}=\Omega_c\cup\Gamma_c\subset[\widehat E(c)]\Subset U$.
Moreover, $\Omega_c$ is connected (as every component must meet $K_0$)
and satisfies the collar area bounds in Theorem~\ref{exhaustion:package}(2)
by lower semicontinuity and \eqref{exhaustion:collar_area}.

Moreover, for any $c_1,c_2\in(0,c_0]\setminus\mathcal{E}_\partial$ with
$c_1>c_2$ (including $c_1=c_0$ with $\Omega_{c_0}:=E_0$), monotonicity
gives $K_0\Subset E_0\subset\Omega_{c_1}\subset\Omega_{c_2}$. Set
$U_{\mathrm{loc}}:=U\setminus K_0$ and restrict the inner phase to
$F_1:=\Omega_{c_1}\cap U_{\mathrm{loc}}=\Omega_{c_1}\setminus K_0$;
then $F_1$ is a local inward $\mathcal{F}_{c_1}$-minimizer in
$U_{\mathrm{loc}}$ (for any relatively compact open $D\Subset U_{\mathrm{loc}}$
and finite-perimeter $G\subset F_1$ with
$\operatorname{spt}(\mathbf{1}_{F_1\setminus G})\Subset D$, the global
set $\widetilde{G}:=G\cup K_0$ satisfies
$K_0\subset\widetilde{G}\subset\Omega_{c_1}$ and differs from
$\Omega_{c_1}$ compactly inside $D$, yielding
$P_g(F_1;D)+c_1|F_1\setminus G|_g\le P_g(G;D)$). Applying
Theorem~\ref{core:maxp}(b)(i) on $U_{\mathrm{loc}}$ to $F_1$
($H^{\mathrm{out}}=c_1$) against the phase boundary
$S_2=\Gamma_{c_2}\subset U_{\mathrm{loc}}\setminus F_1$ ($b=c_2<c_1$,
satisfying the lower volume density bound \eqref{exhaustion:lower_vol})
immediately yields $\Gamma_{c_1}\cap\Gamma_{c_2}=\emptyset$, hence
$[\Omega_{c_1}]\Subset\Omega_{c_2}$, and in particular
$E_0\Subset\Omega_c\Subset U$.

Now let $c\in(0,c_0)\setminus\mathcal{E}_\partial$ be a continuity point
of the monotone function $s\mapsto|\Omega_s|$ (all but countably many
$s\in(0,c_0)$ are continuity points). For any sequence
$c'\downarrow c$ in $(c,c_0)\setminus\mathcal{E}_\partial$, the regions
$\Omega_{c'}$ increase to $\Omega_c$ in $L^1$ and stay inside
$[\Omega_c]\Subset U$. Applying Theorem~\ref{exhaustion:blps_c}(2) to
$\Gamma_{c'}$ (each satisfies \eqref{exhaustion:stability},
\eqref{exhaustion:lower_vol}, genuine phase switching, and
\eqref{exhaustion:variation}) gives Hausdorff convergence
$\Gamma_{c'}\to\Gamma_c$; since every compact subset $K\Subset\Omega_c$
stays at positive distance from $\Gamma_c$, the indicators
$\mathbf{1}_{\Omega_{c'}}$ are eventually locally constant on a
neighborhood of $K$ and converge in $L^1$ to $1$ there, proving
\begin{equation}\label{exhaustion:noslit}
 K\Subset\Omega_c
 \quad\Longrightarrow\quad
 K\subset\Omega_{c'}\quad\text{for all sufficiently close }c'>c.
\end{equation}

Finally, consider a sequence $c_k\downarrow 0$ in
$(0,c_0)\setminus\mathcal{E}_\partial$. The nested regions $\Omega_{c_k}$
have boundaries $\Gamma_{c_k}$ inside the closed half-collars
$\bigcup_j\overline{N_{\delta/2}(S_j)}\subset N_{\mathrm{ext}}(U)$ with
uniformly bounded area and strong free-boundary scalar stability
\eqref{exhaustion:stability}. Applying Theorem~\ref{exhaustion:blps_c}(1)
(with $a_k=c_k\to 0$ on the extended chamber manifold $N_{\mathrm{ext}}(U)$),
a subsequence of $|\Gamma_{c_k}|$ converges in the varifold and Hausdorff
sense to a free-boundary stationary integral $n$-varifold $V_\infty$ in
$N_{\mathrm{ext}}(U)$ supported in $\overline{U}$, satisfying~(W1)--(W2)
with $\dim_{\mathcal{H}}(\operatorname{Sing}V_\infty)\le n-7$. By
Lemma~\ref{core:decompose}, $\operatorname{spt}\|V_\infty\|$ decomposes
into disjoint connected walls in $N_{\mathrm{ext}}(U)$. Any component
meeting an old wall $S_j$ at a regular point coincides with $S_j$ by the
smooth Hopf maximum principle (applied in $\widehat N$ at proper-side
touching points and closed boundary walls, where $\overline{\partial_0 U}$
is absent), and cannot meet $S_j$ only at singular points by
Theorem~\ref{core:maxp}(a) in $N_{\mathrm{ext}}(U)$. Any component
disjoint from $\bigcup_{j=1}^q S_j$ would be an interior wall contained in
the collars $\bigcup_j N_\delta(S_j)$, impossible by
Proposition~\ref{core:package}. Thus
$\operatorname{spt}\|V_\infty\|\subset\bigcup_{j=1}^q S_j$, so
$\Gamma_{c_k}$ leaves every compact subset of $U$. Connectedness of $U$
and $E_0\subset\Omega_{c_k}$ then imply that $\Omega_{c_k}$ exhausts $U$.

\subsection{Parity-cover avoidance theorem}\label{exhaustion:subsec_avoid}

It remains to prove Theorem~\ref{exhaustion:package}(3) for every
admissible $c\in(0,c_0)\setminus\mathcal{E}_\partial$ (i.e., every
continuity point of $s\mapsto|\Omega_s|$ in $(0,c_0)\setminus\mathcal{E}_\partial$;
equivalently, absorbing the at most countable jump set of
$s\mapsto|\Omega_s|$ into $\mathcal{E}_\partial$).

\begin{proposition}[Parity-Cover Avoidance]\label{exhaustion:avoidance}
Let $c\in(0,c_0)\setminus\mathcal{E}_\partial$ be a continuity point of
$s\mapsto|\Omega_s|$, and let $f\in C^\infty(\Omega_c)$ and
$Z=\operatorname{spt}\|V_Z\|\subset\Omega_c$ satisfy the hypotheses of
Theorem~\ref{exhaustion:package}(3). Then $Z\cap\overline{E}_0\neq\emptyset$.
\end{proposition}

\begin{proof}
Suppose for contradiction that $Z\cap\overline{E}_0=\emptyset$.

\medskip
\noindent\textit{Step 1: Zero boundary $n$-measure and nonempty interior.}
At any smooth boundary-parallel touching point
$x\in\operatorname{reg}_i(Z)\cap\partial_0\Omega_c$, by geometric
minimality~(W1) in Theorem~\ref{exhaustion:package}(3), $Z$ is locally a
smooth graph $t=u(y)\ge 0$ in Fermi coordinates over $\partial_0\Omega_c$
solving $H_{e^{2f}g}(\operatorname{graph}u)=0$. By Stampacchia's lemma,
$\nabla u=0$ and $\nabla^2 u=0$ a.e.\ on $\{u=0\}$, hence
$H^{\mathrm{in}}_{\partial_0\Omega_c,\,e^{2f}g}(y)=0$ for
$\mathcal{H}^n$-a.e.\ $y\in\{u=0\}$. By \eqref{exhaustion:avoid_hyp},
$\mathcal{H}^n(\{u=0\})=0$. Since $\operatorname{reg}_b(Z)\subset\partial_0\Omega_c$
is $(n-1)$-dimensional and $\dim_{\mathcal{H}}(\operatorname{Sing}Z)\le n-7$,
we obtain $\mathcal{H}^n(Z\cap\partial_0\Omega_c)=0$. Because $V_Z$ is
nonzero and $n$-rectifiable, $\|V_Z\|(\Omega_c^\circ)=\|V_Z\|(\Omega_c)>0$
(where $\Omega_c^\circ:=\Omega_c\setminus\partial_0\Omega_c$), so we may
fix a point $x_0\in Z\cap\Omega_c^\circ$.

\medskip
\noindent\textit{Step 2: Compact inner continuity level.}
Since $c$ is a continuity point of $s\mapsto|\Omega_s|$ and
$\{x_0\}\Subset\Omega_c$, \eqref{exhaustion:noslit} gives
$x_0\in\Omega_s$ for all $s>c$ sufficiently close to $c$. Since
continuity points of $s\mapsto|\Omega_s|$ are dense and
$\mathcal{E}_\partial$ is countable, choose a continuity point
$c_1\in(c,c_0)\setminus\mathcal{E}_\partial$ with $x_0\in\Omega_{c_1}$.
By Section~\ref{exhaustion:subsec_atw}, $[\Omega_{c_1}]\Subset\Omega_c$ is
compact in $\Omega_c$. Applying \eqref{exhaustion:noslit} once more at the
continuity point $c_1$, choose $c'\in(c_1,c_0)\setminus\mathcal{E}_\partial$
so close to $c_1$ that
\begin{equation}\label{exhaustion:x0_in}
 x_0\in\Omega_{c'}.
\end{equation}

\medskip
\noindent\textit{Step 3: Two-sheeted crossing-parity cover along $Z$.}
Because $\Omega_c$ is a smooth manifold-with-boundary $\partial_0\Omega_c$,
the inclusion $\Omega_c^\circ\hookrightarrow\Omega_c$ is a homotopy
equivalence. Since $\operatorname{Sing}Z$ has codimension at least $8$ in
$\Omega_c^\circ$, any homotopy in $\Omega_c^\circ$ between two loops in
$\Omega_c^\circ\setminus\operatorname{Sing}Z$ perturbs relative to its
ends to miss $\operatorname{Sing}Z$ and be transverse to the smooth
hypersurface $Z^\circ\setminus\operatorname{Sing}Z$
($Z^\circ:=Z\cap\Omega_c^\circ$). Thus mod-$2$ intersection with
$Z^\circ\setminus\operatorname{Sing}Z$ defines a group homomorphism
$\varphi_Z:\pi_1(\Omega_c)\cong\pi_1(\Omega_c^\circ)\to\mathbb{Z}/2\mathbb{Z}$.

Let $\pi:\widetilde{\Omega}_c\to\Omega_c$ be the connected Riemannian
covering corresponding to $\ker(\varphi_Z)$ (so $\pi$ is $1$-sheeted if
$\varphi_Z=0$ and $2$-sheeted if $\varphi_Z\neq 0$), equipped with the
pullback metric $\pi^* g$. Let $W_0$ be the connected component of
$\Omega_c\setminus Z$ containing the connected set $\overline{E}_0$.
Every loop in $W_0\cap\Omega_c^\circ$ avoids $Z$ and hence lies in
$\ker(\varphi_Z)$; by covering space theory, $W_0$ lifts isometrically to
a connected open subset $\widetilde{W}_0^+\subset\widetilde{\Omega}_c$
(a connected component of $\widetilde{\Omega}_c\setminus\pi^{-1}(Z)$)
containing the isometric lifts $\widetilde{K}_0\Subset\widetilde{E}_0$ of
$K_0\Subset E_0$, with $\pi(\overline{\widetilde{E}}_0)=\overline{E}_0$
since $\overline{E}_0\Subset W_0$. Moreover, $\widetilde{W}_0^+$ lies strictly on
\emph{one} side of $\pi^{-1}(Z)$ near every point
$p\in\operatorname{reg}_i(\pi^{-1}(Z))\cap\widetilde{\Omega}_c^\circ$: if
$\widetilde{W}_0^+$ lay on both sides near such $p$, joining the two sides
inside the path-connected interior
$\widetilde{W}_0^+\cap\widetilde{\Omega}_c^\circ$ and closing across $p$
would produce a loop in
$\widetilde{\Omega}_c^\circ\setminus\operatorname{Sing}(\pi^{-1}(Z))$
projecting to an element of $\ker(\varphi_Z)$ with mod-$2$ crossing number
$1$, a contradiction. By continuity, $\widetilde{W}_0^+$ also lies on a
single side of $\pi^{-1}(Z)$ near every orthogonal point
$p\in\operatorname{reg}_b(\pi^{-1}(Z))$ (each side of $\pi^{-1}(Z)$ in a
small Fermi half-ball meets $\widetilde{\Omega}_c^\circ$).

Let $\widetilde{W}_1^+$ be the connected component of
$\widetilde{W}_0^+\cap\pi^{-1}(\Omega_{c_1})$ containing $\widetilde{E}_0$,
and set $W_1:=\pi(\widetilde{W}_1^+)\subset\Omega_{c_1}\setminus Z$. Then
$\pi|_{\widetilde{W}_1^+}:\widetilde{W}_1^+\to W_1$ is a global isometry,
$\overline{\widetilde{W}_1^+}\subset\pi^{-1}([\Omega_{c_1}])\Subset\widetilde{\Omega}_c$
is \emph{compact} inside the smooth manifold-with-boundary
$\widetilde{\Omega}_c$, and
\[
 \partial_{\widetilde{\Omega}_c}\widetilde{W}_1^+
 \subset\pi^{-1}(\Gamma_{c_1})\cup\pi^{-1}(Z).
\]

\medskip
\noindent\textit{Step 4: Global maximal $\mathcal{F}_{c'}$-minimizer and strict separation.}
Let $\widetilde{\Omega}_{c'}^*$ be the maximal-volume minimizer of
$\mathcal{F}_{c'}(F)=P(F;\widetilde{\Omega}_c)+c'|F|$ among all
finite-perimeter sets $\widetilde{K}_0\subset F\subset\widetilde{W}_1^+$;
it exists by BV compactness inside the compact set
$\pi^{-1}([\Omega_{c_1}])\Subset\widetilde{\Omega}_c$ and submodularity.
First we verify that $\widetilde{E}_0\subset\widetilde{\Omega}_{c'}^*$
(so the lower obstacle $\widetilde{K}_0\Subset\widetilde{E}_0$ is strictly
inactive): because $\widetilde{E}_0\Subset\widetilde{W}_1^+$ is the
isometric lift of the $\mathcal{F}_{c_0}$-minimizer $E_0\Subset U$ above
$K_0$, comparing $\pi(\widetilde{\Omega}_{c'}^*\cap\widetilde{E}_0)$
against $E_0$ in $\mathcal{F}_{c_0}$ and
$\widetilde{\Omega}_{c'}^*\cup\widetilde{E}_0\subset\widetilde{W}_1^+$
against $\widetilde{\Omega}_{c'}^*$ in $\mathcal{F}_{c'}$ and applying
submodularity gives
$(c_0-c')|\widetilde{E}_0\setminus\widetilde{\Omega}_{c'}^*|\le 0$. Since
$c_0>c'$, we obtain $\widetilde{E}_0\subset\widetilde{\Omega}_{c'}^*$, and
therefore $\widetilde{K}_0\Subset\widetilde{E}_0\subset\widetilde{\Omega}_{c'}^*$.
For every $q\in[\widetilde{\Omega}_{c'}^*]\setminus\widetilde{K}_0$,
deleting small balls $B_s(q)$ with $s<\min(\operatorname{dist}_{\widetilde{\Omega}_c}(q,\widetilde{K}_0),r_0)$
and $s$ smaller than the local isometric trivialization radius of
$\pi:\widetilde{\Omega}_c\to\Omega_c$ at $q$ gives an admissible inward
competitor, so the lower volume density bound \eqref{exhaustion:lower_vol}
transfers isometrically from $N$ to $\widetilde{\Omega}_c$:
$|\widetilde{\Omega}_{c'}^*\cap B_s(q)|\ge c_{\mathrm{vol}} s^{n+1}$ for
all such $s>0$.

We claim that the compact contact set
$K:=[\widetilde{\Omega}_{c'}^*]\cap\partial_{\widetilde{\Omega}_c}\widetilde{W}_1^+$
is empty. First check regular points of the full lifted barriers
$\pi^{-1}(\Gamma_{c_1})$ and $\pi^{-1}(Z)$:
\begin{enumerate}
\item[(a)] Suppose $q\in K\cap\operatorname{reg}(\pi^{-1}(\Gamma_{c_1}))$.
Since $\widetilde{\Omega}_{c'}^*\subset\widetilde{W}_1^+\subset\pi^{-1}(\Omega_{c_1})$,
$\pi^{-1}(\Gamma_{c_1})$ has geometric constant outward mean curvature
$c_1<c'$ with respect to $\pi^{-1}(\Omega_{c_1})$,
$\mathcal{H}^n(\Gamma_{c_1}\cap\partial_0 U)=0$ (as
$c_1\notin\mathcal{E}_\partial$), and $\pi^{-1}(\Omega_{c_1})$ lies on the
non-pinched side at any boundary-parallel touching point,
Lemma~\ref{exhaustion:calib} applied with $D=\pi^{-1}(\Omega_{c_1})$
immediately forces $q\notin[\widetilde{\Omega}_{c'}^*]$ (regardless of
whether $q$ also lies on $\pi^{-1}(Z)$).
\item[(b)] Suppose $q\in K\cap\operatorname{reg}(\pi^{-1}(Z))$. In the
metric $g$, geometric minimality~(W1) of $Z$ in $e^{2f}g$ and the
conformal mean curvature formula give
$|H_{\pi^{-1}(Z)}|_{\pi^* g}\le n|\nabla f|_g\le c/2<c'$ on
$\operatorname{reg}(\pi^{-1}(Z))$ by \eqref{exhaustion:avoid_hyp}. If
$q\in\operatorname{reg}_i(\pi^{-1}(Z))\cap\partial_0\widetilde{\Omega}_c$
is a boundary-parallel touching point with $\widetilde{W}_0^+$ meeting the
pinched side $\{0<t<u(y)\}$, then near $q$ the connected epigraph
$\{t>u(y)\}$ must be disjoint from $\widetilde{W}_0^+$ (else
$\widetilde{W}_0^+$ would contain all of $\{t>u(y)\}$ near $q$, and taking
a point $(y_*,t_*)\in\widetilde{W}_0^+\cap\{0<t<u(y)\}$ near $q$ and moving
vertically upward to $(y_*,u(y_*))$ produces an interior regular point
$(y_*,u(y_*))$ with $u(y_*)>0$ where $\widetilde{W}_0^+$ occupies both sides
of $\pi^{-1}(Z)$, contradicting Step~3), so
$\widetilde{W}_0^+\cap B_s(q)\subset\{0\le t<u(y)\}$ (with interior
portion in $\{0<t<u(y)\}$) and hence
$|\widetilde{\Omega}_{c'}^*\cap B_s(q)|\le|\widetilde{W}_0^+\cap B_s(q)|=O(s^{n+2})$,
contradicting the lower volume density $c_{\mathrm{vol}} s^{n+1}$. Otherwise (interior,
orthogonal boundary, or non-pinched touching point, where
$\mathcal{H}^n(\pi^{-1}(Z)\cap\partial_0\widetilde{\Omega}_c)=0$ by
Step~1 and $\widetilde{W}_0^+$ lies on a single side of $\pi^{-1}(Z)$ in a
neighborhood of $q$), Lemma~\ref{exhaustion:calib} applied with
$D=\widetilde{W}_0^+$ and $b=c/2<c'$ forces
$q\notin[\widetilde{\Omega}_{c'}^*]$.
\end{enumerate}
Hence $K\subset\operatorname{Sing}(\pi^{-1}(\Gamma_{c_1}))\cup\operatorname{Sing}(\pi^{-1}(Z))$,
which has $\dim_{\mathcal{H}}(K)\le n-7$ and $\mathcal{H}^{n-2}(K)=0$.
Set $\widetilde{U}_{\mathrm{amb}}:=\widetilde{\Omega}_c\setminus\widetilde{K}_0$,
and define the canonical relatively open representative of
$\widetilde{\Omega}_{c'}^*$ in $\widetilde{U}_{\mathrm{amb}}$ by
\[
 F_1:=\widetilde{U}_{\mathrm{amb}}\setminus\operatorname{spt}\bigl(\mathbf{1}_{\widetilde{U}_{\mathrm{amb}}\setminus\widetilde{\Omega}_{c'}^*}\,d\operatorname{vol}_g\bigr).
\]
Away from $K$, $\widetilde{\Omega}_{c'}^*$ is an unconstrained local
$\mathcal{F}_{c'}$-minimizer in $\widetilde{U}_{\mathrm{amb}}$, so its
open density-one representative has boundary of optimal regularity, zero
interior touching points ($\operatorname{Touch}=\emptyset$), and
geometric constant outward mean curvature $c'$, and coincides with $F_1$
on $\widetilde{U}_{\mathrm{amb}}\setminus K$; since $\mathcal{H}^n(K)=0$,
we have $|F_1\triangle\widetilde{\Omega}_{c'}^*|=0$ in
$\widetilde{U}_{\mathrm{amb}}$. Because
$\operatorname{Sing}(\pi^{-1}(\Gamma_{c_1}))$ and
$\operatorname{Sing}(\pi^{-1}(Z))$ have codimension at least $8$, and
$\mathcal{H}^n(\pi^{-1}(Z)\cap\partial_0\widetilde{\Omega}_c)=0$ by
Step~1 (while $|\pi^{-1}(Z)|$ has positive varifold mass in every ball
centered on $\pi^{-1}(Z)$ by monotonicity, and $\Gamma_{c_1}$ has
$\mathcal{H}^n(\Gamma_{c_1}\cap\partial_0 U)=0$), every
ball $B_s(q)$ around any $q\in\pi^{-1}(\Gamma_{c_1})\cup\pi^{-1}(Z)$
meets $\operatorname{reg}_i(\pi^{-1}(\Gamma_{c_1}))\cap\widetilde{\Omega}_c^\circ$
or $\operatorname{reg}_i(\pi^{-1}(Z))\cap\widetilde{\Omega}_c^\circ$,
near which the opposite side is a nonempty open subset of
$\widetilde{\Omega}_c\setminus\overline{\widetilde{W}_1^+}$ (by Step~3,
$\widetilde{W}_1^+$ lies strictly on one side of $\pi^{-1}(Z)$ at every
regular interior point), where $\widetilde{\Omega}_{c'}^*$ vanishes;
hence $\pi^{-1}(\Gamma_{c_1})\cup\pi^{-1}(Z)\subset\widetilde{U}_{\mathrm{amb}}\setminus F_1$.
Combined with the lower volume density
$|F_1\cap B_s(q)|=|\widetilde{\Omega}_{c'}^*\cap B_s(q)|\ge c_{\mathrm{vol}} s^{n+1}>0$
for every $q\in K$, this gives
$S_1:=\partial F_1\cap\widetilde{U}_{\mathrm{amb}}=\operatorname{spt}|D\mathbf{1}_{F_1}|\cap\widetilde{U}_{\mathrm{amb}}$
identically and $K\subset S_1$. Adjoining the closed null set $K$ to the
singular locus outside $K$ gives the enlarged closed exceptional set
$\mathcal{S}_1:=\operatorname{Sing}(S_1\setminus K)\cup K\subset S_1$
with $\dim_{\mathcal{H}}(\mathcal{S}_1)\le n-7$ and
$\mathcal{H}^{n-2}(\mathcal{S}_1)=0$. For every compactly supported
$\zeta\in C_c^\infty(\Sigma_1)$ on $\Sigma_1:=S_1\setminus\mathcal{S}_1$,
because $\operatorname{Touch}(\Sigma_1)=\emptyset$ and
$\operatorname{supp}\zeta\Subset\widetilde{W}_1^+\setminus\widetilde{K}_0$
stays at strictly positive distance from
$\widetilde{K}_0\cup\partial_{\widetilde{\Omega}_c}\widetilde{W}_1^+$,
extending $\zeta\nu_{\mathrm{out}}$ to a smooth tangential field
$X\in\mathfrak{X}^{\mathrm{tan}}(\widetilde{W}_1^+\setminus\widetilde{K}_0)$
supported in a thin tubular neighborhood of $\operatorname{supp}\zeta$
produces globally admissible competitors
$\widetilde{K}_0\subset\phi_\tau(\widetilde{\Omega}_{c'}^*)\subset\widetilde{W}_1^+$
for all small $|\tau|$, yielding strong free-boundary scalar stability
\eqref{exhaustion:stability} on all of $\Sigma_1$; Step~0 of
Theorem~\ref{exhaustion:blps_c} then extends global constant-$c'$
tangential first variation \eqref{exhaustion:global_fv} and, on every
compact $K'\Subset\widetilde{U}_{\mathrm{amb}}$, produces smooth
$2$-capacity cutoffs $\chi_m$ vanishing near $\mathcal{S}_1\cap K'$ with
$\chi_m\to 1$ pointwise on $\Sigma_1\cap K'$ and
$\int_{\Sigma_1\cap K'}|\nabla_{\Sigma_1}\chi_m|^2\to 0$. Passing from
$\mathcal{S}_1$ to the genuine closed singular set
$\operatorname{Sing}(S_1)\subset\mathcal{S}_1$ by the exact same
four-step verification as for $E(a)$ above (density of $\Sigma_1\cap B$
giving phase switching across both sides --- including every connected
lower pocket at any tangentially touching chart --- and
$H^{\mathrm{out}}_{S_1}=c'$ by continuity on
newly smooth patches, density of $\partial(\Sigma_1\cap B)$ and
\eqref{exhaustion:global_fv} giving orthogonality at any newly smooth
free face, and scalar cutoffs $\varphi\chi_m$ extending
\eqref{exhaustion:stability} across $K\cap\operatorname{reg}(S_1)$ to all
of $\operatorname{reg}(S_1)$). Moreover, $F_1\subset\widetilde{U}_{\mathrm{amb}}$
is a local inward $\mathcal{F}_{c'}$-minimizer in
$\widetilde{U}_{\mathrm{amb}}=\widetilde{\Omega}_c\setminus\widetilde{K}_0$:
for every relatively compact open $D\Subset\widetilde{U}_{\mathrm{amb}}$
and every finite-perimeter subset $G\subset F_1$ with
$\operatorname{spt}(\mathbf{1}_{F_1\setminus G})\Subset D$, setting
$\widetilde{G}:=G\cup\widetilde{K}_0$ produces an admissible global
competitor $\widetilde{K}_0\subset\widetilde{G}\subset\widetilde{\Omega}_{c'}^*\subset\widetilde{W}_1^+$
differing from $\widetilde{\Omega}_{c'}^*$ compactly inside $D$, whence
$P_g(F_1;D)+c'|F_1\setminus G|_g\le P_g(G;D)$. Thus $F_1$ and $S_1$
satisfy all hypotheses of Theorem~\ref{core:maxp}(b) in
$\widetilde{U}_{\mathrm{amb}}=\widetilde{\Omega}_c\setminus\widetilde{K}_0$.
Now if $q\in K\cap\operatorname{Sing}(\pi^{-1}(\Gamma_{c_1}))$, applying
Theorem~\ref{core:maxp}(b)(i) in $\widetilde{U}_{\mathrm{amb}}$ to $F_1$
against the phase boundary $S_2=\pi^{-1}(\Gamma_{c_1})$ (satisfying the
lower volume density bound \eqref{exhaustion:lower_vol} with $c'>c_1$)
yields a contradiction; if $q\in K\cap\operatorname{Sing}(\pi^{-1}(Z))$,
applying Theorem~\ref{core:maxp}(b)(ii) in $\widetilde{U}_{\mathrm{amb}}$
to $F_1$ against the \emph{full} unit-weight lifted support
$S_2=\pi^{-1}(Z)$ yields a contradiction: indeed, although $Z$ is only
relatively closed in $\Omega_c$ (not necessarily compactly supported in
$\Omega_c$), applying the local horizontal-field projection step in the
proof of Lemma~\ref{core:decompose} on each smooth coordinate or touching
graph chart of $\operatorname{reg}(Z)$ in $(\Omega_c,\partial_0\Omega_c,e^{2f}g)$
shows that the integer sheet multiplicity $m\in\mathbb{Z}_{\ge 1}$ of
$V_Z$ is locally constant on $\operatorname{reg}(Z)$ (hence constant
$\ge 1$ on each connected component of $\operatorname{reg}(Z)$, with
full-ball density $\Theta^n(\|V_Z\|,\cdot)=m$ on $\operatorname{reg}_i(Z)$
and $m/2$ along the orthogonal free-boundary edge $\operatorname{reg}_b(Z)$,
so $\Theta^n(\|V_Z\|,\cdot)=m$ $\mathcal{H}^n$-a.e.\ on $\operatorname{reg}(Z)$);
therefore the unit-weight
integral varifold $|Z|$ has locally finite mass in $\Omega_c$
($\||Z|\|\le\|V_Z\|$), satisfies~(W1) and~(W2) on $\operatorname{reg}(Z)$
by hypothesis, and is free-boundary stationary in
$(\Omega_c\setminus\operatorname{Sing}Z,e^{2f}g)$, whence applying
\cite[Proposition~B.5]{BLPS26} locally on precompact open balls
$W'\Subset\Omega_c$ (using $\mathcal{H}^{n-2}(\operatorname{Sing}Z)=0$)
extends free-boundary stationarity of $|Z|$ to all of
$(\Omega_c,e^{2f}g)$. Lifting via the local isometry $\pi$, the
multiplicity-one integral varifold $|\pi^{-1}(Z)|$ is free-boundary
stationary in $(\widetilde{\Omega}_c,e^{2(f\circ\pi)}\pi^*g)$, satisfies
optimal regularity and~(W1)--(W2), is disjoint from $F_1$, and obeys
$n|\nabla(f\circ\pi)|_{\pi^* g}\le c/2<c'$, giving the desired
contradiction via Theorem~\ref{core:maxp}(b)(ii).
Therefore $K=\emptyset$.

\medskip
\noindent\textit{Step 5: Short-path lifting, ATW induction, and contradiction.}
Replace $\widetilde{\Omega}_{c'}^*$ by the global relatively open
representative $F_{\mathrm{global}}:=F_1\cup\widetilde{K}_0$ (still
denoted $\widetilde{\Omega}_{c'}^*$). Because
$\widetilde{K}_0\Subset\widetilde{E}_0\subset\widetilde{\Omega}_{c'}^*$
a.e.\ and $\widetilde{E}_0$ is relatively open, every point of
$\widetilde{E}_0\setminus\widetilde{K}_0$ has a relatively open ball in
$\widetilde{U}_{\mathrm{amb}}=\widetilde{\Omega}_c\setminus\widetilde{K}_0$
on which $\mathbf{1}_{\widetilde{U}_{\mathrm{amb}}\setminus\widetilde{\Omega}_{c'}^*}=0$
a.e., giving $\widetilde{E}_0\setminus\widetilde{K}_0\subset F_1$ and
hence $F_{\mathrm{global}}=F_1\cup\widetilde{E}_0$. Thus
$F_{\mathrm{global}}$ is relatively open in $\widetilde{\Omega}_c$
across $\partial\widetilde{K}_0$, coincides almost everywhere with the
original global minimizer, contains $\widetilde{E}_0$ (and
$\widetilde{K}_0$) strictly in its relative interior (so
$\overline{\widetilde{E}}_0\subset[\widetilde{\Omega}_{c'}^*]$), and has
relative boundary $\partial_{\widetilde{\Omega}_c}F_{\mathrm{global}}=S_1$
of zero $(n+1)$-volume by optimal regularity (with no interface on
$\widetilde{K}_0$). Since
$[\widetilde{\Omega}_{c'}^*]\Subset\widetilde{W}_1^+$ is compact and
$\pi|_{\widetilde{W}_1^+}:\widetilde{W}_1^+\to W_1$ is a global isometry,
the compact set $\pi([\widetilde{\Omega}_{c'}^*])$ lies inside the open
set $W_1\subset\Omega_{c_1}\setminus Z$ and therefore has strictly
positive ambient distance in $N$ from the compact boundary
$\partial_N W_1\subset\Gamma_{c_1}\cup Z$:
\[
 \delta_*:=\operatorname{dist}_N\!\left(\pi([\widetilde{\Omega}_{c'}^*]),\,\partial_N W_1\right)>0.
\]
Run the ATW iteration \eqref{exhaustion:step} in $U$ at coefficient $c'$
with step size $h\in(0,h_0)$ satisfying $C_1\sqrt{h}<\delta_*/4$. We prove
by induction on $i\ge 0$ that $[E^i]\subset\pi([\widetilde{\Omega}_{c'}^*])$.

For $i=0$, $[E^0]=\overline{E}_0=\pi(\overline{\widetilde{E}}_0)\subset\pi([\widetilde{\Omega}_{c'}^*])$.
Assume $[E^i]\subset\pi([\widetilde{\Omega}_{c'}^*])$. For any
$x\in[E^{i+1}]$, \eqref{exhaustion:advance} furnishes a point
$y\in[E^i]\subset\pi([\widetilde{\Omega}_{c'}^*])$ with
$\operatorname{dist}_N(x,y)\le C_1\sqrt{h}<\delta_*/4$. Choose any
piecewise smooth path $\gamma$ in $(N,g)$ joining $y$ to $x$ of length
$<\delta_*/2<\delta_*$; since $\operatorname{dist}_N(y,\partial_N W_1)\ge\delta_*$,
$\gamma$ cannot meet $\partial_N W_1$ and therefore stays wholly inside
$W_1$. Thus $[E^{i+1}]\Subset W_1$, so $E^{i+1}$ lifts uniquely under the
global isometry $(\pi|_{\widetilde{W}_1^+})^{-1}$ to a finite-perimeter
set $\widetilde{E}^{i+1}\Subset\widetilde{W}_1^+$ containing
$\widetilde{K}_0$ with compact closure
$[\widetilde{E}^{i+1}]=(\pi|_{\widetilde{W}_1^+})^{-1}([E^{i+1}])\Subset\widetilde{W}_1^+$.
Write $d_i(x):=\operatorname{dist}_N(x,[E^i])\ge 0$. Comparing
$\pi(\widetilde{E}^{i+1}\cap\widetilde{\Omega}_{c'}^*)$ against $E^{i+1}$
in \eqref{exhaustion:step} and
$\widetilde{E}^{i+1}\cup\widetilde{\Omega}_{c'}^*\subset\widetilde{W}_1^+$
against $\widetilde{\Omega}_{c'}^*$ in $\mathcal{F}_{c'}$, adding the two
inequalities, and applying submodularity of relative perimeter gives
\[
 h^{-1}\int_{\widetilde{E}^{i+1}\setminus\widetilde{\Omega}_{c'}^*}(d_i\circ\pi)\,d\operatorname{vol}_{\pi^*g}\le 0.
\]
If $\tilde{x}\in\widetilde{E}^{i+1}\setminus\widetilde{\Omega}_{c'}^*$ has
$d_i(\pi(\tilde{x}))=0$, then
$\pi(\tilde{x})\in[E^i]\subset\pi([\widetilde{\Omega}_{c'}^*])$, so
injectivity of $\pi|_{\widetilde{W}_1^+}$ forces
$\tilde{x}\in[\widetilde{\Omega}_{c'}^*]\setminus\widetilde{\Omega}_{c'}^*\subset\partial\widetilde{\Omega}_{c'}^*$,
a set of zero $(n+1)$-volume by optimal regularity of
$\partial\widetilde{\Omega}_{c'}^*$. Thus $d_i\circ\pi>0$ a.e.\ on
$\widetilde{E}^{i+1}\setminus\widetilde{\Omega}_{c'}^*$, forcing
$|\widetilde{E}^{i+1}\setminus\widetilde{\Omega}_{c'}^*|=0$ and hence
$[E^{i+1}]\subset\pi([\widetilde{\Omega}_{c'}^*])$.

Taking $i\to\infty$ gives $[T_{c',h}]\subset\pi([\widetilde{\Omega}_{c'}^*])$
for all sufficiently small $h>0$, and letting $h\downarrow 0$ gives
$[\Omega_{c'}]\subset\pi([\widetilde{\Omega}_{c'}^*])\Subset W_1$.
Since $x_0\in Z\subset\Omega_c\setminus W_1$, every path in $N$ from
$\pi([\widetilde{\Omega}_{c'}^*])\subset W_1$ to $x_0$ must meet
$\partial_N W_1$, giving
$\operatorname{dist}_N([\Omega_{c'}],x_0)\ge\operatorname{dist}_N(\pi([\widetilde{\Omega}_{c'}^*]),\partial_N W_1)=\delta_*>0$,
contradicting \eqref{exhaustion:x0_in}.
\end{proof}

\section{Realization by finite free-boundary warped ends}\label{collar:sec}

We work in the compact connected smooth Riemannian manifold-with-boundary
$(N^{n+1},\partial N,g)$ ($n\ge 7$) furnished by the finite crossing-parity
cover of Proposition~\ref{core:package}, smoothly embedded in a closed
ambient extension $(\widehat N,g)$, containing the relatively open good
core $U\subset N$ with closure $\widehat U$, free boundary
$\partial_0 U = U\cap\partial N$, and finitely many disjoint inward-minimizing
boundary walls $S_1,\dots,S_q$ (each proper on the $U$-side).
Throughout this section we use the admissible exhaustion parameters
$c\downarrow 0$ in $(0,c_0)\setminus\mathcal E_\partial$ (continuity points
of $s\mapsto|\Omega_s|$), initial region
$E_0\Subset U$ (with $K_0\Subset E_0$), and terminal regions
$\Omega_c\Subset U$ with constant-$c$ free-boundary walls
$\Gamma_c = \partial\Omega_c\cap U$ from Theorem~\ref{exhaustion:package}.
(In this section we use the word wall also for $\Gamma_c$ and for its smooth
approximations, although these are not minimal.)
Here relative compactness $A\Subset U$ means $\overline{A}\subset U$ in the
subspace topology of $N$, so $A$ may meet $\partial_0 U$ but stays at positive
distance from $\bigcup_{j=1}^q S_j$. We emphasize that
Section~\ref{collar:selection_subsec} below---specifically the general mod-$2$
relative cycle and adaptive dyadic interpolation preliminaries, the selection
theorem (Lemma~\ref{collar:selection}), and the local annular
almost-minimizing regularity theorem (Lemma~\ref{collar:interior})---applies
unconditionally on arbitrary smooth compact manifolds-with-boundary
$(P,\partial P,h)$ (and relatively open subsets $\mathcal O$ of smooth
manifolds-with-boundary) and is completely independent of the standing
finiteness hypothesis, the good core $U$, and the exhaustion of
Section~\ref{exhaustion:sec} (which is why Proposition~\ref{core:package}
invokes Lemmas~\ref{collar:selection} and~\ref{collar:interior}(a) in the
$q=0$ case without circularity).

For any $x\in\partial N$ and small $r>0$, let $F_{\partial N}(y,t)$ denote
the inward normal exponential map of $\partial N$ ($t=\operatorname{dist}_g(\cdot,\partial N)\ge 0$)
and define the Fermi radius and Fermi half-ball
\[
 \rho_x^{\mathrm F}\bigl(F_{\partial N}(y,t)\bigr)
   := \sqrt{\operatorname{dist}_{\partial N}(y,x)^2 + t^2},
 \qquad
 B_r^{\mathrm F}(x) := \{\rho_x^{\mathrm F} < r\}.
\]
Because $F_{\partial N}^* g = dt^2 + g_t(y)$, we have
$\partial_t(\rho_x^{\mathrm F})^2|_{t=0} = 0$, so every Fermi sphere
$\partial^+ B_r^{\mathrm F}(x) = \{\rho_x^{\mathrm F}=r\}\cap N$ meets
$\partial N$ orthogonally.

\subsection{Regular portions, orthogonal smoothings, and product widths}

Fix an admissible $c\in(0,c_0)\setminus\mathcal E_\partial$ and abbreviate
$\Omega = \Omega_c$, $\Gamma = \Gamma_c$. By Theorem~\ref{exhaustion:package},
$\Gamma = \partial\Omega\cap U$ is the multiplicity-one reduced-boundary
support of $\Omega$, smoothly embedded up to $\partial_0 U$ away from a
closed singular set $\operatorname{Sing}\Gamma$ of Hausdorff dimension at
most $n-7$ (discrete when $n=7$), of geometric constant outward mean
curvature $c$ on $\operatorname{reg}_i(\Gamma)$ and meeting $\partial_0 U$
orthogonally along $\operatorname{reg}_b(\Gamma)$ (satisfying the global
constant-$c$ free-boundary first-variation identity
\eqref{exhaustion:global_fv}), with $\|\Gamma\|(\partial_0 U)=0$, no touching
sheets, and strongly free-boundary scalar stable regular part
$\operatorname{reg}\Gamma$.

\begin{lemma}\label{collar:cover}
Fix $\alpha\in(0,1)$. For each sufficiently small $r>0$ there exist
$J\le C_c r^{-(n-7+\alpha)}$ sets $B_1,\dots,B_J$ of comparable radii
$r_l\in\{r,60r\}$ covering
$\operatorname{Sing}\Gamma\cup\{x\in\operatorname{reg}\Gamma : |A_\Gamma(x)|>C_c/r\}$,
with bounded overlap of their $20$-fold enlargements
(namely $B_{20 r_l}^{\mathrm F}(x_l)$ or $B_{20 r_l}(x_l)$), such that each
$B_l$ is either:
\begin{enumerate}
\item[(a)] a boundary-centered Fermi half-ball $B_{60r}^{\mathrm F}(x_l)$
with $r_l=60r$ and $x_l\in\partial_0 U$, or
\item[(b)] an interior geodesic ball $B_r(x_l)$ with $r_l=r$ and
$x_l\in\Gamma$ whose $20$-fold enlargement $B_{20r}(x_l)$ is disjoint from
$\partial N$.
\end{enumerate}
The part of $\Gamma$ in the union of the $20$-fold enlargements has $n$-area
at most $C_c r^{7-\alpha}$.
\end{lemma}

\begin{proof}
Consider any sequence of centers $x_k\in\Gamma$ and scales $R_k\downarrow 0$.
If $\operatorname{dist}_g(x_k,\partial N)/R_k\to\infty$, dilating $(N,g)$
about $x_k$ by $R_k^{-1}$ yields smooth convergence to Euclidean space
$(\mathbb R^{n+1},g_{\mathrm{Euc}})$; if instead
$\operatorname{dist}_g(x_k,\partial N)/R_k$ remains bounded, recentering
at a nearest boundary point $\bar x_k\in\partial N$ yields smooth convergence
in Fermi coordinates to Euclidean half-space $(\mathbb R^{n+1}_+,g_{\mathrm{Euc}})$.
In both regimes the rescaled walls $\Gamma_k$ have uniformly bounded area
ratios by the bounded-mean-curvature interior and boundary monotonicity
estimates of Step~4 of Theorem~\ref{exhaustion:blps_c} (cf.\ \cite{All72,GLZ20}), are
embedded, two-sided, and strongly free-boundary scalar stable away from a
closed singular set of Hausdorff dimension at most $n-7$, and have geometric
constant mean curvature $c R_k\to 0$.
By Theorem~\ref{exhaustion:blps_c}(1) (with $a_k = c R_k\to 0$), a
subsequence of $\{\Gamma_k\}$ converges in the varifold sense to a
free-boundary stationary, stable integral $n$-varifold in $\mathbb R^{n+1}$
or $\mathbb R^{n+1}_+$ whose singular set has Hausdorff dimension at most
$n-7$, with locally smooth graphical convergence and locally bounded scaled
second fundamental form up to the boundary away from that singular set.

Set $d = n-7+\alpha$. We claim there exist $b>0$ and $M<\infty$ such that for
all sufficiently small $R>0$ and every $x\in\Gamma$, the bad set
$\bigl(\operatorname{Sing}\Gamma\cup\{|A_\Gamma|>M/R\}\bigr)\cap B_R(x)$
can be covered by balls $B_{\theta_j R}(y_j)$ with $y_j\in\Gamma$,
$b\le \theta_j\le 1/4$, and $\sum_j \theta_j^d \le 1/2$.
Indeed, if this fails along a sequence $R_k\downarrow 0$, $b_k\downarrow 0$,
$M_k\uparrow\infty$, pass to a blow-up limit $V_\infty$ as above, using
interior rescaling around $x_k$ if $\operatorname{dist}_g(x_k,\partial N)/R_k\ge 2$
(in which case the rescaled ambient manifold contains the compact interior
window $W := \overline{B}_{3/2}(0)$ with the rescaled closed unit ball
$\overline{B}_1(0)\Subset W$), and boundary recentering at
$\bar x_k\in\partial N$ if $\operatorname{dist}_g(x_k,\partial N)/R_k < 2$
(in which case the rescaled image of $\overline{B}_{R_k}(x_k)$ lies inside
$B_{7/2}^+(0)\Subset W := \overline{B}_4^+(0)$). Since the limiting singular
set $\operatorname{Sing}(V_\infty)\cap W$ has Hausdorff dimension at most
$n-7 < d$, cover it by finitely many open balls $B_{\sigma_j}(z_j)$ of radii
$\sigma_j\le 1/12$ with $\sum_j (3\sigma_j)^d \le 1/2$. On the compact
complement $W\setminus\bigcup_j B_{\sigma_j}(z_j)$, Theorem~\ref{exhaustion:blps_c}(1)
gives local $C^{2,\alpha}$ graphical convergence of $\Gamma_k$ to
$\operatorname{reg}(V_\infty)$ as ordered CMC-$a_k$ graphs
$u_{k,1}\le\dots\le u_{k,Q}$ ($a_k = c R_k > 0$) with uniformly bounded
$C^{2,\alpha}$ norms (hence uniformly bounded $|A_{\Gamma_k}|$ on each sheet).
Moreover, at every fixed $k$, comparing $\Omega_c$ against
$F := \Omega_c\setminus B_s(x)$ ($K_0\subset F\subset\Omega_c$ for small $s$)
in Theorem~\ref{exhaustion:package}(2) gives
$P(\Omega_c;B_s(x))\le\mathcal H^n(\Omega_c\cap\partial^+ B_s(x))$ for a.e.\ $s$,
and integrating the relative isoperimetric inequality yields the
scale-invariant lower volume density $|\Omega_c\cap B_s(x)|_g\ge c_{\mathrm{vol}}s^{n+1}$
at every $x\in\Gamma_c$. Applying the positive-curvature two-gap exclusion argument of
Theorem~\ref{exhaustion:blps_c}(2) to each fixed large $k$ (with $a_k = c R_k > 0$,
genuine phase switching across every sheet of $\Gamma_k=\partial\Omega_k$,
and the scale-invariant volume density $c_{\mathrm{vol}}$) rules out any
touching between consecutive sheets $u_{k,j}\le u_{k,j+1}$ (at both interior
and orthogonal boundary touching points, where the Neumann/oblique boundary
condition forces the same contradiction as in Step~5 of
Theorem~\ref{exhaustion:blps_c}: enclosing
$\Omega_k^c$ contradicts the strict sign $-2a_k<0$ of the Hessian difference,
while enclosing $\Omega_k$ creates a pinched cusp with
$|\Omega_k\cap B_s|=o(s^{n+1})$, contradicting $c_{\mathrm{vol}}$). Thus for
all sufficiently large $k$, the sheets $u_{k,1}<\dots<u_{k,Q}$ are strictly
disjoint, so $\operatorname{Sing}\Gamma_k\cap W\subset\bigcup_j B_{\sigma_j}(z_j)$
and $|A_{\Gamma_k}|$ is uniformly bounded on $W\setminus\bigcup_j B_{\sigma_j}(z_j)$.
Dropping any ball disjoint from $\Gamma_k$ and recentering each remaining
ball on a point of $\Gamma_k$ (at the cost of tripling its radius, which
covers the original ball in the rescaled metric for large $k$) contradicts
the failure on $\overline{B}_{R_k}(x_k)$ for large $k$.

Starting from a finite cover of $\Gamma$ at small fixed scale and iterating
this claim on every ball of radius $>r$ produces a cover of
$\operatorname{Sing}\Gamma\cup\{|A_\Gamma|>M/r\}$ by balls of radii in
$[br,r]$ whose $d$-powers have sum bounded by $C_c$. Taking a maximal
$r$-separated subset of the bad set yields $J_0\le C_c r^{-d}$ geodesic balls
$B_r(x_l)$ ($x_l\in\Gamma$) covering the bad set with bounded overlap of
$20$-fold enlargements. Retain without change every interior ball $B_r(x_l)$
satisfying $\operatorname{dist}_g(x_l,\partial N)\ge 25r$; its $20$-fold
enlargement $B_{20r}(x_l)$ is strictly disjoint from $\partial N$, giving~(b).
For each remaining center $x_l$ with $\operatorname{dist}_g(x_l,\partial N)<25r$,
let $\bar x_l\in\partial_0 U$ be a nearest boundary point (which lies in
$\partial_0 U$ for all sufficiently small $r$ because $\Gamma\Subset U$ stays
at positive distance from $\bigcup_{j=1}^q S_j$); by comparability
of Fermi and ambient distances at small scale, $B_r(x_l)\subset B_{30r}^{\mathrm F}(\bar x_l)$.
Extracting a maximal $30r$-separated subfamily of these boundary centers
$\{\bar x_l\}$ in the intrinsic distance $d_{\partial N}$ of $\partial N$
and doubling their radii to $r_l=60r$ covers every
$B_{30r}^{\mathrm F}(\bar x_l)$ by the balls $B_{60r}^{\mathrm F}(\bar x_{l'})$
of type~(a) (since $\rho^{\mathrm F}_{\bar x_{l'}}(y,t)^2 = d_{\partial N}(\bar x_{l'},y)^2+t^2$),
with bounded overlap of their $20$-fold enlargements
$B_{1200r}^{\mathrm F}(\bar x_{l'})$ (for $1200r$ below the normal injectivity
radius of $\partial N$) and total count $J\le J_0\le C_c r^{-d}$. The area
bound follows from the bounded-mean-curvature interior and boundary
monotonicity estimates of Step~4 of Theorem~\ref{exhaustion:blps_c}
(cf.\ \cite{All72,GLZ20}),
since each $20$-fold enlargement carries $\Gamma$-area at most $C r_l^n\le C' r^n$
and $J r^n\le C_c r^{7-\alpha}$.
\end{proof}

We now construct smooth connected compact domains $P_i\subset\Omega$
(strictly inside the open set $\Omega\subset U$) whose interior walls
$G_i = \overline{\partial P_i\setminus\partial N}$ are smooth up to
$\partial_0 U$, meet $\partial_0 U$ orthogonally along
$\partial_0 G_i = G_i\cap\partial_0 U$, have no interior touching points
with $\partial_0 U$ (detaching cleanly from any non-pinched boundary-parallel
touching set $K_{\mathrm{tan}} := (\operatorname{reg}_i\Gamma)\cap\partial_0 U$),
converge smoothly in $C^\infty$ to $\Gamma$ on every compact subset of
$\operatorname{reg}\Gamma$, and converge to $\overline{\Omega}$ in volume
and relative perimeter (with $|G_i|\to |\Gamma|$).
Since $\dim_{\mathcal H}(\operatorname{Sing}\Gamma)\le n-7$, if
$\operatorname{Sing}\Gamma\neq\emptyset$, cover the compact set
$\operatorname{Sing}\Gamma$ in two stages by finitely many smaller open balls
$\{B_l'\}_{l=1}^{m_i}$ centered at points $x_l\in\operatorname{Sing}\Gamma$
of radii $\rho_l' := \rho_l/2$ whose doubled balls $B_l$ of radii $\rho_l$
satisfy both $\sum_l \rho_l^n\to 0$ and $\max_l\rho_l\to 0$ as $i\to\infty$:
first cover the compact boundary singular set
$\operatorname{Sing}\Gamma\cap\partial_0 U$ by finitely many open Fermi
half-balls $B_{\rho_l'}^{\mathrm F}(x_l)$ ($x_l\in\operatorname{Sing}\Gamma\cap\partial_0 U$);
then cover the remaining compact interior singular subset
$\operatorname{Sing}\Gamma\setminus\bigcup_{\mathrm{bdry}} B_{\rho_l'}^{\mathrm F}(x_l)\subset\operatorname{int}U$
(which lies at strictly positive distance from $\partial N$) by finitely many
interior geodesic balls $B_{\rho_l'}(x_l)$ ($x_l\in\operatorname{Sing}\Gamma\cap\operatorname{int}U$)
with doubled clearance $B_{2\rho_l}(x_l)\cap\partial N = \emptyset$
(i.e.\ $2\rho_l < \operatorname{dist}_g(x_l,\partial N)$) (if
$\operatorname{Sing}\Gamma=\emptyset$, omit the ball excision and set
$m_i := 0$). For each boundary center $x_l\in\operatorname{Sing}\Gamma\cap\partial_0 U$,
let $\widehat B_l$ (resp.\ $\widehat B_l'$) denote the reflected open ambient
Fermi ball $\{(y,t)\in\widehat N : d_{\partial N}(y,x_l)^2 + t^2 < \rho_l^2\}$
(resp.\ $<(\rho_l')^2$) in the signed Fermi chart across $t=0$ (and set
$\widehat B_l := B_l$, $\widehat B_l' := B_l'$ for interior centers), so
$\widehat B_l\cap N = B_l$, $\widehat B_l'\cap N = B_l'$, and
$\bigcup_l\widehat B_l'$ is an open ambient neighborhood of
$\operatorname{Sing}\Gamma$ in $\widehat N$. Because every excision ball is
centered on $\operatorname{Sing}\Gamma$ with $\max_l\rho_l\to 0$, every fixed
compact regular patch $K'\Subset\operatorname{reg}\Gamma$ (together with a
sufficiently small fixed neighborhood of $K'$ in $\widehat N$) is strictly
disjoint from $\bigcup_l\overline{\widehat B_l}$ (and hence from
$\bigcup_l\overline{B}_l$) for all sufficiently large $i$.
Perturbing the radii $\rho_l$ independently by Sard's theorem makes all
excised spheres $\partial^+ B_{\rho_l}^{\mathrm F}(x_l)$ and
$\partial B_{\rho_l}(x_l)$ and all their finite intersections mutually
transverse in $\operatorname{int}U$, and makes all Fermi sphere traces
$\partial^+ B_{\rho_l}^{\mathrm F}(x_l)\cap\partial_0 U$ and their finite
intersections mutually transverse within $\partial_0 U$ (note that every
Fermi sphere meets $\partial_0 U$ orthogonally). Set
$\Gamma^{\mathrm{reg},i} := \Gamma\setminus\bigcup_l B_l$ (and note that
$\overline{\Gamma\setminus\bigcup_l B_l'}\Subset\operatorname{reg}\Gamma$); note that
$K_{\mathrm{tan}}$ may intersect the excised spheres, so we defer wall--sphere
transversality until after detaching the wall cleanly from $K_{\mathrm{tan}}$.

Before passing to the smoothing sequence $i$, we first construct a single
fixed smooth defining function $u_0$ on an open neighborhood
$\mathcal N_{\mathrm{reg}}\subset\widehat N\setminus\operatorname{Sing}\Gamma$
of the entire regular locus $\operatorname{reg}\Gamma$
in the closed ambient extension $\widehat N$ (independent of $i$), such that
on the $N$-side we have
$\{u_0=0\}\cap\mathcal N_{\mathrm{reg}}\cap N = \operatorname{reg}\Gamma$,
$u_0>0$ on $\Omega\cap\mathcal N_{\mathrm{reg}}$ and $u_0<0$ on
$(N\setminus\overline{\Omega})\cap\mathcal N_{\mathrm{reg}}$,
$|\nabla^g u_0|_g>0$ everywhere on $\mathcal N_{\mathrm{reg}}$, and
$\partial_t u_0(y,0)\equiv 0$ everywhere on a collar of the genuine free
boundary $\partial\operatorname{reg}\Gamma$ in $\partial_0 U$ (not at the
tangential-contact locus $K_{\mathrm{tan}}$, where $\nabla^g u_0$ points
normal to $\partial_0 U$ into $\Omega\cap\operatorname{int}(U)$).
Put $X=\widehat N\setminus\operatorname{Sing}\Gamma$ and
$E=\partial\operatorname{reg}\Gamma$. Both $\operatorname{reg}\Gamma$
and $E$ are closed in $X$, since $\Gamma$ is compact and $E$ is the
boundary of the smooth manifold $\operatorname{reg}\Gamma$.

At each point of $E$ choose a signed Fermi box $V_\alpha\subset X$
about $\partial N$, symmetric under $R(y,t)=(y,-t)$, with $t>0$
on the interior side of $N$. All boxes use the same normal exponential
map in a fixed tubular neighborhood of $\partial N$. Their individual
sizes may tend to zero. In local boundary coordinates $y=(y',y_n)$
with $E=\{y_n=t=0\}$ in the box, orthogonal contact gives
\[
 \Gamma\cap V_\alpha=\{y_n=\varphi_\alpha(y',t),\ t\ge0\},
 \qquad
 \varphi_\alpha(y',0)=\partial_t\varphi_\alpha(y',0)=0 .
\]
Choose the sign of $y_n$ so that $h_\alpha=y_n-\varphi_\alpha(y',t)$
is positive on the $\Omega$ side. Extend $\varphi_\alpha$ smoothly to
negative $t$, shrinking the symmetric box if necessary. In particular
$\partial_t h_\alpha(y,0)=0$ on the entire base of the box.

On $V=\bigcup_\alpha V_\alpha$ take a locally finite smooth partition
of unity $\{\psi_\alpha\}$ subordinate to the boxes. Since $R$ is a
smooth involution of $V$ preserving each box, the weights
\[
 \lambda_\alpha=\tfrac12(\psi_\alpha+\psi_\alpha\circ R)
\]
are again a locally finite subordinate partition, and
$\partial_t\lambda_\alpha(y,0)=0$. Thus $h_V=\sum_\alpha
\lambda_\alpha h_\alpha$ satisfies $\partial_t h_V(y,0)=0$ on
$V\cap\partial N$. Only the weights are symmetrized. No reflection
symmetry of the metric or of the hypersurface is required.

Cover $\operatorname{reg}_i\Gamma$ by open charts in $X\setminus E$
with local defining functions given by signed distance in $\widehat N$,
positive toward $\Omega$. At $K_{\mathrm{tan}}$ this direction points
into $N$, since the lower pinched side would violate the lower volume
density of $\Omega$ proved in Lemma~\ref{collar:cover}. Patch these
functions by a smooth partition of unity on the union $W$ of the charts.
Call the result $h_W$. On $\mathcal N_{\mathrm{reg}}=V\cup W$, set
\[
 u_0=\chi_V h_V+\chi_W h_W
\]
using a smooth partition of unity subordinate to $\{V,W\}$, with
each product extended by zero off its defining open set. The relative
support of $\chi_W$ is closed in $\mathcal N_{\mathrm{reg}}$ and
contained in $W$, hence misses $E$. Consequently $u_0=h_V$ on an
open neighborhood of all of $E$, even when $E$ is noncompact.
If $E$ is empty, use $u_0=h_W$ alone.

On the $N$ side every local function has the prescribed sign and
vanishes exactly on the regular wall. Along the wall their gradients
are positive multiples of the same inward normal, so the gradient of
the convex combination is nonzero there. Shrink $\mathcal N_{\mathrm{reg}}$
to the open set where $|\nabla^g u_0|_g>0$. We have obtained the required
signs and $\partial_t u_0(y,0)=0$ on the open free-edge neighborhood
$\mathcal C'=(\mathcal N_{\mathrm{reg}}\setminus
\operatorname{supp}\chi_W)\cap\partial_0 U$ of $E$, with the support
taken before shrinking (set $\mathcal C'=\emptyset$ if $E=\emptyset$).
Now for each $i$, restrict this fixed $u_0$ to the stage-$i$ compact defining
neighborhood $\overline{W_i^{\mathrm{def}}}\Subset\mathcal N_{\mathrm{reg}}$
of $\overline{\Gamma^{\mathrm{reg},i}}$ constructed below,
and choose a generic sufficiently small regular value $\sigma_i\downarrow 0$
(much smaller than $\min_l\rho_l$ and the focal radius of $\Gamma^{\mathrm{reg},i}$)
by Sard's theorem applied to $u_0$ restricted to every finite intersection of
the excised spheres (both in $\operatorname{int}U$ and along their free
traces in $\partial_0 U$). Then on the $N$-side inside $W_i^{\mathrm{def}}$,
the shifted wall $\{u_0 = \sigma_i\}\cap W_i^{\mathrm{def}}$ lies strictly
inside $\Omega$, detaches cleanly
from $K_{\mathrm{tan}}$ into $\Omega\cap\operatorname{int}(U)$, meets
$\partial_0 U$ orthogonally everywhere along its free boundary
$\{u_0=\sigma_i\}\cap W_i^{\mathrm{def}}\cap\partial_0 U$ (which for small
$\sigma_i$ lies inside $\mathcal C'$, where
$\partial_t(u_0-\sigma_i)(y,0)\equiv 0$, as verified by compactness below),
and is transverse
(both in $\operatorname{int}U$ and along its free face in $\partial_0 U$) to
all excised spheres and all their finite intersections, so the active outward
normals at every corner of $\Omega\setminus(\{u_0\le\sigma_i\}\cup\bigcup_l\overline{B}_l)$
are linearly independent.

To define the smoothed domain globally across all of $\Omega$ and consistently
across all overlapping corner charts, we build a single finite list of
$1+m_i$ globally defined smooth saturated defining functions
$(\tilde u_0,\tilde u_1,\dots,\tilde u_{m_i})$ on $\overline{\Omega}$
(extending smoothly across $\partial_0 U$) at each fixed stage~$i$, with only
the $N$-side values entering the minimum below. First choose an open
ambient neighborhood $V_i^{\mathrm{sing}}\subset\widehat N$ of
$\operatorname{Sing}\Gamma$ with
$\overline{V_i^{\mathrm{sing}}}\subset\bigcup_l\widehat B_l'$ (empty when
$m_i=0$) and fix a smooth cutoff $\eta_i\in C^\infty(\widehat N,[0,1])$ equal
to $1$ on $\widehat N\setminus\bigcup_l\widehat B_l'$ (hence equal to $1$ on
$N\setminus\bigcup_l B_l'$) and $0$ on an open ambient neighborhood of
$\overline{V_i^{\mathrm{sing}}}$ in $\widehat N$, chosen even in $t$ in
signed Fermi coordinates near $\partial_0 U$ so that
$\partial_t\eta_i(y,0)\equiv 0$ everywhere on $\partial_0 U$. Then
$\operatorname{supp}(\eta_i)\cap\Gamma\Subset\operatorname{reg}\Gamma\subset\mathcal N_{\mathrm{reg}}$,
so the compact set
$K_i^{\mathrm{far}} := (\overline{\Omega}\cap\operatorname{supp}(\eta_i))\setminus\mathcal N_{\mathrm{reg}}$
(possibly empty) is disjoint from $\Gamma$; fix a sufficiently small positive
lower bound $d_i>0$ strictly less than $\operatorname{dist}_g(K_i^{\mathrm{far}},\Gamma)$
(taking any small $d_i>0$ when $K_i^{\mathrm{far}}=\emptyset$, with
$\{x\in\overline{\Omega}\cap\operatorname{supp}(\eta_i) : \operatorname{dist}_g(x,\Gamma)\le d_i/2\}\subset\mathcal N_{\mathrm{reg}}$).
Setting
$W_i^{\mathrm{def}} := \{x\in\overline{\Omega}\cap\operatorname{supp}(\eta_i) : \operatorname{dist}_g(x,\Gamma)<d_i/2\}\Subset\mathcal N_{\mathrm{reg}}$,
$u_0$ is smoothly defined everywhere on an ambient neighborhood of
$\overline{W_i^{\mathrm{def}}}$ in $\widehat N$ (covering the entire
near-wall part of the transition region of $\eta_i$, while the constant
extension $2\theta_i$ covers the remainder
$(\overline{\Omega}\cap\operatorname{supp}(\eta_i))\setminus W_i^{\mathrm{def}}$).
On the compact layer
$L_i := \overline{\Omega}\cap\operatorname{supp}(\eta_i)\cap\{\operatorname{dist}_g(\cdot,\Gamma)=d_i/2\}\subset\Omega\cap\mathcal N_{\mathrm{reg}}$,
$u_0>0$, so we fix any positive lower bound $m_i'>0$ such that $u_0\ge m_i'$
on $L_i$ (taking any $m_i'>0$ if $L_i=\emptyset$).
Let $u_l := (d_{\partial N}(y,x_l)^2 + t^2 - \rho_l^2)/(2\rho_l)$ on the
signed Fermi chart of $\widehat B_l$ for boundary balls (matching
$((\rho_{x_l}^{\mathrm F})^2 - \rho_l^2)/(2\rho_l)$ on $N$ with
$\partial_t u_l(y,0)\equiv 0$) and
$u_l := (\operatorname{dist}_g(\cdot,x_l)^2 - \rho_l^2)/(2\rho_l)$ for interior
balls, so $u_l \le -\frac{3}{8}\rho_l \le -3 c_i$ everywhere on
$\overline{B_l'}$ with $c_i := \frac{1}{8}\min_l\rho_l > 0$ (when $m_i=0$,
fix any $c_i>0$ small enough below). Choose $\sigma_i\in(0,\min(c_i/4, m_i'/8))$
generic as above and small enough that the narrow active band
\[
 \mathcal B_i := \bigl\{x\in W_i^{\mathrm{def}} : |u_0(x)-\sigma_i| \le \sigma_i/2\bigr\}
\]
meets $\partial_0 U$ solely inside the open free-edge neighborhood
$\mathcal C'\subset\partial_0 U$ of $\partial\operatorname{reg}\Gamma$ where
$\partial_t u_0(y,0)\equiv 0$. (Indeed, every point
$y\in\mathcal B_i\cap\partial_0 U$ satisfies $u_0(y)\ge\sigma_i/2>0$, hence
$y\in\Omega\cap\partial_0 U$; near any tangential-contact point
$q\in K_{\mathrm{tan}}$, the scale-invariant lower volume density of $\Omega$
(from Lemma~\ref{collar:cover}) rules out a lower pinched side, so $\Omega$
lies strictly on the upper side $\{t>v(y)\}$
with $v\ge 0$, whence $u_0(\cdot,0)\le 0$ on $\partial_0 U$ near $q$ and no
sequence in $\Omega\cap\partial_0 U$ can approach $K_{\mathrm{tan}}$. By
compactness of $\overline{W_i^{\mathrm{def}}}\cap\partial_0 U$, any
subsequential limit as $\sigma_i\downarrow 0$ lies in
$\{u_0=0\}\cap\operatorname{supp}(\eta_i)\cap\partial_0 U\setminus K_{\mathrm{tan}}
 \subset\partial\operatorname{reg}\Gamma$, so
$\mathcal B_i\cap\partial_0 U$ lies strictly inside $\mathcal C'$ for
all sufficiently small $\sigma_i$.) Next choose a saturation threshold
$\theta_i\in(2\sigma_i, \min(c_i/2, m_i'/4))$ (requiring only domain
containment, \emph{not} free-edge collar containment, on the larger sublevel
set): then the closure of $\{x\in W_i^{\mathrm{def}} : u_0(x)-\sigma_i < 2\theta_i\}$
lies inside $W_i^{\mathrm{def}}$ (strictly disjoint from the outer layer
$L_i$, since $2\theta_i+\sigma_i < m_i'$), while for each $l=1,\dots,m_i$ the
set $\{u_l\le 3\theta_i\}$ lies inside the smooth coordinate chart of
$\widehat B_l$ (and for interior balls, since $\theta_i < c_i/2 \le \rho_l/16$
gives $\sqrt{\rho_l^2 + 6\rho_l\theta_i} < \sqrt{11/8}\,\rho_l < 2\rho_l < \operatorname{dist}_g(x_l,\partial N)$,
it is strictly disjoint from $\partial N$). Fix
smooth nondecreasing saturation functions $\psi_i,\hat\psi_i\in C^\infty(\mathbb R)$
satisfying $\psi_i(s)=s$ for $s\le\theta_i$, $\psi_i(s)=2\theta_i$ for
$s\ge 2\theta_i$, and $\hat\psi_i(s)=-\theta_i$ for $s\le -\theta_i$,
$\hat\psi_i(s)=s$ for $s\in[-\theta_i/2,\theta_i]$, $\hat\psi_i(s)=2\theta_i$
for $s\ge 2\theta_i$. Since $\hat\psi_i(u_0-\sigma_i)\equiv 2\theta_i$ near
$L_i$, extending $\hat\psi_i(u_0-\sigma_i)\equiv 2\theta_i$ smoothly onto
$(\overline{\Omega}\cap\operatorname{supp}(\eta_i))\setminus W_i^{\mathrm{def}}$
and $\psi_i(u_l)\equiv 2\theta_i$ outside $\{u_l<2\theta_i\}$ on $N$, set
globally on $\overline{\Omega}$ (extending smoothly across $\partial_0 U$):
\[
 \tilde u_0 := \eta_i\,\hat\psi_i(u_0-\sigma_i) + (1-\eta_i)\cdot 2\theta_i,
 \qquad
 \tilde u_l := \psi_i(u_l)
 \quad (l=1,\dots,m_i),
\]
where each $\tilde u_l$ is globally defined on $N$ (equal to $2\theta_i$
outside $\{u_l<2\theta_i\}$). Then $\tilde u_0\ge -\theta_i$ everywhere on
$\Omega$, while $\tilde u_l = u_l \le -3c_i < -6\theta_i$ on $\overline{B_l'}$,
and $\Omega\setminus(\{u_0\le\sigma_i\}\cup\bigcup_l\overline{B}_l)
 = \{\min(\tilde u_0,\tilde u_1,\dots,\tilde u_{m_i})>0\}\cap\Omega$.
Fix a smooth unit-scale radially symmetric (hence centered,
$\int y\,\rho(y)\,dy = 0$) nonnegative mollifier $\rho\in C_c^\infty(B_1(0))$
on $\mathbb R^{1+m_i}$ with $\int\rho = 1$ to form the global smooth
convolution
$U_\epsilon := M_\epsilon(\tilde u_0,\tilde u_1,\dots,\tilde u_{m_i})$
at scale $\epsilon\in(0,\min(\sigma_i/8,\theta_i/16))$, so
$|M_\epsilon(z)-\min_\gamma z_\gamma|\le\epsilon$,
$M_\epsilon(z)=\min_\gamma z_\gamma$ \emph{identically} (with zero constant
shift, because $\rho$ is centered) whenever the two smallest entries differ
by $>2\epsilon$, and $\partial M_\epsilon/\partial z_\beta(z)=0$ unless
$z_\beta\le\min_\gamma z_\gamma+2\epsilon$ (with $\nabla M_\epsilon$ a convex
combination of the standard basis vectors of the active entries).
This defines a single global smooth function $U_\epsilon$ on $\Omega$
(smooth up to $\partial_0 U$, with zero chart-overlap ambiguity): on
$\bigcup_l\overline{B_l'}$ we have $U_\epsilon \le -5\theta_i < 0$, and on
$\Gamma\setminus\bigcup_l B_l'$ we have $\eta_i\equiv 1$ and
$\tilde u_0 = -\sigma_i$ so $U_\epsilon \le -\sigma_i+\epsilon < -\frac{7}{8}\sigma_i$
(hence $U_\epsilon < -\min(\frac{7}{8}\sigma_i, 5\theta_i) < 0$ everywhere
on $\Gamma$), while
at every point $x\in\overline{\Omega}$ satisfying $|U_\epsilon(x)|<\epsilon$
we have $|\min_\gamma\tilde u_\gamma(x)|<2\epsilon<\theta_i/8$ (hence
$x\notin\bigcup_l\overline{B_l'}$ and $\eta_i\equiv 1$ near $x$) and every
active coordinate $\beta\in\{0,1,\dots,m_i\}$ satisfies
$-2\epsilon < \tilde u_\beta(x) < 4\epsilon < \min(\sigma_i/2,\theta_i/4)$.
Consequently, near $\{U_\epsilon=0\}\cap N$:
(a) every active coordinate lies strictly in $[-\theta_i/2,\theta_i]$ and
agrees identically with the unsaturated defining function $u_0-\sigma_i$ or
$u_l$, with linearly independent active gradients (so $|\nabla^g U_\epsilon|_g$
has a positive lower bound $c_i'>0$ independent of small $\epsilon$);
(b) whenever $\beta=0$ is active, $|u_0(x)-\sigma_i|<4\epsilon<\sigma_i/2$
places $x$ strictly inside the narrow active band $\mathcal B_i$, so on
$\partial_0 U$ it lies strictly inside the genuine free-edge collar where
$\partial_t\tilde u_0(y,0)=\partial_t u_0(y,0)\equiv 0$, while any active
ball entry $\beta=l\ge 1$ near $\partial_0 U$ is a Fermi-ball function with
$\partial_t\tilde u_l(y,0)=\partial_t u_l(y,0)\equiv 0$. By the chain rule,
\[
 \partial_t U_\epsilon(y,0)
 = \sum_{\beta=0}^{m_i} \frac{\partial M_\epsilon}{\partial z_\beta}
   \bigl(\tilde u_0(y,0),\dots,\tilde u_{m_i}(y,0)\bigr)\,
   \partial_t \tilde u_\beta(y,0) = 0
 \qquad \text{on } \partial_0 U
\]
near $\{U_\epsilon=0\}\cap\partial_0 U$.
Hence the smoothed wall $\partial\{U_\epsilon>0\}\cap N = \{U_\epsilon=0\}\cap N$
lies strictly in $\Omega$, is smooth up to $\partial_0 U$, meets $\partial_0 U$
orthogonally, and has no interior touching points with $\partial_0 U$.
Let $P_i\subset\Omega$ be the closure of the connected component of
$\{U_\epsilon>0\}\cap\Omega$ containing a fixed interior point $p_0\in E_0$,
and let $G_i := \overline{\partial P_i\setminus\partial_0 U}\subset\{U_\epsilon=0\}\cap N$
denote the closed retained wall bounding $P_i$ (consistent with
$G_i = \overline{\partial P_i\setminus\partial N}$ above since
$\partial P_i\cap\partial N\subset\partial_0 U$, retaining its compact
orthogonal free edge $\partial_0 G_i = G_i\cap\partial_0 U$ while attaching
no ends along any discarded component). Since $\Omega$ is connected and
every compact connected subset $K\Subset\Omega$ containing $p_0$ stays at
positive distance from $\partial\Omega\cap U=\Gamma$, we have $K\subset P_i$
for all sufficiently large $i$; likewise, for every compact regular patch
$K\Subset\operatorname{reg}\Gamma$ (disjoint from the shrinking
singular-centered balls $\bigcup_l\overline{B}_l$ for large $i$), pushing
$K$ slightly inward along $-Z$ produces a compact subset inside $\Omega$ that
is joined to $p_0$ by a compact connected subset of $\Omega$ (staying at
positive distance from $\Gamma$, hence contained in $P_i$ for all
sufficiently large $i$), so $G_i$ retains every compact regular patch and
converges to $\Gamma$ in $C^\infty$ on every compact subset of
$\operatorname{reg}\Gamma$. Fixing at stage $i$ a slightly larger compact
regular patch $K^{\mathrm{reg},i}\Subset\operatorname{reg}\Gamma$ containing
a relative neighborhood of $\Gamma\setminus\bigcup_l B_{\rho_l}$, the
shifted smooth hypersurface $\{u_0=\sigma_i\}\cap N$ over
$K^{\mathrm{reg},i}$ has area within $o_{\sigma_i}(1)$ of
$\mathcal H^n(K^{\mathrm{reg},i})\le|\Gamma|$ before any ball-boundary
clipping. Moreover, at each fixed $i$ (after fixing $\{B_l\}$ and
$\sigma_i$), transversality of the $1+m_i$ faces $\{u_0=\sigma_i\}$ and
$\{\partial B_l\}_{l=1}^{m_i}$ in $\operatorname{int}U$ and along
$\partial_0 U$ implies that at every point $p$ of the compact
codimension-$\ge 2$ corner strata, linear independence of the incident
active gradients $\{\nabla^g\tilde u_\beta(p)\}$ furnishes a fixed unit
direction $v_p\in T_p\widehat N$ (tangent to $\partial_0 U$ if
$p\in\partial_0 U$, where every incident face satisfies
$\partial_t\tilde u_\beta(y,0)\equiv 0$) with $D_{v_p}\tilde u_\beta(p)>0$
for every incident face $\beta$. Choosing a small fixed coordinate chart
$\mathcal C_p$ around $p$ (independent of $\epsilon$) on which no
non-incident face is active for small $\epsilon$ while every incident face
satisfies $D_{v_p}\tilde u_\beta\ge c_p>0$ and $|\nabla^g\tilde u_\beta|_g\le C_p$,
and passing to a finite subcover $\{\mathcal C_{p_a}\}$ of the compact
corner strata, the \emph{zero-level} smoothing zone (the subset of
$\{U_\epsilon=0\}\cap N$ where at least two entries of
$(\tilde u_0,\dots,\tilde u_{m_i})$ lie within $2\epsilon$ of their minimum,
where no active entry is saturated) is confined for all small $\epsilon$ to
strips of thickness $O_i(\epsilon)$ around the corner strata inside
$\bigcup_a\mathcal C_{p_a}$. Inside each chart $\mathcal C_{p_a}$, because
$\nabla M_\epsilon$ is a convex combination of the standard basis vectors of
the active entries, we obtain both $D_{v_{p_a}} U_\epsilon\ge c_{p_a}>0$ and
$|\nabla^g U_\epsilon|_g\le C_{p_a}$ uniformly for all small $\epsilon$, so
$\{U_\epsilon=0\}\cap\mathcal C_{p_a}$ is a single smooth graph in the
$v_{p_a}$-direction with uniform slope bound $C_{p_a}/c_{p_a}$ independent
of $\epsilon$. Summing over the finite subcover $\{\mathcal C_{p_a}\}$
shows that the $\mathcal H^n$-area of $\{U_\epsilon=0\}\cap N$ inside the
zero-level smoothing zone is $o_{\epsilon,i}(1)$ as $\epsilon\downarrow 0$.
Choosing $\sigma_i>0$ small enough that the unclipped shifted area excess
over $K^{\mathrm{reg},i}$ is $<1/(2i)$, and then $\epsilon=\epsilon(i)\ll\sigma_i$
small enough that the zero-level smoothing-zone area is $<1/(2i)$, and letting
$\sum_l\rho_l^n\to 0$, gives convergence of $P_i$ to $\overline{\Omega}$ in
volume and relative perimeter (by lower semicontinuity and the upper bound
$\mathcal H^n(G_i)\le|\Gamma| + \sum_l C\rho_l^n + 1/i\to|\Gamma|$).

We now construct the smooth outward unit vector field $Z_i$ generating the
boundary-preserving tubular flow of $G_i$, keeping its definition on fixed
regular patches completely independent of the shrinking saturation threshold
$\theta_i\downarrow 0$ (using only the unit-norm, orthogonality, and
boundary-tangency flow properties verified below, without imposing the
global defining-function gradient bounds of \cite[Definition~4.1]{BLPS26}).
First, since $u_0$ is smoothly defined across $t=0$ on the open ambient
neighborhood $\mathcal N_{\mathrm{reg}}$ of $\operatorname{reg}\Gamma$ in
$\widehat N$, set $Z := -\nabla^g u_0/|\nabla^g u_0|_g$ on
$\mathcal N_{\mathrm{reg}}\subset\widehat N$.
Along the open free-edge neighborhood $\mathcal C'$ of the genuine free
boundary $\partial\operatorname{reg}\Gamma$ in $\partial_0 U$,
$\partial_t u_0(y,0)\equiv 0$ ensures
$Z\in T(\partial_0 U)$; near the tangential-contact locus $K_{\mathrm{tan}}$,
by contrast, $Z$ is the smooth outward unit normal field of
$\operatorname{reg}_i\Gamma$ in $\widehat N$ (normal---not tangent---to
$\partial_0 U$ along $K_{\mathrm{tan}}$), whose inward flow $-Z$ points
strictly into $\Omega\cap\operatorname{int}(U)$, while $\Omega\cap\partial_0 U$
is locally empty near $K_{\mathrm{tan}}$. Fix an increasing exhaustion
$K^{(1)}\Subset K^{(2)}\Subset\cdots\uparrow\operatorname{reg}\Gamma$ by
compact regular patches (taking $K^{(m)} := \Gamma$ for all $m\ge 1$ when
$\operatorname{Sing}\Gamma=\emptyset$). For each $m\ge 1$, choose an open ambient
neighborhood $\widetilde W^{(m)}\Subset\mathcal N_{\mathrm{reg}}$ of $K^{(m)}$
in $\widehat N$ with $\overline{\widetilde W^{(m)}}\cap\operatorname{Sing}\Gamma=\emptyset$
tight enough that $\widetilde W^{(m)}\cap\Omega\cap\partial_0 U\subset\mathcal C'$,
and define the \emph{increasing} nested sequence of open ambient neighborhoods
\[
 W^{(m)} := \bigcup_{j=1}^m \widetilde W^{(j)} \Subset \mathcal N_{\mathrm{reg}}
 \qquad (m\ge 1),
\]
so $W^{(1)}\subset W^{(2)}\subset\cdots$, $K^{(m)}\subset W^{(m)}$,
$\overline{W^{(m)}}\cap\operatorname{Sing}\Gamma=\emptyset$, and
$W^{(m)}\cap\Omega\cap\partial_0 U\subset\mathcal C'$ (so $Z\in T(\partial_0 U)$
everywhere on $W^{(m)}\cap\Omega\cap\partial_0 U$, in particular on
$W^{(m)}\cap P_i\cap\partial_0 U$). Next, at each stage~$i$, use $U_\epsilon$
\emph{only} to select the smooth wall $G_i$ and define the local unit normal
field $Z_i^{\mathrm{loc}} := -\nabla^g U_\epsilon/|\nabla^g U_\epsilon|_g$
on a thin $i$-dependent relatively open collar
$V_i^{\mathrm{thin}} := \{x\in\Omega : |U_\epsilon(x)|<\epsilon_i'\}$ around
$G_i$ in $N$ (where $U_\epsilon$ is defined, relatively open in $N$ since
$\Omega$ is relatively open in $N$ and $G_i\subset\Omega$), with $\epsilon_i'\in(0,\epsilon)$
chosen small enough that $|\nabla^g U_\epsilon|_g\ge c_i'/2>0$ everywhere on
$V_i^{\mathrm{thin}}$ (no active saturation plateau meets $V_i^{\mathrm{thin}}$)
and $\partial_t U_\epsilon(y,0)\equiv 0$ on $V_i^{\mathrm{thin}}\cap\partial_0 U$
(guaranteed by $|U_\epsilon|<\epsilon$ above). Because $G_i$ detaches
strictly into $\operatorname{int}(U)$ away from $\partial_0 G_i$,
$Z_i^{\mathrm{loc}}$ is smooth, unit-length, equals $\nu_{G_i}$ along $G_i$,
and lies in $T(\partial_0 U)$ everywhere on $V_i^{\mathrm{thin}}\cap\partial_0 U$.
For each large $i$, let $m(i)\in\{0,1,\dots,i\}$ be the largest index
such that $\overline{W^{(m(i))}}$ is disjoint from
$\bigcup_{l=1}^{m_i}\overline{\widehat B_l}$ and the globally defined
saturated ball entries satisfy
$\min_{1\le l\le m_i}\tilde u_l(x) > \theta_i$ everywhere on
$\overline{W^{(m(i))}}\cap N$ (equivalently, $\overline{W^{(m(i))}}\cap N$ is
disjoint from the closed sublevel sets $\{x\in N : \tilde u_l(x)\le\theta_i\}$,
with $W^{(0)}:=\emptyset$, and $m(i):=i$ when $m_i=0$).
Because every excision ball is centered on $\operatorname{Sing}\Gamma$ with
$\max_l\rho_l\to 0$ and $\theta_i\to 0$ (and each closed set
$\{x\in N : \tilde u_l(x)\le\theta_i\}=\{u_l\le\theta_i\}$ lies within
distance $2\rho_l$ of $x_l\in\operatorname{Sing}\Gamma$ since
$\theta_i<c_i/2<\rho_l$), we have
$m(i)\to\infty$ as $i\to\infty$. At every point
$x\in V_i^{\mathrm{thin}}\cap W^{(m(i))} = V_i^{\mathrm{thin}}\cap(W^{(m(i))}\cap N)$
of the relatively open overlap in $N$, $|U_\epsilon(x)|<\epsilon<\theta_i/16$
gives $|\min_\gamma\tilde u_\gamma(x)|<2\epsilon<\theta_i/8$, while
$x\in W^{(m(i))}\cap N$ gives $\eta_i\equiv 1$ near $x$ and
$\tilde u_l(x)\ge\theta_i$ for all $l\ge 1$, so
$\tilde u_l(x)-\tilde u_0(x)>\frac{7}{8}\theta_i>2\epsilon$ for every
$l\ge 1$; since the mollifier $\rho$ is centered,
$U_\epsilon = \tilde u_0 = \hat\psi_i(u_0-\sigma_i) = u_0-\sigma_i$
identically on a relative neighborhood of $x$ in $N$, which forces
$Z_i^{\mathrm{loc}} \equiv Z$ \emph{identically} on the entire relatively open
overlap $V_i^{\mathrm{thin}}\cap(W^{(m(i))}\cap N)$. We therefore define the
smooth unit vector field $Z_i$ on the relatively open $N$-side domain
$V_i^{\mathrm{thin}}\cup(W^{(m(i))}\cap N)$ directly by gluing without
renormalization, paired with its given smooth ambient extension $Z$ across
$t=0$ on the open ambient neighborhood $W^{(m(i))}\subset\widehat N$:
\[
 Z_i := Z_i^{\mathrm{loc}} \quad\text{on } V_i^{\mathrm{thin}},
 \qquad
 Z_i := Z \quad\text{on } W^{(m(i))}.
\]
Then $|Z_i|_g\equiv 1$ everywhere on $V_i^{\mathrm{thin}}\cup W^{(m(i))}$
(smooth on the $N$-side $V_i^{\mathrm{thin}}\cup(W^{(m(i))}\cap N)$ and on
the ambient open set $W^{(m(i))}\subset\widehat N$, with zero
saturation-plateau differentiation), $Z_i|_{G_i}=\nu_{G_i}$, and
$Z_i\in T(\partial_0 U)$ everywhere on
$\bigl(V_i^{\mathrm{thin}}\cup(W^{(m(i))}\cap P_i)\bigr)\cap\partial_0 U$.
Choosing $\delta_i\in(0,\sigma_i/2)$ sufficiently small that the flow of
$Z_i$ on $G_i\times(-\delta_i,\delta_i)$ remains inside $V_i^{\mathrm{thin}}$,
the flow $F_{Z_i}: G_i\times(-\delta_i,\delta_i)\to N$ is a diffeomorphism
onto a relatively open tubular neighborhood of $G_i$ in $N$ that maps
$\partial_0 G_i\times(-\delta_i,\delta_i)$ into $\partial_0 U$ and stays
strictly inside $\operatorname{int}(U)$ near $K_{\mathrm{tan}}$.
Moreover, for any fixed compact neighborhood $K'\Subset\operatorname{reg}\Gamma$
of a compact set $K\Subset\operatorname{reg}\Gamma$, fix $m_0\ge 1$ with
$K'\subset K^{(m_0)}$; then for all sufficiently large $i$ we have
$m(i)\ge m_0$, so by nestedness $W^{(m_0)}\subset W^{(m(i))}$ and
$Z_i\equiv Z$ identically on the fixed $i$-independent ambient neighborhood
$W^{(m_0)}\subset\widehat N$ of $K'$ (both on the $N$-side $W^{(m_0)}\cap N$
and on its ambient extension across $t=0$). Letting $K'_i := \{F_Z(x,-\tau_i(x)) : x\in K'\}\subset G_i$
($\tau_i = O(\sigma_i)\downarrow 0$ smoothly on $K'$) be the corresponding
shifted diffeomorphic image of $K'$ on $G_i = \{u_0=\sigma_i\}\cap N$ (near
$K'$), we have $K'_i\to K'$ smoothly in $C^\infty$ (with
$K'_i\setminus\partial_0 G_i\subset\operatorname{int}(U)$), and there exists
a fixed width $\delta=\delta(K')>0$ independent of large $i$ such that the
flow $F_{Z_i}$ on $K'_i\times[-\delta,\delta]$ coincides identically with
$F_Z$ inside the fixed ambient neighborhood $W^{(m_0)}\subset\widehat N$
(with uniform $C^\infty$ bounds on all derivatives of $Z_i$ and $F_{Z_i}$
depending only on $K'$), while its inward half
$F_{Z_i}(K'_i\times[-\delta,0])$ is a smooth diffeomorphism into
$P_i\subset\Omega$ mapping $(K'_i\cap\partial_0 G_i)\times[-\delta,0]$ into
$\partial_0 U$ and $(K'_i\setminus\partial_0 G_i)\times[-\delta,0]$ strictly
into $\operatorname{int}(U)$.

Let $P_i(T)$ denote $P_i$ with the product end $G_i\times[0,T]$ attached
along $G_i\times\{0\}$ via $F_{Z_i}$ (so $\partial_0 P_i(T) :=
\partial_0 P_i\cup(\partial_0 G_i\times[0,T])$ is smooth across $s=0$).
Endow $P_i(T)$ with the continuous joined metric $g_{\mathrm{join}}$ equal
to $g$ on $P_i$ and $ds^2 + g|_{G_i}$ on $G_i\times[0,T]$. Throughout the
paper, on both the joined corner domain $P_i(T)$ and any smooth compact
connected manifold-with-boundary $(P,\partial P,h)$, we define the relative
$p$-widths $\omega_p$ in the \emph{zero relative homology component} via
complementary-phase families: $\omega_p(P_i(T))$ is the infimum of
$\sup_{\tilde x\in\widetilde X}\operatorname{Per}_{g_{\mathrm{join}}}(E(\tilde x);\operatorname{int}P_i(T))$
over all odd-equivariant $L^1$-continuous families of finite-perimeter sets
$E:\widetilde X\to\mathcal C(P_i(T))$ (meaning
$E(\iota(\tilde x))=P_i(T)\setminus E(\tilde x)$ a.e.) without concentration
of mass on the double cover $\widetilde X\to X$ of a finite cubical complex
$X$ whose classifying class $\lambda\in H^1(X;\mathbb Z_2)$ satisfies
$\lambda^p\neq 0$. On every smooth compact connected manifold-with-boundary
$(P,\partial P,h)$ without corners, Section~\ref{collar:selection_subsec}
proves that this complementary-phase definition coincides identically with
the relative min-max width in the zero relative homology component
$\mathcal Z_n(P,\partial P;\mathbb Z_2)\cong\mathcal C(P)/\{E\sim P\setminus E\}$
(note that restricting to the zero relative homology component is essential,
as nonzero classes in $H_n(P,\partial P;\mathbb Z_2)$ are not boundaries of
phases). Moreover, on $P_i(T)$, restricting any Caccioppoli phase to a
subdomain cannot increase interior relative perimeter and preserves
complementation (hence $\lambda^p$), so $\omega_p(P_i(T))$ is nondecreasing
in $T$, while vertical rescaling $s\mapsto (T'/T)s$ on $G_i\times[0,T]$
scales relative perimeter by at most $\max(1,T'/T)$, giving
$(1-\delta/T)\omega_p(P_i(T))\le\omega_p(P_i(T-\delta))\le\omega_p(P_i(T))$.
Consequently, for any family of smooth compact rounded manifolds-without-corners
$\widetilde P_i(T)$ with smooth metrics $\tilde g_\delta$ satisfying
$P_i(T-\delta)\subset\widetilde P_i(T)\subset P_i(T)$ and
$(1-\delta)g_{\mathrm{join}}\le\tilde g_\delta\le(1+\delta)g_{\mathrm{join}}$
(smoothing the orthogonal corner $\partial_0 G_i\times\{T\}$ and the seam
metric inside a $\delta$-neighborhood), domain restriction gives the exact
sandwich
$(1-\delta)^{n/2}\omega_p(P_i(T-\delta))\le\omega_p(\widetilde P_i(T),\tilde g_\delta)\le(1+\delta)^{n/2}\omega_p(P_i(T))$,
and therefore
$\omega_p(P_i(T)) = \lim_{\delta\downarrow 0}\omega_p(\widetilde P_i(T),\tilde g_\delta)$
bridges the corner domain $P_i(T)$ directly to the smooth-boundary relative
cycle theory of Section~\ref{collar:selection_subsec} and \cite[Section~2]{LMN18}.

\begin{lemma}\label{collar:products}
The limits
\[
 b_p(c,T) := \lim_{i\to\infty} \omega_p\bigl(P_i(T)\bigr),
 \qquad
 b_p(c) := \lim_{T\to\infty} b_p(c,T)
\]
exist and are independent of the choice of smoothings in the class
constructed above. In this class the smooth connected compact domains
$P_i\subset\Omega$ eventually contain every fixed compact subset of
$\Omega$, and $G_i=\partial_{\mathrm{rel}}P_i$ satisfies $|G_i|\to|\Gamma|$.
Over each compact regular patch the wall is eventually a single inward
graph $F_Z(x,-\tau_i(x))$ with $\tau_i\to0$ smoothly. In the corresponding
collar $P_i$ occupies precisely the side $a\ge\tau_i(x)$ in coordinates
$F_Z(x,-a)$. Outside any fixed open neighborhood of
$\operatorname{Sing}\Gamma$ these graphs eventually account for all of
$G_i$. Moreover
$b_p(c,T)$ is nondecreasing in $T$, and $0 < b_p(c,T)\le b_p(c)\le C_p$
uniformly in admissible $c$.
\end{lemma}

\begin{proof}
Restriction to a fixed interior ball in $E_0$ gives a uniform positive lower
bound, and restriction to $P_i(T)$ for $T<T'$ gives monotonicity in $T$.
For the uniform upper bound, restrict a lifted relative $p$-sweepout of
$(N,\partial N,g)$ (of maximum mass $\le C_N p^{1/(n+1)}$ by \cite{LMN18})
to the core $P_i$, and on $G_i\times[0,T]$ take the negative sets of a
degree-$\le p$ polynomial $P_v(s)=\sum_{j=0}^p v_j s^j$ where $v\in S^p$ is
an odd-equivariant map on the double cover of the $p$-skeleton of the
parameter complex. There are at most $p$ horizontal slices on the end, the
seam mismatch at $s=0$ costs at most $|G_i|$, and there is zero boundary
cost on both $\partial_0 P_i(T)$ and $G_i\times\{T\}$. Since $|G_i|\to|\Gamma_c|$
is uniformly bounded in admissible $c$ (by Theorem~\ref{exhaustion:package}(2)),
we obtain $b_p(c,T)\le C_p$.

For localized comparison and smoothing independence, let $B_1,\dots,B_J$
(with radii $r_l\in\{r,60r\}$) be the cover of Lemma~\ref{collar:cover}.
Define the globally Lipschitz normalized distance function $\varrho: N\to[0,18]$
by $\varrho(x) := \min_{1\le l\le J}\tilde d_l(x)$ when $J\ge 1$---where
$\tilde d_l(x) := \min(d_l(x)/r_l,\,18)$ truncates $d_l/r_l$ outside the
coordinate neighborhood $B_{18 r_l}$ ($d_l = \rho_{x_l}^{\mathrm F}$ on
type-(a) balls and $d_l = \operatorname{dist}_g(\cdot,x_l)$ on type-(b)
balls)---and set $\varrho\equiv 18$ when $J=0$ (so $B=\emptyset$,
$\widetilde B^{(j)}=\emptyset$, and $D_\lambda := \{\varrho<\lambda\}=\emptyset$
for every $\lambda\in(0,18)$, with zero excision error below). Fixing a
strictly positive constant $C_L = C_L(N,g)\ge 1$, we have
$|\nabla^g\varrho|_g\le C_L/r$ a.e.\ globally on $N$ and
$\{\varrho<\lambda\} = D_\lambda$ for every $\lambda\in(0,18)$ in both cases
$J\ge 1$ and $J=0$. Because $\operatorname{Sing}\Gamma\subset D_1\Subset D_2\Subset D_{10}$,
choose a smooth cutoff function $\chi\in C^\infty(\operatorname{reg}\Gamma,[0,1])$
such that $\chi\equiv 1$ on $\Gamma\setminus D_{10}$ and $\chi\equiv 0$ on
$\operatorname{reg}\Gamma\cap D_2$, so $K_\chi := \operatorname{supp}(\chi)$
is a compact subset of the smooth manifold-with-free-boundary
$\operatorname{reg}\Gamma$ completely disjoint from $\operatorname{Sing}\Gamma$
(and for every $l=1,\dots,J$, $d_l/r_l$ is $C^\infty$-smooth on a neighborhood
of $K_\chi\cap\overline{B_{14 r_l}}$ inside $\operatorname{reg}\Gamma$).
Since $\mathcal H^n(\Gamma\cap D_{15})\le C_c r^{7-\alpha}$ and the $20$-fold
enlargements have bounded overlap, applying the coarea formula on the smooth
locus $\operatorname{reg}\Gamma$ with weight $\chi$ to each individual
normalized distance $d_l/r_l$ over $\tau\in[11,13]$ and summing over
$l=1,\dots,J$ gives
\[
 \int_{11}^{13}\sum_{l=1}^J \int_{\operatorname{reg}\Gamma\cap\partial^+ B_{\tau r_l}}\chi\,d\mathcal H^{n-1}\,d\tau
 \le \frac{C}{r}\sum_{l=1}^J \int_{\operatorname{reg}\Gamma\cap B_{13 r_l}}\chi\,d\mathcal H^n
 \le \frac{C'}{r}\mathcal H^n(\Gamma\cap D_{13})
 \le C_c r^{6-\alpha}.
\]
By Sard's theorem (applied for each $l=1,\dots,J$ to the smooth map
$d_l/r_l$ on an open neighborhood $W_l\subset\operatorname{reg}\Gamma\cap B_{15 r_l}$
of $K_\chi\cap\overline{B_{14 r_l}}$ and on its smooth free boundary
$W_l\cap\operatorname{reg}_b\Gamma$, where $d_l/r_l$ is $C^\infty$-smooth)
and Chebyshev's inequality, pick a common
radius $\tau\in(11,13)$ that is simultaneously a regular value of every
$d_l/r_l$ on $W_l$ and on $W_l\cap\operatorname{reg}_b\Gamma$
and satisfies
$\sum_{l=1}^J \int_{\operatorname{reg}\Gamma\cap\partial^+ B_{\tau r_l}}\chi\,d\mathcal H^{n-1}\le C_c r^{6-\alpha}$.
Because $\chi$ is smooth and compactly supported inside $\operatorname{reg}\Gamma$
and $\tau$ is a regular value of $d_l/r_l$ both in the interior and along the
free boundary near $K_\chi$, each weighted slice integral
$\tau_l\mapsto \int_{\operatorname{reg}\Gamma\cap\partial^+ B_{\tau_l r_l}}\chi\,d\mathcal H^{n-1}$
varies continuously in $\tau_l$ near $\tau$ by the compactly supported
submersion formula; applying arbitrarily small independent perturbations
$\tau_l\in(\tau-\eta,\tau+\eta)\subset(10.5,13.5)$ makes all spheres
$\partial^+ B_{\tau_l r_l}$ and their finite intersections mutually
transverse (in $\operatorname{int}U$ and on $\partial_0 U$) and transverse
to $\operatorname{reg}\Gamma$ and $\operatorname{reg}_b\Gamma$ on $K_\chi$
while preserving the summed weighted bound
$\sum_{l=1}^J\int_{\operatorname{reg}\Gamma\cap\partial^+ B_{\tau_l r_l}}\chi\,d\mathcal H^{n-1}\le 2 C_c r^{6-\alpha}$.
Setting $B := \bigcup_{l=1}^J B_{\tau_l r_l}$ (so
$D_{10.5}\subset B\subset D_{13.5}$), every exposed face of
$\Gamma\cap\partial^+ B$ lies outside $D_{10.5}\supset D_{10}$, where
$\chi\equiv 1$, and is therefore charged at full weight:
\[
 \mathcal H^n(\Gamma\cap\overline{B})\le C_c r^{7-\alpha},
 \qquad
 \mathcal H^{n-1}(\Gamma\cap\partial^+ B)
 \le \sum_{l=1}^J\int_{\operatorname{reg}\Gamma\cap\partial^+ B_{\tau_l r_l}}\chi\,d\mathcal H^{n-1}
 \le 2 C_c r^{6-\alpha},
\]
where $\partial^+ B := \partial B\cap\operatorname{int}_{\mathrm{rel}}(N)$
is the relative boundary of $B$ inside $N$ (boundary pieces on $\partial N$
carry zero relative perimeter cost). By smooth convergence $G_i\to\Gamma$
near $\partial^+ B$ and perimeter convergence $|G_i|\to|\Gamma|$ (with
$\mathcal H^n(\Gamma\cap D_{15})\le C_c r^{7-\alpha}$), any two
sufficiently fine smoothings $P_i, P_j$ satisfy
$\mathcal H^n(G_i\cap B)\le 2 C_c r^{7-\alpha}$,
$\mathcal H^n(G_j\cap D_{15})\le 2 C_c r^{7-\alpha}$, and
$\mathcal H^{n-1}(G_i\cap\partial^+ B)\le 3 C_c r^{6-\alpha}$ for this
common domain $B$.

Off $D_{10}\Subset B$, fix a compact regular patch
$K_{10} := \Gamma\setminus D_9\Subset\operatorname{reg}\Gamma$ (containing a
relative neighborhood of $\Gamma\setminus D_{10}$ in $\operatorname{reg}\Gamma$).
For any two sufficiently fine smoothings $P_i, P_j$ (even if constructed
from independent smoothing choices, and in particular for the level sets
$\{u_0=\sigma_i\}$ and $\{u_0=\sigma_j\}$ of our fixed global defining
function $u_0$), over a fixed open neighborhood of $K_{10}$ in
$\operatorname{reg}\Gamma$ the walls $G_i$ and $G_j$ are smooth normal
graphs $\{F_Z(x,-\tau_i(x))\}$ and $\{F_Z(x,-\tau_j(x))\}$ along the fixed
adapted flow $F_Z$ with $\eta_{i,j} := \|\tau_i\|_{C^1}+\|\tau_j\|_{C^1}\to 0$
on $K_{10}$ (avoiding any claim of smooth convergence of domains clipped at
ball boundaries), and for large $i,j$ the corresponding shifted regular
collar contains $P_i\setminus D_{10}$ near $G_i$. Interpolating the graph
displacement $\tau_i(x)\mapsto\tau_j(x)$ along the flow lines of $F_Z$ over
an inner collar of width $\Delta_{i,j} := \sqrt{\eta_{i,j}}\ll r$ based on
$K_{10}$ inside $\Omega$ (leaving the complement of the $\Delta_{i,j}$-collar
fixed as the identity) produces a smooth $(1+o_{i,j}(1))$-bilipschitz
diffeomorphism $\Psi_{i,j}$ defined on a neighborhood of $P_i\setminus B$
(moving points by $O(\eta_{i,j})\ll r$ and mapping $P_i\setminus B$
diffeomorphically onto $P_j\setminus\widetilde B^{(j)}$ and $G_i\setminus B$
onto $G_j\setminus\widetilde B^{(j)}$), where we define the transported
excision cut $\widetilde B^{(j)} := P_j\setminus\Psi_{i,j}(P_i\setminus B)$. For large
$i,j$ we have $D_{10}\cap P_j\subset \widetilde B^{(j)}\subset D_{15}\cap P_j$,
while the transported cut $\partial^+\widetilde B^{(j)} = \Psi_{i,j}(\partial^+ B\cap P_i)$
satisfies
$\mathcal H^n(\partial^+\widetilde B^{(j)})\le (1+o_{i,j}(1))\mathcal H^n(\partial^+ B)\le C J r^n = O_c(r^{7-\alpha})$
and
$\mathcal H^{n-1}(G_j\cap\partial^+\widetilde B^{(j)})\le (1+o_{i,j}(1))\mathcal H^{n-1}(G_i\cap\partial^+ B)\le 4 C_c r^{6-\alpha}$.
Moreover $\Psi_{i,j}|_{G_i\setminus B}\times\operatorname{id}_{[0,T]}$ maps
$(G_i\setminus B)\times[0,T]$ $(1+o_{i,j}(1))$-bilipschitzly onto
$(G_j\setminus\widetilde B^{(j)})\times[0,T]$.
Given a lifted odd-equivariant volume-continuous $p$-sweepout $\{E(x)\}$ on
$P_i(T)$ (over the double cover $\widetilde X$ of the $p$-skeleton of the
parameter complex), define a lifted family $\{\widetilde E(x)\}$ on $P_j(T)$
as follows: push forward $E(x)$ via $\Psi_{i,j}$ on
$(P_j\setminus\widetilde B^{(j)})\cup((G_j\setminus\widetilde B^{(j)})\times[0,T])$
(at multiplicative mass cost $1+o_{i,j}(1)$); on the remaining region
$\widetilde B^{(j)}\subset D_{15}\cap P_j$, partition $\widetilde B^{(j)}$
sequentially using the $15$-fold enlarged balls $\widetilde B_l := B_{15 r_l}$
into $\widetilde B^{(j)}\cap\widetilde B_1$,
$\widetilde B^{(j)}\cap(\widetilde B_2\setminus\widetilde B_1)$, \dots, and on
each piece replace by the negative set of the odd-equivariant polynomial
$P_{v(x)}$ in one coordinate (Fermi radius or a Cartesian chart coordinate,
costing at most $p C (15 r_l)^n$ per ball and $O(J r^n) = O_{c,p}(r^{7-\alpha})$
in total across all $J$ pieces and their interfaces, including
$\partial^+\widetilde B^{(j)}$); and on
$(G_j\cap\widetilde B^{(j)})\times[0,T]$ take $\{P_{v(x)}(s)<0\}$, charging
at most $p\mathcal H^n(G_j\cap D_{15})$ for horizontal slices plus the seam
$\mathcal H^n(G_j\cap D_{15})$ at $s=0$ and the vertical interface
$T\mathcal H^{n-1}(G_j\cap\partial^+\widetilde B^{(j)})$. Because $v$ is odd-equivariant on the same double cover
$\widetilde X\to X$ and every $v(x)\in S^p$ defines a nonzero polynomial
$P_{v(x)}$ of degree at most $p$ (whose zero set is a union of at most $p$
smooth coordinate slices of $(n+1)$-measure zero, with
$\{P_{-v}<0\}=\{P_v>0\}$ agreeing a.e.\ with the complement of $\{P_v<0\}$),
each piece of the finite disjoint partition of $P_j(T)$ varies continuously
in $L^1$ and odd-equivariantly on $\widetilde X$; hence the glued family
$\{\widetilde E(x)\}$ is odd-equivariant and volume-continuous (therefore
flat-continuous). Moreover, for every $x\in\widetilde X$, $q\in P_j(T)$, and
small $\rho>0$, $\mathbf M(\partial\widetilde E(x)\llcorner B_\rho(q))$ is
bounded by $(1+o_{i,j}(1))\mathbf M(\partial E(x)\llcorner\Psi_{i,j}^{-1}(B_\rho(q)))$
plus the $\mathcal H^n$-measure in $B_\rho(q)$ of the fixed finite union of
smooth gluing interfaces ($\partial^+\widetilde B^{(j)}$, $G_j\times\{0\}$,
$\partial\widetilde B_l$, and the vertical walls over $\partial^+\widetilde B^{(j)}$)
plus at most $p$ smooth coordinate slices per piece (each of mass $O(\rho^n)$
uniformly in $x,q$); since $\{E(x)\}$ has no concentration of mass, neither
does $\{\widetilde E(x)\}$. Because $\widetilde E(\iota(x)) = P_j(T)\setminus\widetilde E(x)$
a.e.\ on the same double cover $\widetilde X\to X$, $\{\widetilde E(x)\}$ is
an admissible odd-equivariant $L^1$-continuous phase family on $P_j(T)$
without concentration of mass detecting the exact same $p$-th cup power
$\lambda^p\neq 0$ (and hence directly valid for the complementary-phase width
$\omega_p(P_j(T))$), while adding mass at most
\begin{equation}\label{collar:glue}
 C_{c,p}\bigl(r^{7-\alpha} + T r^{6-\alpha}\bigr)
\end{equation}
up to the multiplicative $1+o_{i,j}(1)$ factor. Letting $i,j\to\infty$ and
then $r\downarrow 0$ proves the Cauchy criterion and independence of
smoothings. For a fixed smoothing $P_i(T)$ (where no diffeomorphism is
needed), the exact additive estimate \eqref{collar:glue} applies when
modifying the metric only on $B\cup((G_i\cap B)\times[0,T])$, provided the
modified metric is bounded above by a fixed multiple of the product metric
there.
\end{proof}

\subsection{Localized free-boundary selection and annular regularity}\label{collar:selection_subsec}

This subsection is unconditional and completely independent of the standing
finiteness hypothesis, the good core $U$, and the exhaustion of
Section~\ref{exhaustion:sec}. Let $(P,\partial P,h)$ be a smooth compact
connected Riemannian manifold-with-boundary (without corners), smoothly
embedded in a closed extension $(\widehat P,h)$. Following \cite[Section~2]{LMN18}, let
$Z_n(P,\partial P;\mathbb Z_2)$ denote the space of mod-$2$ integral
$n$-currents $T\in I_n(P;\mathbb Z_2)$ with
$\operatorname{spt}(\partial T)\subset\partial P$, modulo the equivalence
$T\sim S \iff T-S\in I_n(\partial P;\mathbb Z_2)$, equipped with the
quotient relative mass
$\mathbf M_h([T]) := \inf\{\mathbf M_h(T+S) : S\in I_n(\partial P;\mathbb Z_2)\}$
and quotient relative flat metric
$\mathcal F([T_1]-[T_2]) := \inf\{\mathbf M_h(Q)+\mathbf M_h(R) : Q\in I_{n+1}(P;\mathbb Z_2),\; R\in I_n(P;\mathbb Z_2),\; S\in I_n(\partial P;\mathbb Z_2),\; T_1-T_2 = \partial Q + R + S\pmod 2\}$.
The flat metric of \cite[pp.~6--7]{LMN18} allows rectifiable $Q,R$.
Since $T_1,T_2,S$ are integral, $\partial Q=T_1-T_2-R-S$ and
$\partial R=\partial(T_1-T_2-S)$ are both rectifiable. Thus these
$Q,R$ are already integral, and the two infima coincide.

We work in the zero relative homology component
$\mathcal Z_n(P,\partial P;\mathbb Z_2) := \{[T] : [T]=0\in H_n(P,\partial P;\mathbb Z_2)\}$
(mod-$2$ relative boundaries), which we identify explicitly with the
Caccioppoli phase space $\mathcal C(P)/\{E\sim P\setminus E\}$:
\begin{itemize}
\item For every Caccioppoli set $E\in\mathcal C(P)$ (with zero extension
$\widetilde E\subset\widehat P$ outside $P$), the full boundary current
$T_E := \partial[[\widetilde E]] = \partial[[E]]\llcorner\operatorname{int}P + [[\operatorname{Tr}_{\partial P}(E)]]$
in $\widehat P$ satisfies $\partial T_E = 0$ and has finite mass
$\operatorname{Per}_h(E;\operatorname{int}P)+\mathcal H^n_h(\operatorname{Tr}_{\partial P}(E))<\infty$,
so $T_E\in Z_n(P,\partial P;\mathbb Z_2)$ is a genuine mod-$2$ relative
cycle (even when $\operatorname{Tr}_{\partial P}(E)$ does not have finite
$(n-1)$-perimeter in $\partial P$). Moreover, complementation gives
$T_{P\setminus E} - T_E = \partial[[P]] = [[\partial P]]\in I_n(\partial P;\mathbb Z_2)$,
so $[E]\mapsto [T_E]$ is well-defined into $\mathcal Z_n(P,\partial P;\mathbb Z_2)$.
Conversely, every $[T]$ with $[T]=0\in H_n(P,\partial P;\mathbb Z_2)$ admits
a top-dimensional filling $Q\in I_{n+1}(P;\mathbb Z_2)$ with
$T - \partial Q\in I_n(\partial P;\mathbb Z_2)$, and every mod-$2$ integral
$(n+1)$-current $Q\in I_{n+1}(P;\mathbb Z_2)$ is $Q=[[E]]$ for a unique
Caccioppoli set $E\in\mathcal C(P)$ (with
$\operatorname{Per}_h(E;\operatorname{int}P)\le\mathbf M_h([T])<\infty$).
\item Two Caccioppoli sets $E_1,E_2\in\mathcal C(P)$ define the same
relative class $[T_{E_1}]=[T_{E_2}]$ if and only if
$\partial[[E_1\triangle E_2]]\llcorner\operatorname{int}P=0$, which by
top-dimensional relative constancy on connected $P$ holds if and only if
$E_1=E_2$ or $E_1=P\setminus E_2$ a.e.
\item By \cite[Proposition~2.4]{LMN18}, the quotient relative mass equals
$\mathbf M_h([T_E]) = \|T_E\|_h(\operatorname{int}P) = \operatorname{Per}_h(E;\operatorname{int}P)$,
with the infimum over $S\in I_n(\partial P;\mathbb Z_2)$ approached by
approximating $[[\operatorname{Tr}_{\partial P}(E)]]$ in $L^1(\partial P)$
by integral Lipschitz chains in $I_n(\partial P;\mathbb Z_2)$ (note that
the interior restriction $T_E\llcorner\operatorname{int}P = \partial[[E]]\llcorner\operatorname{int}P$
need not itself belong to $I_n(P;\mathbb Z_2)$ when $\operatorname{Tr}_{\partial P}(E)$
has infinite $(n-1)$-perimeter in $\partial P$). We therefore distinguish
explicitly between the mod-$2$ relative integral class
$\tau = [T_E]\in\mathcal Z_n(P,\partial P;\mathbb Z_2)$ (on which the
quotient relative mass $\mathbf M_h(\tau)$ and quotient relative flat metric
$\mathcal F$ are defined) and its canonical multiplicity-$1$ \emph{interior
rectifiable restriction}
$\tau^{\mathrm{int}} := T_E\llcorner\operatorname{int}P = \partial[[E]]\llcorner\operatorname{int}P$
(which is independent of the choice of representative $T\in\tau$ because
every $S\in I_n(\partial P;\mathbb Z_2)$ is supported in $\partial P$, and
which determines both the interior Radon mass measure
$\|\tau\|_h := \|\tau^{\mathrm{int}}\|_h = |D\mathbf 1_E|_h\llcorner\operatorname{int}P$
and the associated integral $n$-varifold
$|\tau|_h := |\partial^* E\cap\operatorname{int}P|_h$ on $P$, carrying zero
mass on $\partial P$).
\item We next establish directly the small-mass relative filling theorem
and small-flat-norm phase equivalence on $(P,\partial P,h)$. Let $C_I = C_I(P,h)\ge 1$ be the relative $\mathrm{BV}$ isoperimetric
constant of $(P,\partial P,h)$ (enlarged to $\ge 1$ if necessary), so that
\[
 \min\bigl(|S|_h,\,|P\setminus S|_h\bigr)
 \le C_I\,\operatorname{Per}_h(S;\operatorname{int}P)^{(n+1)/n}
 \qquad \text{for every } S\in\mathcal C(P).
\]
Form the smooth closed Riemannian double $(DP,h_D)$ by gluing two copies
$P_+,P_-$ of $P$ along $\partial P$, modifying $h$ on a thin collar of
$\partial P$ to a product metric near $\partial P$ so that $(DP,h_D)$ is a
smooth closed $(n+1)$-manifold with a smooth isometric involution
$\iota: DP\to DP$ fixing $\partial P$, swapping $P_+$ and $P_-$, and
satisfying $C_D^{-1}h\le h_D|_{P_+}\le C_D h$. Smoothly embed
$DP\hookrightarrow\mathbb R^N$ (with metric distortion bounded by $C_E$),
choose a smooth tubular neighborhood $U_\rho(DP)\subset\mathbb R^N$ with
smooth nearest-point retraction $\pi_{DP}: U_\rho(DP)\to DP$, and fix a
cubic lattice in $\mathbb R^N$ of mesh $\delta_0\in(0,\rho/(4\sqrt N))$.
Set $\eta_{\mathrm{FF}}(P,h) := \delta_0^n/\bigl(4 C(N) C_D^{n/2} C_E^{n/2}\bigr)>0$,
where $C(N)$ is the Euclidean Federer--Fleming deformation mass constant.
Given any relative cycle $R\in Z_n(P,\partial P;\mathbb Z_2)$ with
$\mathbf M_h([R])<\eta_{\mathrm{FF}}(P,h)$, choose $B\in I_n(\partial P;\mathbb Z_2)$
such that $R' := R+B\in Z_n(P,\partial P;\mathbb Z_2)$ satisfies
$\mathbf M_h(R') < \eta_{\mathrm{FF}}(P,h)$. Because
$\operatorname{spt}(\partial R')\subset\partial P$ and
$\iota|_{\partial P}=\operatorname{id}_{\partial P}$, we have
$\partial(\iota_\# R') = \iota_\#(\partial R') = \partial R'$, so
$\widehat R := R' + \iota_\# R'\in I_n(DP;\mathbb Z_2)$ is a closed mod-$2$
integral $n$-cycle in $DP$ ($\partial\widehat R = 0\pmod 2$) with
$\mathbf M_{h_D}(\widehat R) \le 2 C_D^{n/2}\mathbf M_h(R')$. Applying the
Federer--Fleming deformation theorem to $\widehat R$ in $\mathbb R^N$
(cf.\ \cite[Theorem~29.1]{Sim83}, whose radial-projection proof onto
skeletons of a generically shifted $\delta_0$-grid applies verbatim with
$\mathbb Z_2$ coefficients) yields a grid-supported mod-$2$ $n$-cycle
$P_{\mathrm{Euc}}$ and $Q_{\mathrm{Euc}}\in I_{n+1}(U_\rho(DP);\mathbb Z_2)$
with $\widehat R - P_{\mathrm{Euc}} = \partial Q_{\mathrm{Euc}}\pmod 2$
(staying inside $U_\rho(DP)$ since every cube meeting $DP$ has diameter
$\delta_0\sqrt N<\rho/4$) and
$\mathbf M_{\mathrm{Euc}}(P_{\mathrm{Euc}})\le C(N)\mathbf M_{\mathrm{Euc}}(\widehat R) < \delta_0^n$.
Since every nonzero $n$-dimensional grid face has Euclidean area $\delta_0^n$,
we must have $P_{\mathrm{Euc}}=0$; pushing forward by $\pi_{DP}$ (which
fixes $DP$ and hence $\widehat R$) gives
$Q_{\mathrm{def}} := (\pi_{DP})_\# Q_{\mathrm{Euc}}\in I_{n+1}(DP;\mathbb Z_2)$
with $\partial Q_{\mathrm{def}} = \widehat R\pmod 2$. Representing the
top-dimensional current $Q_{\mathrm{def}} = [[S_{\mathrm{def}}]]$ by a
measurable set $S_{\mathrm{def}}\subset DP$ and setting
$S := S_{\mathrm{def}}\cap P_+\subset P$, we have
$\partial[[S]]\llcorner\operatorname{int}P = \partial Q_{\mathrm{def}}\llcorner\operatorname{int}P_+ = \widehat R\llcorner\operatorname{int}P_+ = R'\llcorner\operatorname{int}P$
(as $\operatorname{spt}(\iota_\# R')\subset P_-$ is disjoint from
$\operatorname{int}P_+$), so $S\in\mathcal C(P)$ has finite perimeter in
$\operatorname{int}P$, its full boundary current
$T_S := \partial[[\widetilde S]]\in I_n(P;\mathbb Z_2)$ satisfies
$(R'-T_S)\llcorner\operatorname{int}P = 0$, hence
$R'-T_S\in I_n(\partial P;\mathbb Z_2)$, and therefore
$[R] = [R'] = [T_S]\in\mathcal Z_n(P,\partial P;\mathbb Z_2)$. Replacing
$S$ by the smaller-volume representative $S_0\in\{S,P\setminus S\}$
preserves $[T_{S_0}]=[R]$ and yields $Q_R := [[S_0]]\in I_{n+1}(P;\mathbb Z_2)$
with $[\partial Q_R]=[R]$ and
$\mathbf M_h(Q_R) = |S_0|_h \le C_I\operatorname{Per}_h(S_0;\operatorname{int}P)^{(n+1)/n} = C_I\mathbf M_h([R])^{(n+1)/n}$
(cf.\ also \cite[Appendix~B, p.~27]{LMN18}, applying the chain map to the
single edge $[0,[R]]$ for the linear small-mass null-homology bound).

Now fix
$\eta_0 = \eta_0(P,h)\in\bigl(0,\min(\frac{1}{3}|P|_h, C_I^{-n}, \eta_{\mathrm{FF}}(P,h))\bigr)$.
First, whenever two arbitrary relative cycles $T_1,T_2\in Z_n(P,\partial P;\mathbb Z_2)$
satisfy $\mathcal F([T_1]-[T_2])<\eta_0$, choosing a decomposition
$T_1-T_2 = \partial Q + R + S\pmod 2$ with $\mathbf M_h(Q)+\mathbf M_h(R)<\eta_0$
makes $R$ a relative $n$-cycle (since $\partial R = \partial(T_1-T_2-S)\in I_{n-1}(\partial P;\mathbb Z_2)$)
of relative mass $\mathbf M_h([R])\le\mathbf M_h(R)<\eta_{\mathrm{FF}}(P,h)$,
hence $[R]=[\partial Q_R]$ and $[T_1]-[T_2]=[\partial(Q+Q_R)]=0\in H_n(P,\partial P;\mathbb Z_2)$;
thus the zero relative homology component $\mathcal Z_n(P,\partial P;\mathbb Z_2)$
is \emph{clopen} in the full quotient relative cycle space under
$\mathcal F$ (with flat separation $\ge\eta_0(P,h)$ from every other
component), so every $\mathcal F$-close discretization vertex or fine
interpolation slice automatically belongs to
$\mathcal Z_n(P,\partial P;\mathbb Z_2) \cong \mathcal C(P)/\{E\sim P\setminus E\}$.
Second, for $\tau_1=[T_{E_1}]$ and $\tau_2=[T_{E_2}]$ in
$\mathcal Z_n(P,\partial P;\mathbb Z_2)$ with $\mathcal F(\tau_1-\tau_2)<\eta_0$,
any quotient decomposition
$T_{E_1}-T_{E_2} = \partial[[Q]] + R + S\pmod 2$ with
$|Q|_h+\mathbf M_h(R)<\eta_0$ restricts on $\operatorname{int}P$ to
\[
 \partial[[E_1\triangle E_2\triangle Q]]\llcorner\operatorname{int}P
 = R\llcorner\operatorname{int}P \pmod 2,
\]
so $\operatorname{Per}_h(E_1\triangle E_2\triangle Q;\operatorname{int}P)\le\mathbf M_h(R\llcorner\operatorname{int}P)\le\mathbf M_h(R)<\eta_0$.
Letting $S_0\in\{E_1\triangle E_2\triangle Q,\, P\setminus(E_1\triangle E_2\triangle Q)\}$
be the smaller-volume representative, the ordinary $\mathrm{BV}$ relative
isoperimetric inequality gives
$|S_0|_h\le C_I\mathbf M_h(R)^{(n+1)/n}\le\mathbf M_h(R)$. Hence
$Q' := Q\triangle S_0\in\mathcal C(P)$ satisfies
$\partial[[Q']]\llcorner\operatorname{int}P = \partial[[E_1\triangle E_2]]\llcorner\operatorname{int}P\pmod 2$
and $|Q'|_h\le |Q|_h + \mathbf M_h(R)$; by relative constancy on connected
$P$, $Q'=E_1\triangle E_2$ or $Q'=E_1\triangle(P\setminus E_2)$ a.e. Taking
the infimum (and comparing against $Q=[[E_1\triangle E_2]]$ or
$[[E_1\triangle(P\setminus E_2)]]$ with $R=0$) establishes that the quotient
flat metric agrees identically with the phase metric below $\eta_0(P,h)$:
\[
 \mathcal F(\tau_1-\tau_2)
 = \min\bigl(|E_1\triangle E_2|_h,\, |E_1\triangle(P\setminus E_2)|_h\bigr)
 \qquad \text{whenever } \mathcal F(\tau_1-\tau_2)<\eta_0(P,h),
\]
with a \emph{unique} small-volume Caccioppoli filling $Q(\tau_1,\tau_2)\in\mathcal C(P)$
satisfying $|Q(\tau_1,\tau_2)|_h = \mathcal F(\tau_1-\tau_2) < \frac{1}{3}|P|_h$
and (when $\mathbf M_h(\tau_1-\tau_2)<\eta_0$)
$|Q(\tau_1,\tau_2)|_h\le C_I\mathbf M_h(\tau_1-\tau_2)^{(n+1)/n}\le\mathbf M_h(\tau_1-\tau_2)$.
\end{itemize}
In particular, along any flat-continuous loop $\gamma:S^1\to\mathcal Z_n(P,\partial P;\mathbb Z_2)$,
subdividing $S^1$ into arcs of flat diameter $<\eta_0(P,h)$ and summing the
unique small-volume Caccioppoli fillings $Q(\gamma(t_{r-1}),\gamma(t_r))$
modulo $2$ produces a mod-$2$ relative $(n+1)$-cycle
$[\gamma]\in H_{n+1}(P,\partial P;\mathbb Z_2)\cong\mathbb Z_2$ (equal to
$[P]$ or $0$ by the constancy theorem \cite[Section~2, p.~9]{LMN18}), which
equals $[P]$ if and only if lifting $\gamma$ continuously to $\mathcal C(P)$
switches $E$ to $P\setminus E$; hence the Almgren generator
$\lambda\in H^1(\mathcal Z_n(P,\partial P;\mathbb Z_2);\mathbb Z_2)$ is
precisely the classifying class of the complementary-phase double cover
$\mathcal C(P)\to\mathcal Z_n(P,\partial P;\mathbb Z_2)$. (Note also that
any relative $p$-sweepout of \cite[Section~2]{LMN18} on a connected
parameter complex $X$---or componentwise on a disconnected complex, after
restricting to a connected component detecting the $p$-th cup power---with
image in another connected component of relative mod-$2$ $n$-cycles is
translated into our relative-boundary component by adding a fixed base
slice $\Phi(x_0)$, at most doubling its maximum mass while preserving its
$p$-th cup power, so the Weyl growth upper bound $\omega_p\le C p^{1/(n+1)}$
of \cite[Theorem~1.1]{LMN18} holds directly in our zero relative homology
component---indeed, because $H_n(P,\partial P;\mathbb Z_2)$ is finite on
compact $(P,\partial P)$, translating by one of finitely many fixed homology
representatives incurs at most a uniformly bounded additive mass error.)

To avoid any ambiguity between current support, closure support, and
phase-local support, for a relatively open subset $A\subset P$ and a
relative boundary class $\tau = [T_E]\in\mathcal Z_n(P,\partial P;\mathbb Z_2)$,
we say a mod-$2$ relative boundary class $\sigma\in\mathcal Z_n(P,\partial P;\mathbb Z_2)$
is \emph{phase-supported in $A$ relative to $\tau$} (written
$\operatorname{spt}_{\mathrm{ph}}(\sigma-\tau)\Subset A$) if there exists a
Caccioppoli set $R\in\mathcal C(P)$ with compact essential support
$\operatorname{spt}(\mathbf 1_R)\Subset A$ (meaning $\mathbf 1_R=0$ a.e.\
outside a compact subset of $A$; equivalently, choosing the aligned phase
$E_\sigma := E\triangle R$, $E_\sigma = E$ a.e.\ outside a compact subset of
$A$) such that $\sigma-\tau = [T_R]\in\mathcal Z_n(P,\partial P;\mathbb Z_2)$
(so the interior rectifiable restriction satisfies
$(\sigma-\tau)^{\mathrm{int}} = \partial[[R]]\llcorner\operatorname{int}P\pmod 2$).
(Note that $\operatorname{spt}_{\mathrm{ph}}(\sigma-\tau)\Subset A$ strictly
implies $\operatorname{spt}((\sigma-\tau)^{\mathrm{int}})\Subset A$, and if
$E_\sigma = E$ a.e.\ outside a compact set $K\Subset A$ then
$\operatorname{spt}(\mathbf 1_{E_\sigma\triangle E})\subset K\Subset A$ is
preserved under $L^1$-limits.) For any norm $\nu\in\{\mathcal F,\mathbf M\}$
and $\epsilon,\delta>0$, let $\mathcal A_n(A;\epsilon,\delta;\nu)$ denote the
set of mod-$2$ relative boundary classes $\tau\in\mathcal Z_n(P,\partial P;\mathbb Z_2)$
such that no finite sequence $\tau=\tau_0,\tau_1,\dots,\tau_\ell$ in
$\mathcal Z_n(P,\partial P;\mathbb Z_2)$ with $\operatorname{spt}_{\mathrm{ph}}(\tau_a-\tau)\Subset A$,
consecutive $\nu$-steps $\nu(\tau_{a+1}-\tau_a)\le\delta$, and localized
interior masses $\|\tau_a\|_h(A)\le\|\tau\|_h(A)+\delta$
(equivalently $\mathbf M_h(\tau_a)\le\mathbf M_h(\tau)+\delta$ since
$\tau_a^{\mathrm{int}}=\tau^{\mathrm{int}}$ outside a compact subset of $A$,
where for brevity we also write $\mathbf M_h(\tau\llcorner A):=\|\tau\|_h(A)=\operatorname{Per}_h(E;A\cap\operatorname{int}P)$),
ends with $\mathbf M_h(\tau_\ell\llcorner A)<\mathbf M_h(\tau\llcorner A)-\epsilon$
(cf.\ \cite[Definition~3.18]{LZ21b}).

\smallskip
\noindent\emph{Direct mod-$2$ localized set interpolation and cubical framework.}
We establish the two mod-$2$ relative-boundary inputs needed below without
relying on the integer-current boundary-intersection proof of
\cite[Appendix~B]{LZ21b}:
\begin{enumerate}
\item[(i)] \emph{Self-contained adaptive dyadic set-interpolation lemma
(both boundary, strictly interior, and global $W\Subset U$).}
Let $W\Subset U\subset P$ be relatively open subsets (including the global
case $W=U=P$, as well as proper subsets either meeting $\partial P$ or
strictly interior $\overline{W}\cap\partial P=\emptyset$),
let $K'$ be the canonical compact intermediate collar
$K' := \{x\in P : \operatorname{dist}_h(x,\overline{W})\le\frac{1}{2}\operatorname{dist}_h(\overline{W},P\setminus U)\}$
when $U\neq P$ (with $W\Subset K'\Subset U$), and set $K' := P$ whenever
$U = P$ (noting that $P$ is compact in $U=P$, so every subset of $P$ has
compact support in $U=P$). Let $L>0$, $\delta>0$. We claim there exists
$\delta_{\mathrm{interp}} = \delta_{\mathrm{interp}}(L,\delta,W,U,h)>0$
(depending only on $(L,\delta,W,U,h)$, \emph{not} on the endpoint phases)
such that for any fixed reference set $E\in\mathcal C(P)$ and any two
aligned sets $E_1,E_2\in\mathcal C(P)$ satisfying
$\operatorname{spt}(\mathbf 1_{E_a\triangle E})\Subset W$,
$\operatorname{Per}_h(E_a;U\cap\operatorname{int}P)\le L$ ($a=1,2$), and
$|E_1\triangle E_2|_h\le\delta_{\mathrm{interp}}$, there exists a finite
sequence of Caccioppoli sets $E_1 = F_0,F_1,\dots,F_N = E_2$ with:
(a) $\operatorname{spt}(\mathbf 1_{F_j\triangle E})\subset K'\Subset U$;
(b) $\operatorname{Per}_h(F_j;U\cap\operatorname{int}P)\le\max\bigl(\operatorname{Per}_h(E_1;U\cap\operatorname{int}P),\operatorname{Per}_h(E_2;U\cap\operatorname{int}P)\bigr)+\delta$
(and $\operatorname{Per}_h(F_j;\operatorname{int}P)\le\max(\operatorname{Per}_h(E_1;\operatorname{int}P),\operatorname{Per}_h(E_2;\operatorname{int}P))+\delta$);
and (c) $\mathbf M_h([T_{F_j}]-[T_{F_{j-1}}]) = \operatorname{Per}_h(F_j\triangle F_{j-1};\operatorname{int}P)\le\delta$.

\emph{Proof of~(i).} Cover $\overline{W}$ by finitely many smooth
coordinate charts $\varphi_\alpha: V_\alpha\xrightarrow{\sim}(-1,2)^{n+1}$
(interior charts) or $(-1,2)^n\times[0,2)$ (boundary Fermi charts with
$\{t=0\}$ mapping to $\partial P$), $\alpha=1,\dots,S$, with
$\overline{V_\alpha}\subset K'\Subset U$, and smaller open sets $V_\alpha^0\Subset V_\alpha$
covering $\overline{W}$ with $\varphi_\alpha(V_\alpha^0)\subset(0,1)^{n+1}$
(resp.\ $(0,1)^n\times[0,1)$). Let $C_1,C_2>0$ depend only on the charts and
$h|_{K'}$ so that in each chart $\alpha$, averaging over a coordinate grid
shift $a_\alpha\in(0,h_0)^{n+1}$ bounds the $\mathcal H^n_h$-area of
$Q := E_1\triangle E_2$ on the generation-$0$ coordinate walls by
$(C_1/h_0)|Q|_h$, and the $(n+1)$ internal bisector hyperplanes of any
generation-$g$ cube of side $h_g := 2^{-g}h_0$ have total $\mathcal H^n_h$-area
at most $(n+1)C_2 h_g^n$. Set $\beta := \delta/4$, choose
$h_0 = h_0(L,\delta,W,U,h)>0$ small enough that every shifted $h_0$-cube in
chart $\alpha$ meeting $V_\alpha^0$ lies strictly inside $V_\alpha\Subset K'$
and satisfies
\[
 \frac{2L(n+1)C_2}{\beta(1-2^{-n})}\,h_0^n \;\le\; \frac{\delta}{4},
\]
and set $\delta_{\mathrm{interp}} := \delta h_0/(8 S C_1) > 0$. Now given
$E_1,E_2$ with $|Q|_h\le\delta_{\mathrm{interp}}$ ($\operatorname{spt}(\mathbf 1_Q)\Subset W$),
for each $\alpha$ and shift $a_\alpha\in(0,h_0)^{n+1}$ let $W_\alpha(a_\alpha)$
be the union of shifted $h_0$-cubes in chart $\alpha$ meeting $V_\alpha^0$
(using bottom layer $[0,a_{\alpha,n+1})$ on boundary charts so
$\{t=0\}\subset\partial P$ carries zero relative perimeter), and define
pairwise disjoint regions
$\widetilde W_\alpha := W_\alpha\setminus\bigcup_{\gamma<\alpha} W_\gamma$.
Because $\mathcal H^n_h((\partial^* E_1\cup\partial^* E_2)\cap\operatorname{int}P)<\infty$,
for a.e.\ shift $a_\alpha\in(0,h_0)^{n+1}$ every dyadic coordinate
hyperplane of every generation $g\ge 0$ carries zero perimeter of $E_1$ and
$E_2$ inside $\operatorname{int}P$; by Fubini/coarea and Chebyshev's inequality, choose $(a_1,\dots,a_S)$
so that the union $\Gamma_0$ of all generation-$0$ cell walls (including
boundary faces of each $W_\alpha$) satisfies
$\mathcal H^n_h((\partial^* E_1\cup\partial^* E_2)\cap\Gamma_0\cap\operatorname{int}P)=0$
and
$\mathcal H^n_h(Q^{(1)}\cap\Gamma_0\cap\operatorname{int}P)\le (2 S C_1/h_0)|Q|_h\le\delta/4$.
Adaptively bisect any generation-$g$ cell $C\cap\widetilde W_\alpha$ whose
combined open-interior endpoint perimeter
$\operatorname{Per}_h(E_1;C^\circ\cap\widetilde W_\alpha^\circ\cap\operatorname{int}P)+\operatorname{Per}_h(E_2;C^\circ\cap\widetilde W_\alpha^\circ\cap\operatorname{int}P) > \beta$
into $2^{n+1}$ subcells along the $(n+1)$ mid-hyperplanes of $C$. Because
$\mu := \mathcal H^n_h\llcorner((\partial^* E_1\cup\partial^* E_2)\cap\operatorname{int}P)$ is a
finite atomless Radon measure ($n\ge 7$), compactness (K\"onig's lemma)
forces termination after finitely many generations. At each generation
$g\ge 0$, the active cells are pairwise disjoint inside $U$, so at most
$2L/\beta$ cells are bisected; summing the unconditional area of all
bisection walls over all $g\ge 0$ bounds the entire refinement-wall network
$\Gamma_{\ge 1}$ inside $\operatorname{int}P$ by
\[
 \mathcal H^n_h(\Gamma_{\ge 1}\cap\operatorname{int}P)
 \le \sum_{g=0}^\infty \frac{2L}{\beta}\,(n+1)C_2\,(2^{-g}h_0)^n
 = \frac{2L(n+1)C_2}{\beta(1-2^{-n})}\,h_0^n \le \frac{\delta}{4}.
\]
Thus $\Gamma_{\mathrm{tot}} := \Gamma_0\cup\Gamma_{\ge 1}$ satisfies
$\mathcal H^n_h((\partial^* E_1\cup\partial^* E_2)\cap\Gamma_{\mathrm{tot}}\cap\operatorname{int}P)=0$
and $\mathcal H^n_h(Q^{(1)}\cap\Gamma_{\mathrm{tot}}\cap\operatorname{int}P)\le\delta/2$,
while every final cell $P_1,\dots,P_N\subset K'\Subset U$ satisfies
$\operatorname{Per}_h(E_1;P_i^\circ\cap\operatorname{int}P)+\operatorname{Per}_h(E_2;P_i^\circ\cap\operatorname{int}P)\le\beta=\delta/4$.
Order $P_1,\dots,P_N$ with
$\operatorname{Per}_h(E_2;P_i^\circ\cap\operatorname{int}P)\le\operatorname{Per}_h(E_1;P_i^\circ\cap\operatorname{int}P)$
first ($i\le N_-$) and $>$ second ($i>N_-$), and set $F_0 := E_1$,
$F_j := F_{j-1}\triangle(Q\cap P_j)$ (so $F_N = E_2$ since
$\operatorname{spt}(\mathbf 1_Q)\Subset W\subset\bigcup_i P_i$). Because
$\mathcal H^n_h((\partial^* E_1\cup\partial^* E_2)\cap\Gamma_{\mathrm{tot}}\cap\operatorname{int}P)=0$,
by \cite[Theorems~16.2--16.3]{Mag12} every jump of $F_j$ across
$\Gamma_{\mathrm{tot}}\cap\operatorname{int}P$ is contained in
$Q^{(1)}\cap\Gamma_{\mathrm{tot}}\cap\operatorname{int}P$, giving
\[
 \operatorname{Per}_h(F_j;U\cap\operatorname{int}P)
 \le \max\bigl(\operatorname{Per}_h(E_1;U\cap\operatorname{int}P),
               \operatorname{Per}_h(E_2;U\cap\operatorname{int}P)\bigr)
     + \mathcal H^n_h(Q^{(1)}\cap\Gamma_{\mathrm{tot}}\cap\operatorname{int}P)
 \le L + \frac{\delta}{2}
\]
(comparing against $E_1$ for $j\le N_-$ and against $E_2$ for $j>N_-$;
because $F_j=E_1=E_2=E$ a.e.\ on the open exterior neighborhood
$P\setminus K'$ of $P\setminus U$, adding the identical unchanged exterior
contribution $\operatorname{Per}_h(E;(\operatorname{int}P)\setminus U)$ to
both sides yields the corresponding global bound on all of $\operatorname{int}P$),
$\operatorname{spt}(\mathbf 1_{F_j\triangle E})\subset K'\Subset U$, and
$\operatorname{Per}_h(F_j\triangle F_{j-1};\operatorname{int}P) = \operatorname{Per}_h(Q\cap P_j;\operatorname{int}P) \le \beta + \mathcal H^n_h(Q^{(1)}\cap\Gamma_{\mathrm{tot}}\cap\operatorname{int}P) \le 3\delta/4 < \delta$.

\emph{Same-cycle $\mathcal F$-to-$\mathbf M$ consequence.}
Let $\tau = [T_E]\in\mathcal A_n(U;\epsilon,\delta;\mathbf M)$ and
$W\Subset U$.
\begin{itemize}
\item If $U\neq P$, then $\overline{W}\subset U\subsetneq P$, so the
complement $P\setminus\overline{W}$ is a nonempty relatively open subset of
$P$ and hence $|P\setminus\overline{W}|_h > 0$. Set
$\delta' := \min\bigl(\delta/2,\,\delta_{\mathrm{interp}}(\mathbf M_h(\tau\llcorner U)+\delta/2,\delta/2,W,U,h),\,\frac{1}{2}\eta_0(P,h),\,\frac{1}{3}|P\setminus\overline{W}|_h\bigr)>0$.
For any $\mathcal F$-deformation $\tau=\tau_0,\dots,\tau_\ell$ with
$\operatorname{spt}_{\mathrm{ph}}(\tau_a-\tau)\Subset W$, steps
$\mathcal F(\tau_a-\tau_{a-1})\le\delta'<\eta_0(P,h)$, and localized masses
$\le\mathbf M_h(\tau\llcorner U)+\delta'$, the aligned phases $E_a$ agreeing
with $E$ a.e.\ outside a compact subset of $W$ satisfy
$P\setminus(E_a\triangle E_{a-1})\supset P\setminus\overline{W}$ a.e., so
$|E_a\triangle(P\setminus E_{a-1})|_h\ge|P\setminus\overline{W}|_h > \delta'$
and hence $|E_a\triangle E_{a-1}|_h = \mathcal F(\tau_a-\tau_{a-1})\le\delta'$.
Applying~(i) on $(W,U)$ to each consecutive pair $(E_{a-1},E_a)$ produces an
$\mathbf M$-deformation of mod-$2$ relative boundary classes with
$\operatorname{spt}_{\mathrm{ph}}\Subset U$, steps $\le\delta/2$, and bump
$\le\delta$.
\item If $U=P$ (including when $W$ is a dense proper open subset of $P$
with $|P\setminus\overline{W}|_h=0$), apply~(i) globally with
$(W',U')=(P,P)$ and set
$\delta' := \min\bigl(\delta/2,\,\delta_{\mathrm{interp}}(\mathbf M_h(\tau)+\delta/2,\delta/2,P,P,h),\,\frac{1}{2}\eta_0(P,h)\bigr)>0$.
Starting from $E_0 := E$, align consecutive phases successively via
$E_a := E_{a-1}\triangle Q_a$, where $Q_a = Q(\tau_{a-1},\tau_a)$ is the
unique small-volume Caccioppoli filling of $\tau_a-\tau_{a-1}$ (so
$|E_a\triangle E_{a-1}|_h = |Q_a|_h = \mathcal F(\tau_a-\tau_{a-1})\le\delta'<\eta_0(P,h)$).
Because $\operatorname{spt}(\mathbf 1_{E_a\triangle E})\subset P = W'$ holds
automatically on compact $P$, applying~(i) with $(W',U')=(P,P)$ to each
consecutive pair $(E_{a-1},E_a)$ produces an $\mathbf M$-deformation of
mod-$2$ relative boundary classes with $\operatorname{spt}_{\mathrm{ph}}\Subset P=U$,
steps $\le\delta/2$, and bump $\le\delta$.
\end{itemize}
In both cases, \emph{the exact same relative boundary class} $\tau$
satisfies $\tau\in\mathcal A_n(W;\epsilon,\delta';\mathcal F)$.
\item[(ii)] \emph{Mod-$2$ relative discretization, interpolation on cubical
subcomplexes, and preservation of $\lambda^p$.}
For mod-$2$ relative cycles $\mathcal Z_n(P,\partial P;\mathbb Z_2)$ on any
cubical subcomplex $X\subset I(m,k)$, discretization of flat-continuous maps
without concentration of mass and $\mathbf M_h$-continuous interpolation of
fine discrete maps are given directly in the mod-$2$ cubical framework by
\cite[Theorem~2.10 and Appendix~A]{LMN18} (discretization) and
\cite[Theorem~2.11 and Appendix~B]{LMN18} (interpolation) (analogous to the integer
relative-current antecedents \cite[Theorems~4.12 and~4.14]{LZ21b} and
\cite[Section~3]{GLWZ21}), while
homotopy invariance and pullback preservation of the generator $\lambda$
(cf.\ \cite[Proposition~2.12]{LMN18}, whose proof there cites an earlier
source) are proved directly in our complementary-phase double-cover model
immediately below.
Fix $\delta_0>0$ satisfying
$\delta_0 < \min\bigl(\eta_0(P,h),\,\frac{1}{4}|P|_h,\,(4 C_I)^{-1}|P|_h\bigr)$
(so $4\delta_0 < |P|_h$ unconditionally, and
$|Q(\alpha)|_h\le C_I\mathbf M_h(\psi(b)-\psi(a))^{(n+1)/n}\le\mathbf M_h(\psi(b)-\psi(a))$
for $\mathbf M_h(\psi(b)-\psi(a))<\delta_0\le C_I^{-n}$). On each fine edge
$\alpha=[a,b]$ with $\mathbf M_h(\psi(b)-\psi(a))<\delta_0$, the unique
small-volume Caccioppoli filling $Q(\alpha)\in\mathcal C(P)$ has full
boundary current
$T_{Q(\alpha)} = \partial[[\widetilde Q(\alpha)]] = \partial[[Q(\alpha)]]\llcorner\operatorname{int}P + [[R(\alpha)]]\in I_n(P;\mathbb Z_2)$
representing $\psi(b)-\psi(a)\in\mathcal Z_n(P,\partial P;\mathbb Z_2)$
(so $\partial[[Q(\alpha)]]\llcorner\operatorname{int}P = (\psi(b)-\psi(a))^{\mathrm{int}}\pmod 2$),
where the measurable boundary trace
$R(\alpha) := \operatorname{Tr}_{\partial P}(Q(\alpha))\subset\partial P$
obeys the $\mathrm{BV}$ trace bound \cite[Theorem~18.1]{Mag12}
\[
 \mathcal H^n_h(R(\alpha))
 \le C_{\mathrm{tr}}\bigl(\operatorname{Per}_h(Q(\alpha);\operatorname{int}P)+|Q(\alpha)|_h\bigr)
 \le 2 C_{\mathrm{tr}}\,\mathbf M_h(\psi(b)-\psi(a)),
\]
providing the mod-$2$ analogues of the filling and trace bounds
in \cite[Lemma~3.17 and Theorem~4.14]{LZ21b}; moreover, around every fine
$2$-cell $\beta$ with edges $\alpha_1,\dots,\alpha_4$, the mod-$2$ sum
$Q_\beta := \sum_{r=1}^4 Q(\alpha_r)\pmod 2$ has
$\partial[[Q_\beta]]\llcorner\operatorname{int}P = 0$ and
$|Q_\beta|_h\le 4\delta_0 < |P|_h$, forcing $Q_\beta=\emptyset$
a.e.\ (and $\sum_{r=1}^4 \mathbf 1_{R(\alpha_r)}=0\pmod 2$ $\mathcal H^n_h$-a.e.\ on $\partial P$) without requiring global
phase lifts on $X$. Because the cellwise mod-$2$ interpolation $\Psi|_\alpha$ in
\cite[Theorem~2.11 and Appendix~B]{LMN18} (analogous to
\cite[Theorem~4.14(ii)]{LZ21b})
depends only on the vertices of $\alpha$ and agrees on shared faces, it
restricts verbatim to any cubical subcomplex $X\subset I(m,k)$. Finally, if
two flat-continuous maps $\Psi_0,\Psi_1: X\to\mathcal Z_n(P,\partial P;\mathbb Z_2)$
satisfy $\sup_{x\in X}\mathcal F(\Psi_0(x),\Psi_1(x)) < \eta_0(P,h)$,
assigning to each $x\in X$ the unique small-volume Caccioppoli filling
$Q(x)$ of $\Psi_1(x)-\Psi_0(x)$ gives a volume-continuous map
$x\mapsto Q(x)$, and symmetric difference $E\mapsto E\triangle Q(x)$
furnishes a canonical equivariant isomorphism between the pulled-back
$\mathbb Z_2$-phase double covers of $\Psi_0$ and $\Psi_1$, so
$\Psi_1^*\lambda = \Psi_0^*\lambda\in H^1(X;\mathbb Z_2)$. More generally,
if $\Psi_0$ and $\Psi_1$ are joined by a flat-continuous homotopy
$H: X\times[0,1]\to\mathcal Z_n(P,\partial P;\mathbb Z_2)$, uniform
continuity on compact $X\times[0,1]$ yields a partition
$0=s_0<s_1<\dots<s_N=1$ with
$\sup_{x\in X}\mathcal F(H(x,s_r),H(x,s_{r-1}))<\eta_0(P,h)$ for every
$r=1,\dots,N$ (equivalently, homotopy invariance of pullback cohomology),
so applying the small-distance comparison inductively gives
$\Psi_1^*\lambda = \Psi_0^*\lambda\in H^1(X;\mathbb Z_2)$, preserving
detection of $\lambda^p$.
\end{enumerate}

A varifold $V$ on $P$ is \emph{almost minimizing in $A$} if there exist
$\epsilon_j,\delta_j\downarrow 0$ and relative boundary classes
$\tau_j = [T_{E_j}]\in\mathcal A_n(A;\epsilon_j,\delta_j;\mathcal F)$ with
associated interior varifolds $|\tau_j|_h = |\partial^* E_j\cap\operatorname{int}P|_h$
satisfying $\mathbf F(|\tau_j|_h,V)\to 0$.

Put $m = 2p+1$, and fix any metric $d$ on $P$ that is locally bilipschitz to
$\operatorname{dist}_h$ (defaulting to $d = \operatorname{dist}_h$ unless
specified otherwise). A finite collection $\{U_1,\dots,U_N\}$ of nonempty
relatively open subsets of $P$ is \emph{$d$-$2$-admissible} (simply
\emph{$2$-admissible} when $d=\operatorname{dist}_h$) if
\[
 d(U_a, U_b)
 > \min\bigl(\operatorname{diam}_d(U_a),\, \operatorname{diam}_d(U_b)\bigr)
 \qquad \text{for all } a\neq b.
\]
(In particular, for $d=\operatorname{dist}_h$, any $N$ concentric geodesic
or Fermi annuli with $s_a > 50 r_{a+1}$ inside a Fermi comparability ball,
and any $N$ balls $B_{r_a}(y_a)$ with pairwise distance $>2\min(r_a,r_b)$,
are $2$-admissible; for a general locally bilipschitz metric $d$, if all $N$
concentric $h$-annuli lie inside a single common comparison neighborhood
$V_0\subset P$ on which $L_d^{-1}\operatorname{dist}_h \le d \le L_d\operatorname{dist}_h$
(with $B_{r_1}^{\mathrm F}(y)\subset V_0$ below the Fermi comparability
radius) and satisfy $s_a > 50 L_d^2 r_{a+1}$, then they are
$d$-$2$-admissible.) We say that a varifold $V$
on $(P,\partial P,h)$ satisfies the \emph{simultaneous $5^m$ free-boundary
almost-minimizing condition} (with respect to $d$) if there exist a
\emph{single} sequence of relative boundary classes
$\tau_j = [T_{E_j}]\in\mathcal Z_n(P,\partial P;\mathbb Z_2)$ with
$\mathbf F_h(|\tau_j|_h,V)\to 0$ and
$\epsilon_j,\delta_j\downarrow 0$ such that for every $j$ and \emph{every}
$d$-$2$-admissible $5^m$-tuple $\{U_1,\dots,U_{5^m}\}$ of relatively open
subsets of $P$, $\tau_j\in\mathcal A_n(U_a;\epsilon_j,\delta_j;\mathbf M)$
for at least one index $a\in\{1,\dots,5^m\}$. (By item~(i) above, passing to
a subsequence for any fixed $d$-$2$-admissible $5^m$-tuple $\{U_a\}$ and
$W_a\Subset U_a$ implies that this same sequence $\{\tau_j\}$ satisfies
$\tau_j\in\mathcal A_n(W_a;\epsilon_j,\delta'_j;\mathcal F)$ for some $a$.)

\begin{lemma}[cf.\ {\cite{MNS19,Son23,Li23,LZ21b}}]\label{collar:selection}
Let $\zeta\ge 0$ be smooth on $(P,\partial P,h)$, let $d$ be any metric on
$P$ locally bilipschitz to $\operatorname{dist}_h$, and set
$h_t = e^{2t\zeta}h$, $w(t) = \omega_p(P,h_t)$. At every interior point $t$
of differentiability of $w$, there exists an $h_t$-varifold $V$ on $P$ of
total mass $w(t)$, free-boundary stationary (i.e., $\delta_{h_t}V(X)=0$ for
all $X\in\mathfrak X^{\mathrm{tan}}(P)$), satisfying the simultaneous $5^m$
free-boundary almost-minimizing condition with respect to $d$ ($m=2p+1$, with
a single sequence of relative boundary classes $\tau_j = [T_{E_j}]$,
$\mathbf F_{h_t}(|\tau_j|_{h_t},V)\to 0$), and obeying
\[
 n\int_P \zeta\,d\|V\|_{h_t} \le w'(t).
\]
Moreover, with $\nu_{\partial P}$ the exterior unit normal of $\partial P$,
\begin{equation*}\tag{OV}\label{collar:outward}
 \delta_{h_t}V(X)\ge 0
 \quad\text{whenever}\quad
 h_t(X,\nu_{\partial P})\ge 0\ \text{on }\partial P
\end{equation*}
for every smooth vector field $X$ up to $\partial P$.

\smallskip
\noindent\emph{Sequence-specific fixed-metric version.}
When $\zeta\equiv 0$ ($h_t\equiv h$) and $m\ge 2p+1$ is any fixed integer,
given any minimizing sequence of $\mathbf F_h$-continuous $p$-sweepouts
$\Psi_j: Y_j\to\mathcal Z_n(P,\partial P;\mathbb Z_2)$ defined on cubical
subcomplexes $Y_j\subset I(m,k_j)$ of the standard cubical grid on
$[0,1]^m$, with $\sup\mathbf M_h(\Psi_j)\le\omega_p(P,h)+d_j$
($d_j>0$, $d_j\downarrow 0$), such that every subsequential varifold limit of slices
$\Psi_j(y_j)$ with $\mathbf M_h(\Psi_j(y_j))\to\omega_p(P,h)$ is
free-boundary stationary (e.g.\ obtained by restricting a pulled-tight
minimizing sequence), there exist vertices $y_j\in Y_j'^{(0)}\subset Y_j$ of
cubical refinements $Y_j'$ of $Y_j$ and nearby relative boundary classes
$\tau_j = [T_{E_j}]\in\mathcal Z_n(P,\partial P;\mathbb Z_2)$ satisfying
$\mathcal F(\tau_j,\Psi_j(y_j))\to 0$
and $\mathbf F_h(|\tau_j|_h,|\Psi_j(y_j)|_h)\to 0$ such that, along a
subsequence, $|\tau_j|_h\to V$ where $V$ is free-boundary stationary of mass
$\omega_p(P,h)$ and satisfies \eqref{collar:outward} and the simultaneous
$5^m$ free-boundary almost-minimizing condition with respect to $d$.
\end{lemma}

\begin{proof}
Fix $t$ and let $d_j>0$, $d_j\downarrow 0$. At $t+d_j$ choose flat-continuous mod-$2$
relative $p$-sweepouts $\widetilde\Psi_j$ in $\mathcal Z_n(P,\partial P;\mathbb Z_2)$
(no concentration of mass) defined on a finite cubical subcomplex
$K_j$ \cite[Section~2]{LMN18} with
$\sup\mathbf M_{t+d_j}(\widetilde\Psi_j)\le w(t+d_j)+d_j^3$.
Restricting $\widetilde\Psi_j$ to the $p$-skeleton $Z_j := K_j^{(p)}$
does not increase the maximum mass and preserves $(\widetilde\Psi_j^*\lambda)^p\neq 0$:
indeed, the relative cellular cochain complex $C^*(K_j,K_j^{(p)};\mathbb Z_2)$
vanishes in degrees $\le p$, so the restriction homomorphism
$H^p(K_j;\mathbb Z_2)\to H^p(K_j^{(p)};\mathbb Z_2)$ is injective. Embedding $Z_j$ PL into $(0,1)^m$ ($m=2p+1$) and taking a sufficiently fine
cubical neighborhood $X_j\subset I(m,k_j)$ contained in a regular
neighborhood of $Z_j$ admitting a continuous retraction $r_j: X_j\to Z_j$,
we pull $\widetilde\Psi_j$ back along $r_j$ (since $r_j|_{Z_j}=\operatorname{id}_{Z_j}$,
this preserves the image, maximum mass, and $p$-th cup power) so that
$\widetilde\Psi_j$ is defined on a genuine cubical subcomplex
$X_j\subset I(m,k_j)$ of the standard cubical grid on $[0,1]^m$.
First apply the mod-$2$ relative discretization theorem
\cite[Theorem~2.10 and Appendix~A]{LMN18} and interpolation theorem
\cite[Theorem~2.11 and Appendix~B]{LMN18} together with the direct
complementary-phase double-cover preservation of $\lambda^p$ proved in
item~(ii) above in $h_{t+d_j}$ to obtain an $\mathbf M$-continuous (hence
$\mathbf F$-continuous) $p$-sweepout $\widehat\Psi_j$ on $X_j$ with
$\sup\mathbf M_{t+d_j}(\widehat\Psi_j)\le w(t+d_j)+2d_j^3$. Since
$h_{t+d_j}\to h_t$ smoothly on $P$ and $w(t+d_j)\to w(t)$, the untightened
$h_t$-masses across the entire sequence are uniformly bounded by a common
constant
$L_{\mathrm{tot}} := \sup_j\sup_{x\in X_j}\mathbf M_{h_t}(\widehat\Psi_j(x)) + 1 < \infty$.
Next fix once and for all the $\mathbf F$-continuous free-boundary
Almgren--Pitts pull-tight map $\mathbf H_{h_t}$ constructed on the compact
mass-bounded varifold space $\{W : \|W\|_{h_t}(P)\le L_{\mathrm{tot}}\}$
from the boundary-preserving ambient tangential-isotopy construction in the
proof of \cite[Proposition~4.17, p.~27]{LZ21b} (whose ambient tangential
diffeomorphism isotopies $\phi_s$ act on relative mod-$2$ phase boundaries by
pushforward $E\mapsto\phi_s(E)$, preserving
$\mathcal Z_n(P,\partial P;\mathbb Z_2)$ and its complementary-phase double
cover, fixing every free-boundary stationary varifold in
$\mathcal S_{\mathrm{tot}} := \{W\text{ free-boundary stationary} : \|W\|_{h_t}(P)\le L_{\mathrm{tot}}\}$,
and decreasing mass strictly off $\mathcal S_{\mathrm{tot}}$), and apply it
to obtain $\Psi_j := \mathbf H_{h_t}(1,\widehat\Psi_j)$.

We claim that for any fixed $\mathbf F_{h_t}$-continuous map
$\Psi: Y\to\mathcal Z_n(P,\partial P;\mathbb Z_2)$ on a compact cubical
subcomplex $Y\subset I(m,k_0)$, there exist discrete families
$\Phi^{(r)}: Y(l_r)_0\to\mathcal Z_n(P,\partial P;\mathbb Z_2)$ on
sufficiently fine refinements $Y(l_r)\subset I(m,k_0+l_r)$ with arbitrarily
small fineness $\mathbf m(\Phi^{(r)})\to 0$,
$\sup_{x\in Y(l_r)_0}\mathcal F(\Phi^{(r)}(x),\Psi(x))\to 0$, and
\emph{vertex varifold closeness}
$\sup_{x\in Y(l_r)_0}\mathbf F_{h_t}(|\Phi^{(r)}(x)|,|\Psi(x)|)\to 0$.
Indeed, put $L := \max_{x\in Y}\mathbf M_{h_t}(\Psi(x))$, fix an interior
point $x_0\in\operatorname{int}P$, and let $\eta\in(0,\frac{1}{4})$ be
arbitrary. Choose a small radius
$R\in(0,\frac{1}{2}\operatorname{dist}_{h_t}(x_0,\partial P))$ so that
$|B_R(x_0)|_{h_t}<\eta$ and the $h_t$-geodesic normal-coordinate metric on
$B_R(x_0)$ is $(1+\eta)$-bilipschitz to the Euclidean metric. Because $\Psi$
is $\mathbf F_{h_t}$-continuous on compact $Y$ (so $x\mapsto\|\Psi(x)\|_{h_t}$
is weakly continuous with zero point masses), we may choose
$\rho\in(0,\eta R)$ small enough that
$\sup_{x\in Y}\|\Psi(x)\|_{h_t}(B_\rho(x_0))<\eta$. Next, pick $N$
pairwise disjoint geodesic balls $B_{r_0}(z_1),\dots,B_{r_0}(z_N)\Subset B_{\rho/2}(x_0)$
of equal small radius $r_0$ with
$\sum_{a=1}^N \mathcal H^n_{h_t}(\partial B_{r_0}(z_a)) > L$ (feasible
since $N$ disjoint balls of radius $r_0\sim\rho N^{-1/(n+1)}$ inside
$B_{\rho/2}(x_0)$ have total boundary area $\sim\rho^n N^{1/(n+1)}\to\infty$
as $N\to\infty$). For each $s\in[0,L]$, define $E_D(s)\subset B_{\rho/2}(x_0)$
by taking the union of the first $k-1$ full balls $B_{r_0}(z_a)$ together
with the unique concentric ball $B_{t(s)}(z_k)$ ($t(s)\in[0,r_0]$) whose
boundary completes the exact mass
$\mathbf M_{h_t}(\partial[[E_D(s)]]) = \sum_{a=1}^{k-1}\mathcal H^n_{h_t}(\partial B_{r_0}(z_a)) + \mathcal H^n_{h_t}(\partial B_{t(s)}(z_k)) = s$.
Then $D(s) := [T_{E_D(s)}]\in\mathcal Z_n(P,\partial P;\mathbb Z_2)$
($0\le s\le L$) is flat-continuous, has no concentration of mass, is
supported in $B_{\rho/2}(x_0)$, and satisfies $\mathbf M_{h_t}(D(s))=s$.
Define the auxiliary map
\[
 \Xi(x) := \Psi(x) + D\bigl(L - \mathbf M_{h_t}(\Psi(x))\bigr) \pmod 2
 \qquad (x\in Y).
\]
Because $x\mapsto\mathbf M_{h_t}(\Psi(x))$ is continuous on $Y$, $\Xi$ is
flat-continuous with no concentration of mass, takes values in
$\mathcal Z_n(P,\partial P;\mathbb Z_2)$, and satisfies for every $x\in Y$:
\[
 \mathbf M_{h_t}(\Xi(x))\le \mathbf M_{h_t}(\Psi(x)) + (L-\mathbf M_{h_t}(\Psi(x))) = L,
 \qquad
 \|\Xi(x)\|_{h_t}(B_\rho(x_0)) > L - \mathbf M_{h_t}(\Psi(x)) - \eta.
\]
(Note that this auxiliary-ball addition and the radial collapse below form
our self-contained localization step; \cite[Theorem~2.10]{LMN18} is invoked
verbatim only for the global discretization of $\Xi$.) Applying the global
discretization theorem \cite[Theorem~2.10]{LMN18}
verbatim to $\Xi$ yields discrete maps
$\xi_i: Y(l_i)_0\to\mathcal Z_n(P,\partial P;\mathbb Z_2)$ with
$\mathbf m(\xi_i)\to 0$,
$\sup_{x\in Y(l_i)_0}\mathcal F(\xi_i(x),\Xi(x))\to 0$ (so $\xi_i(x)$ lies
in the relative-boundary component for large $i$), and
$\sup_{x\in Y(l_i)_0}\mathbf M_{h_t}(\xi_i(x))\le L + \delta_i$
($\delta_i\downarrow 0$). By compactness of $Y$, continuity of
$x\mapsto\mathbf M_{h_t}(\Psi(x))$, and lower semicontinuity of mass on the
open ball $B_\rho(x_0)$, for all sufficiently large $i$ every vertex
$x\in Y(l_i)_0$ satisfies
$\|\xi_i(x)\|_{h_t}(B_\rho(x_0))\ge L - \mathbf M_{h_t}(\Psi(x)) - 2\eta$
(otherwise a violating subsequence $x_i\to x_\infty\in Y$ would have
$\mathcal F(\xi_i(x_i),\Xi(x_\infty))\to 0$ and
$\liminf_i\|\xi_i(x_i)\|_{h_t}(B_\rho(x_0))\ge\|\Xi(x_\infty)\|_{h_t}(B_\rho(x_0))\ge L-\mathbf M_{h_t}(\Psi(x_\infty))-\eta$,
contradiction), and hence
\[
 \|\xi_i(x)\|_{h_t}\bigl(P\setminus B_\rho(x_0)\bigr)
 = \mathbf M_{h_t}(\xi_i(x)) - \|\xi_i(x)\|_{h_t}(B_\rho(x_0))
 \le \mathbf M_{h_t}(\Psi(x)) + 2\eta + \delta_i.
\]
In $h_t$-geodesic normal coordinates around $x_0$, define the radial
Lipschitz collapse $\Pi_{\rho,R}: P\to P$ equal to $x_0$ on $\{|y|\le\rho\}$,
$\frac{R(|y|-\rho)}{(R-\rho)|y|}y$ on $\{\rho\le|y|\le R\}$, and the
identity outside $B_R(x_0)$. Since $\rho<\eta R$ and normal-coordinate
distortion on $B_R(x_0)$ is $\le 1+\eta$ in each direction (applying the
coordinate comparison to both domain and target), the map $\Pi_{\rho,R}$ is
globally Lipschitz with
$\operatorname{Lip}_{h_t}(\Pi_{\rho,R})\le (1+\eta)^2(1-\eta)^{-1} = 1+O(\eta)$,
fixes $\partial P$, and restricts on $P\setminus\overline{B_\rho(x_0)}$ to
a piecewise-smooth, locally bi-Lipschitz homeomorphism onto
$P\setminus\{x_0\}$. Set $\phi_i(x) := (\Pi_{\rho,R})_\#\xi_i(x)$ (well-defined on the quotient
$\mathcal Z_n(P,\partial P;\mathbb Z_2)$ since $\Pi_{\rho,R}$ is globally
Lipschitz and fixes $\partial P$, preserving $I_n(\partial P;\mathbb Z_2)$).
By the area formula on the top-dimensional filling $[[E_{\xi_i(x)}]]$ (since
$\overline{B_\rho(x_0)}$ collapses to $\{x_0\}$ with zero Jacobian and
$\Pi_{\rho,R}$ is injective off $\overline{B_\rho(x_0)}$), pushforward
commutes with $\partial$ while fixing $\partial P$, so each $\phi_i(x)$ is
the mod-$2$ relative boundary class
$[T_{\Pi_{\rho,R}(E_{\xi_i(x)}\setminus\overline{B_\rho(x_0)})}]\in\mathcal Z_n(P,\partial P;\mathbb Z_2)$
satisfying
\[
 \mathbf M_{h_t}(\phi_i(x))
 \le (1+O(\eta))^n\|\xi_i(x)\|_{h_t}\bigl(P\setminus B_\rho(x_0)\bigr)
 \le (1+O(\eta))^n\bigl(\mathbf M_{h_t}(\Psi(x)) + 2\eta + \delta_i\bigr),
\]
$\mathbf m(\phi_i)\le (1+O(\eta))^n\mathbf m(\xi_i)\to 0$, and---since
$(\Pi_{\rho,R})_\# D(s)=0$ identically (as $\operatorname{spt} D(s)\subset B_{\rho/2}(x_0)$)
while for $\Psi(x)=[T_{E(x)}]$ the pushed-forward phase
$\Pi_{\rho,R}(E(x)\setminus\overline{B_\rho(x_0)})$ agrees with $E(x)$
outside $B_R(x_0)$---
\[
 \mathcal F(\phi_i(x),\Psi(x))
 \le (1+O(\eta))^{n+1}\mathcal F(\xi_i(x),\Xi(x)) + |B_R(x_0)|_{h_t}
 \le (1+O(\eta))^{n+1}\mathcal F(\xi_i(x),\Xi(x)) + \eta.
\]
Taking a diagonal sequence as $\eta\downarrow 0$ and $i\to\infty$ produces
discrete maps $\Phi^{(r)}: Y(l_r)_0\to\mathcal Z_n(P,\partial P;\mathbb Z_2)$
with $\mathbf m(\Phi^{(r)})\to 0$,
$\sup_{x\in Y(l_r)_0}\mathcal F(\Phi^{(r)}(x),\Psi(x))\to 0$, and the
pointwise upper mass bound
$\sup_{x\in Y(l_r)_0}\bigl(\mathbf M_{h_t}(\Phi^{(r)}(x))-\mathbf M_{h_t}(\Psi(x))\bigr)\to 0$.
If vertex varifold closeness failed along a subsequence of vertices
$x_r\to x_\infty\in Y$ with
$\mathbf F_{h_t}(|\Phi^{(r)}(x_r)|,|\Psi(x_r)|)\ge c_0>0$, then
$\Psi(x_r)\to\Psi(x_\infty)$ in $\mathbf F_{h_t}$ implies
$\Phi^{(r)}(x_r)\to\Psi(x_\infty)$ in $\mathcal F$ and
$\limsup_r\mathbf M_{h_t}(\Phi^{(r)}(x_r))\le\mathbf M_{h_t}(\Psi(x_\infty))$.
Choosing consistent complementary phase representatives
$\Phi^{(r)}(x_r) = [T_{E_r}]$ and $\Psi(x_\infty) = [T_{E_\infty}]$
so that $|E_r\triangle E_\infty|_{h_t} = \mathcal F(\Phi^{(r)}(x_r)-\Psi(x_\infty))\to 0$,
lower semicontinuity of relative perimeter yields
$\mathbf M_{h_t}(\Phi^{(r)}(x_r))\to\mathbf M_{h_t}(\Psi(x_\infty))$.
Passing to a varifold limit $W = \lim_r |\Phi^{(r)}(x_r)|$ on $P$, weighted
lower semicontinuity of $\mathrm{BV}$ variation against every nonnegative
$\varphi\in C_c^0(\operatorname{int}P)$ gives
$\int\varphi\,d\|W\|\ge \int\varphi\,d\||\Psi(x_\infty)|\|$, so
$\|W\|\ge\||\Psi(x_\infty)|\|$ as Radon measures on $\operatorname{int}P$;
equality of total masses on $P$ then forces $\|W\| = \||\Psi(x_\infty)|\|$
identically on $P$ (in particular $\|W\|(\partial P)=0$, with zero mass loss
onto $\partial P$). On every relatively compact open subdomain
$U'\Subset\operatorname{int}P$ whose boundary carries zero limiting
variation ($\|\Psi(x_\infty)\|(\partial U')=0$), weak convergence
$\|\Phi^{(r)}(x_r)\|\rightharpoonup\|W\|=\|\Psi(x_\infty)\|$ gives
$\operatorname{Per}_{h_t}(E_r;U')\to\operatorname{Per}_{h_t}(E_\infty;U')$,
so $E_r\to E_\infty$ strictly in $\mathrm{BV}(U')$. By Reshetnyak's
continuity theorem on each such good subdomain $U'$ (applied to every
continuous Grassmannian integrand $f\in C_c^0(G_n(U'))$, identified with an
even, positively $1$-homogeneous continuous integrand in the unit normal
$\pm\nu$), we have
$\int f\,d|\Phi^{(r)}(x_r)|\to\int f\,d|\Psi(x_\infty)|$. Exhausting
$\operatorname{int}P$ by such good subdomains $U'$ extends this identity to
all $f\in C_c^0(G_n(\operatorname{int}P))$; since
$\|W\|(\partial P)=\||\Psi(x_\infty)|\|(\partial P)=0$, the associated
unoriented-plane measures agree everywhere on $G_n(P)$, giving
$W = |\Psi(x_\infty)|$ on $P$, a contradiction.

Let $C_{\mathrm{int}} = C_{\mathrm{int}}(m,P,h_t)\ge 1$ be the constant in
the cell-mass bound of the mod-$2$ cubical interpolation theorem
\cite[Theorem~2.11 and Appendix~B]{LMN18}
for $(m+1)$-dimensional cubical subcomplexes of $[0,1]^{m+1}$. Set
$\epsilon_j := d_j^{1/2}\downarrow 0$, choose
$\delta_j \in (0,\eta_0(P,h_t))$ with
$\delta_j \le \bigl(2^{m+4} C_{\mathrm{int}}\bigr)^{-1} d_j^3$ (so literally
$\delta_j = o(d_j^2)$ and small relative to $C_{\mathrm{int}}$), and apply
the preceding claim to $\Psi_j$ on a cubical subdivision
$X_j'\subset I(m,k_j')$ of $X_j$ chosen sufficiently fine that the cellwise
flat oscillation of $\Psi_j$ on every cube $\alpha$ of $X_j'$ is at most
$\delta_j^2 = o(\delta_j)$, while the discrete family $\Phi_j$ satisfies
mass fineness $\mathbf m(\Phi_j) \le \bigl(2^{2m+4} m\bigr)^{-1}\delta_j^2 = o(\delta_j)$,
$\sup_{x\in X_j'^{(0)}}\mathcal F(\Phi_j(x),\Psi_j(x)) \le \delta_j^2 = o(\delta_j)$,
$\sup_{x\in X_j'^{(0)}}\mathbf F_{h_t}(|\Phi_j(x)|,|\Psi_j(x)|) \le \delta_j^2 = o(\delta_j)$,
and $\sup_{x\in X_j'^{(0)}}\mathbf M_t(\Phi_j(x))\le w(t+d_j)+o(d_j^2) = w(t)+O(d_j)$.
Let $V_{\mathrm{high},j}$ be the finite set of vertices $x\in X_j'^{(0)}$ with
$\mathbf M_t(\Phi_j(x))\ge w(t)-2d_j^2$. For any sequence $x_j\in V_{\mathrm{high},j}$,
we have
$\mathbf M_t(\widehat\Psi_j(x_j)) - \mathbf M_t(\Psi_j(x_j))
 \le \mathbf M_{t+d_j}(\widehat\Psi_j(x_j)) - (w(t)-3d_j^2) = O(d_j)\to 0$.
Let $L_0 := \sup_j\mathbf M_{h_t}(\widehat\Psi_j(x_j)) + 1 \le L_{\mathrm{tot}}$
be a common upper bound for the untightened masses along $\{x_j\}$, and let
$\mathcal S := \mathcal S_{\mathrm{tot}}\cap\{W : \|W\|_{h_t}(P)\le L_0\}$
denote the compact subset of free-boundary stationary varifolds in
$\{W : \|W\|_{h_t}(P)\le L_0\}$. Because the pull-tight map $\mathbf H_{h_t}$
chosen above on $\{W : \|W\|_{h_t}(P)\le L_{\mathrm{tot}}\}$ restricts
continuously to the compact mass-bounded varifold space
$\{W : \|W\|_{h_t}(P)\le L_0\}$, fixes every free-boundary stationary varifold
in $\mathcal S$, and produces a continuous mass drop
$\Delta(W) := \|W\|_{h_t}(P) - \|\mathbf H_{h_t}(1,W)\|_{h_t}(P)\ge 0$
that is strictly positive for every $W\notin\mathcal S$, compactness of
$\{W : \|W\|_{h_t}(P)\le L_0,\,\mathbf F_{h_t}(W,\mathcal S)\ge\eta\}$
guarantees a strictly positive minimum mass drop on every $\eta$-separated
bounded-mass slice (whenever nonempty); hence the vanishing mass drop
$\Delta(|\widehat\Psi_j(x_j)|)\to 0$ forces every subsequential limit $V$
of $|\widehat\Psi_j(x_j)|$ to lie in $\mathcal S$, and continuity of
$\mathbf H_{h_t}$ together with $\mathbf H_{h_t}(1,V)=V$ forces
$\mathbf F_{h_t}(|\widehat\Psi_j(x_j)|,|\Psi_j(x_j)|)\to 0$, so along that
subsequence both $|\Phi_j(x_j)|$ and the untightened slices
$T_j := \widehat\Psi_j(x_j)$ converge to the \emph{exact same}
free-boundary stationary varifold limit $V$. Consequently,
\[
 n d_j\int_P \zeta\,d\||T_j|\|_{h_t}
 \le \mathbf M_{t+d_j}(T_j)-\mathbf M_t(T_j)
 \le w(t+d_j)+2d_j^3 - \mathbf M_t(\Psi_j(x_j))
 \le w(t+d_j)-w(t)+O(d_j^2),
\]
giving $n\int_P\zeta\,d\|V\|_{h_t}\le w'(t)$ for every subsequential limit
$V$ of vertices in $V_{\mathrm{high},j}$ (cf.\ \cite{MNS19,Li23}).

We claim that for all sufficiently large $j$, there exists a vertex
$x_j\in V_{\mathrm{high},j}$ such that $\tau_j := \Phi_j(x_j)$ satisfies
$\tau_j\in\mathcal A_n(U_a;\epsilon_j,\delta_j;\mathbf M)$ for at least one
$a\in\{1,\dots,5^m\}$ of \emph{every} $d$-$2$-admissible $5^m$-tuple
$\{U_1,\dots,U_{5^m}\}$. Suppose for contradiction that for some arbitrarily
large $j$, every vertex $v\in V_{\mathrm{high},j}$ admits a
$d$-$2$-admissible $5^m$-tuple $\mathcal U(v) = \{U_1(v),\dots,U_{5^m}(v)\}$
such that $\Phi_j(v)\notin\mathcal A_n(U_a(v);\epsilon_j,\delta_j;\mathbf M)$
for all $a=1,\dots,5^m$. Define the finite graph $G$ on $V_{\mathrm{high},j}$
by connecting two distinct vertices $v,w\in V_{\mathrm{high},j}$ whenever
their grid $L^\infty$-distance (supremum coordinate distance in $I(m,k_j')$)
is at most~$2$ grid steps (in particular, all pairs of vertices sharing a
cube of $X_j'$, as well as all pairs in touching cubes, are adjacent in $G$).
In the standard grid $I(m,k_j')$ on $[0,1]^m$, there are at most $5^m-1$
nonzero integer offsets in $\{-2,-1,0,1,2\}^m$, so the maximum degree of $G$
is literally $\Delta\le 5^m-1$. Select one set $U(v)\in\mathcal U(v)$ for
each $v\in V_{\mathrm{high},j}$ greedily by $d$-diameter: at each step,
pick a pair $(v^*,U^*)$ with $v^*$ remaining unprocessed and
$U^*\in\mathcal U_{\mathrm{rem}}(v^*)$ minimizing $\operatorname{diam}_d(U^*)$
over all remaining vertices and undeleted sets, assign $U(v^*):=U^*$, and
for every remaining neighbor $u$ of $v^*$ in $G$, delete from
$\mathcal U_{\mathrm{rem}}(u)$ any set intersecting $U^*$. By the triangle
inequality for $d$, minimality of $\operatorname{diam}_d(U^*)$, and
$d$-$2$-admissibility of $\mathcal U(u)$, $U^*$ intersects \emph{at most one}
set in $\mathcal U_{\mathrm{rem}}(u)$ (if $U_1,U_2\in\mathcal U_{\mathrm{rem}}(u)$
both met $U^*$, then
$d(U_1,U_2)\le\operatorname{diam}_d(U^*)\le\min(\operatorname{diam}_d(U_1),\operatorname{diam}_d(U_2))$,
contradicting $d$-$2$-admissibility). Since each vertex $u$ has at most
$\Delta\le 5^m-1$ neighbors in $G$, at least $5^m-\Delta\ge 1$ set always
remains in $\mathcal U_{\mathrm{rem}}(u)$, so the induction assigns to every
$v\in V_{\mathrm{high},j}$ a set $U(v)\in\mathcal U(v)$ with
$U(v)\cap U(w)=\emptyset$ whenever $v,w$ have grid $L^\infty$-distance $\le 2$
(in particular, all vertices in $\alpha^{(0)}\cap V_{\mathrm{high},j}$ of
any closed cube $\alpha$ of $X_j'$ have pairwise disjoint sets $U(v)$).

Because $\Phi_j(v)\notin\mathcal A_n(U(v);\epsilon_j,\delta_j;\mathbf M)$,
each $v\in V_{\mathrm{high},j}$ admits a finite sequence
$\Phi_j(v)=\gamma_v(0),\gamma_v(1),\dots,\gamma_v(L_v)$ of mod-$2$ relative
boundaries with $\operatorname{spt}_{\mathrm{ph}}(\gamma_v(s)-\gamma_v(0))\Subset U(v)$,
consecutive $\mathbf M_t$-steps $\le\delta_j$, masses
$\mathbf M_t(\gamma_v(s))\le\mathbf M_t(\Phi_j(v))+\delta_j$, and terminal
mass $\mathbf M_t(\gamma_v(L_v))<\mathbf M_t(\Phi_j(v))-\epsilon_j$. Put
$\Delta_v(s):=\gamma_v(s)-\gamma_v(0)$ (a mod-$2$ relative boundary
phase-supported compactly inside $U(v)$). Let $\lambda_v: X_j'\to[0,1]$ be the continuous multilinear
cubical hat function on $I(m,k_j')$ ($\lambda_v(v)=1$, $\lambda_v(w)=0$ for
$w\neq v$, and $\sum_{v\in\alpha^{(0)}}\lambda_v\equiv 1$ on every closed
cube $\alpha\subset X_j'$). For $(x,\tau)\in X_j'\times[0,1]$ and
$v\in V_{\mathrm{high},j}$, define the continuous saturated progress
\[
 \theta_v(x,\tau) := \tau\cdot\min\bigl(1,\, 2^m\lambda_v(x)\bigr)\in[0,1].
\]
Choose a common triadic refinement level $\tilde k_j \ge k_j'$ (setting
$X_j'' := I(m,\tilde k_j)\cap X_j'$ and time subdivision $I(1,\tilde k_j)$,
so that $X_j''\times I(1,\tilde k_j)\subset I(m+1,\tilde k_j)$ is an
isotropic triadic subcomplex) so large that
$3^{-\tilde k_j}\operatorname{Lip}(\theta_v)\,L_v < 1$ for all
$v\in V_{\mathrm{high},j}$; hence across every edge of the subdivided
space-time grid $X_j''\times I(1,\tilde k_j)$,
$|\theta_v(x,\tau)-\theta_v(x',\tau')|\,L_v < 1$, so the rounded integer index
$s_v(x,\tau) := \lfloor\theta_v(x,\tau)L_v\rfloor\in\{0,\dots,L_v\}$ changes
by at most~$1$ across every subdivided space-time edge (and is globally
consistent on all shared faces). For each fine vertex $x\in X_j''^{(0)}$,
let $\alpha(x)$ be the minimal closed cube of $X_j'$ containing $x$, and
let $v_{\mathrm{base}}(x)\in\alpha(x)^{(0)}$ be its lexicographically
smallest vertex (so $v_{\mathrm{base}}(x)$ depends only on $x$, equals $v$
at every old vertex $v\in X_j'^{(0)}$, and for any fine edge $[x,x']$ lying
in an old cube $\alpha$ we have $v_{\mathrm{base}}(x),v_{\mathrm{base}}(x')\in\alpha^{(0)}$,
whence $\mathbf M_t(\Phi_j(v_{\mathrm{base}}(x))-\Phi_j(v_{\mathrm{base}}(x')))\le m\,\mathbf m(\Phi_j)$).
Define the discrete space-time map of mod-$2$ relative boundaries on
$X_j''^{(0)}\times I(1,\tilde k_j)^{(0)}$ by
\[
 \mathbf H^{\mathrm{disc}}_j(x,\tau)
 := \Phi_j\bigl(v_{\mathrm{base}}(x)\bigr)
    + \sum_{v\in\alpha(x)^{(0)}\cap V_{\mathrm{high},j}} \Delta_v\bigl(s_v(x,\tau)\bigr)
 \pmod 2.
\]
Note that for any old cube $\alpha\ni x$, every $v\in\alpha^{(0)}\setminus\alpha(x)^{(0)}$
satisfies $\lambda_v(x)=0$, hence $s_v(x,\tau)=0$ and $\Delta_v(0)=0$; thus
the sum agrees identically with summing over $S(\alpha):=\alpha^{(0)}\cap V_{\mathrm{high},j}$
on every face of $\alpha$. Across any fine space-time edge
$[(x,\tau),(x',\tau')]$ in $\alpha\times[\tau_a,\tau_{a+1}]$, we have
\[
 \mathbf M_t\bigl(\mathbf H^{\mathrm{disc}}_j(x,\tau)-\mathbf H^{\mathrm{disc}}_j(x',\tau')\bigr)
 \le m\,\mathbf m(\Phi_j) + \sum_{v\in S(\alpha)}\delta_j
 \le 2^m\delta_j + m\,\mathbf m(\Phi_j).
\]
At $\tau=1$, put $\widetilde\Phi_j(x):=\mathbf H^{\mathrm{disc}}_j(x,1)$.
For any $x\in X_j''^{(0)}$ in an old cube $\alpha$, the sets
$\{U(v)\}_{v\in S(\alpha)}$ are pairwise disjoint, and on each $U(v)$ writing
$\Phi_j(v_{\mathrm{base}}(x))+\Delta_v(s_v) = \gamma_v(s_v)+(\Phi_j(v_{\mathrm{base}}(x))-\Phi_j(v))\pmod 2$
gives
\begin{align*}
 \mathbf M_t\bigl(\widetilde\Phi_j(x)\llcorner U(v)\bigr)
 &\le \mathbf M_t\bigl(\gamma_v(s_v)\llcorner U(v)\bigr)
      + \mathbf M_t\bigl((\Phi_j(v_{\mathrm{base}}(x))-\Phi_j(v))\llcorner U(v)\bigr)\\
 &\le \mathbf M_t\bigl(\Phi_j(v_{\mathrm{base}}(x))\llcorner U(v)\bigr)
      + \bigl(\mathbf M_t(\gamma_v(s_v))-\mathbf M_t(\Phi_j(v))\bigr)
      + 2 m\,\mathbf m(\Phi_j).
\end{align*}
Summing over $v\in S(\alpha)$ and adding the complement
$P\setminus\bigcup_{v\in S(\alpha)} U(v)$ yields
\[
 \mathbf M_t\bigl(\widetilde\Phi_j(x)\bigr)
 \le \mathbf M_t\bigl(\Phi_j(v_{\mathrm{base}}(x))\bigr)
     + \sum_{v\in S(\alpha)}\bigl(\mathbf M_t(\gamma_v(s_v(x,1)))-\mathbf M_t(\Phi_j(v))\bigr)
     + 2^{m+1} m\,\mathbf m(\Phi_j).
\]
Now check the three types of old cubes $\alpha\subset X_j'$:
\begin{itemize}
\item if $\alpha^{(0)}\subset V_{\mathrm{high},j}$ (all-high cube), then
since $|\alpha^{(0)}|\le 2^m$ and $\sum_{v\in\alpha^{(0)}}\lambda_v(x)=1$,
some anchor $v_0\in\alpha^{(0)}$ satisfies $\lambda_{v_0}(x)\ge 2^{-m}$,
hence $\theta_{v_0}(x,1)=1$, $s_{v_0}(x,1)=L_{v_0}$, and
$\mathbf M_t(\gamma_{v_0}(L_{v_0}))-\mathbf M_t(\Phi_j(v_0)) < -\epsilon_j = -d_j^{1/2}$,
while each remaining $v\in S(\alpha)\setminus\{v_0\}$ contributes at most
$+\delta_j$, yielding
$\mathbf M_t(\widetilde\Phi_j(x))\le w(t)+O(d_j)-d_j^{1/2}+2^m\delta_j+2^{m+1}m\,\mathbf m(\Phi_j)<w(t)-\frac{1}{2}d_j^{1/2}$;
\item if $\alpha$ is a transition cube meeting both $V_{\mathrm{high},j}$
and $X_j'^{(0)}\setminus V_{\mathrm{high},j}$, some vertex $w\in\alpha^{(0)}$
has $\mathbf M_t(\Phi_j(w))<w(t)-2d_j^2$, so
$\mathbf M_t(\Phi_j(v_{\mathrm{base}}(x)))<w(t)-2d_j^2+m\,\mathbf m(\Phi_j)$
and $\mathbf M_t(\widetilde\Phi_j(x))<w(t)-2d_j^2+2^m\delta_j+(2^{m+1}+1)m\,\mathbf m(\Phi_j)<w(t)-\frac{3}{2}d_j^2$;
\item if $\alpha^{(0)}\cap V_{\mathrm{high},j}=\emptyset$, then
$S(\alpha)=\emptyset$ and $\mathbf M_t(\widetilde\Phi_j(x))<w(t)-2d_j^2$.
\end{itemize}
Applying the mod-$2$ relative cubical interpolation theorem
\cite[Theorem~2.11 and Appendix~B]{LMN18} (together with item~(ii) above)
to the full space-time discrete map $\mathbf H^{\mathrm{disc}}_j$
on the isotropic triadic subcomplex $X_j''\times I(1,\tilde k_j)\subset I(m+1,\tilde k_j)$ produces an
$\mathbf M_t$-continuous (hence flat-continuous without concentration of
mass) homotopy $\mathbf H_j: X_j'\times[0,1]\to\mathcal Z_n(P,\partial P;\mathbb Z_2)$
valued in the zero relative homology component $\mathcal Z_n(P,\partial P;\mathbb Z_2)\cong\mathcal C(P)/\{E\sim P\setminus E\}$
(since the space-time fineness $2^m\delta_j+m\,\mathbf m(\Phi_j)$ keeps
every interpolated slice within flat distance $<\eta_0(P,h_t)$ of its
cube vertices, and $\mathcal Z_n(P,\partial P;\mathbb Z_2)$ is clopen
under $\mathcal F$ with separation $\ge\eta_0(P,h_t)$ as established above). At $\tau=0$, for every $x\in X_j'$
lying in a fine cube $\beta\subset\alpha$ of $X_j''$ (with a fine vertex
$x_0\in\beta^{(0)}$), we have
$\mathcal F(\mathbf H_j(x,0),\Psi_j(x))
 \le \mathcal F(\mathbf H_j(x,0),\mathbf H_j(x_0,0))
     + \mathcal F(\Phi_j(v_{\mathrm{base}}(x_0)),\Psi_j(v_{\mathrm{base}}(x_0)))
     + \mathcal F(\Psi_j(v_{\mathrm{base}}(x_0)),\Psi_j(x))
 \le C_{\mathrm{int}}(2^m\delta_j+m\,\mathbf m(\Phi_j)) + \delta_j^2 + \delta_j^2
 < \eta_0(P,h_t)$
for large $j$ (using the cellwise flat oscillation bound $\le\delta_j^2$ of
$\Psi_j$ on $\alpha$). By the direct double-cover isomorphism in item~(ii)
above, $\mathbf H_j(\cdot,0)^*\lambda = \Psi_j^*\lambda = \widetilde\Psi_j^*\lambda$;
since $\mathbf H_j$ is a continuous homotopy from $\mathbf H_j(\cdot,0)$ to
$\widetilde\Psi_j^{\mathrm{new}} := \mathbf H_j(\cdot,1)$, the new sweepout
$\widetilde\Psi_j^{\mathrm{new}}$ detects the exact same $p$-th cup power
$\lambda^p$, while its maximum mass satisfies
\[
 \sup_{x\in X_j'}\mathbf M_t\bigl(\mathbf H_j(x,1)\bigr)
 \le \sup_{x\in X_j''^{(0)}}\mathbf M_t\bigl(\widetilde\Phi_j(x)\bigr)
     + C_{\mathrm{int}}\bigl(2^m\delta_j + m\,\mathbf m(\Phi_j)\bigr)
 < w(t) - \frac{3}{2}d_j^2 + \frac{1}{4}d_j^2 < w(t),
\]
contradicting the definition of $w(t)$. Passing to a subsequence of the
resulting good vertices $\tau_j := \Phi_j(x_j)$ gives a free-boundary
stationary varifold $V = \lim_j|\tau_j|$ satisfying $n\int\zeta\,d\|V\|_{h_t}\le w'(t)$
and the simultaneous $5^m$ free-boundary almost-minimizing condition with
respect to $d$.

For the sequence-specific fixed-metric assertion ($\zeta\equiv 0$,
$\mathbf F_h$-continuous $\Psi_j: Y_j\to\mathcal Z_n(P,\partial P;\mathbb Z_2)$
on $Y_j\subset I(m,k_j)$ with stationary critical limits), apply the
discretization and vertex varifold-closeness claim above directly to $\Psi_j$
on a fine cubical refinement $Y_j'\subset I(m,k_j')$ of $Y_j$ (with
cellwise flat oscillation of $\Psi_j$ on cubes of $Y_j'$ at most
$\delta_j^2$) to obtain discrete families $\Phi_j$ with
$\mathbf m(\Phi_j)\le (2^{2m+4}m)^{-1}\delta_j^2 = o(\delta_j)$,
$\sup_{y\in Y_j'^{(0)}}\mathcal F(\Phi_j(y),\Psi_j(y))\le\delta_j^2$, and
$\sup_{y\in Y_j'^{(0)}}\mathbf F_h(|\Phi_j(y)|,|\Psi_j(y)|)\le\delta_j^2$,
where $\delta_j\le (2^{m+4}C_{\mathrm{int}})^{-1}d_j^3 = o(d_j^2)$ and
$\epsilon_j=d_j^{1/2}$. Setting
$V_{\mathrm{high},j} := \{y\in Y_j'^{(0)} : \mathbf M_h(\Phi_j(y))\ge\omega_p(P,h)-2d_j^2\}$,
the exact same greedy $d$-$2$-admissible selection (grid $L^\infty$-distance
$\le 2$, $\Delta\le 5^m-1$) and explicit space-time multilinear cubical
deformation $\mathbf H^{\mathrm{disc}}_j$ on the isotropic triadic subcomplex
$Y_j''\times I(1,\tilde k_j)\subset I(m+1,\tilde k_j)$ (with
$d_j$ in place of $w(t+d_j)-w(t)$) yields vertices
$y_j\in V_{\mathrm{high},j}\subset Y_j'^{(0)}\subset Y_j$ whose
discretizations $\tau_j := \Phi_j(y_j)$ satisfy
$\mathcal F(\tau_j,\Psi_j(y_j))\to 0$,
$\mathbf F_h(|\tau_j|,|\Psi_j(y_j)|)\to 0$, and the simultaneous $5^m$
almost-minimizing condition with respect to $d$; since
$\mathbf M_h(\Psi_j(y_j))\to\omega_p(P,h)$, the stationarity hypothesis on
critical limits of $\Psi_j$ ensures that any subsequential limit
$V = \lim_j|\tau_j| = \lim_j|\Psi_j(y_j)|$ is free-boundary stationary of
mass $\omega_p(P,h)$.

To prove \eqref{collar:outward}, first let $X$ be compactly supported in a
relatively open subset $W\Subset U$ where a subsequence of $\{\tau_j\}$ is
$(\epsilon_j,\delta_j;\mathbf M)$-almost minimizing on $U$ (hence
$(\epsilon_j,\delta'_j;\mathcal F)$-almost minimizing on $W$ by item~(i)
above), with $h_t(X,\nu_{\partial P})\ge 0$ on $\partial P$. Extend $h_t$ and $X$ smoothly
to a short exterior collar of $\partial P$ in $\widehat P$, and let
$d_{\partial P}^{\mathrm{sgn}}$ be the signed distance to $\partial P$
(positive in $\operatorname{int}P$, negative in $\widehat P\setminus P$).
Because $X(d_{\partial P}^{\mathrm{sgn}})\le 0$ on $\partial P=\{d_{\partial P}^{\mathrm{sgn}}=0\}$,
smoothness gives $X(d_{\partial P}^{\mathrm{sgn}})\le C d_{\partial P}^{\mathrm{sgn}}$
on the interior $\{d_{\partial P}^{\mathrm{sgn}}\ge 0\}$ near $\partial P$.
If any forward trajectory $\gamma(\tau)=\phi_\tau(p)$ starting in
$\{d_{\partial P}^{\mathrm{sgn}}\le 0\}$ entered $\{d_{\partial P}^{\mathrm{sgn}}>0\}$
at some $\tau_1>0$, then on $[\tau_{\mathrm{exit}},\tau_1]$ (where
$\tau_{\mathrm{exit}} := \sup\{\tau\in[0,\tau_1):d_{\partial P}^{\mathrm{sgn}}(\gamma(\tau))\le 0\}$)
we would have $d_{\partial P}^{\mathrm{sgn}}(\gamma(\tau))\ge 0$,
$d_{\partial P}^{\mathrm{sgn}}(\gamma(\tau_{\mathrm{exit}}))=0$, and
$\frac{d}{d\tau}d_{\partial P}^{\mathrm{sgn}}(\gamma(\tau))\le C d_{\partial P}^{\mathrm{sgn}}(\gamma(\tau))$,
forcing $d_{\partial P}^{\mathrm{sgn}}(\gamma(\tau))\equiv 0$ by Gronwall's
inequality, a contradiction. Thus $\phi_\tau$ preserves the closed exterior
$\{d_{\partial P}^{\mathrm{sgn}}\le 0\}$ for all small $\tau\ge 0$. If $\delta_{h_t}V(X)<0$, then along the canonical boundaries $\tau_j$ the mass
derivative is uniformly negative on $[0,\tau_0]$ for large $j$. Fix a small
normal collar neighborhood
$P_{\tau_*} := P\cup\{F_{\partial P}(y,t) : y\in\partial P,\,-\tau_*<t\le 0\}\subset\widehat P$
on which normal projection $\pi: P_{\tau_*}\to P$ (equal to the identity on
$P$ and collapsing the exterior collar onto $\partial P$) is well-defined
and uniformly Lipschitz, and shrink $\tau_0>0$ so that
$\phi_\tau(P)\subset P_{\tau_*}$ for all $\tau\in[0,\tau_0]$. Then $\pi\circ\phi_\tau: P\to P$ is uniformly Lipschitz, equals the identity
outside $W$, and maps $\partial P$ into $\partial P$, so
$(\pi\circ\phi_\tau)_\#$ preserves $I_n(\partial P;\mathbb Z_2)$ and
descends to $\mathcal Z_n(P,\partial P;\mathbb Z_2)$, making
$\tau\mapsto (\pi\circ\phi_\tau)_\#\tau_j$ Lipschitz continuous in quotient
relative flat norm and phase-supported in $W$ relative to $\tau_j$. Because
$\phi_\tau(\partial P)\subset\{d_{\partial P}^{\mathrm{sgn}}\le 0\}$ stays
disjoint from $\operatorname{int}P$ while $\pi|_{\operatorname{int}P}=\operatorname{id}_{\operatorname{int}P}$
and $\pi(P_{\tau_*}\setminus P)\subset\partial P$, the interior rectifiable
restriction satisfies
$\bigl((\pi\circ\phi_\tau)_\#\tau_j\bigr)^{\mathrm{int}} = \bigl((\phi_\tau)_\#(\tau_j^{\mathrm{int}})\bigr)\llcorner\operatorname{int}P$,
so by \cite[Proposition~2.4]{LMN18} its quotient relative mass in $P$ is at
most the $\widehat P$-mass $\|(\phi_\tau)_\#(\tau_j^{\mathrm{int}})\|_{h_t}(\widehat P)$
(the boundary trace and any part pushed into $P_{\tau_*}\setminus\operatorname{int}P$
project onto $\partial P$ and carry zero relative mass). Discretizing
$\tau\in[0,\tau_0]$ yields an admissible $\mathcal F$-deformation in $W$
with arbitrarily small flat steps, no mass increase, and a uniform terminal
drop, contradicting almost minimization.

To globalize \eqref{collar:outward}, fix any $x\in\partial P$ and let
$(y,t) = (y^1,\dots,y^n,t)$ ($t=\operatorname{dist}_{h_t}(\cdot,\partial P)\ge 0$)
be Fermi coordinates centered at $x$ with Fermi radius
$\rho_x^{\mathrm F} := \sqrt{|y|^2 + t^2}$. The Fermi radial field
$R^{\mathrm F} := \sum_{a=1}^n y^a\partial_{y^a} + t\partial_t$ lies in
$\mathfrak X^{\mathrm{tan}}(P)$ (since its $\partial_t$-component $t$
vanishes on $\partial P=\{t=0\}$) and satisfies
$\nabla R^{\mathrm F} = \operatorname{Id} + O_x(\rho_x^{\mathrm F})$,
hence $\operatorname{div}_T R^{\mathrm F} = n + O_x(\rho_x^{\mathrm F})$
for every $n$-plane $T$ and
$|R^{\mathrm F}||\nabla^T\rho_x^{\mathrm F}|\le \rho_x^{\mathrm F}(1+C_x\rho_x^{\mathrm F})$.
Testing free-boundary stationarity with $R^{\mathrm F}$ times a nonincreasing
radial cutoff of $\rho_x^{\mathrm F}$ gives
$(n-C_x s)M(s)\le s(1+C_x s)M'(s)$ for
$M(s) := \|V\|_{h_t}(\{\rho_x^{\mathrm F}<s\})$, whence $M(s)=O_x(s^n)$
(cf.\ \cite[Theorem~3.4]{GLZ20}, which proves the analogous free-boundary
monotonicity formula without integrality in the Euclidean embedded setting;
the preceding Fermi-coordinate calculation establishes the intrinsic version
used here). Every sufficiently small punctured
Fermi ball $\{0<\rho_x^{\mathrm F}<r_0\}$ about $x$ is covered by
relatively open subannuli $W\Subset U$ on each of which the simultaneous
$5^m$ condition supplies a subsequence of $\{\tau_j\}$ that is
$(\epsilon_j,\delta_j;\mathbf M)$-almost minimizing on $U$: indeed, by
pigeonhole extraction (identical to Step~0 of Lemma~\ref{collar:interior}
below), at most $5^m-1$ separated radius scales can fail along nested
subsequences, so shrinking $r_0$ below the innermost bad scale yields a
single subsequence good on every subannulus $A^{\mathrm F}(x;a,b)$ with
$0<a<b<r_0$ (and the resulting inequality $\delta_{h_t}V(X)\ge 0$ concerns
the common limiting varifold $V$, so using a local subsequence per good
subannulus introduces no conflict).
Cutting off an outward field $X$ smoothly from $0$ on $\{\rho_x^{\mathrm F}\le s\}$
to $1$ on $\{\rho_x^{\mathrm F}\ge \frac{3}{2}s\}$ (whose gradient is
supported in $\{s\le\rho_x^{\mathrm F}\le\frac{3}{2}s\}\subset\{\rho_x^{\mathrm F}<2s\}$)
and using a nonnegative partition of unity on the punctured Fermi ball
incurs a first-variation error of
$O_{x,X}(s^{-1}M(2s)) = O_{x,X}(s^{n-1})\to 0$. A global nonnegative
partition of unity over boundary balls and the interior then proves
\eqref{collar:outward}.
\end{proof}

We next establish optimal regularity up to the free boundary $\partial P$,
geometric minimality~(W1), and local full scalar stability~(W2) (including
across any touching sets, without requiring \cite[Question~1.20]{BLPS26}),
both for a fixed metric and for a sequence of canonical mod-$2$ relative
boundaries on exhausting compact manifolds with smoothly converging metrics
$h_k\to h$, relying solely on free-boundary minimizing regularity
\cite{Gru87,DPM15} (Section~\ref{exhaustion:sec}), our pinched-side wedge
deletion (Lemma~\ref{core:pinched}), and the free-boundary Schoen--Simon
compactness and sheeting theory \cite{BLPS26} (and
Theorem~\ref{exhaustion:blps_c}(1)), unconditionally and independently of the
finiteness and core assumptions of Section~\ref{core:sec}.

\begin{lemma}\label{collar:interior}
Let $\mathcal O$ be a relatively open subset of a smooth $(n+1)$-dimensional
Riemannian manifold-with-boundary $(N,\partial N,h)$ with $n\ge 7$ (possibly
meeting $\partial N$ along $\partial_0\mathcal O = \mathcal O\cap\partial N$).
\begin{enumerate}
\item[(a)] If $(N,\partial N,h) = (P,\partial P,h)$ is compact and $V$
is a varifold on $P$ that satisfies the simultaneous $5^m$ free-boundary
almost-minimizing condition on $P$ (for some locally bilipschitz metric
$d$) and whose restriction to $\mathcal O$ is free-boundary stationary
and satisfies \eqref{collar:outward} on $\partial_0\mathcal O$, then
$V\llcorner G_n(\mathcal O)$ is an integral $n$-varifold
in $\mathcal O$ with optimal regularity up to $\partial_0\mathcal O$
(smoothly embedded up to $\partial_0\mathcal O$ outside a closed singular
set $\operatorname{Sing}V$ of Hausdorff dimension at most $n-7$, discrete
when $n=7$), satisfies geometric minimality~(W1) ($H_h\equiv 0$ on
$\operatorname{reg}_i(V)$ including any touching points, and orthogonal
contact with $\partial_0\mathcal O$ along $\operatorname{reg}_b(V)$), and
satisfies local full free-boundary scalar stability~(W2) (inequality
\eqref{core:stab} on a neighborhood of every point $x\in\mathcal O$, with
no vanishing requirement on touching sets).
\item[(b)] More generally, let $(P_k,\partial P_k,h_k)$ be a sequence of
smooth compact connected manifolds-with-boundary containing relatively open
subsets $\mathcal O_k\subset P_k$ exhausting $\mathcal O$
($\mathcal O_k\uparrow\mathcal O$ via embeddings identifying $\mathcal O_k$
with relatively open subsets of $\mathcal O$ and
$\mathcal O_k\cap\partial P_k = \mathcal O_k\cap\partial_0\mathcal O$, with
$h_k\to h$ in $C^\infty_{\mathrm{loc}}(\mathcal O)$), and let $V_k$ be
free-boundary stationary varifolds on $(\mathcal O_k,\partial_0\mathcal O_k,h_k)$
satisfying \eqref{collar:outward} on $\partial_0\mathcal O_k$ and converging
locally to a varifold $V$ on $\mathcal O$ (meaning
$\int\psi\,dV_k\to\int\psi\,dV$ for every $\psi\in C_c^0(G_n(\mathcal O))$).
Suppose there exist a fixed integer $m\ge 1$, parameters
$\epsilon_k,\delta_k\downarrow 0$, and a single sequence of canonical
mod-$2$ relative boundaries
$\tau_k = [T_{E_k}]\in\mathcal Z_n(P_k,\partial P_k;\mathbb Z_2)$
such that $|\tau_k|_{h_k}\to V$ locally on $\mathcal O$. We write this as
$\mathbf F_{K,h_k}(|\tau_k|,V)\to0$ for each compact $K\Subset\mathcal O$.
Here and below the local distance compares the two measures multiplied
by a common continuous cutoff equal to one near $K$ and supported in a
fixed relatively compact open neighborhood of $K$, using the bounded
Lipschitz distance in a fixed background metric on the Grassmann bundle.
This avoids restricting measures to a possibly charged frontier.
Assume also that $\tau_k$ satisfy the \emph{uniform
$5^m$ annular almost-minimizing condition on $\mathcal O$}: for every fixed
point $y\in\mathcal O$ and every fixed $5^m$-tuple of concentric relatively
compact $h$-Fermi (if $y\in\partial_0\mathcal O$) or $h$-geodesic (if
$y\in\operatorname{int}\mathcal O$) annuli
$\{A_a := A(y;s_a,r_a)\}_{a=1}^{5^m}$ inside $\mathcal O$ with
$s_a > 50 r_{a+1}$ ($1\le a\le 5^m-1$) and $B_{r_1}^{\mathrm F}(y)\Subset\mathcal O$
(resp.\ $B_{r_1}(y)\Subset\mathcal O$) below the Fermi comparability radius,
for all sufficiently large $k$ there exists at least one index
$a=a(k)\in\{1,\dots,5^m\}$ such that $A_{a(k)}\Subset\mathcal O_k$ and
$\tau_k\in\mathcal A_n(A_{a(k)};\epsilon_k,\delta_k;\mathbf M)$ in
$(P_k,h_k)$. Then $V$ is a free-boundary stationary integral $n$-varifold
in $(\mathcal O,h)$ satisfying \eqref{collar:outward} on
$\partial_0\mathcal O$, optimal regularity up to $\partial_0\mathcal O$
($\dim_{\mathcal H}(\operatorname{Sing}V)\le n-7$, discrete when $n=7$),
geometric minimality~(W1), and local full free-boundary scalar
stability~(W2).
\end{enumerate}
\end{lemma}

\begin{proof}
Part~(a) follows from the local argument of part~(b) with
$(P_k,\partial P_k,h_k)\equiv (P,\partial P,h)$, $\mathcal O_k\equiv\mathcal O$,
and $V_k\equiv V\llcorner G_n(\mathcal O)$ (requiring free-boundary
stationarity and \eqref{collar:outward} only on $\mathcal O$ and
$\partial_0\mathcal O$),
using the single simultaneous $5^m$ witness sequence $\{\tau_k\}$: at each
fixed point $y\in\mathcal O$, first shrink the initial radius $\rho_0(y)$
so that $B_{2\rho_0(y)}^{\mathrm F,h}(y)$ lies inside a single common
comparison neighborhood $V_y\Subset\mathcal O$ on which
$L_{d,y}^{-1}\operatorname{dist}_h\le d\le L_{d,y}\operatorname{dist}_h$,
and replace the annular separation ratio $50$ by the enlarged constant
$C_{d,y} := 50 L_{d,y}^2$ (so concentric $h$-annuli inside $V_y$ with
$s_a > C_{d,y} r_{a+1}$ are $d$-$2$-admissible). Thus we
prove~(b) directly. Throughout the proof of~(b), to keep all ambient
extensions strictly local without assuming any global embedding of the
varying compact manifolds $P_k$ into a single ambient manifold, whenever an
argument operates on a fixed relatively compact smooth open region
$A_0\Subset\mathcal O$ (with compact closure $\overline{A_0}\Subset\mathcal O$,
which lies inside $\mathcal O_k$ for all sufficiently
large $k$ via the given embeddings $\iota_k:\mathcal O_k\hookrightarrow\mathcal O$
identifying $\mathcal O_k\cap\partial P_k$ with $\mathcal O_k\cap\partial_0\mathcal O$),
we attach a single fixed smooth exterior collar of depth $2\tau_1$ to
$\partial_0 A_0 := A_0\cap\partial_0\mathcal O$ to form a common local
ambient extension $\widehat A_0 := A_0\cup(\partial_0 A_0\times(-2\tau_1,0])$
(independent of $k$) and extend the pulled-back metrics
$(\iota_k^{-1})^* h_k\to h$ smoothly in $C^\infty$ across $\widehat A_0$
(using a fixed smooth extension operator in boundary charts, shrinking
$\tau_1>0$ if needed so positive definiteness holds uniformly on the compact
closure $\overline{\widehat A_0}$ for all large $k$);
local references to
$(P,\partial P)$ on $A_0$ denote $(A_0,\partial_0 A_0)$ identified with
$(\iota_k^{-1}(A_0),\iota_k^{-1}(\partial_0 A_0))\subset(P_k,\partial P_k)$,
and any deformed phase on $A_0$ agreeing with $\widetilde E_k$ near
$\partial^+ A_0$ is extended back to all of $P_k$ by keeping $\widetilde E_k$
unchanged outside $\iota_k^{-1}(A_0)$. Under $h_k\to h$ in
$C^\infty_{\mathrm{loc}}(\mathcal O)$, free-boundary stationarity and
\eqref{collar:outward} pass immediately to the limit $V$ (noting that the
outward-pointing condition $X(t)\le 0$ on $\partial_0\mathcal O=\{t=0\}$ is
metric-independent, depending only on the outward side of $\partial_0\mathcal O$,
and is preserved under nonnegative partitions of unity). Interior points
$x\in\mathcal O\setminus\partial_0\mathcal O$ follow by the exact same
argument below with geodesic balls and \cite{SS81}; we write the full proof
at a boundary point $x\in\operatorname{spt}\|V\|\cap\partial_0\mathcal O$
(notation for interior points is identical with $\partial_0\mathcal O$ absent).

\smallskip
\noindent\emph{Step 0: Local good-replacement annuli under $h_k\to h$.}
Fix any point $y\in\mathcal O$. We claim that after passing to a subsequence
of $\{(\tau_k,P_k,h_k)\}$ (depending only on $y$, which does not alter the
already convergent limit $V$), there exists $\rho_0(y)>0$ (with
$B_{2\rho_0(y)}^{\mathrm F,h}(y)\Subset\mathcal O$ below the Fermi
comparability radius) such that for every fixed $0<s<t<\rho_0(y)$ and all
sufficiently large $k$, $A^{\mathrm F,h}(y;s,t)\Subset\mathcal O_k$ and
$\tau_k\in\mathcal A_n(A^{\mathrm F,h}(y;s,t);\epsilon_k,\delta_k;\mathbf M)$
in $(P_k,h_k)$. Indeed, if no such $\rho_0(y)$ existed, we could
inductively construct fixed concentric annuli
$A_l := A^{\mathrm F,h}(y;s_l,t_l)\Subset\mathcal O$ with
$t_{l+1} < s_l/50$ and nested subsequences
$S^{(0)}\supset S^{(1)}\supset\dots\supset S^{(5^m)}$ such that
$\tau_k\notin\mathcal A_n(A_l;\epsilon_k,\delta_k;\mathbf M)$ for all
$k\in S^{(l)}$ ($l=1,\dots,5^m$); then for all large $k\in S^{(5^m)}$,
$\tau_k$ fails $\mathbf M$-almost minimization simultaneously on all $5^m$
fixed separated annuli $\{A_1,\dots,A_{5^m}\}$, contradicting the uniform
$5^m$ annular almost-minimizing hypothesis. We now perform an explicit
diagonal extraction along the expanding $h$-annuli
$U_m := A^{\mathrm F,h}(y; 2^{-m}\rho_0(y), (1-2^{-m})\rho_0(y))$
($m\ge 2$) and a fixed compact exhaustion $K_m\uparrow\mathcal O$. For each
$m\ge 2$, set the strictly larger annulus
$U_m^+ := A^{\mathrm F,h}(y; 2^{-m-1}\rho_0(y), (1-2^{-m-1})\rho_0(y))\Subset B_{\rho_0(y)}^{\mathrm F,h}(y)$;
for all sufficiently large $k$, we have $U_m^+\Subset\mathcal O_k$ and
$\tau_k\in\mathcal A_n(U_m^+;\epsilon_k,\delta_k;\mathbf M)$ in $(P_k,h_k)$
with uniformly bounded local mass
$\mathbf M_{h_k}(\tau_k\llcorner U_m^+)\le M_0(y)<\infty$ (since
$|\tau_k|_{h_k}\to V$ locally). Applying our self-contained mod-$2$
localized set-interpolation lemma (item~(i) of
Section~\ref{collar:selection_subsec}) on $U_m\Subset U_m^+$ inside
$(P_k,h_k)$, we inductively pick indices $k_2 < k_3 < \dots$ ($k_m\to\infty$)
and parameters $\delta'_m\in(0,2^{-m})$ (also below $\delta_{k_m}/2$,
$\eta_0(P_{k_m},h_{k_m})$, and $\frac{1}{3}|P_{k_m}\setminus\overline{U_m}|_{h_{k_m}}$)
such that $\mathbf F_{K_m,h_{k_m}}(|\tau_{k_m}|,V) < 2^{-m}$ and
$\tau_{k_m}\in\mathcal A_n(U_m;\epsilon_{k_m},\delta'_m;\mathcal F)$ in
$(P_{k_m},h_{k_m})$. Relabeling $P_{k_m},h_{k_m},\tau_{k_m},\epsilon_{k_m},\delta'_m$
back to $P_k,h_k,\tau_k,\epsilon_k,\delta_k$, we obtain a single sequence
of relative boundary classes
$\tau_k = [T_{E_k}]\in\mathcal Z_n(P_k,\partial P_k;\mathbb Z_2)$
with $\mathbf F_{K,h_k}(|\tau_k|_{h_k},V)\to 0$ on every compact $K\Subset\mathcal O$
and $\epsilon_k,\delta_k\downarrow 0$ such that for \emph{every} fixed
$0<s_0<t_0<\rho_0(y)$, choosing $k_0(s_0,t_0)$ so large that
$2^{-k_0}\rho_0(y) < s_0$ and $t_0 < (1-2^{-k_0})\rho_0(y)$ guarantees
$A^{\mathrm F,h}(y;s_0,t_0)\subset U_k\Subset\mathcal O_k$ and hence
$\tau_k\in\mathcal A_n(A^{\mathrm F,h}(y;s_0,t_0);\epsilon_k,\delta_k;\mathcal F)$
in $(P_k,h_k)$ for all $k\ge k_0(s_0,t_0)$. (In particular, for any fixed
$\rho\in(0,\rho_0(y)/2)$ and $s\in(0,\rho/4)$ in Step~3 below, taking
$k\ge k_0(s/2,7\rho/4)$ places the entire annulus
$A^{\mathrm F,h}(y;s/2,7\rho/4)$ strictly inside $U_k\Subset\mathcal O_k$.)

\smallskip
\noindent\emph{Step 1: Existence, (W1), optimal regularity, and full scalar stability of replacements.}
Fix $0<s_0<t_0<\rho_0(y)$, set $A := A^{\mathrm F,h}(y;s_0,t_0)$, and let
$K\Subset A$ be a compact subset (e.g.\ a closed $h$-Fermi subannulus or
closed $h$-Fermi half-ball). Choose $s_1\in(0,s_0)$ and $t_1\in(t_0,\rho_0(y))$
so that $K\Subset A\Subset A_1 := A^{\mathrm F,h}(y;s_1,t_1)\Subset B_{\rho_0(y)}^{\mathrm F,h}(y)$.
For all $k\ge k_0(s_1,t_1)$, $\tau_k$ is $(\epsilon_k,\delta_k;\mathcal F)$-almost
minimizing in $A_1$ inside $(P_k,h_k)$. Minimize $h_k$-relative mass among
all relative boundary classes in $\mathcal Z_n(P_k,\partial P_k;\mathbb Z_2)$
reachable from $\tau_k$ by admissible $\mathcal F$-deformations supported in
$K$ (with steps $\le\delta_k$ and masses $\le\mathbf M_{h_k}(\tau_k)+\delta_k$).
By compactness of finite-perimeter sets and lower semicontinuity of relative
perimeter, a minimizer $\tau_k^* = [T_{E_k^*}]\in\mathcal Z_n(P_k,\partial P_k;\mathbb Z_2)$
exists (a late member of a minimizing sequence reaches the $L^1$-limit
$E_k^*$ in one flat step, since $\mathcal F_{h_k}([T_{E_{k,m}^*}]-[T_{E_k^*}])\le|E_{k,m}^*\triangle E_k^*|_{h_k}\to 0$
and $\operatorname{Per}_{h_k}(E_k^*;\operatorname{int}P_k)\le\liminf_m\operatorname{Per}_{h_k}(E_{k,m}^*;\operatorname{int}P_k)$),
agrees with $\tau_k$ outside $K$, satisfies
$\mathbf M_{h_k}(\tau_k\llcorner W)-\epsilon_k\le \mathbf M_{h_k}(\tau_k^*\llcorner W)\le \mathbf M_{h_k}(\tau_k\llcorner W)$
for every open set $W$ with $K\Subset W\Subset A_1$, and is
$(2\epsilon_k,\delta_k;\mathcal F)$-almost minimizing in $A_1$:
concatenating the defining deformation $\tau_k\leadsto\tau_k^*$ in $K$ with
any admissible deformation of $\tau_k^*$ in $A_1$ of bump $\le\delta_k$ and
drop $>2\epsilon_k$ would yield an admissible deformation of $\tau_k$ in
$A_1$ of bump $\le\delta_k$ and drop $>\epsilon_k$.
Along a subsequence, $|\tau_k^*|_{h_k}$ converges on compacta of $\mathcal O$
to an $h$-varifold replacement $V^*$ of $V$ on $K$, agreeing with $V$
outside $K$, satisfying \emph{localized mass equality}
$\int\psi\,d\|V^*\|_h = \int\psi\,d\|V\|_h$ for every
$\psi\in C_c^0(A_1)$ equal to $1$ on $K$ (hence $\|V^*\|_h(W)=\|V\|_h(W)$
whenever $K\Subset W\Subset A_1$ and $\|V\|_h(\partial^+ W)=0$),
free-boundary stationary in $(\mathcal O,h)$ (including across $\partial^+ K$
inside $A_1$, since any tangential flow supported in $A_1$ with negative
first variation contradicts $(2\epsilon_k,\delta_k;\mathcal F)$-almost
minimization of $\tau_k^*$), and satisfying \eqref{collar:outward} on
$\partial_0\mathcal O$ (by the outward projection argument of
Lemma~\ref{collar:selection} inside $A_1$, patched with \eqref{collar:outward}
for $V$ outside $K$ via a nonnegative partition of unity $(\eta,1-\eta)$
subordinate to $\{A_1,\mathcal O\setminus K\}$, using metric-independence
of the outward sign $\{X(t)\le 0\}$ on $\partial_0\mathcal O$).

Crucially, inside $\operatorname{int}_{\mathrm{rel}}K$, each $E_k^*$ is a
\emph{local $h_k$-free-boundary perimeter minimizer}: any competitor
$\widetilde E\in\mathcal C(P_k)$ differing from $E_k^*$ inside a small ball
contained in $\operatorname{int}_{\mathrm{rel}}K$ of $h_k$-volume
$<\delta_k$ with strictly smaller $h_k$-relative perimeter
$\operatorname{Per}_{h_k}(\widetilde E;\operatorname{int}P_k) < \operatorname{Per}_{h_k}(E_k^*;\operatorname{int}P_k)$
defines a mod-$2$ relative boundary class
$\widetilde\tau := [T_{\widetilde E}]\in\mathcal Z_n(P_k,\partial P_k;\mathbb Z_2)$
phase-supported in $K$ relative to $\tau_k^* = [T_{E_k^*}]$ satisfying both
the relative flat-step bound
$\mathcal F_{h_k}(\widetilde\tau-\tau_k^*)\le|\widetilde E\triangle E_k^*|_{h_k}<\delta_k$
and the relative mass ceiling
$\mathbf M_{h_k}(\widetilde\tau) = \operatorname{Per}_{h_k}(\widetilde E;\operatorname{int}P_k) < \operatorname{Per}_{h_k}(E_k^*;\operatorname{int}P_k) = \mathbf M_{h_k}(\tau_k^*)\le\mathbf M_{h_k}(\tau_k)<\mathbf M_{h_k}(\tau_k)+\delta_k$,
so $\widetilde\tau = [T_{\widetilde E}]$ is reachable from $\tau_k$ in one
additional admissible $\mathcal F$-step in $K$, contradicting minimality of
$\tau_k^*$.
By Gr\"uter's free-boundary minimizing regularity theorem \cite{Gru87} and
curved-metric $\varepsilon$-regularity \cite[Theorem~3.1]{DPM15} together
with the reflected-cone dimension reduction of Section~\ref{exhaustion:sec},
the regular part
$\Sigma_k := \operatorname{reg}\bigl(\overline{\partial^* E_k^*\cap\operatorname{int}P_k}\bigr)\cap\operatorname{int}_{\mathrm{rel}}K$
of the relative perimeter support (including its orthogonal free boundary
along $\partial_0\mathcal O$)
is smoothly embedded up to $\partial_0\mathcal O$ outside a closed singular
set of Hausdorff dimension at most $n-7$, two-sided (oriented by $E_k^*$),
minimal ($H_{h_k}\equiv 0$), and meets $\partial_0\mathcal O$ orthogonally.
Moreover, $\Sigma_k$ has \emph{zero interior touching points}
($\operatorname{Touch}(\Sigma_k)=\emptyset$): at any putative regular
touching point $q\in\operatorname{reg}_i(\Sigma_k)\cap\partial_0\mathcal O$,
whichever of $E_k^*$ or $(\operatorname{int}_{\mathrm{rel}}K)\setminus E_k^*$
occupies the pinched region $\{0<t<u(y)\}$ strictly decreases $h_k$-relative
perimeter under the local wedge deletion of Lemma~\ref{core:pinched}(a)
(as free-boundary perimeter is symmetric under complementation), contradicting
local perimeter minimality. Because $\operatorname{Touch}(\Sigma_k)=\emptyset$,
every $\varphi\in C_c^\infty(\Sigma_k)$ is realized by an ambient tangential
vector field $X\in\mathfrak X^{\mathrm{tan}}(\operatorname{int}_{\mathrm{rel}}K)$
with $X|_{\Sigma_k}=\varphi\nu_{\Sigma_k}$ and boundary-preserving flow
$\phi_\tau$. Set
$\tau_k^*(\tau) := [T_{\phi_\tau(E_k^*)}]\in\mathcal Z_n(P_k,\partial P_k;\mathbb Z_2)$,
whose $h_k$-relative mass is
$\mathbf M_{h_k}(\tau_k^*(\tau)) = \operatorname{Per}_{h_k}(\phi_\tau(E_k^*);\operatorname{int}P_k)$
by \cite[Proposition~2.4]{LMN18}. By free-boundary stationarity of $\Sigma_k$,
$\frac{d}{d\tau}\big|_{\tau=0}\operatorname{Per}_{h_k}(\phi_\tau(E_k^*);\operatorname{int}P_k)=0$;
if $\frac{d^2}{d\tau^2}\big|_{\tau=0}\operatorname{Per}_{h_k}(\phi_\tau(E_k^*);\operatorname{int}P_k)<0$,
then for all sufficiently small $|\tau|>0$, $\phi_\tau(E_k^*)$ differs from
$E_k^*$ inside $\operatorname{supp}X\Subset\operatorname{int}_{\mathrm{rel}}K$
with both
$\mathcal F_{h_k}(\tau_k^*(\tau)-\tau_k^*)\le|\phi_\tau(E_k^*)\triangle E_k^*|_{h_k}\le C|\tau|\operatorname{Per}_{h_k}(E_k^*;\operatorname{int}P_k)<\delta_k$
and strictly decreased relative mass
$\mathbf M_{h_k}(\tau_k^*(\tau)) = \operatorname{Per}_{h_k}(\phi_\tau(E_k^*);\operatorname{int}P_k) < \operatorname{Per}_{h_k}(E_k^*;\operatorname{int}P_k) = \mathbf M_{h_k}(\tau_k^*)\le\mathbf M_{h_k}(\tau_k)+\delta_k$,
so $\tau_k^*(\tau)$ is reachable from $\tau_k^*$ in a single
admissible $\mathcal F$-step in $K$, contradicting minimality of $\tau_k^*$.
Thus $\frac{d^2}{d\tau^2}\big|_{\tau=0}\operatorname{Per}_{h_k}(\phi_\tau(E_k^*);\operatorname{int}P_k)\ge 0$,
so $\Sigma_k$ satisfies the \emph{full unrestricted free-boundary scalar
stability inequality} \eqref{core:stab} in $(\operatorname{int}_{\mathrm{rel}}K,h_k)$. Applying
Theorem~\ref{exhaustion:blps_c}(1) (with $a_k\equiv 0$, extending
\cite[Theorem~1.1 and Section~5.6]{BLPS26} to varying metrics) shows that
$V^*\llcorner\operatorname{int}_{\mathrm{rel}}K$ is an integral $n$-varifold
of optimal regularity up to $\partial_0\mathcal O$
($\dim_{\mathcal H}(\operatorname{Sing}V^*)\le n-7$, discrete when $n=7$),
satisfying geometric minimality~(W1) ($H_h\equiv 0$ on
$\operatorname{reg}_i(V^*)$ including any limiting touching points, and
orthogonal contact along $\operatorname{reg}_b(V^*)$) and full unrestricted
scalar stability \eqref{core:stab} on $\operatorname{reg}(V^*)\cap\operatorname{int}_{\mathrm{rel}}K$
(on two-sided components, and on the unit normal double cover of one-sided
components).

\smallskip
\noindent\emph{Step 2: Rectifiability, integrality, good tangent cones, and stratification.}
We first verify that $V$ has locally bounded \emph{full} first variation in
a fixed local ambient extension $(\widehat{\widetilde W},h)$ of any
relatively compact relatively open coordinate half-ball
$W\Subset\widetilde W\Subset\mathcal O$ meeting $\partial_0\mathcal O$
(before knowing integrality). Fix a single smooth vector field
$N_0\in C_c^\infty(\widehat{\widetilde W},T\widehat{\widetilde W})$
(independent of $Y$) with $h(N_0,\nu_{\partial_0\mathcal O})\ge 0$
everywhere on $\partial_0\mathcal O\cap\widetilde W$ and
$h(N_0,\nu_{\partial_0\mathcal O})=1$ on $\partial_0\mathcal O\cap\overline{W}$.
Then for every $Y\in C_c^1(\widehat W,T\widehat{\widetilde W})$ (where
$\widehat W\Subset\widehat{\widetilde W}$ is an open collar extension of $W$
with $\widehat W\cap\widetilde W = W$), both $\|Y\|_\infty N_0 + Y$ and
$\|Y\|_\infty N_0 - Y$ have nonnegative inner product with
$\nu_{\partial_0\mathcal O}$ everywhere along $\partial_0\mathcal O\cap\widetilde W$,
so \eqref{collar:outward} yields
$|\delta_h V(Y)|\le \|Y\|_\infty\,\delta_h V(N_0)$. Thus $V$ has bounded full
first variation on $\widehat W$, and hence locally bounded full first
variation in $\widehat{\widetilde W}$.
For small $\rho\in(0,\rho_0(x)/4)$, a replacement $V^*$ of $V$ on
$\overline{A^{\mathrm F}}(x;\rho/2,3\rho/2)$ must intersect
$\overline{A^{\mathrm F}}(x;3\rho/4,5\rho/4)$: otherwise the nonempty part
of $V^*$ inside $B_{\rho/2}^{\mathrm F}(x)$ would be isolated inside a
strictly convex Fermi half-ball, contradicting free-boundary stationarity
when tested against the tangential field $\chi\,\nabla(\rho_x^{\mathrm F})^2$
(recall $\partial_t(\rho_x^{\mathrm F})^2|_{t=0}=0$). Since $V^*$ is an
integral $n$-varifold on $A^{\mathrm F}(x;\rho/2,3\rho/2)$ (Step~1), pick a
point $w\in A^{\mathrm F}(x;11\rho/16,21\rho/16)$ with
$\Theta^n(\|V^*\|,w)\ge 1$ if $w\in\operatorname{int}P$ or $\ge 1/2$ if
$w\in\partial P$, set $r := \rho/16$, and write $b := \operatorname{dist}_h(w,\partial P)$.
Using uniform local comparability $\frac{3}{4}\operatorname{dist}_h(\cdot,p)\le\rho_p^{\mathrm F}(\cdot)\le\frac{4}{3}\operatorname{dist}_h(\cdot,p)$
near $\partial P$ for small $\rho$:
if $b\ge r/8$, ordinary interior monotonicity \cite{All72} on
$B_{r/16}(w)\subset\operatorname{int}P\cap A^{\mathrm F}(x;\rho/2,3\rho/2)$
gives $\|V^*\|(B_{r/16}(w))\ge e^{-C r}\omega_n(r/16)^n$;
if $0<b<r/8$, interior monotonicity on
$B_{b/2}(w)\subset B_{2b}^{\mathrm F}(p)$ (where $p\in\partial P$ is a
nearest boundary point) followed by boundary-centered monotonicity at
$p\in\partial P$ (derived in Step~4 of Theorem~\ref{exhaustion:blps_c},
cf.\ \cite[Theorem~3.4]{GLZ20}) from $2b$ up to $r/2$ gives
$\|V^*\|(B_{r/2}^{\mathrm F}(p))\ge e^{-C r}(r/(4b))^n\cdot e^{-C b}\omega_n(b/2)^n = e^{-C(r+b)}\omega_n(r/8)^n$
with $B_{r/2}^{\mathrm F}(p)\subset A^{\mathrm F}(x;\rho/2,3\rho/2)$;
and if $b=0$, boundary-centered monotonicity at $w\in\partial P$ up to $r/2$
gives $\|V^*\|(B_{r/2}^{\mathrm F}(w))\ge\frac{1}{2}e^{-C r}\omega_n(r/2)^n$.
In all three cases, for a.e.\ small $\rho$ (namely whenever
$\|V\|(\partial^+ B_{2\rho}^{\mathrm F}(x))=0$, or equivalently via a smooth
cutoff $\psi\in C_c^0(B_{5\rho/2}^{\mathrm F}(x))$ equal to $1$ on
$B_{2\rho}^{\mathrm F}(x)$) we obtain the locally uniform lower mass bound
$\|V\|(B_{2\rho}^{\mathrm F}(x)) = \|V^*\|(B_{2\rho}^{\mathrm F}(x))\ge \tilde c_0(W)\rho^n$
for $x\in\operatorname{spt}\|V\|\cap W$ on each precompact subdomain
$W\Subset\mathcal O$.
Shrinking $c_0 = c_0(W)>0$ (absorbing $2^n\omega_n$ and the local Fermi-chart
comparison factors on $W$) yields the locally uniform lower $n$-density bound
$\Theta^n(\|V\|,\cdot)\ge c_0(W)>0$ everywhere on $\operatorname{spt}\|V\|\cap W$.
Hence $V$ is rectifiable by Allard's rectifiability theorem
\cite[\S 5.5]{All72} in each local ambient extension $\widehat{\widetilde W}$
(cf.\ \cite{Ede20} for the
free-boundary integral compactness framework), and on any precompact
neighborhood $W\Subset\mathcal O$ of $x$ the rescaled original
varifold $c_0(W)^{-1}V$ satisfies
$\Theta^n(\|c_0(W)^{-1}V\|,\cdot)\ge 1$ everywhere on $\operatorname{spt}\|V\|\cap W$,
meeting hypothesis~(3.15) of \cite[Proposition~3.17]{LPS26}. Applying
\cite[Proposition~3.17]{LPS26} to $c_0(W)^{-1}V$ on $W$ shows that every tangent
varifold $c_0(W)^{-1}\mathbf C\in\operatorname{VarTan}(c_0(W)^{-1}V,x)$ is a
rectifiable varifold cone in $\mathbb R^{n+1}_+$; rescaling back by $c_0(W)$
shows that every $\mathbf C\in\operatorname{VarTan}(V,x)$ is a rectifiable
varifold cone in $\mathbb R^{n+1}_+$.

Along any blow-up sequence $r_\ell\downarrow 0$ producing a tangent cone
$\mathbf C = \lim_{\ell\to\infty} r_\ell^{-1}V\in\operatorname{VarTan}(V,x)$
in $\mathbb R^{n+1}_+$, fix $0<a<b$ and for each sufficiently large $\ell$
(with $2b r_\ell<\rho_0(x)$) let $V_\ell^*$ be the Step~1 replacement of $V$
on $K_\ell := \overline{A^{\mathrm F,h}}(x;a r_\ell, b r_\ell)$ (inside the
enlarged annulus $A^{\mathrm F,h}(x;a r_\ell/2, 2b r_\ell)$), obtained along a
subsequence in $k$ as $V_\ell^* = \lim_{k\to\infty}|\tau_{k,\ell}^*|_{h_k}$
from the \emph{multiplicity-one, properly embedded, two-sided} local
$h_k$-perimeter minimizers $\tau_{k,\ell}^* = [T_{E_{k,\ell}^*}]$ on
$\operatorname{int}_{\mathrm{rel}}(K_\ell)$. Extracting a subsequence in
$\ell$, the rescaled replacements $r_\ell^{-1}V_\ell^*$ converge weakly on
all of $\mathbb R^{n+1}_+$ to a stationary limiting replacement
$\mathbf C'$ agreeing with $\mathbf C$ on $B^+_a(0)$ and outside
$\overline{B^+_b}(0)$ with equal total mass in $B^+_{2b}(0)$ (hence equal
mass in $B^+_r(0)$ for $r\le a$ and $r > b$, in particular at $r=a/2$ and
$r=2b$). For each $\ell$, choose $k(\ell)\ge k_0(a r_\ell/2, 2b r_\ell)$
within the convergent subsequence defining $V_\ell^*$ sufficiently late that,
in $r_\ell$-rescaled Fermi coordinates around $x$, the rescaled metric
$g_\ell := r_\ell^{-2}h_{k(\ell)}$ is $2^{-\ell}$-close in $C^\ell$ on
$B^+_{4b}(0)$ to $r_\ell^{-2}h$ (hence $g_\ell\to g_{\mathrm{Euc}}$ in
$C^\infty_{\mathrm{loc}}(B^+_{4b}(0))$ as $\ell\to\infty$) while the
rescaled minimizing phase varifold
$\widetilde W_\ell := r_\ell^{-1}|\tau_{k(\ell),\ell}^*|_{h_{k(\ell)}}$ is
$2^{-\ell}$-close in varifold distance on $B^+_{3b}(0)$ to
$r_\ell^{-1}V_\ell^*$ (so $\widetilde W_\ell\rightharpoonup\mathbf C'$ on
$B^+_{3b}(0)$, and in particular on $A^+(0;a,b)$). Reflecting $\mathbf C'$ evenly
across $\{x_{n+1}=0\}$ via \cite[Lemma~2.2]{LZ21b} yields a stationary
varifold $\overline{\mathbf C}'$ in $\mathbb R^{n+1}$ whose Euclidean
monotonicity ratios $r^{-n}\|\overline{\mathbf C}'\|(B_r(0))$ agree at
$r=a/2$ and $r=2b$. By the equality case of the Euclidean stationary
monotonicity formula on $A(0;a/2,2b)$ (valid for general stationary
varifolds prior to rectifiability across the seams, cf.\ \cite[\S 40.2]{Sim83}),
the radial error integral vanishes, forcing $x\in T$ for
$\overline{\mathbf C}'$-a.e.\ $(x,T)$ in $A(0;a/2,2b)$. Testing stationarity
of $\overline{\mathbf C}'$ against $X(x) := f(x)\,x$ for any
$f\in C_c^1(A(0;a/2,2b))$ gives
$\operatorname{div}_T X(x) = n f(x) + \langle Df(x), x^T\rangle = n f(x) + x\cdot Df(x)$
$\overline{\mathbf C}'$-a.e., hence the distributional degree-$n$
homogeneity equation
$\int\bigl(n f(x) + x\cdot Df(x)\bigr)\,d\|\overline{\mathbf C}'\|(x) = 0$
on $A(0;a/2,2b)$: for $s$ near $1$ and $g_s(x) := f(sx)$,
$\frac{d}{ds}\bigl(s^n\int f(sx)\,d\|\overline{\mathbf C}'\|(x)\bigr) = s^{n-1}\int(n g_s + x\cdot Dg_s)\,d\|\overline{\mathbf C}'\| = 0$,
so $\|\overline{\mathbf C}'\|$ is radially homogeneous of degree $n$ on
$A(0;a/2,2b)$. Since $\overline{\mathbf C}'$ already agrees with the conical
weight measure $\|\overline{\mathbf C}\|$ on $B_a(0)$ and outside
$\overline{B_b}(0)$ (matching on the overlapping annuli $A(0;a/2,a)$ and
$A(0;b,2b)$), $\|\overline{\mathbf C}'\|$ is globally conical on
$\mathbb R^{n+1}$ and equals $\|\overline{\mathbf C}\|$ everywhere (so
$\|\mathbf C'\| = \|\mathbf C\|$ everywhere on $\mathbb R^{n+1}_+$, without
assuming inherited lower density or prior rectifiability on the seam
spheres); in particular, the seam spheres
$\partial^+ B^+_a(0)\cup\partial^+ B^+_b(0)$ carry zero weight. On the open
complement $\mathbb R^{n+1}_+\setminus(\partial^+ B^+_a(0)\cup\partial^+ B^+_b(0))$,
$\mathbf C'$ is rectifiable (equal to the rectifiable cone $\mathbf C$
outside $\overline{A^+}(0;a,b)$, while on $A^+(0;a,b)$ it is the varifold
limit $\mathbf C' = \lim_{\ell\to\infty}\widetilde W_\ell$ of the original
multiplicity-one, properly embedded, two-sided local $g_\ell$-perimeter
minimizers $r_\ell^{-1}\tau_{k(\ell),\ell}^*$, each satisfying~(W1), full
scalar stability~(W2), and $\dim_{\mathcal H}(\operatorname{Sing})\le n-7$
in $g_\ell\to g_{\mathrm{Euc}}$ in $C^\infty_{\mathrm{loc}}(B^+_{4b}(0))$
by Step~1, so Theorem~\ref{exhaustion:blps_c}(1) with $a_\ell\equiv 0$ shows
$\mathbf C'$ is an integral minimal varifold on $A^+(0;a,b)$), so equality
of weight measures off the zero-mass seam spheres identifies the approximate
tangent planes $\|\mathbf C'\|$-a.e.\ and gives $\mathbf C' = \mathbf C$ as
Grassmannian varifolds everywhere. Applying Theorem~\ref{exhaustion:blps_c}(1)
to the original multiplicity-one minimizing phase sequence
$\{r_\ell^{-1}\tau_{k(\ell),\ell}^*\}$ on $A^+(0;a,b)$ and exhausting
$\mathbb R^{n+1}_+\setminus\{0\}$ by letting $a\downarrow 0$ and
$b\uparrow\infty$ (then extending full scalar stability across $\{0\}$ via
\cite[Corollary~B.6]{BLPS26}, since $\mathcal H^{n-2}(\{0\})=0$ and
$\|\mathbf C\|(B^+_r(0))=C r^n$) therefore shows that $\mathbf C$ is a
free-boundary stationary, full-scalar-stable integral $n$-cone in
$\mathbb R^{n+1}_+$ satisfying~(W1) and
$\dim_{\mathcal H}(\operatorname{Sing}\mathbf C)\le n-7$. Evaluating at
planar tangent points shows that $V$ is integral.

If a tangent cone $\mathbf C\in\operatorname{VarTan}(V,y)$ is non-flat,
reflect $\mathbf C$ evenly across $T_y\partial P = \{x_{n+1}=0\}$ to a
stationary integral cone $\overline{\mathbf C}$ in $\mathbb R^{n+1}$
\cite[Lemma~2.2]{LZ21b}, and let $S(\overline{\mathbf C})\subset\mathbb R^{n+1}$
be its reflected spine (using the notation of
\cite[Definition~3.27 and Remark~3.29]{LPS26}). Because orthogonal regular
sheets of $\mathbf C$ reflect smoothly by Schwarz reflection while any
interior-touching regular sheet in $\{x_{n+1}\ge 0\}$ is $\{x_{n+1}=0\}$
itself by \cite{SW89} (retaining its reflected weight multiplicity), we have
$\operatorname{Sing}\overline{\mathbf C} = \operatorname{Sing}\mathbf C\cup\theta(\operatorname{Sing}\mathbf C)$
and $\dim_{\mathcal H}(\operatorname{Sing}\overline{\mathbf C})\le n-7$.
Every $v\in S(\overline{\mathbf C})$ has the same non-flat tangent cone
$\overline{\mathbf C}$ and hence lies in $\operatorname{Sing}\overline{\mathbf C}$,
forcing $\dim S(\overline{\mathbf C})\le n-7$. Thus every tangent cone is
either flat (a multiplicity-$Q$ hyperplane $T_y\partial P$ of density $Q$ or
an orthogonal half-hyperplane $H_y$ of density $Q/2$) or has reflected spine
dimension at most $n-7$. By Almgren's stratification theorem for
free-boundary stationary integral varifolds \cite[Proposition~3.30]{LPS26}
(cf.\ \cite[Proposition~C.7]{BLPS26} and Section~\ref{exhaustion:sec}), the
set $\mathcal S_{\mathrm{nf}}$ of points with no flat tangent cone satisfies
$\dim_{\mathcal H}(\mathcal S_{\mathrm{nf}})\le n-7$.

\smallskip
\noindent\emph{Step 3: Regularity at every flat point via tangent-cone gluing and Fermi-sphere recovery.}
Let $y\in(\operatorname{spt}\|V\|\cap\partial_0\mathcal O)\setminus\mathcal S_{\mathrm{nf}}$,
so some tangent cone $\mathbf C\in\operatorname{VarTan}(V,y)$ is flat:
either $Q|H_y|$ (boundary-orthogonal, $\Theta^n(\|V\|,y)=Q/2$) or
$Q|T_y\partial P|$ (boundary-parallel, $\Theta^n(\|V\|,y)=Q$). Fix a small scale $\rho\in(0,\rho_0(y)/2)$ along the blow-up sequence
producing $\mathbf C$ (chosen small enough below) and let $\{\tau_k\}$ be
the diagonal sequence from Step~0, which for every \emph{fixed}
$s\in(0,\rho/4)$ is $(\epsilon_k,\delta_k;\mathcal F)$-almost minimizing in
the fixed annulus $A^{\mathrm F,h}(y;s/2,7\rho/4)\Subset B_{\rho_0(y)}^{\mathrm F,h}(y)$
for all sufficiently large $k\ge k_0(s/2,7\rho/4)$.

Take a first replacement $V^*$ of $V$ on $K_1 := \overline{A^{\mathrm F}}(y;\rho/4,\rho)$
via $h_k$-minimizers $\tau_k^*$ (defined for all $k\ge k_0(\rho/8,7\rho/4)$).
By Step~1, for every fixed $s\in(0,\rho/4)$, $\tau_k^*$ is
$(2\epsilon_k,\delta_k;\mathcal F)$-almost minimizing in
$A^{\mathrm F,h}(y;s/2,7\rho/4)$ for all sufficiently large $k\ge k_0(s/2,7\rho/4)$,
satisfies the localized mass equality
$\|V^*\|(B_{3\rho/2}^{\mathrm F}(y)) = \|V\|(B_{3\rho/2}^{\mathrm F}(y))$
(taking a full-measure outer radius near $3\rho/2$), and $V^*$ is an
optimal-regularity, full-scalar-stable limit of local free-boundary perimeter
minimizers on $A^{\mathrm F}(y;\rho/4,\rho)$ satisfying~(W1). By localized
mass preservation on $B_{3\rho/2}^{\mathrm F}(y)$ and monotonicity rigidity
as $\rho\downarrow 0$, the rescaled replacements $\rho^{-1}V^*_\rho$
converge in the varifold sense to the flat cone $\mathbf C$ on
$A^+(0;1/4,1)$ as $\rho\downarrow 0$. We claim that for all sufficiently
small $\rho$ along the blow-up sequence producing $\mathbf C$ (retaining for
each $\rho$ the convergent subsequence defining $V^*_\rho = \lim_k|\tau_k^*|_{h_k}$),
there exists $k_1(\rho)\ge k_0(\rho/8,7\rho/4)$ such that for every $k\ge k_1(\rho)$
in that retained subsequence the \emph{multiplicity-one, properly embedded,
two-sided} local $h_k$-perimeter minimizer $\tau_k^* = [T_{E_k^*}]$ (with
$\dim_{\mathcal H}(\operatorname{Sing}\tau_k^*)\le n-7$, (W1), and full
scalar stability~(W2) by Step~1) decomposes on
$A^{\mathrm F}(y;3\rho/8,7\rho/8)$ into $Q$ smooth strictly ordered
$h_k$-minimal graphs with uniform scaled $C^{2,\alpha}$ bounds (height
$o_\rho(\rho)$ and gradient $o_\rho(1)$ as $\rho\downarrow 0$). Indeed, if
this failed along a subsequence $\rho_\nu\downarrow 0$ and arbitrarily late
failing indices in the corresponding retained subsequences, selecting a
failing index $k_\nu\ge k_0(\rho_\nu/8,7\rho_\nu/4)$ sufficiently late that
on the buffered open annulus $A^{\mathrm F}(y;9\rho_\nu/32,31\rho_\nu/32)\Subset A^{\mathrm F}(y;\rho_\nu/4,\rho_\nu)$
the rescaled metrics
$\rho_\nu^{-2}h_{k_\nu}$ are $2^{-\nu}$-close in $C^\nu$ to $\rho_\nu^{-2}h$
(hence $\rho_\nu^{-2}h_{k_\nu}\to g_{\mathrm{Euc}}$ in $C^\infty_{\mathrm{loc}}$
as $\nu\to\infty$) while $\rho_\nu^{-1}|\tau_{k_\nu}^*|_{h_{k_\nu}}$ is $2^{-\nu}$-close
in varifold distance (against $1$-Lipschitz test functions compactly supported
in the rescaled buffered annulus $A^+(0;9/32,31/32)$) to
$\rho_\nu^{-1}V^*_{\rho_\nu}$ (hence converges to $\mathbf C$ on
$A^+(0;9/32,31/32)$ as $\nu\to\infty$, and by the uniform local lower mass
bound for the $h_{k_\nu}$-free-boundary perimeter minimizers $\tau_{k_\nu}^*$
from two-center monotonicity in Step~2, the supports converge in Hausdorff
distance on the closed intermediate annulus $\overline{A^+}(0;5/16,15/16)$),
Theorem~\ref{exhaustion:blps_c}(1) (Step~3,
$a_k\equiv 0$, cf.\ \cite[Theorems~1.12(ii), 1.15(ii), and Propositions~5.1--5.2]{BLPS26})
applied to this diagonal sequence of multiplicity-one two-sided minimizers
gives smooth ordered graphical convergence on $A^+(0;3/8,7/8)$ with scaled
height and gradient $o(1)$, contradicting failure for large $\nu$. Fixing
such a sufficiently small $\rho$ and passing $k\to\infty$ (with
$\rho^{-2}h_k\to\rho^{-2}h$ smoothly, grouping any coinciding limiting
sheets by the strong maximum principle) expresses $V^*$ on the middle
annulus $A^{\mathrm F}(y;3\rho/8,7\rho/8)$ as a finite union of smooth
strictly ordered $h$-minimal graphs $u_1<\dots<u_J$ (meeting $\partial P$
orthogonally in the orthogonal case, or interior minimal graphs
$0\le u_1<\dots<u_J$ with no free boundary in the parallel case) with
positive integer multiplicities $m_1,\dots,m_J$ ($\sum_{j=1}^J m_j = Q$).

We now pick a single gluing radius $r_0\in(5\rho/8,3\rho/4)$ avoiding all
boundary-edge transitions:
\begin{itemize}
\item In the orthogonal case, every sheet $\operatorname{graph}(u_j)\cap S_r$
meets $\operatorname{int}(P)$ for every $r\in(5\rho/8,3\rho/4)$; set
$r_0 := 11\rho/16$.
\item In the parallel case, $0\le u_1 < u_2 < \dots < u_J$ implies that
every higher sheet $j\ge 2$ lies strictly in $\operatorname{int}(P)$
everywhere on $A^{\mathrm F}(y;3\rho/8,7\rho/8)$. For the lowest sheet $j=1$,
either $u_1\equiv 0$ identically on $A^{\mathrm F}(y;5\rho/8,3\rho/4)\cap\partial P$
(in which case set $r_0 := 11\rho/16$), or there exists a point
$p_1\in\operatorname{graph}(u_1)\cap A^{\mathrm F}(y;5\rho/8,3\rho/4)\cap\operatorname{int}(P)$
(in which case set $r_0 := \rho_y^{\mathrm F}(p_1)\in(5\rho/8,3\rho/4)$).
\end{itemize}
Thus for each sheet $j=1,\dots,J$, either \emph{(Case~A)} there exists an
interior point $p_*\in\operatorname{graph}(u_j)\cap S_{r_0}\cap\operatorname{int}(P)$
(where $S_{r_0}:=\partial^+ B_{r_0}^{\mathrm F}(y)$), or \emph{(Case~B)}
$j=1$ in the parallel case with $u_1\equiv 0$ identically on an open
neighborhood of $S_{r_0}\cap\partial P$ in $\partial P$ (no free boundary).

For any fixed $s\in(0,\rho/4)$, take a second replacement $V^{**}_s$ of
$V^*$ on $K_2(s) := \overline{A^{\mathrm F}}(y;s,r_0)$ via $h_k$-minimizers
$\tau_{k,s}^{**}$ (defined for all $k\ge k_0(s/2,7\rho/4)$). By Step~1,
$\tau_{k,s}^{**}$ is $(4\epsilon_k,\delta_k;\mathcal F)$-almost minimizing
on $A^{\mathrm F,h}(y;s/2,3\rho/2)$---containing $S_{r_0}$ in its
interior---and $V^{**}_s\llcorner A^{\mathrm F}(y;s,r_0)$ already has optimal
regularity ($\dim_{\mathcal H}(\operatorname{Sing})\le n-7$), (W1), and
full scalar stability.

We prove $V^{**}_s = V^*$ on $A^{\mathrm F}(y;3\rho/8,r_0)$ using \emph{only}
the single chosen seam point $p_*$ per sheet (never approaching any
orthogonal boundary edge $\partial\operatorname{reg}(u_j)\cap S_{r_0}$).
Fix $j\in\{1,\dots,J\}$ and pick a tiny ball
$B_\sigma(p_*)\Subset A^{\mathrm F}(y;\rho/2,7\rho/8)$ disjoint from
$\operatorname{graph}(u_\ell)$ ($\ell\neq j$), with
$B_\sigma(p_*)\Subset\operatorname{int}(P)$ strictly disjoint from $\partial P$
in Case~A, or a Fermi half-ball $B_\sigma^{\mathrm F}(p_*)$ on which
$u_1\equiv 0$ in Case~B. At every point
$q\in\operatorname{graph}(u_j)\cap S_{r_0}\cap B_\sigma(p_*)$, $V^{**}_s$
equals $m_j|\operatorname{graph}(u_j)|$ on $\{\rho_y^{\mathrm F}>r_0\}$ and
is a limit of $(4\epsilon_k,\delta_k;\mathcal F)$-almost-minimizing cycles
on $B_\sigma(p_*)$. By Step~2, every tangent cone
$\mathbf C_q\in\operatorname{VarTan}(V^{**}_s,q)$ is a stationary, stable
integral $n$-cone of optimal regularity ($\dim_{\mathcal H}\operatorname{Sing}\le n-7$)
agreeing with $m_j|T_q\operatorname{graph}(u_j)|$ on the outer half-space
$H_S^+ := \{v\cdot\nu_{S_{r_0}}(q)>0\}$ (transverse to $\operatorname{graph}(u_j)$).
In Case~A, since $\dim_{\mathcal H}(\operatorname{Sing}\mathbf C_q)\le n-7$,
open-closed unique continuation on the connected manifold
$P_0\setminus\operatorname{Sing}\mathbf C_q$ (where $P_0 := T_q\operatorname{graph}(u_j)$)
gives $\mathbf C_q\ge m_j|P_0|$; any nonzero residual cone
$\mathbf R := \mathbf C_q - m_j|P_0|\ge 0$ supported in $\overline{H_S^-}$
contains $H_S$ by Solomon--White \cite{SW89}, creating an
$(n-1)$-dimensional crossing $H_S\cap P_0\subset\operatorname{Sing}\mathbf C_q$,
contradicting $\dim_{\mathcal H}(\operatorname{Sing}\mathbf C_q)\le n-7$.
In Case~B, since $\dim_{\mathcal H}(\operatorname{Sing}\mathbf C_q)\le n-7$
by Step~2, the punctured hyperplane $T_q\partial P\setminus\operatorname{Sing}\mathbf C_q$
is connected (codimension $\ge 7$); open-closed unique continuation on
$T_q\partial P\setminus\operatorname{Sing}\mathbf C_q$ starting from
$H_S^+\cap T_q\partial P$ gives $\mathbf C_q\ge m_1|T_q\partial P|$. Set the
nonnegative residual cone $\mathbf R := \mathbf C_q - m_1|T_q\partial P|\ge 0$,
which is free-boundary stationary in $\mathbb R^{n+1}_+$ and supported in
$\overline{H_S^-}$. Reflect $\mathbf R$ evenly across $T_q\partial P = \{x_{n+1}=0\}$
via \cite[Lemma~2.2]{LZ21b} to a stationary integral $n$-cone
$\overline{\mathbf R}$ in $\mathbb R^{n+1}$ supported in $\overline{H_S^-}$
(since $S_{r_0}\perp\partial P$, reflection preserves $H_S^-$). If
$\mathbf R\neq 0$, Solomon--White \cite{SW89} forces
$H_S\subset\operatorname{spt}\|\overline{\mathbf R}\|$, hence the orthogonal
half-hyperplane $H_S\cap\mathbb R^{n+1}_+\subset\operatorname{spt}\|\mathbf R\|\subset\operatorname{spt}\|\mathbf C_q\|$;
then every point of the $(n-1)$-dimensional seam $H_S\cap T_q\partial P$
carries both $T_q\partial P$ and the orthogonal half-hyperplane
$H_S\cap\mathbb R^{n+1}_+$ in $\operatorname{spt}\|\mathbf C_q\|$ and hence
lies in $\operatorname{Sing}\mathbf C_q$, contradicting
$\dim_{\mathcal H}(\operatorname{Sing}\mathbf C_q)\le n-7$ (without ever
assuming $\dim_{\mathcal H}(\operatorname{Sing}\overline{\mathbf C}_q)\le n-7$).
Thus in both cases $\mathbf R = 0$ and
$\mathbf C_q = m_j|T_q\operatorname{graph}(u_j)|$ uniquely at every
$q\in\operatorname{graph}(u_j)\cap S_{r_0}\cap B_\sigma(p_*)$.

Crucially, because $B_\sigma(p_*)$ stays strictly inside $\operatorname{int}(P)$
in Case~A and has $u_1\equiv 0\subset\partial P$ with no free boundary in
Case~B, the density $\Theta^n(\|V^{**}_s\|,q)\equiv m_j$ is
\emph{identically constant} (with zero boundary-edge jump) on
$\operatorname{graph}(u_j)\cap S_{r_0}\cap B_\sigma(p_*)$. For any sequence
of seam points $q_\ell\to q_\infty$ in
$\operatorname{graph}(u_j)\cap S_{r_0}\cap B_{3\sigma/4}(p_*)$ and scales
$d_\ell\downarrow 0$, let $\mathbf W$ be any subsequential varifold limit of
the rescalings $d_\ell^{-1}(V^{**}_s - q_\ell)$ in $\mathbb R^{n+1}$
(Case~A) or $\mathbb R^{n+1}_+$ (Case~B). Set $\overline{\mathbf W} := \mathbf W$
in Case~A and let $\overline{\mathbf W}$ be the even reflection of
$\mathbf W$ across $T_{q_\infty}\partial P$ (\cite[Lemma~2.2]{LZ21b}) in
Case~B ($\varepsilon_{\mathrm{dbl}}=1$ in Case~A, $2$ in Case~B). Interior
and boundary monotonicity squeezes every density ratio
$\omega_n^{-1}r^{-n}\|\overline{\mathbf W}\|(B_r(0))$ between
$\liminf_\ell\varepsilon_{\mathrm{dbl}}\Theta^n(\|V^{**}_s\|,q_\ell) = \varepsilon_{\mathrm{dbl}}m_j$
and $\varepsilon_{\mathrm{dbl}}\Theta^n(\|V^{**}_s\|,q_\infty) = \varepsilon_{\mathrm{dbl}}m_j$,
so $\overline{\mathbf W}$ is a stationary varifold in $\mathbb R^{n+1}$ of
constant Euclidean monotonicity ratio $\Theta_0 := \varepsilon_{\mathrm{dbl}}m_j$
centered at $0$ (hence its weight measure $\|\overline{\mathbf W}\|$ is
conical about $0$ by the distributional homogeneity argument of Step~2,
prior to seam rectifiability), agreeing identically with
$\varepsilon_{\mathrm{dbl}}m_j|P_0|$ ($P_0 := T_{q_\infty}\operatorname{graph}(u_j)$)
on the outer open half-space $H_S^+ := \{v\cdot\nu_{S_{r_0}}(q_\infty)>0\}$.
For any nonzero point $e\in P_0\cap H_S^+$, $\overline{\mathbf W}$ equals
$\varepsilon_{\mathrm{dbl}}m_j|P_0|$ on a neighborhood of $e$, so
$\Theta^n(\|\overline{\mathbf W}\|,e) = \Theta_0 = \lim_{R\to\infty}\omega_n^{-1}R^{-n}\|\overline{\mathbf W}\|(B_R(e))$;
applying the same Euclidean monotonicity equality and distributional
homogeneity test $X(x) = f(x)(x-e)$ centered at $e$ shows that
$\|\overline{\mathbf W}\|$ is conical about both $0$ and $e$, hence
invariant under translation along $\mathbb R e$ (via scaling about $0$ by
$\lambda>0$ followed by scaling about $e$ by $\lambda^{-1}$). Varying $e$
over the open half-plane $P_0\cap H_S^+$ (which spans all of $P_0$) proves
that $\|\overline{\mathbf W}\|$ is invariant under all translations in $P_0$.
Because $S_{r_0}$ is transverse to $P_0$ at $q_\infty$, the open half-space
$H_S^+$ intersects every hyperplane parallel to $P_0$; since
$\overline{\mathbf W}\llcorner H_S^+ = \varepsilon_{\mathrm{dbl}}m_j|P_0\cap H_S^+|$,
translation invariance along $P_0$ forces
$\|\overline{\mathbf W}\| = \varepsilon_{\mathrm{dbl}}m_j\mathcal H^n\llcorner P_0$
(whence Allard's rectifiability theorem \cite[\S 5.5]{All72} for the
stationary varifold $\overline{\mathbf W}$ identifies its approximate
tangent planes as $P_0$ almost everywhere, giving
$\overline{\mathbf W} = \varepsilon_{\mathrm{dbl}}m_j|P_0|$), hence
$\mathbf W = m_j|P_0|$ uniquely.

Now define the open ambient inner seam collar
\[
 U_{\sigma,\eta}^- := \bigl\{z\in B_{\sigma/2}(p_*) :
   0 < d(z) < \eta,\; \operatorname{dist}_h(z,\operatorname{graph}(u_j)) < \eta\bigr\},
 \qquad d(z) := r_0 - \rho_y^{\mathrm F}(z).
\]
We first exclude support points of $V^{**}_s$ lying outside arbitrarily thin
graphical cones around $\operatorname{graph}(u_j)$: for every $\varepsilon>0$
there exists $\eta(\varepsilon)>0$ such that every
$z\in\operatorname{spt}\|V^{**}_s\|\cap U_{\sigma,\eta(\varepsilon)}^-$
satisfies $\operatorname{dist}_h(z,\operatorname{graph}(u_j))\le\varepsilon\,d(z)$.
Indeed, if this failed along a sequence
$z_\ell\in\operatorname{spt}\|V^{**}_s\|\cap B_{\sigma/2}(p_*)$ with
$d(z_\ell)>0$, $z_\ell\to q_\infty\in\operatorname{graph}(u_j)\cap S_{r_0}\cap\overline{B_{\sigma/2}(p_*)}$,
and $\operatorname{dist}_h(z_\ell,\operatorname{graph}(u_j))>\varepsilon\,d(z_\ell)$,
let $q_\ell\in\operatorname{graph}(u_j)\cap S_{r_0}\cap B_{3\sigma/4}(p_*)$
be a nearest seam point to $z_\ell$ and put $d_\ell := \operatorname{dist}_h(z_\ell,q_\ell)>0$.
Because $S_{r_0}$ is transverse to $\operatorname{graph}(u_j)$ at $q_\infty$,
$d_\ell$ is comparable to $\max\bigl(d(z_\ell),\operatorname{dist}_h(z_\ell,\operatorname{graph}(u_j))\bigr)$,
so the rescaled points $\tilde z_\ell := d_\ell^{-1}(z_\ell-q_\ell)$ lie on
the unit sphere at distance $\ge c_1\varepsilon>0$ from $P_0 = T_{q_\infty}\operatorname{graph}(u_j)$
and converge along a subsequence to $\tilde z_\infty$ with
$\operatorname{dist}(\tilde z_\infty,P_0)\ge c_1\varepsilon$. Because $V^{**}_s$ is free-boundary stationary on the entire fixed ball
$B_\sigma(p_*)$ (in Case~A) or $B_\sigma^{\mathrm F}(p_*)$ (in Case~B,
including across the seam $S_{r_0}$) and is an integral $n$-varifold on
$\operatorname{int}_{\mathrm{rel}}K_2(s)$ (Step~1), set
$r_\ell := c_1\varepsilon d_\ell/16$ and pick a point
$w_\ell\in B_{r_\ell}(z_\ell)\cap\operatorname{int}_{\mathrm{rel}}K_2(s)$
with $\Theta^n(\|V^{**}_s\|,w_\ell)\ge 1$ if $w_\ell\in\operatorname{int}P$
or $\ge 1/2$ if $w_\ell\in\partial P$. Write
$b_\ell := \operatorname{dist}_h(w_\ell,\partial P)\ge 0$ (shrinking
$\sigma>0$ if necessary so that
$\frac{3}{4}\operatorname{dist}_h(\cdot,p)\le\rho_p^{\mathrm F}(\cdot)\le\frac{4}{3}\operatorname{dist}_h(\cdot,p)$
for every $p\in\partial P\cap B_\sigma^{\mathrm F}(p_*)$):
\begin{itemize}
\item If $b_\ell\ge r_\ell/8$ (which always holds in Case~A for large $\ell$),
then $B_{r_\ell/16}(w_\ell)\subset\operatorname{int}P\cap B_{4r_\ell}(z_\ell)$,
so ordinary interior monotonicity \cite{All72} centered at $w_\ell$ gives
$\|V^{**}_s\|(B_{4r_\ell}(z_\ell))\ge\|V^{**}_s\|(B_{r_\ell/16}(w_\ell))\ge e^{-C_1 r_\ell}\omega_n(r_\ell/16)^n$.
\item If $0<b_\ell<r_\ell/8$, let $p_\ell\in\partial P$ be a nearest
boundary point to $w_\ell$. Ordinary interior monotonicity \cite{All72} on
$B_{b_\ell/2}(w_\ell)\subset\operatorname{int}P$ gives
$\|V^{**}_s\|(B_{b_\ell/2}(w_\ell))\ge e^{-C_1 b_\ell}\omega_n(b_\ell/2)^n$.
Since $B_{b_\ell/2}(w_\ell)\subset B_{2b_\ell}^{\mathrm F}(p_\ell)$ and
$B_{r_\ell/2}^{\mathrm F}(p_\ell)\subset B_{3r_\ell}(w_\ell)\subset B_{4r_\ell}(z_\ell)$
(as $\operatorname{dist}_h(\cdot,w_\ell)\le\frac{4}{3}(r_\ell/2)+r_\ell/8<3r_\ell$),
applying boundary-centered monotonicity at $p_\ell\in\partial P$ (derived for
intrinsic Fermi half-balls in Step~4 of Theorem~\ref{exhaustion:blps_c},
cf.\ \cite[Theorem~3.4]{GLZ20}) from radius $2b_\ell$ up to $r_\ell/2$ gives
$\|V^{**}_s\|(B_{4r_\ell}(z_\ell))\ge\|V^{**}_s\|(B_{r_\ell/2}^{\mathrm F}(p_\ell))
 \ge e^{-C_1 r_\ell}\bigl(\frac{r_\ell/2}{2b_\ell}\bigr)^n\|V^{**}_s\|(B_{2b_\ell}^{\mathrm F}(p_\ell))
 \ge e^{-C_1(r_\ell+b_\ell)}\omega_n(r_\ell/8)^n$.
\item If $b_\ell=0$ (so $w_\ell\in\partial P$ with
$\Theta^n(\|V^{**}_s\|,w_\ell)\ge 1/2$), then
$B_{r_\ell/2}^{\mathrm F}(w_\ell)\subset B_{r_\ell}(w_\ell)\subset B_{4r_\ell}(z_\ell)$,
and boundary-centered monotonicity at $w_\ell\in\partial P$ from $0$ up to
$r_\ell/2$ gives
$\|V^{**}_s\|(B_{4r_\ell}(z_\ell))\ge\frac{1}{2}e^{-C_1 r_\ell}\omega_n(r_\ell/2)^n$.
\end{itemize}
In every case, for all sufficiently large $\ell$ we obtain
$\|V^{**}_s\|(B_{c_1\varepsilon d_\ell/4}(z_\ell)) = \|V^{**}_s\|(B_{4r_\ell}(z_\ell))\ge c_2 r_\ell^n$
for a uniform constant $c_2 := \frac{1}{2}\omega_n 16^{-n} > 0$ independent of $\ell$.
Since $B_{c_1\varepsilon/4}(\tilde z_\ell)\subset\overline{B_{c_1\varepsilon/2}(\tilde z_\infty)}$
for all sufficiently large $\ell$ (a compact ball disjoint from $P_0$),
upper semicontinuity of weak Radon measure convergence on compact sets yields
$\|\mathbf W\|(\overline{B_{c_1\varepsilon/2}(\tilde z_\infty)})
 \ge \limsup_\ell \|d_\ell^{-1}(V^{**}_s-q_\ell)\|(B_{c_1\varepsilon/4}(\tilde z_\ell))
 \ge c_2 (c_1\varepsilon/16)^n > 0$,
contradicting $\mathbf W = m_j|P_0|$.

Fix $\varepsilon_0>0$ small and choose $\eta_0\in(0,\min(\eta(\varepsilon_0),\sigma/16))$
so that every $z\in\operatorname{spt}\|V^{**}_s\|\cap U_{\sigma,\eta_0}^-$
satisfies $\operatorname{dist}_h(z,\operatorname{graph}(u_j))\le\varepsilon_0\,d(z)$.
Taking both lateral slack ($\sigma/2\to\sigma/4$) and inner slack
($\eta_0\to\eta_0/4$), every point
$z\in\operatorname{spt}\|V^{**}_s\|\cap U_{\sigma/2,\eta_0/4}^-$ has its
nearest point $w\in\operatorname{graph}(u_j)$ inside the slightly larger
reference collar
$W_{3\sigma/4,\eta_0/3}^- := \{w\in\operatorname{graph}(u_j)\cap B_{3\sigma/8}(p_*): 0<d(w)<\eta_0/3\}$
(with $W_{3\sigma/4,\eta_0/3}^-\subset\partial P$ in Case~B since $u_1\equiv 0$),
and lies strictly inside the half-radius sheeting cylinder over $w$.
Moreover, for every $w\in W_{3\sigma/4,\eta_0/3}^-$,
the ambient sheeting cylinder $C_w$ of base radius $R_w := d(w)/3$ and
vertical half-height $h_w := d(w)/6$ sits compactly inside the buffered
larger cylinder $\widetilde C_w$ of base radius $\widetilde R_w := \frac{3}{8}d(w)$
and vertical half-height $\widetilde h_w := \frac{1}{5}d(w)$, which still lies
strictly inside the Whitney ball $B_{d(w)/2}(w)$ (or Whitney Fermi half-ball
$B_{d(w)/2}^{\mathrm F}(w)$ in Case~B, since
$(3/8)^2+(1/5)^2 = 289/1600 < 1/4$) and strictly inside
$U_{\sigma,\eta_0}^-\cap\operatorname{int}_{\mathrm{rel}}K_2(s)$. Because
$S_{r_0}$ is transverse to $\operatorname{graph}(u_j)$ at $p_*$, every
$w\in W_{3\sigma/4,\eta_0/3}^-$ lies within distance $\le C_0 d(w)$ of a seam
point $q(w)\in\operatorname{graph}(u_j)\cap S_{r_0}\cap B_{3\sigma/4}(p_*)$.
Translating the moving-center seam limit $m_j|T_{q_\infty}\operatorname{graph}(u_j)|$
by the bounded tangential offset $d(w)^{-1}(w-q(w))$ shows that the
rescalings $d(w)^{-1}(V^{**}_s - w)$ on the buffered cylinders
$\widetilde C_w\Subset U_{\sigma,\eta_0}^-\cap\operatorname{int}_{\mathrm{rel}}K_2(s)$
converge uniformly as $d(w)\downarrow 0$ to $m_j|T_{q_\infty}\operatorname{graph}(u_j)|$,
with all support of $V^{**}_s$ inside $\overline{C_w}\Subset\widetilde C_w$
contained in an $o(d(w))$-slab around $\operatorname{graph}(u_j)$. Because
$V^{**}_s = \lim_k|\tau_{k,s}^{**}|_{h_k}$ along its retained
convergent subsequence on $\operatorname{int}_{\mathrm{rel}}K_2(s)$,
where each $\tau_{k,s}^{**} = [T_{E_{k,s}^{**}}]$ is a
\emph{multiplicity-one, properly embedded, two-sided} local $h_k$-perimeter
minimizer (Step~1), the identical two-parameter contradiction argument shows
that for every $\delta_0>0$ there exists $\eta_1(\delta_0)\in(0,\eta_0]$
such that whenever $w\in W_{3\sigma/4,\eta_0/3}^-$ has
$d(w)<\eta_1(\delta_0)$, there exists $k_1(w)\ge k_0(s/2,7\rho/4)$ for which
for every $k\ge k_1(w)$ in that retained subsequence the support of
$\tau_{k,s}^{**}$ inside $\overline{C_w}$ decomposes over the half-radius
base of radius $R_w/2 = d(w)/6$ into $m_j$ smooth ordered $h_k$-minimal
graphs with scaled height $\le\delta_0 d(w)$ and gradient $\le\delta_0$:
indeed, if this failed along a sequence
$w_\ell\in W_{3\sigma/4,\eta_0/3}^-$ with $d(w_\ell)\downarrow 0$ and
arbitrarily late failing indices in the retained subsequence, selecting a
failing index $k_\ell\ge k_0(s/2,7\rho/4)$ sufficiently late that on the
buffered open cylinder
$\widetilde C_{w_\ell}\Subset U_{\sigma,\eta_0}^-\cap\operatorname{int}_{\mathrm{rel}}K_2(s)$
the rescaled metrics $d(w_\ell)^{-2}h_{k_\ell}$ are $2^{-\ell}$-close in
$C^\ell$ to $d(w_\ell)^{-2}h$ (hence converge smoothly to $g_{\mathrm{Euc}}$
as $\ell\to\infty$) while $d(w_\ell)^{-1}(|\tau_{k_\ell,s}^{**}|_{h_{k_\ell}}-w_\ell)$ is
$2^{-\ell}$-close in varifold distance (tested against all $1$-Lipschitz
varifold test functions compactly supported in the rescaled buffered cylinder
$\widetilde C := d(w_\ell)^{-1}(\widetilde C_{w_\ell}-w_\ell)$) to
$d(w_\ell)^{-1}(V^{**}_s-w_\ell)$ (which converges on $\widetilde C$ to
$m_j|T_{q_\infty}\operatorname{graph}(u_j)|$), the uniform local lower mass
bound for the $h_{k_\ell}$-free-boundary perimeter minimizers
$\tau_{k_\ell,s}^{**}$ (via two-center monotonicity in Step~2)
upgrades varifold convergence on the buffered
open cylinder $\widetilde C$ to Hausdorff support convergence on the closed
smaller cylinder $\overline{C} = d(w_\ell)^{-1}(\overline{C_{w_\ell}}-w_\ell)\Subset\widetilde C$
(ruling out any stray support approaching the top, bottom, or lateral faces
of $\overline{C_{w_\ell}}$ and confining the support inside $\overline{C}$ to
an $o(1)$-slab around $T_{q_\infty}\operatorname{graph}(u_j)$); applying
Theorem~\ref{exhaustion:blps_c}(1) (Step~3, $a_k\equiv 0$,
cf.\ \cite{SS81} in Case~A and \cite[Theorem~1.12(ii)]{BLPS26} in Case~B)
to this diagonal sequence of multiplicity-one two-sided minimizers on
$\overline{C}$ then gives smooth ordered graphical exhaustion over the
half-radius disk of radius $1/6$ with scaled height and gradient $o(1)$,
contradicting failure for large $\ell$. Shrinking $\eta_0$ accordingly, for each fixed
$w\in W_{3\sigma/4,\eta_0/3}^-$ passing $k\to\infty$ (with $h_k\to h$
smoothly on fixed $C_w$) decomposes $V^{**}_s$ over the half-radius base of
radius $R_w/2 = d(w)/6$ into $m_j$ smooth ordered $h$-minimal graphs over
$\operatorname{graph}(u_j)$ (counted with multiplicity, summing to $m_j$ by
mass convergence to $m_j|T_{q_\infty}\operatorname{graph}(u_j)|$), with
height $o(d(w))$ and gradient $o(1)$ as $d(w)\downarrow 0$. Patching these uniquely ordered sheets across overlaps of
the half-radius domains for all $w\in W_{3\sigma/4,\eta_0/3}^-$ defines
$m_j$ smooth ordered minimal graphs $v_1\le\dots\le v_{m_j}$ (counted with
multiplicity, with $0\le v_1\le\dots\le v_{m_1}$ in Case~B) on the entire
larger reference collar $W_{3\sigma/4,\eta_0/3}^-$, satisfying
$v_a(w)=o(d(w))$ and $|\nabla v_a(w)|=o(1)$ as $d(w)\downarrow 0$.
Extending each $v_a$ by $0$ across $S_{r_0}$ on
$\{w\in\operatorname{graph}(u_j)\cap B_{3\sigma/8}(p_*): -\eta_0/3<d(w)\le 0\}$
yields a $C^1$ weak solution $\tilde v_a$ across $S_{r_0}$ on
$W_{3\sigma/4,\eta_0/3} := \{w\in\operatorname{graph}(u_j)\cap B_{3\sigma/8}(p_*): |d(w)|<\eta_0/3\}$
of the smooth divergence-form difference elliptic PDE against $0$ (in
$\operatorname{int}\mathcal O$ for Case~A, or in the local ambient collar
extension of $B_\sigma^{\mathrm F}(p_*)$ for Case~B since
$H_{\partial_0\mathcal O}\equiv 0$ on $B_\sigma^{\mathrm F}(p_*)\cap\partial_0\mathcal O$
by~(W1) of $V^*$) with continuous conormal flux across $S_{r_0}$. By
interior elliptic regularity and unique continuation on
$W_{3\sigma/4,\eta_0/3}$, we obtain $\tilde v_a\equiv 0$ on the entire
reference collar $W_{3\sigma/4,\eta_0/3}^-$. Finally, since every point of
$\operatorname{spt}\|V^{**}_s\|\cap U_{\sigma/2,\eta_0/4}^-$ has its nearest
point $w\in W_{3\sigma/4,\eta_0/3}^-$ and lies inside the half-radius
sheeting cylinder over $w$ (where $V^{**}_s$ is represented by the $m_j$
graphs $v_1=\dots=v_{m_j}\equiv 0$), restricting to $U_{\sigma/2,\eta_0/4}^-$
yields $V^{**}_s = m_j|\operatorname{graph}(u_j)|$ on the nonempty
relatively open patch $U_{\sigma/2,\eta_0/4}^-$.

For each $j$, because $\dim_{\mathcal H}(\operatorname{Sing}V^{**}_s)\le n-7$
has codimension at least $7$ in the smooth $n$-manifold
$\operatorname{graph}(u_j)\cap A^{\mathrm F}(y;3\rho/8,r_0)$ (and at least
$6$ in $\partial\operatorname{graph}(u_j)$), the complement
$M_j := (\operatorname{graph}(u_j)\cap A^{\mathrm F}(y;3\rho/8,r_0))\setminus\operatorname{Sing}(V^{**}_s)$
is connected. Let
$\Omega_j := \{x\in M_j : V^{**}_s = m_j|\operatorname{graph}(u_j)| \text{ near } x\}$.
Then $\Omega_j$ is nonempty (containing $U_{\sigma/2,\eta_0/4}^-\cap M_j$) and
open in $M_j$; every $x_0\in\overline{\Omega_j}\cap M_j$ lies in
$\operatorname{spt}\|V^{**}_s\|\setminus\operatorname{Sing}(V^{**}_s)=\operatorname{reg}(V^{**}_s)$,
where $V^{**}_s$ is locally a constant-multiplicity smooth connected minimal
hypersurface agreeing with $m_j|\operatorname{graph}(u_j)|$ on a nonempty
open subset near $x_0$, so smooth elliptic unique continuation forces
$x_0\in\Omega_j$. Thus $\Omega_j = M_j$, giving $V^{**}_s\ge V^*$ on
$A^{\mathrm F}(y;3\rho/8,r_0)$ (since $\mathcal H^n(\operatorname{Sing}V^{**}_s)=0$
and the sheets $\operatorname{graph}(u_j)$ are pairwise disjoint), and since
$V^{**}_s = V^*$ on $\{\rho_y^{\mathrm F}>r_0\}$ while $V^*$ has zero mass
on $S_{r_0}$, we have $R := V^{**}_s - V^*\ge 0$ on the entire annulus
$A^{\mathrm F}(y;3\rho/8,7\rho/8)$ with $R\equiv 0$ on $\{\rho_y^{\mathrm F}>r_0\}$.
If $\operatorname{spt}\|R\|\cap A^{\mathrm F}(y;3\rho/8,7\rho/8)\neq\emptyset$
(including the case where $\operatorname{spt}\|R\|$ is supported solely on
the gluing sphere $S_{r_0}$), pick $r_1\in(3\rho/8,r_0)$ such that
$\operatorname{spt}\|R\|\cap\overline{A^{\mathrm F}}(y;r_1,r_0)\neq\emptyset$
and let
$r_{\max} := \max\{\rho_y^{\mathrm F}(z) : z\in\operatorname{spt}\|R\|\cap\overline{A^{\mathrm F}}(y;r_1,r_0)\}\in(r_1,r_0]$,
attained at some $z_*$. Fix a small radius $\delta>0$ with
$B_\delta^{\mathrm F}(z_*)\Subset A^{\mathrm F}(y;3\rho/8,7\rho/8)$
(or $B_\delta(z_*)\Subset\operatorname{int}P\cap A^{\mathrm F}(y;3\rho/8,7\rho/8)$
if $z_*\in\operatorname{int}P$). On $B_\delta^{\mathrm F}(z_*)$ we have
$\operatorname{spt}\|R\|\subset\{\rho_y^{\mathrm F}\le r_{\max}\}$ (even
when $r_{\max}=r_0$, since $R\equiv 0$ on $\{\rho_y^{\mathrm F}>r_0\}$). Set
$\tilde w := (\rho_y^{\mathrm F})^2 - r_{\max}^2 - \sigma(\rho_{z_*}^{\mathrm F})^4$
(or $-\sigma\operatorname{dist}_h(\cdot,z_*)^4$ if $z_*\in\operatorname{int}P$)
with $\sigma>0$ small enough that $\tilde w$ remains strictly convex on
$B_\delta^{\mathrm F}(z_*)$, and choose $\eta\in(0,\frac{1}{16}\sigma\delta^4)$
and a smooth radial cutoff $\chi\in C_c^\infty(B_\delta^{\mathrm F}(z_*))$
equal to $1$ on $B_{\delta/2}^{\mathrm F}(z_*)$. Then on
$\operatorname{spt}\|R\|\cap B_\delta^{\mathrm F}(z_*)$, the support of
$\psi(\tilde w)$ (where $\psi(\tau)=\exp(-1/(\tau+\eta))$ for $\tau>-\eta$
and $0$ otherwise) lies strictly inside $B_{\delta/2}^{\mathrm F}(z_*)$
where $\chi\equiv 1$, so the compactly supported tangential barrier field
$X := \chi\,\psi(\tilde w)\nabla\tilde w\in\mathfrak X^{\mathrm{tan}}_c(A^{\mathrm F}(y;3\rho/8,7\rho/8))$
yields $\delta_h R(X) > 0$, contradicting free-boundary stationarity of $R$.
Therefore $R\equiv 0$, i.e.\ $V^{**}_s = V^*$ identically on
$A^{\mathrm F}(y;3\rho/8,7\rho/8)$ (including on $S_{r_0}$) for all
$s\in(0,\rho/4)$.

Because $K_2(s)\Subset B_{7\rho/8}^{\mathrm F}(y)$ and $V^{**}_s = V^*$ on
$A^{\mathrm F}(y;3\rho/8,7\rho/8)$, localized mass equality of $V^{**}_s$
gives $\|V^{**}_s\|(B_{r_0}^{\mathrm F}(y)) = \|V^*\|(B_{r_0}^{\mathrm F}(y)) \le \|V^*\|(B_{3\rho/2}^{\mathrm F}(y)) = \|V\|(B_{3\rho/2}^{\mathrm F}(y))$.
To pass to $s\downarrow 0$ without applying Theorem~\ref{exhaustion:blps_c}(1)
to weighted limits, choose a sequence $s_\ell\downarrow 0$ and a compact
exhaustion $K_1\Subset K_2\Subset\dots\uparrow B_{r_0}^{\mathrm F}(y)\setminus\{y\}$
with $K_\ell\Subset A^{\mathrm F}(y;s_\ell,r_0)$. Support the cutoff
for $K_\ell$ inside this open annulus. For each $\ell$, choose
$k_\ell\ge k_0(s_\ell/2,7\rho/4)$ sufficiently large that the original
\emph{multiplicity-one, two-sided, proper, full-scalar-stable} minimizing
phase boundaries
$\Sigma_\ell := \operatorname{reg}\bigl(\overline{\partial^* E^{**}_{k_\ell,s_\ell}\cap\operatorname{int}P_{k_\ell}}\bigr)\cap\operatorname{int}_{\mathrm{rel}}K_2(s_\ell)$
from Step~1 satisfy
$\mathbf F_{K_\ell,h_{k_\ell}}(|\tau^{**}_{k_\ell,s_\ell}|, V^{**}_{s_\ell}) < 2^{-\ell}$
and $h_{k_\ell}\to h$ smoothly in $C^\infty$. Applying
Theorem~\ref{exhaustion:blps_c}(1) ($a_k\equiv 0$) on each fixed compact
$K_m$ to the multiplicity-one two-sided sequence $\{\Sigma_\ell\}_{\ell\ge m}$
(and exhausting $B_{r_0}^{\mathrm F}(y)\setminus\{y\}$) yields a
subsequential limit $\widetilde V = \lim_\ell V^{**}_{s_\ell}$ on
$B_{r_0}^{\mathrm F}(y)\setminus\{y\}$ that is an optimal-regularity,
full-scalar-stable integral $n$-varifold satisfying~(W1) and
$\widetilde V = V^*$ on $A^{\mathrm F}(y;3\rho/8,r_0)$. By the intrinsic Fermi-ball boundary monotonicity formula derived in Step~4
of Theorem~\ref{exhaustion:blps_c} (cf.\ \cite[Theorem~3.4]{GLZ20}) applied
to $V^{**}_s$ at $y$, we have the uniform estimate
\[
 \|V^{**}_s\|(B_r^{\mathrm F}(y))
 \le e^{C\rho}\Bigl(\frac{r}{r_0}\Bigr)^n \|V^*\|(B_{r_0}^{\mathrm F}(y))
 \le e^{C\rho}\Bigl(\frac{r}{r_0}\Bigr)^n \|V\|(B_{3\rho/2}^{\mathrm F}(y))
\]
for all $0<s<r<r_0$, which rules out mass concentration at $\{y\}$ as
$s\downarrow 0$ and gives both
$\|\widetilde V\|(B_{r_0}^{\mathrm F}(y)) = \|V^*\|(B_{r_0}^{\mathrm F}(y))$
and $\|\widetilde V\|(B_r^{\mathrm F}(y))\le C r^n$. Since
$\mathcal H^{n-2}(\{y\})=0$, stationarity of $\widetilde V$ extends across
$\{y\}$ (with $\|\widetilde V\|(\{y\})=0$) by \cite[Proposition~B.5]{BLPS26}.
Likewise, as $\rho_\nu\downarrow 0$ along the blow-up sequence for
$\mathbf C$ (passing to a subsequence with
$r_{0,\nu}/\rho_\nu\to\hat r_0\in[5/8,3/4]$), define the compact annular
exhaustion
$L_m := \overline{A^+}(0; 2^{-m}, \hat r_0 - 2^{-m}) \Subset B_{\hat r_0}^+(0)\setminus\{0\}$
($m\ge 4$) and pass to a further subsequence in $\nu$ so that
$r_{0,\nu}/\rho_\nu > \hat r_0 - 2^{-\nu-1}$ (retaining a compact outer
annular buffer of width $\ge 2^{-\nu-1}$ between $L_\nu$ and
$\partial^+ B_{r_{0,\nu}/\rho_\nu}^+(0)$ for every $\nu$);
for each $\nu$ select $s_\nu\downarrow 0$ small enough ($s_\nu/\rho_\nu < 2^{-\nu-1}$)
and then $k_\nu$ large enough that on $L_\nu$ the rescaled metrics
$\rho_\nu^{-2}h_{k_\nu}$ are $2^{-\nu}$-close in $C^\nu$ to
$\rho_\nu^{-2}h$ (hence converge to $g_{\mathrm{Euc}}$ in
$C^\infty_{\mathrm{loc}}(B_{\hat r_0}^+(0)\setminus\{0\})$) while the
rescaled \emph{multiplicity-one, two-sided, proper, full-scalar-stable}
minimizing phase boundaries $\rho_\nu^{-1}\Sigma_{k_\nu,s_\nu}$ approximate
$\rho_\nu^{-1}\widetilde V_{\rho_\nu}$ within $2^{-\nu}$ against all
$1$-Lipschitz varifold test functions compactly supported inside the
buffered open annulus $\operatorname{int}_{\mathrm{rel}}(L_\nu)$ (avoiding
any implicit zero-mass assumption on $\partial L_\nu$).
Applying Theorem~\ref{exhaustion:blps_c}(1) ($a_k\equiv 0$) to this
diagonal multiplicity-one two-sided sequence on each $L_m$ yields a
subsequential limit $\widetilde V_\infty$ of
$\rho_\nu^{-1}\widetilde V_{\rho_\nu}$ on $B_{\hat r_0}^+(0)\setminus\{0\}$
that has optimal regularity on $B_{\hat r_0}^+(0)\setminus\{0\}$, extends
as a free-boundary stationary varifold across $\{0\}$ (with
$\|\widetilde V_\infty\|(\{0\})=0$) by \cite[Proposition~B.5]{BLPS26}, and
agrees with $\mathbf C$ on $A^+(0;3/8,\hat r_0)$ (since
$\rho_\nu^{-1}\widetilde V_{\rho_\nu}=\rho_\nu^{-1}V^*_{\rho_\nu}\to\mathbf C$
on $A^+(0;3/8,R_\nu)$ where $R_\nu := r_{0,\nu}/\rho_\nu\in(5/8,3/4)$).
To establish exact mass equality without passing across the moving sphere
$\partial^+ B_{R_\nu}^+(0)$, fix the radius $t = 1/2\in(3/8,5/8)$. For each
$\nu$, since $R_\nu > 5/8 > 1/2$ and
$\rho_\nu^{-1}\widetilde V_{\rho_\nu} = \rho_\nu^{-1}V^*_{\rho_\nu}$
identically on $B_{R_\nu}^+(0)\setminus B_{1/2}^+(0)\subset A^+(0;3/8,R_\nu)$,
subtracting that common outer-annulus mass from the finite-index identity
$\|\rho_\nu^{-1}\widetilde V_{\rho_\nu}\|_{\rho_\nu^{-2}h}(B_{R_\nu}^+(0)) = \|\rho_\nu^{-1}V^*_{\rho_\nu}\|_{\rho_\nu^{-2}h}(B_{R_\nu}^+(0))$
yields the fixed-radius identity
$\|\rho_\nu^{-1}\widetilde V_{\rho_\nu}\|_{\rho_\nu^{-2}h}(B_{1/2}^+(0)) = \|\rho_\nu^{-1}V^*_{\rho_\nu}\|_{\rho_\nu^{-2}h}(B_{1/2}^+(0))$.
On $B_{1/2}^+(0)$, the uniform density bound
$\|\rho_\nu^{-1}\widetilde V_{\rho_\nu}\|_{\rho_\nu^{-2}h}(B_r^+(0))\le C r^n$
rules out mass concentration at $\{0\}$, while on the open annulus
$A^+(0;3/8,5/8)$ containing the fixed sphere $\partial^+ B_{1/2}^+(0)$ we
have $\rho_\nu^{-1}\widetilde V_{\rho_\nu}=\rho_\nu^{-1}V^*_{\rho_\nu}\to\mathbf C$
with $\|\mathbf C\|(\partial^+ B_{1/2}^+(0))=0$ (as $\mathbf C$ is conical),
ruling out mass concentration on $\partial^+ B_{1/2}^+(0)$; on the right-hand
side, because $\rho_\nu^{-1}V^*_{\rho_\nu}$ agrees with $\rho_\nu^{-1}V$ on
$B_{1/4}^+(0)$ and satisfies
$\|\rho_\nu^{-1}V^*_{\rho_\nu}\|_{\rho_\nu^{-2}h}(B_{3/2}^+(0)) = \|\rho_\nu^{-1}V\|_{\rho_\nu^{-2}h}(B_{3/2}^+(0))$,
Step~2's Euclidean monotonicity rigidity yields
$\rho_\nu^{-1}V^*_{\rho_\nu}\rightharpoonup\mathbf C$ on all of $B_{3/2}^+(0)$
with zero mass concentration on both the inner seam $\partial^+ B_{1/4}^+(0)$
and $\partial^+ B_{1/2}^+(0)$ (so
$\|\rho_\nu^{-1}V^*_{\rho_\nu}\|_{\rho_\nu^{-2}h}(B_{1/2}^+(0))\to\|\mathbf C\|(B_{1/2}^+(0))$).
Passing $\nu\to\infty$ therefore gives
$\|\widetilde V_\infty\|(B_{1/2}^+(0)) = \|\mathbf C\|(B_{1/2}^+(0))$.
Adding the identical mass on $B_{\hat r_0}^+(0)\setminus B_{1/2}^+(0)\subset A^+(0;3/8,\hat r_0)$
(where $\widetilde V_\infty = \mathbf C$) yields
$\|\widetilde V_\infty\|(B_{\hat r_0}^+(0)) = \|\mathbf C\|(B_{\hat r_0}^+(0))$;
by the same open-closed unique continuation argument on the connected
manifold $(B_{\hat r_0}^+(0)\cap\operatorname{spt}\|\mathbf C\|)\setminus(\operatorname{Sing}\widetilde V_\infty\cup\{0\})$,
$\widetilde V_\infty\ge\mathbf C$ on $B_{\hat r_0}^+(0)$, and mass equality
forces $\widetilde V_\infty = \mathbf C$ on all of $B_{\hat r_0}^+(0)$.
Choosing $\rho$ sufficiently small therefore ensures that $\widetilde V$ is
arbitrarily varifold-close to $\mathbf C$ on $B_{5\rho/8}^{\mathrm F}(y)$.
Set the closed exceptional set $\mathcal S := \operatorname{Sing}\widetilde V\cup\{y\}$,
which satisfies $\dim_{\mathcal H}(\mathcal S)\le n-7$ (hence
$\mathcal H^{n-2}(\mathcal S)=0$). We remove $\{y\}$ in the following
non-circular sequence:
\begin{enumerate}
\item[(1)] On the punctured regular locus
$\operatorname{reg}(\widetilde V)\cap(B_{5\rho/8}^{\mathrm F}(y)\setminus\mathcal S) = (\operatorname{spt}\|\widetilde V\|\cap B_{5\rho/8}^{\mathrm F}(y))\setminus\mathcal S$,
Step~1 and the synchronized punctured exhaustion above give smooth embeddedness
up to $\partial_0\mathcal O$, geometric minimality~(W1), and full unrestricted
free-boundary scalar stability~\eqref{core:stab} (for tests compactly supported
away from $\mathcal S$).
\item[(2)] Because $\dim_{\mathcal H}(\mathcal S)\le n-7$, each connected
component of $(\operatorname{spt}\|\widetilde V\|\cap B_{5\rho/8}^{\mathrm F}(y))\setminus\mathcal S$
is two-sided by the pushed-loop argument of Theorem~\ref{core:maxp} (Step~1,
accommodating interior touching points) and carries constant positive integer
multiplicity (by the local horizontal-field constancy argument below, with no
compact-support assumption). Passing to the unit-weight support
$\widetilde\Sigma := \operatorname{spt}\|\widetilde V\|\cap B_{5\rho/8}^{\mathrm F}(y)$
removes multiplicities componentwise outside $\mathcal S$; since
$\|\widetilde\Sigma\|\le\|\widetilde V\|$, both the local area bound
$\|\widetilde\Sigma\|(B_r^{\mathrm F}(z))\le C r^n$ and the small height and
tilt-excess bounds around $\mathbf C$ transfer directly from $\widetilde V$ to
$\widetilde\Sigma$.
\item[(3)] Because $\widetilde\Sigma\setminus\mathcal S$ is smoothly embedded
up to $\partial_0\mathcal O$, two-sided, geometrically minimal ($H_h\equiv 0$
on $\operatorname{reg}_i(\widetilde\Sigma\setminus\mathcal S)$ including any
touching points, and orthogonal to $\partial_0\mathcal O$ along
$\operatorname{reg}_b(\widetilde\Sigma\setminus\mathcal S)$), and satisfies
full unrestricted free-boundary scalar stability~\eqref{core:stab} on
$\widetilde\Sigma\setminus\mathcal S$ while $\mathcal H^{n-2}(\mathcal S)=0$
with local $O(r^n)$ area growth, \cite[Proposition~B.5]{BLPS26} extends
free-boundary stationarity of the unit-weight varifold $|\widetilde\Sigma|$
across the entire closed exceptional set $\mathcal S$ (including $\{y\}$).
\item[(4)] This supplies all local hypotheses needed to apply the local
buffered-cylinder sheeting argument of Theorem~\ref{exhaustion:blps_c}(1)
(Step~3 with constant sequence $\Sigma_k\equiv\widetilde\Sigma$ and
$a_k\equiv 0$, which establishes the local cylinder forms of
\cite[Theorems~1.12(ii) and 1.15(ii)]{BLPS26} and \cite{SS81} directly on
each buffered cylinder without requiring a global immersion in all of $M$)
directly to the singular hypersurface $\widetilde\Sigma$ whose closed
exceptional set $\mathcal S$ still contains $\{y\}$ (requiring no a priori
regularity or stability test through $y$), respecting the half-radius $R/2$
conclusion, vertical confinement, and geometric scale thresholds. Specifically,
in rescaled coordinates on $B_{5/8}^+(0)$, fix $\gamma_0\in(0,1/16]$ below the
geometric radius threshold of Step~3 of Theorem~\ref{exhaustion:blps_c}(1)
(cf.\ \cite[Theorems~1.12(ii) and 1.15(ii)]{BLPS26}):
\begin{itemize}
\item in the boundary-parallel case ($\mathbf C = Q|T_y\partial P|$), choose
a finite $\gamma_0/4$-net $\{x_a\}$ of $\overline{B_{1/2}^n(0)}\subset T_y\partial P$
and place boundary-centered cylinders $B_{\gamma_0}^n(x_a)\times[0,\gamma_0)$
strictly inside $B_{5/8}^+(0)$ (since $1/2+\sqrt{2}\gamma_0<5/8$); applying
Step~3 of Theorem~\ref{exhaustion:blps_c}(1) ($a_k\equiv 0$, cf.\
\cite[Theorem~1.12(ii)]{BLPS26}) yields smooth ordered minimal graphs over the
overlapping half-radius bases $B_{\gamma_0/2}^n(x_a)$, which genuinely cover
$\overline{B_{1/2}^n(0)}$ (with $\gamma_0/4$ overlap margin);
\item in the boundary-orthogonal case ($\mathbf C = Q|H_y|$), choose a finite
$\gamma_0/4$-net $\{x_a\}$ of the free-boundary edge
$\overline{B_{1/2}^{n-1}(0)}\subset\partial H_y$ with boundary-centered
half-cylinders of base radius $\gamma_0$ and height $\gamma_0$ strictly inside
$B_{5/8}^+(0)$, so Step~3 of Theorem~\ref{exhaustion:blps_c}(1) ($a_k\equiv 0$,
cf.\ \cite[Theorem~1.15(ii)]{BLPS26}) yields smooth orthogonal
minimal graphs over the half-radius half-disks of radius $\gamma_0/2$, which
genuinely cover $\{|x'|\le 1/2,\,0\le x_{n+1}\le\gamma_0/4\}$ (since
$\sqrt{(\gamma_0/4)^2+(\gamma_0/4)^2} = \frac{\sqrt{2}}{4}\gamma_0 < \gamma_0/2$);
and choose a finite $\gamma_1/4$-net ($\gamma_1 := \gamma_0/8$) of the compact
interior portion $\{x\in H_y : |x|\le 1/2,\, x_{n+1}\ge\gamma_0/4\}$ with
strictly interior cylinders of base radius $\gamma_1$ and height $\gamma_1$
inside $B_{5/8}^+(0)\cap\operatorname{int}(\mathbb R^{n+1}_+)$, so interior
sheeting (Theorem~\ref{exhaustion:blps_c}(1) / \cite{SS81}) yields smooth
minimal graphs over the half-radius interior disks of radius $\gamma_1/2$,
which genuinely cover the interior portion.
\end{itemize}
Because the union $K_{\mathrm{cyl}}\Subset B_{5/8}^+(0)\subset B_{\hat r_0}^+(0)$
of the closures of these finitely many buffered cylinders is a fixed compact
subset strictly inside the open ball $B_{5/8}^+(0)\subset B_{\hat r_0}^+(0)$
(where $\hat r_0 \ge 5/8$), local Hausdorff convergence
$\rho_\nu^{-1}\operatorname{spt}\|\widetilde V_{\rho_\nu}\|\to\operatorname{spt}\|\mathbf C\|$
on $B_{\hat r_0}^+(0)$ along the selected blow-up subsequence $\rho_\nu\downarrow 0$
places $\rho_\nu^{-1}\operatorname{spt}\|\widetilde V_{\rho_\nu}\|\cap K_{\mathrm{cyl}}$
inside an $o_\nu(1)$-slab around $\operatorname{spt}\|\mathbf C\|$ (well
inside the vertical confinement margin of every cylinder in $K_{\mathrm{cyl}}$)
for all sufficiently large $\nu$ (fixing such a small $\rho=\rho_\nu$).
\item[(5)] Patching the uniquely ordered sheets across the open overlaps
(reattaching the constant integer multiplicities on each sheet and passing
$o_\rho(1)$ rescaled $C^2$ bounds through overlaps) decomposes $\widetilde V$
on a sheeting domain containing $B_{\rho/2}^{\mathrm F}(y)$ (which overlaps
$A^{\mathrm F}(y;3\rho/8,\rho/2)$ where $V^{**}_s = \widetilde V$ is already
known) as a finite union $\widetilde V = \sum_{j=1}^r m_j'|\Sigma_j|$ of
pairwise disjoint strictly ordered smooth minimal graphs (recovering
smoothness across $\{y\}$ and satisfying~(W1)) with rescaled $C^2$ norms
$o_\rho(1)$; and
\item[(6)] once each sheet $\Sigma_j$ is smooth across $\{y\}$ with $O(r^n)$
area growth ($n\ge 7 > 2$), standard logarithmic $2$-capacity cutoffs around
$\{y\}$ (as at the end of Step~4 below) extend full scalar
stability~\eqref{core:stab} to all tests through $\{y\}$.
\end{enumerate} On each rescaled sheet
$\rho^{-1}\Sigma_j$, the small $C^2$ bound makes the squared Fermi radius
$w\mapsto \rho^{-2}(\rho_y^{\mathrm F}(w))^2$ strictly convex (Hessian
$2g_{\mathrm{Euc}}+o_\rho(1)$), so for every $s\in(0,\rho/4)$ the sublevel
set $\Sigma_j\cap\overline{B_s^{\mathrm F}}(y)$ is either empty, a single
point (at its unique minimum), or a strictly convex disk/half-disk strictly
inside $\Sigma_j\cap B_{\rho/2}^{\mathrm F}(y)$; hence in every case the
annular truncation $\Sigma_j\cap A^{\mathrm F}(y;s,\rho/2)$ is connected
($n\ge 7$), and deleting $\operatorname{Sing}V^{**}_s$ (codimension $\ge 7$)
preserves connectedness. Applying the exact same open-closed unique
continuation on each connected punctured sheet
$(\Sigma_j\cap A^{\mathrm F}(y;s,\rho/2))\setminus\operatorname{Sing}V^{**}_s$
(starting from the overlap $A^{\mathrm F}(y;3\rho/8,\rho/2)$) and the
strictly convex Fermi-sphere barrier on the residual $V^{**}_s - \widetilde V$
yields $V^{**}_s = \widetilde V$ identically on $A^{\mathrm F}(y;s,\rho/2)$.

Finally, set $\mathbf\Sigma := \bigcup_{j=1}^r\Sigma_j$ and
$X := \operatorname{spt}\|V\|\cap(B_{\rho/4}^{\mathrm F}(y)\setminus\mathbf\Sigma)$.
We prove $X=\emptyset$. First, for every $s\in(0,\rho/4)$,
$\operatorname{spt}\|V\llcorner B_s^{\mathrm F}(y)\|\cap\partial^+ B_s^{\mathrm F}(y)\subset\mathbf\Sigma$:
otherwise a point $z_*\in\operatorname{spt}\|V\llcorner B_s^{\mathrm F}(y)\|\cap\partial^+ B_s^{\mathrm F}(y)\setminus\mathbf\Sigma$
satisfies $z_*\in\operatorname{spt}\|V^{**}_s\|$ (since $V^{**}_s = V$ on
$B_s^{\mathrm F}(y)$) while $V^{**}_s = \widetilde V = 0$ on
$B_\epsilon^{\mathrm F}(z_*)\setminus\overline{B_s^{\mathrm F}}(y)$ for small
$\epsilon$, so $\operatorname{spt}\|V^{**}_s\|\cap B_\epsilon^{\mathrm F}(z_*)\subset\{\rho_y^{\mathrm F}\le s\}$;
testing free-boundary stationarity of $V^{**}_s$ with the localized vector
field $\chi\,\psi(\tilde w)\nabla\tilde w\in\mathfrak X^{\mathrm{tan}}_c(B_\epsilon^{\mathrm F}(z_*))$,
where $\tilde w := (\rho_y^{\mathrm F})^2 - s^2 - \sigma(\rho_{z_*}^{\mathrm F})^4$
(or $-\sigma\operatorname{dist}_h(\cdot,z_*)^4$ if $z_*\in\operatorname{int}P$,
preserving $\partial_t\tilde w|_{t=0}=0$),
$\chi\in C_c^\infty(B_\epsilon^{\mathrm F}(z_*),[0,1])$ satisfies
$\chi\equiv 1$ on $B_{\epsilon/2}^{\mathrm F}(z_*)$ (with
$\partial_t\chi|_{t=0}=0$ if $z_*\in\partial P$), and
$\psi(\tau)=\exp(-1/(\tau+\eta))$ for $\tau>-\eta$ ($0$ otherwise) with
$\eta\in(0,\sigma(\epsilon/2)^4/2)$ so that $\psi(\tilde w)\equiv 0$ on
$\operatorname{spt}\|V^{**}_s\|\cap\operatorname{supp}(\nabla\chi)$
(where $\rho_y^{\mathrm F}\le s$ and $\rho_{z_*}^{\mathrm F}\ge\epsilon/2$
give $\tilde w\le -\sigma(\epsilon/2)^4<-\eta$), gives
$\delta_h V^{**}_s(\chi\,\psi(\tilde w)\nabla\tilde w)>0$, a contradiction.
Consequently, for every $x\in X' := X\setminus\{y\}$ (so $s=\rho_y^{\mathrm F}(x)\in(0,\rho/4)$),
we have $x\notin\operatorname{spt}\|V\llcorner B_s^{\mathrm F}(y)\|$, meaning
$\rho_y^{\mathrm F}\ge \rho_y^{\mathrm F}(x)$ on $X'\cap B_{\delta_x}(x)$ for
some open ball $B_{\delta_x}(x)$. Thus $\rho_y^{\mathrm F}$ attains a local
minimum at every point of $X'$. Since $X'$ is second-countable, the image
$\rho_y^{\mathrm F}(X')=\{s_1,s_2,\dots\}$ is at most countable. If
$X'\neq\emptyset$, then since $X'$ is locally compact Hausdorff, the Baire
category theorem yields an open ball
$B_\epsilon(x_0)\Subset B_{\rho/4}^{\mathrm F}(y)\setminus(\mathbf\Sigma\cup\{y\})$
with $x_0\in X'$ and $\operatorname{spt}\|V\|\cap B_\epsilon(x_0)\subset\partial^+ B_{s_0}^{\mathrm F}(y)$
for a single $s_0>0$. Setting $w := (\rho_y^{\mathrm F})^2 - s_0^2$, we have
$T_x V\subset T_x(\partial^+ B_{s_0}^{\mathrm F}(y)) = (\nabla w)^\perp$
$\|V\|$-a.e.\ in $B_\epsilon(x_0)$, so for any nonnegative cutoff
$\chi\in C_c^\infty(B_\epsilon(x_0))$ with $\chi(x_0)=1$,
$\chi\nabla w\in\mathfrak X^{\mathrm{tan}}$ has vanishing $\langle\nabla^T\chi,\nabla w\rangle$
term and satisfies
$0 = \delta_h V(\chi\nabla w) = \int\chi\operatorname{tr}_T\nabla^2 w\,d\|V\|\ge n\int\chi\,d\|V\|>0$,
a contradiction. Hence $X'=\emptyset$, so $X\subset\{y\}$. If $y\in X$, then
since $\mathbf\Sigma$ is closed in $B_{\rho/4}^{\mathrm F}(y)$, $y$ would be
an isolated point of $\operatorname{spt}\|V\|$ carrying positive point mass
$\|V\|(\{y\})>0$, contradicting rectifiability (Step~2) and the upper mass
bound $\|V\|(B_r^{\mathrm F}(y))\le C r^n\to 0$ as $r\downarrow 0$.
Therefore $X=\emptyset$, so
$\operatorname{spt}\|V\|\cap B_{\rho/4}^{\mathrm F}(y)\subset\mathbf\Sigma = \bigcup_{j=1}^r\Sigma_j$.
Because the smooth connected minimal sheets $\Sigma_1,\dots,\Sigma_r$ are
pairwise disjoint and $y\in\operatorname{spt}\|V\|$, there is a unique
sheet $\Sigma_{j_0}$ passing through $y$; choosing $\rho'\in(0,\rho/4)$
smaller than the distance from $y$ to $\bigcup_{j\neq j_0}\Sigma_j$ gives
$\operatorname{spt}\|V\|\cap B_{\rho'}^{\mathrm F}(y)\subset\Sigma_{j_0}$.
Because $\Sigma_{j_0}$ is a smooth minimal hypersurface, the integer
density $\theta$ of $V\llcorner B_{\rho'}^{\mathrm F}(y) = \theta|\Sigma_{j_0}\cap B_{\rho'}^{\mathrm F}(y)|$
(possibly a priori vanishing on part of $\Sigma_{j_0}$) is locally constant:
away from interior touching points (on
$\operatorname{int}(\Sigma_{j_0})\setminus\operatorname{Touch}(\Sigma_{j_0})$,
noting $\mathcal H^n(\partial\Sigma_{j_0})=0$) this is Allard's constancy
theorem \cite[Theorem~4.6(3)]{All72}, while near any interior touching point write
$\Sigma_{j_0}$ in Fermi coordinates $(y^1,\dots,y^n,t)$ as a smooth minimal
graph $\{t=u(y)\}$ ($u\ge 0$). Given any smooth compactly supported
intrinsic tangent field $W\in C_c^\infty(\Sigma_{j_0}\cap B_{\rho'}^{\mathrm F}(y), T\Sigma_{j_0})$,
write $W(y,u(y)) = \sum_a W^a(y)\partial_{y^a} + W^t(y)\partial_t$ and
$\nu_{\Sigma_{j_0}}(y,u(y)) = \sum_a \nu^a(y)\partial_{y^a} + \nu^t(y)\partial_t$;
since $\Sigma_{j_0}$ is a smooth graph over $\partial P$, we have
$\nu^t(y)\neq 0$ everywhere. Setting $f(y) := -W^t(y)/\nu^t(y)$, the
horizontal field $Y(y) := \sum_a(W^a(y)+f(y)\nu^a(y))\partial_{y^a}$ has
identically zero $\partial_t$-component. Multiplying by a smooth ambient
cutoff $\eta(y,t)\in C_c^\infty(B_{\rho'}^{\mathrm F}(y))$ equal to $1$ on a
neighborhood of $\operatorname{supp}(W)\subset\Sigma_{j_0}\cap B_{\rho'}^{\mathrm F}(y)$,
the ambient vector field $X(y,t) := \eta(y,t)Y(y)$ is smooth, compactly
supported in $B_{\rho'}^{\mathrm F}(y)$, and literally tangent to
$\partial P = \{t=0\}$ everywhere ($X\in\mathfrak X^{\mathrm{tan}}(P)$). Along $\Sigma_{j_0}=\{t=u(y)\}$,
$X = W + f\nu_{\Sigma_{j_0}}$ has tangential projection $X^\top = W$ and
normal part $X^\perp = f\nu_{\Sigma_{j_0}}$; since $\Sigma_{j_0}$ is
geometrically minimal ($H_{\Sigma_{j_0}}\equiv 0$ by~(W1)),
$\operatorname{div}_{\Sigma_{j_0}} X = \operatorname{div}_{\Sigma_{j_0}} W - h(X^\perp,\vec H_{\Sigma_{j_0}}) = \operatorname{div}_{\Sigma_{j_0}} W$.
Thus $0 = \delta_h V(X) = \int_{\Sigma_{j_0}}\theta\,\operatorname{div}_{\Sigma_{j_0}} W\,d\mathcal H^n$
for every $W\in C_c^\infty(\Sigma_{j_0}\cap B_{\rho'}^{\mathrm F}(y), T\Sigma_{j_0})$,
forcing $\theta\equiv\theta_{j_0}$ (a positive integer, since
$y\in\operatorname{spt}\|V\|$) everywhere on the connected hypersurface
$\Sigma_{j_0}\cap B_{\rho'}^{\mathrm F}(y)$. In particular, $y\in\operatorname{reg}(V)$
and $V$ inherits~(W1) everywhere on $\operatorname{reg}(V)$, with
$\operatorname{Sing}V\subset\mathcal S_{\mathrm{nf}}$ and
$\dim_{\mathcal H}(\operatorname{Sing}V)\le n-7$.

\smallskip
\noindent\emph{Step 4: Discreteness for $n=7$ and local full scalar stability~(W2).}
To prove discreteness of $\operatorname{Sing}V$ when $n=7$, suppose
$y_j\in\operatorname{Sing}V$ are distinct points converging to
$y\in\operatorname{Sing}V$, put $r_j := \rho_y^{\mathrm F}(y_j)\downarrow 0$,
and dilate $V$ about $y$ by $r_j^{-1}$ to obtain rescaled varifolds
$V_j'\to\mathbf C\in\operatorname{VarTan}(V,y)$ (in rescaled metrics
$h'_j\to g_{\mathrm{Euc}}$) and rescaled singular points
$\tilde y_j\to w_\infty$ with $|w_\infty|=1$. By Step~2,
$\dim_{\mathcal H}(\operatorname{Sing}\mathbf C)\le 0$, so by homogeneity
$\operatorname{Sing}\mathbf C\subset\{0\}$; hence $w_\infty\in\operatorname{reg}(\mathbf C)$
is a smooth regular point of $\mathbf C$, with flat tangent plane or
orthogonal half-plane $\mathbf P := Q|T_{w_\infty}\mathbf C| = \lim_{\delta\downarrow 0}\delta^{-1}(\mathbf C - w_\infty)$.
Fix a secondary sequence of scales $\delta_l\downarrow 0$ ($\delta_l\in(0,1/8)$),
and for each $l$ pick $j(l)\to\infty$ so large that
$r_{j(l)} = o(\delta_l)$ and
$|\tilde y_{j(l)}-w_\infty| = o(\delta_l)$ (so any $O(r_{j(l)}^2)$ shift
between Fermi and exponential coordinates rescales to
$O(r_{j(l)}/\delta_l)=o(1)$, and the doubly rescaled singular point
$\hat y_l := \delta_l^{-1}(\tilde y_{j(l)}-w_\infty)$ lies in
$B_{1/8}^{\mathrm F}(0)$) and the doubly rescaled varifold
$\widehat V_l := \delta_l^{-1}(V'_{j(l)}-w_\infty)$ (dilating $V$ by
$(\delta_l r_{j(l)})^{-1}$ about the basepoint
$w_l := F_{\partial P}(r_{j(l)} w_\infty)$ in Fermi coordinates centered at
$y$, or about $\exp_y(r_{j(l)}w_\infty)\in\operatorname{int}P$ if
$w_\infty\in\operatorname{int}\mathbb R^{n+1}_+$, with rescaled metrics
$\hat h_l\to g_{\mathrm{Euc}}$) converges in the varifold sense as
$l\to\infty$ to the \emph{flat} plane or orthogonal half-plane $\mathbf P$
on $B_4^{\mathrm F}(0)$ (note we do not assume $0\in\operatorname{spt}\|\widehat V_l\|$).
By Step~0 at $y$, keeping the nested approximation index $k$ for the varying
metrics $h_k\to h$, for each fixed $l$ (with $r_{j(l)}<\rho_0(y)/4$) the
ball $B_{2\delta_l r_{j(l)}}^{\mathrm F}(w_l)$ lies strictly inside the
fixed good-replacement annulus
$A^{\mathrm F,h}(y;r_{j(l)}/2,2r_{j(l)})\Subset B_{\rho_0(y)}^{\mathrm F,h}(y)$,
on which the diagonal cycles $\tau_k$ are $(\epsilon_k,\delta_k;\mathcal F)$-almost
minimizing in $h_k$ for all sufficiently large $k\ge k_0(l)$. Dilating $\tau_k$ and $h_k$ about $w_l$ by the fixed factor
$\lambda_l := (\delta_l r_{j(l)})^{-1}\ge 1$ scales $n$-dimensional mass by
$\lambda_l^n$ and $(n+1)$-dimensional volume by $\lambda_l^{n+1}$;
for any quotient flat-norm decomposition
$T = \partial Q + R + S \pmod 2$ with $(n+1)$-dimensional filling
$Q\in I_{n+1}(P_k;\mathbb Z_2)$, $n$-dimensional residual
$R\in I_n(P_k;\mathbb Z_2)$, and free-face term
$S\in I_n(\partial P_k;\mathbb Z_2)$, passing to the rescaled metric
$\hat h_{l,k} := \lambda_l^2 h_k$ gives
$\mathbf M_{\hat h_{l,k}}(Q) = \lambda_l^{n+1}\mathbf M_{h_k}(Q)$ and
$\mathbf M_{\hat h_{l,k}}(R) = \lambda_l^n\mathbf M_{h_k}(R)$ (leaving $S$
free), so infimizing yields the two-sided comparison
$\lambda_l^n\mathcal F_{h_k}([T])\le\mathcal F_{\hat h_{l,k}}([T])\le\lambda_l^{n+1}\mathcal F_{h_k}([T])$
(in particular $\mathcal F_{h_k}\le\lambda_l^{-n}\mathcal F_{\hat h_{l,k}}$).
Setting $\hat\epsilon_{l,k} := \lambda_l^n\epsilon_k\to 0$
and $\hat\delta_{l,k} := \lambda_l^n\delta_k\to 0$ as $k\to\infty$ at each
fixed $l$ (so any $\hat\delta_{l,k}$-step / $\hat\delta_{l,k}$-bump
deformation in $\hat h_{l,k}$ pulls back to a $\le\delta_k$-step and
$\le\delta_k$-bump deformation in $h_k$, with phase support pulling back
into the good annulus) therefore provides, for each fixed
$l$, nested canonical cycles $\{\hat\tau_{l,k}\}_{k\ge k_0(l)}$ in rescaled
metrics $\hat h_{l,k}\to\hat h_l$ (letting $k\to\infty$ at each fixed $l$
before the diagonal extraction in $l$) converging to $\widehat V_l$ and
$(\hat\epsilon_{l,k},\hat\delta_{l,k};\mathcal F)$-almost minimizing on the
\emph{full} ball $B_2^{\mathrm F}(0)$ (or interior ball $B_2(0)$ when
$w_\infty\in\operatorname{int}\mathbb R^{n+1}_+$). Running Step~3 at each
fixed $l$ centered at $0$ on unit scale ($\rho=1$) using the nested
approximations $\{\hat\tau_{l,k}\}_{k\ge k_0(l)}$ yields:
\begin{itemize}
\item first replacements $\widehat W_l^*$ of $\widehat V_l$ on
$\overline{A^{\mathrm F}}(0;1/4,1)$ satisfying the localized mass equality
\[
 \|\widehat W_l^*\|(B_{3/2}^{\mathrm F}(0))
 = \|\widehat V_l\|(B_{3/2}^{\mathrm F}(0))
 \longrightarrow \|\mathbf P\|(B_{3/2}^+(0));
\]
since $\widehat V_l\to\mathbf P$ (which is flat), monotonicity rigidity directly
forces $\widehat W_l^*\to\mathbf P$ on $A^{\mathrm F}(0;1/4,1)$ as $l\to\infty$;
because $\widehat W_l^* = \lim_k|\hat\tau_{l,k}^*|$ is the limit of the
multiplicity-one, properly embedded, two-sided local $\hat h_{l,k}$-perimeter
minimizers $\hat\tau_{l,k}^*$ (Step~1), applying Theorem~\ref{exhaustion:blps_c}(1)
(Step~3, $a_k\equiv 0$, cf.\ \cite[Theorems~1.12(ii) and 1.15(ii)]{BLPS26})
directly to $\hat\tau_{l,k}^*$ for large $l$ and large $k\ge k_1(l)$ and
passing $k\to\infty$ decomposes $\widehat W_l^*$ on $A^{\mathrm F}(0;3/8,7/8)$
into strictly ordered smooth minimal graphs over $\mathbf P$;
\item second replacements $\widehat W_{l,s}^{**}$ on
$\overline{A^{\mathrm F}}(0;s,r_{0,l})$ with $r_{0,l}\in(5/8,3/4)$ (agreeing
with $\widehat W_l^*$ on $A^{\mathrm F}(0;3/8,r_{0,l})$ by Case~A/B gluing),
whose $s\downarrow 0$ limits $\widetilde W_l$ on $B_{r_{0,l}}^{\mathrm F}(0)$
(obtained via Step~3's diagonal reduction to the original multiplicity-one
two-sided minimizing phases from Step~1) satisfy the fixed-radius mass
identity
$\|\widetilde W_l\|_{\hat h_l}(B_{1/2}^{\mathrm F}(0)) = \|\widehat W_l^*\|_{\hat h_l}(B_{1/2}^{\mathrm F}(0)) \to \|\mathbf P\|(B_{1/2}^+(0))$
(by subtracting the common outer-annulus mass on
$B_{r_{0,l}}^{\mathrm F}(0)\setminus B_{1/2}^{\mathrm F}(0)\subset A^{\mathrm F}(0;3/8,r_{0,l})$
at each finite $l$ before passing $l\to\infty$, avoiding any moving-sphere
limit) and hence---passing to a subsequence with
$r_{0,l}\to\hat r_0\in[5/8,3/4]$---converge as $l\to\infty$ (via the same
diagonal reduction, open-closed unique continuation on $\mathbf P$, and mass
equality on $B_{1/2}^+(0)$ and $B_{\hat r_0}^+(0)$) to $\mathbf P$;
\item via Step~3's non-circular puncture-removal sequence (punctured stability
outside $\mathcal S_l := \operatorname{Sing}\widetilde W_l\cup\{0\}$,
unit-support reduction, stationarity extension across $\mathcal S_l$, and
the finite net of overlapping sheeting cylinders on the compact union
$K_{\mathrm{cyl}}\Subset B_{5/8}^{\mathrm F}(0)$ using boundary-centered
cylinders along $\partial\mathbf P$ and interior cylinders away from the edge,
respecting the $R/2$ radius, vertical confinement, and scale thresholds of
the local sheeting argument of Step~3 of Theorem~\ref{exhaustion:blps_c}(1)
(with $a_k\equiv 0$, cf.\ \cite[Theorems~1.12(ii) and 1.15(ii)]{BLPS26} and
\cite{SS81}),
for all large $l$ the varifold $\widetilde W_l$ decomposes on
$B_{1/2}^{\mathrm F}(0)$ into pairwise disjoint strictly ordered smooth
minimal graphs $\sum_{a=1}^{r_l} m_a|\Sigma_{l,a}|$, and Step~3's
Baire-category Fermi-sphere recovery centered at $0$ yields
$\operatorname{spt}\|\widehat V_l\|\cap B_{1/4}^{\mathrm F}(0)\subset\bigcup_{a=1}^{r_l}\Sigma_{l,a}$.
\end{itemize}
Because $\hat y_l\in\operatorname{spt}\|\widehat V_l\|\cap B_{1/8}^{\mathrm F}(0)$
and the smooth sheets $\Sigma_{l,a}$ are pairwise disjoint, a tiny
neighborhood of $\hat y_l$ meets only one smooth sheet $\Sigma_{l,a_0}$; by
Step~3's horizontal-field projection constancy argument, $\hat y_l\in\operatorname{reg}(\widehat V_l)$,
contradicting $\hat y_l\in\operatorname{Sing}(\widehat V_l)$. Thus
$\operatorname{Sing}V$ is discrete when $n=7$.

Finally, we verify local full scalar stability~(W2) at every point
$x\in\mathcal O$ (both regular and singular), \emph{including} for test
functions nonvanishing across touching sets $\operatorname{Touch}(\Sigma)$
(note we do \emph{not} assume a positive answer to \cite[Question~1.20]{BLPS26},
which asks whether the boundary-orthogonal $\varepsilon$-regularity and
sheeting theorems \cite[Theorems~1.14 and~1.15]{BLPS26} remain valid under
the weaker stability condition tested only away from the touching set;
instead we exploit the global almost-minimizing property of $\tau_k$ on an
annulus around $x$ via a single detachment replacement on $K_T$). Fix
$r\in(0,\rho_0(x)/4)$ so small that $W_x := B_r^{\mathrm F}(x)$ is
contractible. Since $\dim_{\mathcal H}(\operatorname{Sing}V)\le n-7$,
the pushed-loop argument in Step~1 of Theorem~\ref{core:maxp} gives
a smooth unit normal $\nu_\Sigma$ on each connected component $\Sigma$
of $\operatorname{reg}(V)\cap W_x$, including across touching points.
Fix any
$\varphi\in C_c^\infty(\Sigma\setminus\{x\})$ (note that when
$x\in\operatorname{Sing}V$, $x\notin\Sigma$, so
$\Sigma\setminus\{x\} = \Sigma$ automatically). Then
$K_\varphi := \operatorname{supp}\varphi$ is a compact subset of
$\Sigma\cap A$ for a single open annulus $A := A^{\mathrm F}(x;s,2r)$
($0<s<r$) on which the diagonal sequence $\{\tau_k\}$ from Step~0 is
$(\epsilon_k,\delta_k;\mathcal F)$-almost minimizing for $h_k$. Suppose for
contradiction that the scalar second-variation quadratic form in
\eqref{core:stab} satisfies $Q_\Sigma(\varphi)<0$. Let
$T := K_\varphi\cap\operatorname{Touch}(\Sigma)\subset\operatorname{reg}_i(\Sigma)\cap\partial_0\mathcal O$.
Because $T$ is compact and disjoint from $\partial\Sigma\cup\operatorname{Sing}V$
and from all other components of $\operatorname{spt}\|V\|$, $\Sigma$ is
locally a smooth graph $\{t=u(y)\}$ ($u\ge 0$) over $\partial_0\mathcal O$
on a compact graphical neighborhood $N_{\mathrm{gr}}\Subset A\setminus(\partial\Sigma\cup\operatorname{Sing}V)$
of $T$ disjoint from all other components of $\operatorname{spt}\|V\|$
(so $V\llcorner N_{\mathrm{gr}} = Q|\Sigma\cap N_{\mathrm{gr}}|$). Inside
$N_{\mathrm{gr}}$, cover $T$ by finitely many pairwise disjoint compact
domains $K_T = \bigcup_\beta K_{T,\beta}\Subset N_{\mathrm{gr}}$, formed
by starting with smooth Fermi cylinders
$\{F_{\partial P}(y,t) : y\in\overline{U_{T,\beta}},\,0\le t\le\delta_T\}$
(over pairwise disjoint smooth connected footprints
$U_{T,\beta}\subset\partial_0\mathcal O$ with nonempty smooth boundaries
$\partial U_{T,\beta}$ inside $N_{\mathrm{gr}}\cap\partial_0\mathcal O$,
and $\delta_T>0$ chosen with $\Sigma\cap K_{T,\beta}$ lying strictly in
$\{0\le t\le\delta_T/2\}$) and smoothly rounding the top corner
$\partial U_{T,\beta}\times\{\delta_T\}$ inside the open collar
$\{3\delta_T/4 < t \le \delta_T\}$ (completely above $\Sigma\cap K_{T,\beta}$).
Thus each $K_{T,\beta}$ has a nonempty $C^\infty$-smooth relative boundary
seam $\partial^+ K_{T,\beta}$ (with zero corners) meeting $\partial_0\mathcal O$
orthogonally along $\partial U_{T,\beta}\times\{0\}$ and agreeing with the
smooth vertical cylinder $\partial U_{T,\beta}\times[0,3\delta_T/4]$ on the
entire band containing $\Sigma\cap K_{T,\beta}$ (hence everywhere transverse
to $\Sigma$).
Moreover, on each connected component $K_{T,\beta}$, either
$\partial U_{T,\beta}\cap\overline{\{u>0\}}=\emptyset$, so $u\equiv 0$
identically on an open neighborhood of $\partial U_{T,\beta}$ in $\partial P$
(giving Case~B gluing across the smooth orthogonal seam $\partial^+ K_{T,\beta}$), or
else $\partial U_{T,\beta}\cap\overline{\{u>0\}}\neq\emptyset$, in which
case an arbitrarily small smooth bump of $\partial U_{T,\beta}$ (staying
inside $N_{\mathrm{gr}}$) passes through a point $y_1$ with $u(y_1)>0$,
giving an interior seam point
$p_* = F_{\partial P}(y_1,u(y_1))\in\partial^+ K_{T,\beta}\cap\Sigma\cap\operatorname{int}(P)$
(giving Case~A gluing across $\partial^+ K_{T,\beta}$; if $T=\emptyset$,
skip the $K_T$-replacement). Let $\widetilde\tau_k = [T_{\widetilde E_k}]\in\mathcal Z_n(P_k,\partial P_k;\mathbb Z_2)$
be the $h_k$-mass-minimizing replacement of $\tau_k$ on $K_T$ (Step~1), with
canonical interior rectifiable restriction
$R_k := \widetilde\tau_k^{\mathrm{int}} = T_{\widetilde E_k}\llcorner\operatorname{int}P_k = \partial[[\widetilde E_k]]\llcorner\operatorname{int}P_k$
and associated interior varifold
$V_k^{\mathrm{int}} := |R_k|_{h_k} = |\partial^*\widetilde E_k\cap\operatorname{int}P_k|_{h_k}$,
converging to $\widetilde V$. Then $\widetilde\tau_k$ is
$(2\epsilon_k,\delta_k;\mathcal F)$-almost minimizing in $A$, agrees with
$\tau_k$ outside $K_T$, and is a local $h_k$-free-boundary perimeter
minimizer on $\operatorname{int}_{\mathrm{rel}}(K_T)$; its varifold limit
$\widetilde V$ agrees with $V$ outside $K_T$ with localized mass equality
$\|\widetilde V\|(K_T)=\|V\|(K_T)=Q\mathcal H^n(\Sigma\cap K_T)$. Applying
the gluing argument of Step~3, Cases~A and~B (which uses only local
transversality and smoothness of the orthogonal seam $\partial^+ K_{T,\beta}$)
on each connected component of $K_T$ and open-closed unique continuation on
each connected component of
$(\Sigma\cap\operatorname{int}_{\mathrm{rel}}(K_T))\setminus\operatorname{Sing}\widetilde V$
gives $\widetilde V\ge Q|\Sigma|$ on $K_T$, and localized mass equality
$\|\widetilde V\|(K_T) = \|V\|(K_T) = Q\mathcal H^n(\Sigma\cap K_T)$
immediately forces $\widetilde V\llcorner K_T - Q|\Sigma\cap K_T| = 0$
(with no barrier needed on $\partial^+ K_T$), hence $\widetilde V = V$ on $A$
(with $\widetilde V\llcorner K_T = Q|\Sigma\cap K_T|$).
Choose nested compact Fermi-cylinder neighborhoods
$T\subset K_T''\Subset\operatorname{int}_{\mathrm{rel}}(K_T')$
and $K_T'\Subset\operatorname{int}_{\mathrm{rel}}(K_T)$ whose components
$K_{T,\beta}' = \{F_{\partial P}(y,t) : y\in\overline{U_{T,\beta}'},\,0\le t\le\delta_T'\}$
have smooth connected boundary footprints $U_{T,\beta}'\Subset U_{T,\beta}$
and vertical height $\delta_T'\in(0,3\delta_T/4)$ strictly above
$\Sigma\cap K_{T,\beta}'$ (leaving ample vertical and lateral room inside
$\operatorname{int}_{\mathrm{rel}}(K_{T,\beta})$ for half-radius sheeting).
On each connected component $K_{T,\beta}'$ (covered by finitely many small
flat balls inside $\operatorname{int}_{\mathrm{rel}}(K_{T,\beta})$, using
boundary-centered half-balls near $\{u=0\}$ and interior balls where $u>0$),
applying Theorem~\ref{exhaustion:blps_c}(1) (Step~3, $a_k\equiv 0$, cf.\
\cite[Theorem~1.12(ii)]{BLPS26} near $\{u=0\}$ and interior sheeting
\cite{SS81} where $u>0$) directly to the multiplicity-one, properly
embedded, two-sided minimizing phase boundaries $R_k = \widetilde\tau_k^{\mathrm{int}}$
decomposes $\operatorname{spt}\|V_k^{\mathrm{int}}\|\cap K_T'$ for all
large $k$ into $Q$ smooth ordered $h_k$-minimal graphs
$0\le u_{k,1}<\dots<u_{k,Q}$ over $\partial P\cap K_T'$ with no free
boundary. Because the interior rectifiable restriction
$R_k = (\partial^*\widetilde E_k)\llcorner\operatorname{int}(P_k)$
carries zero mass on $\partial P_k$, $u_{k,1}$ cannot vanish identically on
any open subset of $\partial P\cap K_T'$, and Lemma~\ref{core:pinched}(a)
rules out any isolated or partial touching point ($u_{k,1}(q)=0$ with
$u_{k,1}\not\equiv 0$ near $q$). Hence $u_{k,1}>0$ strictly everywhere on
$\partial P\cap K_T'$, so $\operatorname{spt}\|V_k^{\mathrm{int}}\|\cap K_T'$
is completely disjoint from $\partial P_k$ and on each connected component
$K_{T,\beta}'$ of $K_T'$, $\mathbf 1_{\widetilde E_k}$ takes a single
constant value $\varepsilon_{k,\beta}\in\{0,1\}$ on a thin boundary collar
of $\partial P\cap K_{T,\beta}'$. Fix a relatively compact smooth open neighborhood $A_0\Subset\mathcal O$ of
$\overline{A}$ (so $A\Subset A_0\Subset\mathcal O_k$ for all sufficiently
large $k$, identified with $\iota_k^{-1}(A_0)\subset P_k$ via the given
embeddings $\iota_k$) and a collar depth $\tau_1>0$ independent of $k$
chosen small enough that $A_0$ contains a full positive-depth Fermi product
collar $\overline{U_0}\times[0,\tau_1]$ over a compact neighborhood
$\overline{U_0}\subset\partial_0 A_0$ of $\partial_0 A_0\cap\overline{A}$
(in particular over $\partial_0 A_0\cap K_T'$). Form
the fixed common smooth local ambient extension of depth $2\tau_1$,
$\widehat A_0 := A_0\cup\bigl(\partial_0 A_0\times(-2\tau_1,0]\bigr)$
(where $\partial_0 A_0 := A_0\cap\partial_0\mathcal O$, with Fermi collar
coordinates $(y,t)$ having $t=0$ on $\partial_0 A_0$, $t>0$ in
$\operatorname{int}A_0$, and $t\in(-2\tau_1,0]$ in the exterior collar), and
let $\widehat A\Subset\widehat A_0$ be an open ambient extension of $A$
(with $\widehat A\cap A_0 = A$, e.g.\ $A\cup(\partial_0 A\times(-3\tau_1/2,0])$)
containing the compact depth-$\tau_1$ exterior phase cylinder
$K_T'^{\mathrm{ext}} := \{F_{\partial_0 A_0}(y,t) : y\in\partial_0 A_0\cap K_T',\, -\tau_1\le t\le 0\}\Subset\widehat A\Subset\widehat A_0$.
Extend the pulled-back smooth metrics $(\iota_k^{-1})^* h_k\to h$ smoothly in
$C^\infty$ across the fixed manifold $\widehat A_0$ (writing $h_k$ for
$(\iota_k^{-1})^* h_k$ on $\widehat A_0$). Define the locally extended phase
$\widetilde E_k^{\mathrm{ext}}\subset\widehat A_0$ to equal
$\iota_k(\widetilde E_k\cap\iota_k^{-1}(A_0))$ on $A_0$, the constant
$\varepsilon_{k,\beta}$ on each component $K_{T,\beta}'^{\mathrm{ext}}$ (of
depth $\tau_1$, $-\tau_1\le t\le 0$), and $0$ elsewhere in
$\widehat A_0\setminus A_0$ (in particular $0$ throughout
$\partial_0 A_0\times(-2\tau_1,-\tau_1)$), creating zero reduced boundary
of $\widetilde E_k^{\mathrm{ext}}$ on the open footprint
$\operatorname{int}_{\partial_0 A_0}(\partial_0 A_0\cap K_T')$ or inside the
corresponding open exterior collar
$\{F_{\partial_0 A_0}(y,t) : y\in\operatorname{int}_{\partial_0 A_0}(\partial_0 A_0\cap K_T'),\, -\tau_1<t\le 0\}$
(its only possible reduced boundary in $\widehat A_0\setminus\operatorname{int}A_0$
lies on $\partial_0 A_0\setminus\operatorname{int}_{\partial_0 A_0}(\partial_0 A_0\cap K_T')$,
the lateral face
$W_{\mathrm{lat}} := \{F_{\partial_0 A_0}(y,t) : y\in\partial(\partial_0 A_0\cap K_T'),\, -\tau_1\le t\le 0\}$,
and the compact internal bottom face
$W_{\mathrm{bot}} := \{F_{\partial_0 A_0}(y,-\tau_1) : y\in\partial_0 A_0\cap K_T'\}\subset\{t=-\tau_1\}\cap\widehat A$).
Extend $\varphi\nu_\Sigma$ to a smooth
ambient vector field $X\in C_c^\infty(\widehat A, T\widehat A_0)$ with
$\operatorname{supp}(X)\Subset\widehat A\Subset\widehat A_0$ (so
$\operatorname{supp}(X)\cap A_0\Subset A$, strictly disjoint from
$\partial^+ A_0$), supported strictly above $\{t=-\tau_1/2\}$ (hence
strictly disjoint from the internal bottom face $W_{\mathrm{bot}}$ and from
$\{t\le -\tau_1\}$), disjoint from $\operatorname{Sing}(V)$ and from all other
components of $\operatorname{spt}\|V\|$, that is tangent to $\partial_0 A_0$
everywhere outside the strictly smaller footprint
$U_T'' := \operatorname{int}_{\partial_0 A_0}(K_T''\cap\partial_0 A_0)\Subset\operatorname{int}_{\partial_0 A_0}(K_T'\cap\partial_0 A_0)$
(feasible since $T\subset U_T''$ and $\nu_\Sigma\in T(\partial_0 A_0)$ along
$\partial\Sigma$). Let $\phi_\tau$ be the two-sided flow of $X$ in
$\widehat A_0$, and fix a compact neighborhood
$W\Subset\widehat A\Subset\widehat A_0$ of $\operatorname{supp}X$ disjoint
from $\{t\le -\tau_1\}$ (hence from $W_{\mathrm{bot}}$), from
$\operatorname{Sing}(V)$, and from all other
components of $\operatorname{spt}\|V\|$.
In Fermi collar coordinates $(y,t)$ on the product collar
$U_0\times(-2\tau_1,\tau_1]\subset\widehat A_0$ over $U_0\subset\partial_0 A_0$
(where $\partial_0 A_0=\{t=0\}$, extending $X\equiv 0$ outside
$\operatorname{supp}(X)\Subset\widehat A$ across the artificial lateral edge
of $\partial_0 A_0$), smoothness of
$X\in C_c^\infty(\widehat A, T\widehat A_0)$ and tangency $X^t(y,0)=0$ for
all $y\in\partial_0 A_0\setminus U_T''$ yield a uniform normal-component
Lipschitz bound $|X^t(y,t)|\le C_X|t|$ on
$(U_0\setminus U_T'')\times[-\tau_1,\tau_1]$ (while $X\equiv 0$ identically
outside $U_0\times(-\tau_1/2,\tau_1]$ near $\partial_0 A_0$). Because
$W_{\mathrm{lat}}\cup(\partial_0 A_0\setminus K_T')$ stays at positive
distance from $\overline{U_T''}\times[-\tau_1,\tau_1]$ (by the lateral
buffer $U_T''\Subset\operatorname{int}_{\partial_0 A_0}(K_T'\cap\partial_0 A_0)$),
choose $\tau_0>0$ independent of $k$ so small that for all $|\tau|\le\tau_0$,
$\phi_\tau(W_{\mathrm{lat}}\cup(\partial_0 A_0\setminus K_T'))$ remains
disjoint from $\overline{U_T''}\times[-\tau_1,\tau_1]$ (note $\phi_\tau$ is
the identity outside $W$, in particular on $W_{\mathrm{bot}}$ and near
$\partial^+ A_0$). Along any trajectory $\gamma(\tau)=\phi_\tau(z)$
starting at $z\in W_{\mathrm{lat}}\cup(\partial_0 A_0\setminus K_T')$ (with
$t(z)\le 0$), whenever $\gamma(\tau)$ lies in the collar $\{|t|\le\tau_1\}$
its base coordinate stays outside $\overline{U_T''}$, so
$\bigl|\frac{d}{d\tau} t(\gamma(\tau))\bigr| = |X^t(\gamma(\tau))|\le C_X|t(\gamma(\tau))|$;
by Gronwall's inequality (applied both forward and backward in $\tau$),
$\{t=0\}$ cannot be crossed from $\{t\le 0\}$ into $\{t>0\}$, keeping
$\phi_\tau(W_{\mathrm{lat}}\cup(\partial_0 A_0\setminus K_T'))\subset\{t\le 0\} = \widehat A_0\setminus\operatorname{int}A_0$
for all $|\tau|\le\tau_0$, while
$\phi_\tau(W_{\mathrm{bot}}) = W_{\mathrm{bot}}\subset\widehat A_0\setminus\operatorname{int}A_0$.
Having established this forward and backward
trajectory invariance of all exterior reduced-boundary faces
$W_{\mathrm{lat}}\cup(\partial_0 A_0\setminus K_T')\cup W_{\mathrm{bot}}$, no
exterior reduced boundary of $\widetilde E_k^{\mathrm{ext}}$ ever enters
$\operatorname{int}A_0$ under $\phi_\tau$ ($|\tau|\le\tau_0$). Consequently,
for $|\tau|\le\tau_0$, define the global competitor phase
$\widehat E_k(\tau)\in\mathcal C(P_k)$ on $P_k$ by setting
$\widehat E_k(\tau) := \iota_k^{-1}\bigl(\phi_\tau(\widetilde E_k^{\mathrm{ext}})\cap A_0\bigr)$
on $\iota_k^{-1}(A_0)$ and keeping $\widehat E_k(\tau) := \widetilde E_k$
unchanged on $P_k\setminus\iota_k^{-1}(A_0)$ (which agrees identically with
$\widetilde E_k$ on a neighborhood of $\partial^+(\iota_k^{-1}(A_0))$ because
$\phi_\tau = \operatorname{id}$ outside $W\Subset\widehat A$), and put
$\sigma_k(\tau) := [T_{\widehat E_k(\tau)}]\in\mathcal Z_n(P_k,\partial P_k;\mathbb Z_2)$
(which is phase-supported in $A$ relative to $\widetilde\tau_k$). For
$|\tau_1'|,|\tau_2'|\le\tau_0$, the $\mathrm{BV}$-flux estimate for the
smooth flow $\phi_\tau$ on $W\Subset\widehat A_0$ yields the uniform
Lipschitz relative-flat-distance bound
\begin{align*}
 \mathcal F_{h_k}\bigl(\sigma_k(\tau_1') - \sigma_k(\tau_2')\bigr)
 &\le \bigl|\widehat E_k(\tau_1')\triangle\widehat E_k(\tau_2')\bigr|_{h_k}\\
 &\le \bigl|\phi_{\tau_1'}(\widetilde E_k^{\mathrm{ext}})
            \triangle\phi_{\tau_2'}(\widetilde E_k^{\mathrm{ext}})\bigr|_{h_k}\\
 &\le C\|X\|_\infty|\tau_1'-\tau_2'|\,
      \operatorname{Per}_{\widehat A_0,h_k}(\widetilde E_k^{\mathrm{ext}};W),
\end{align*}
where
$\operatorname{Per}_{\widehat A_0,h_k}(\widetilde E_k^{\mathrm{ext}};W)
 \le \|V_k^{\mathrm{int}}\|_{h_k}(W) + \mathcal H^n_{h_k}((\partial_0 A_0\cup W_{\mathrm{lat}})\cap W)$
is uniformly bounded (with zero contribution from $W_{\mathrm{bot}}$ since
$W\cap W_{\mathrm{bot}}=\emptyset$), while because no exterior reduced boundary
enters $\operatorname{int}A_0$ and $\widehat E_k(\tau)=\widetilde E_k$
outside $\iota_k^{-1}(W\cap A_0)$, identifying $R_k\llcorner\iota_k^{-1}(A_0)$
and $V_k^{\mathrm{int}}\llcorner\iota_k^{-1}(A_0)$ with their pushforwards
to $\widehat A_0$ via $\iota_k$ shows that on $A_0$ the interior rectifiable
restriction of $\sigma_k(\tau)$ satisfies the exact identity
\begin{align*}
 \sigma_k(\tau)^{\mathrm{int}}\llcorner A_0
 &= \partial\bigl[\bigl[\phi_\tau(\widetilde E_k^{\mathrm{ext}})\cap A_0\bigr]\bigr]
    \llcorner\operatorname{int}A_0\\
 &= \bigl((\phi_\tau)_\#(R_k\llcorner A_0)\bigr)\llcorner\operatorname{int}A_0
\end{align*}
(pushing forward only the interior rectifiable current $R_k\llcorner A_0$
and its associated varifold $V_k^{\mathrm{int}}\llcorner A_0$ in the common
local extension $\widehat A_0$, never the relative equivalence class
$\widetilde\tau_k$). Since $\phi_\tau$ is the identity outside $W$,
$\sigma_k(\tau)^{\mathrm{int}}$ and $R_k$ coincide outside
$\iota_k^{-1}(W\cap A_0)$; by \cite[Proposition~2.4]{LMN18}, the global
$h_k$-relative mass change of $\sigma_k(\tau)$ on $P_k$ therefore satisfies
\begin{align*}
 \mathbf M_{h_k}(\sigma_k(\tau)) - \mathbf M_{h_k}(\widetilde\tau_k)
 &= \|(\phi_\tau)_\# V_k^{\mathrm{int}}\|_{h_k}(W\cap\operatorname{int}A_0)
    - \|V_k^{\mathrm{int}}\|_{h_k}(W\cap\operatorname{int}A_0)\\
 &\le \Delta f_k(\tau)
 := \|(\phi_\tau)_\# V_k^{\mathrm{int}}\|_{h_k}(W) - \|V_k^{\mathrm{int}}\|_{h_k}(W)
\end{align*}
(using $\|V_k^{\mathrm{int}}\|_{h_k}(\widehat A_0\setminus\operatorname{int}A_0)=0$,
hence $\|V_k^{\mathrm{int}}\|_{h_k}(W\setminus\operatorname{int}A_0)=0$,
directly by definition of the interior restriction
$R_k = T_{\widetilde E_k}\llcorner\operatorname{int}P_k$ and
$V_k^{\mathrm{int}} = |R_k|_{h_k}$).
Choosing $\tau_0$ further small enough that
$\frac{d^2}{d\tau^2}\bigl(\|(\phi_\tau)_\# V\|_h(W)-\|V\|_h(W)\bigr)\le\frac{1}{2}Q\cdot Q_\Sigma(\varphi)<0$,
since $V_k^{\mathrm{int}}\to V$ as varifolds on $W$ and $h_k\to h$ smoothly in
$C^\infty(W)$, $\Delta f_k\to\Delta f$ in $C^2([-\tau_0,\tau_0])$ with
$\Delta f'(0)=0$ (by~(W1)) and $\Delta f''(\tau)\le\frac{1}{2}Q\cdot Q_\Sigma(\varphi)<0$.
Hence for all large $k$, $\Delta f_k''(\tau)\le\frac{1}{4}Q\cdot Q_\Sigma(\varphi)<0$
on $[-\tau_0,\tau_0]$; choosing a sign $\varsigma_k\in\{\pm 1\}$ with
$\varsigma_k\Delta f_k'(0)\le 0$, $s\mapsto\Delta f_k(\varsigma_k s)$ is strictly
decreasing on $[0,\tau_0]$ with uniform terminal mass drop at least
$\frac{1}{8}|Q\cdot Q_\Sigma(\varphi)|\tau_0^2 > 2\epsilon_k$, contradicting
$(2\epsilon_k,\delta_k;\mathcal F)$-almost minimization of $\widetilde\tau_k$
in $A$. Thus \eqref{core:stab} holds for all
$\varphi\in C_c^\infty(\operatorname{reg}(V)\cap(W_x\setminus\{x\}))$, hence
by standard $W^{1,2}$-density for all
$\varphi\in C_c^{0,1}(\operatorname{reg}(V)\cap(W_x\setminus\{x\}))$, which
already equals $C_c^{0,1}(\operatorname{reg}(V)\cap W_x)$ when
$x\in\operatorname{Sing}V$; when $x\in\operatorname{reg}(V)$, since
$n\ge 7>2$ and $\|V\|(B_\rho(x))\le C\rho^n$, testing with a standard
logarithmic $2$-capacity cutoff around $\{x\}$ extends \eqref{core:stab}
across $\{x\}$ to all of $\operatorname{reg}(V)\cap W_x$, proving~(W2).
\end{proof}

\subsection{The two-stage warped end and its short initial part}

\begin{theorem}\label{collar:realization}
Fix $p\ge 1$. If $b_p(c)$ has positive limit $b$ along a sequence of
admissible parameters $c\downarrow 0$, then $b$ is the mass of a
free-boundary stationary integral $n$-varifold supported compactly in $U$
(possibly meeting $\partial_0 U$, but disjoint from $\bigcup_{j=1}^q S_j$).
It satisfies geometric minimality~(W1) and local full free-boundary scalar
stability~(W2) with optimal regularity up to $\partial_0 U$
($\dim_{\mathcal H}(\operatorname{Sing})\le n-7$, discrete when $n=7$),
and every one-sided component occurs with even multiplicity.
\end{theorem}

The remainder of this section proves Theorem~\ref{collar:realization}. Fix
$\alpha := 1/2$ in Lemma~\ref{collar:cover}. Take iterated limits in the
order $i\to\infty$ (at fixed $c,r$), then $r\downarrow 0$ (at fixed $c$),
and finally $c\downarrow 0$ along the given subsequence, passing to
successive subsequences throughout. Constants subscripted by $c$ may depend
on the fixed wall $\Gamma_c$, those subscripted by $p$ on the width index,
and unsubscripted constants only on $(N,g)$ and $n$; constants that may
depend on both $c$ and the singular-neighborhood scale $r$ are written
explicitly as $C_0(c,r)$ or $D(c,r)$ and cancel when passing to $i\to\infty$
at fixed $(c,r)$.

Set
\[
 L := r^{-5/4},\qquad \kappa := r^{3/2},\qquad u := a c r,
 \qquad \kappa L = r^{1/4},
\]
with $a>0$ a small fixed constant to be chosen below. On the collar of $G_i$
given by the boundary-preserving flow $F_{Z_i}: G_i\times(-\delta_i,\delta_i)\to N$
(extending smoothly to a positive-$v$ collar in the closed ambient extension
$\widehat N$ near limiting touching points $K_{\mathrm{tan}}$, whereas the
end construction below uses only $0\le q_i(s)\le\epsilon_i<\delta_i$ inside
the tubular collar of $G_i$ in $N$),
the pullback of $g$ has the form
\[
 F_{Z_i}^* g = dv^2 + 2\,\omega_{i,v}\odot dv + \gamma_{i,v},
\]
where $\gamma_{i,v}$ is the induced metric on $F_{Z_i}(G_i\times\{v\})$ and
$\omega_{i,v}(W) := g\bigl((F_{Z_i})_* W, Z_i\bigr)$ is a smooth $1$-form on
$G_i$ satisfying $\omega_{i,0}\equiv 0$ (since $Z_i|_{G_i}=\nu_{G_i}\perp TG_i$),
hence $|\omega_{i,v}| = O_i(|v|)$. On a fixed compact regular patch $K_{\mathrm{reg}} := \Gamma\setminus D_{5/4}\Subset\operatorname{reg}\Gamma$
(containing a relative neighborhood of $\Gamma\setminus D_{3/2}$ and of
$\Gamma\setminus D_2$), choose $m_0\ge 1$ in the nested regular exhaustion
above so that $K_{\mathrm{reg}}\subset K^{(m_0)}$. Then for all sufficiently
large $i$ ($m(i)\ge m_0$, so $W^{(m_0)}\subset W^{(m(i))}$), the glued vector
field $Z_i$ (together with its ambient extension $Z$ on $W^{(m(i))}\subset\widehat N$)
satisfies $Z_i\equiv Z$ identically on the fixed $i$-independent ambient
neighborhood $W^{(m_0)}\subset\widehat N$ of $K_{\mathrm{reg}}$ (never touching
any saturation plateau), and the shifted smooth hypersurfaces
$K_{\mathrm{reg},i} := \{F_Z(x,-\tau_i(x)) : x\in K_{\mathrm{reg}}\}\subset G_i$
($\tau_i\to 0$ smoothly in $C^\infty$ on $K_{\mathrm{reg}}$) contain
$G_i\setminus D_{3/2}$ (hence $G_i\setminus D_2$). Hence the uniform
positive-$v$ estimates on $K_{\mathrm{reg},i}\times[-\delta(c,r),\delta(c,r)]$
are taken via $F_{Z_i}\equiv F_Z$ inside the fixed ambient neighborhood
$W^{(m_0)}\subset\widehat N$ and restricted to the actual $i$-dependent
collar $0\le q_i(s)\le\epsilon_i<\delta_i$ of $G_i$ in $N$ (while the
negative-$v$ inward collar $v\in[-\delta(c,r),0]$ stays uniformly inside
$P_i\subset N$); restricting these uniform $C^\infty$ bounds on
$K_{\mathrm{reg},i}$ to $G_i\setminus D_{3/2}$ yields a constant $C_0(c,r)$
(independent of large $i$) such that
$|\omega_{i,v}| + |\partial_v\omega_{i,v}| \le C_0(c,r)$ uniformly for large
$i$ and $|v|\le\delta(c,r)$ off $D_{3/2}$.

To eliminate the cross-term $\omega_{i,v}$ smoothly on the end without
losing control of the geodesic curvature $\nabla^{h_i}_{\partial_s}\partial_s$,
we use a \emph{two-stage transition} of total length $2\epsilon_i$ on
$G_i\times[0,L]$. Fix smooth nonincreasing cutoffs $\theta_1,\theta_2:\mathbb R\to[0,1]$
with $\theta_1\equiv 1$ near $0$, $\theta_1\equiv 0$ on $[1,\infty)$, and
$\theta_2\equiv 1$ on $(-\infty,1]$, $\theta_2\equiv 0$ on $[2,\infty)$.
For $\epsilon_i\in(0,\delta_i/4)$ set
\[
 q_i(s) := \int_0^s \theta_1(v/\epsilon_i)\,dv,
 \qquad
 \psi_i(s) := \int_0^s \Bigl[\frac{c}{n}\bigl(1-q_i'(v)\bigr)\theta_2(v/\epsilon_i)
   + \kappa\bigl(1-\theta_2(v/\epsilon_i)\bigr)\Bigr]\,dv,
\]
and define the smooth metric $h_i$ on $P_i(L)$ to equal $g$ on $P_i$ and
\begin{equation}\label{collar:twostage}
 h_i := ds^2 + 2\,q_i'(s)\,\omega_{i,q_i(s)}\odot ds
        + e^{-2\psi_i(s)}\gamma_{i,q_i(s)}
 \qquad (s\ge 0).
\end{equation}
Near $s=0$ we have $q_i(s)=s$, $q_i'(s)=1$, and $\psi_i(s)=0$, so $h_i$
agrees identically with $F_{Z_i}^* g$ near $s=0$ and is therefore $C^\infty$
across the seam $s=0$. Moreover:
\begin{itemize}
\item On \emph{Stage 1} ($s\in[0,\epsilon_i]$), $\theta_2\equiv 1$ and
$\psi_i'(s)=\frac{c}{n}(1-q_i'(s))$. Writing $\alpha_s := q_i'(s)\omega_{i,q_i(s)}$,
we have $|\alpha_s|\le C_i\epsilon_i$ (and $|\alpha_s|\le C_0(c,r)\epsilon_i$
off $D_2$), while
$|\partial_s\alpha_s| \le |q_i''(s)||\omega_{i,q_i(s)}| + |\partial_v\omega_{i,q_i(s)}| \le C_i$
independently of $\epsilon_i$ (and bounded by $C_0'(c,r)$ independently of
large $i$ and $\epsilon_i$ off $D_2$, because
$|q_i''(s)||\omega_{i,q_i(s)}| \le \epsilon_i^{-1}\|\theta_1'\|_\infty\cdot C_0(c,r)\epsilon_i$).
\item On \emph{Stage 2 and the warped tail} ($s\in[\epsilon_i,L]$),
$q_i'(s)\equiv 0$ and $q_i(s)\equiv \bar\epsilon_i := q_i(\epsilon_i)\le\epsilon_i$,
so the cross-term vanishes identically and
\[
 h_i = ds^2 + e^{-2\psi_i(s)}\gamma_{i,\bar\epsilon_i}
 \qquad (s\ge \epsilon_i)
\]
is an exact warped product with $\nabla^{h_i}_{\partial_s}\partial_s\equiv 0$
and slice shape operator $A_s = -\psi_i'(s)\operatorname{Id}$, where
$\psi_i'(s)\in[\kappa, c/n]$ on $[\epsilon_i,2\epsilon_i]$ and
$\psi_i'(s)\equiv \kappa$ on $[2\epsilon_i,L]$ (for small $r$ with $\kappa<c/n$).
\end{itemize}
Choose $\epsilon_i\downarrow 0$ so small at each $i$ (after $c,r$ are fixed)
that on $0\le v\le \epsilon_i$, $\gamma_{i,v}$ is $o_i(1)$-close to
$\gamma_{i,0}$ in tangential $C^1$,
$\epsilon_i\bigl(1+C_i+\sup|\nabla^{h_i}\partial_s|+\sup|A_{i,v}|+D(c,r)C_0(c,r)+C_0''(c,r)^2\bigr)\to 0$
(where $A_{i,v}$ is the shape operator of $F_{Z_i}(G_i\times\{v\})$ in $g$,
with $\operatorname{tr} A_{i,v} := \operatorname{div}_{G_{i,v}}(\nu_{i,v}) = -H^{\mathrm{out}}_{i,v}$,
$C_0''(c,r)$ is the Stage~1 constant in Lemma~\ref{collar:variation}, and
$D(c,r)$ is fixed in Lemma~\ref{collar:loss}), and
$\psi_i(2\epsilon_i)\le 2\epsilon_i(c/n+\kappa)\to 0$. Here $o_i(1)$ always
denotes a quantity tending to $0$ as $i\to\infty$ at fixed $(c,r)$.

To avoid corners at the far end $\partial_0 G_i\times\{L\}$ when applying
Lemma~\ref{collar:selection}, we smoothly round the orthogonal corner
$\partial_0 G_i\times\{L\}$ inside the warped-product tail $s\in[L-1,L]$:
in Fermi coordinates $(y,t,s)$ near $\partial_0 G_i\times\{L\}$ (where
$t=\operatorname{dist}_{G_i}(\cdot,\partial_0 G_i)\ge 0$ and $\partial_0 P_i(L)=\{t=0\}$),
replace $\{t\ge 0,\,L-s\ge 0\}$ inside $\{0\le t\le\delta_i',\,L-\delta_i'\le s\le L\}$
(with $\delta_i'\in(0,1/4)$ shrinking to $0$) by a $C^\infty$ convex rounding
profile in the $(t,s)$-plane matching the flat segments $t=0$
($s\le L-\delta_i'$) and $s=L$ ($t\ge\delta_i'$) to infinite order (e.g.\ by
integrating a smooth nonnegative curvature bump supported strictly inside
the corner arc), whose exterior unit normal $\nu_{\partial\widetilde P_i(L)}$
satisfies
\begin{equation}\label{collar:cornernormal}
 h_i\bigl(\partial_s,\nu_{\partial\widetilde P_i(L)}\bigr) \ge 0
 \qquad \text{everywhere on }\partial\widetilde P_i(L)\cap\{s\ge 0\}
\end{equation}
(equal to $0$ on $\partial_0\widetilde P_i(L)\cap\{0\le s\le L-\delta_i'\}$,
positive on the rounded corner, and $+1$ on the terminal face
$\{s=L,\,t\ge\delta_i'\}$). Thus $\widetilde P_i(L)$ is a smooth compact
manifold with smooth boundary $\partial\widetilde P_i(L)$, and
$P_i(L-\delta_i')\subset \widetilde P_i(L)\subset P_i(L)$.

Write $D_\lambda := \{\varrho<\lambda\}$ for the union of the $\lambda$-fold
enlargements of the sets $B_1,\dots,B_J$ from Lemma~\ref{collar:cover}
(empty when $J=0$, also using base membership on the end). Since
$G_i\setminus D_2\subset K_{\mathrm{reg},i}$ for all sufficiently large $i$
and $K_{\mathrm{reg},i}\to K_{\mathrm{reg}}$ smoothly in $C^\infty$ (with
$Z_i=Z$ near $K_{\mathrm{reg}}$), restricting the uniform estimates on
$K_{\mathrm{reg},i}$ to $G_i\setminus D_2$ gives
$|\operatorname{tr} A_{i,v}+c|\le c/4$ and $|A_{i,v}|\le C_c/r$ for
$0\le v\le \epsilon_i$ and all large $i$. On Stage 1 ($s\in[0,\epsilon_i]$) off $D_2$, the
horizontal divergence of $\partial_s$ satisfies
\begin{equation}\label{collar:divstage1}
 \operatorname{div}^{h_i}(\partial_s)
 = q_i'(s)\operatorname{tr} A_{i,q_i(s)} - n\psi_i'(s) + O_{c,r}(\epsilon_i)
 \le -\frac{3}{4}c + o_i(1)
 \qquad (s\in[0,\epsilon_i],\ x\notin D_2).
\end{equation}

Recall from Section~\ref{exhaustion:sec} the fixed smooth boundary-collar
function $\phi_\partial = \chi(d_{\partial N})\,d_{\partial N}$ on $N$
(with $\phi_\partial = 0$ and $\partial_{\mathbf n_{\partial N}}\phi_\partial = +1$
on $\partial N$, and $M_\partial := \sup_N |\nabla\phi_\partial|_g$),
the parameter $\alpha_c := \frac{c}{8 n M_\partial}$, and the perturbed
ambient metric $g^{(c)} := e^{-2\alpha_c\phi_\partial}g$ (Remark~\ref{exhaustion:conformal_shift}).
Extend $\phi_\partial$ smoothly across $s=0$ to $\widetilde P_i(L)$ by
\[
 \widetilde\phi_\partial(x,s) := \phi_\partial\bigl(F_{Z_i}(x,q_i(s))\bigr)
 \qquad (s\ge 0),
\]
so that $\widetilde\phi_\partial$ is $C^\infty$ across $s=0$, satisfies
$\partial_s\widetilde\phi_\partial\equiv 0$ identically on $s\ge\epsilon_i$
(since $q_i'\equiv 0$ there), and obeys
$n\alpha_c|\partial_s\widetilde\phi_\partial|\le n\alpha_c M_\partial = c/8$
throughout the inner strip and Stage 1.

Construct an ambient smooth function $\zeta:N\to[0,1]$ equal to $1$ on $D_7$,
$0$ off $D_8$, with $|D\zeta|_g\le C/r$, by assembling smooth radial cutoffs
of the individual Fermi half-balls $B_{7 r_l}^{\mathrm F}(x_l)$ ($r_l=60r$)
and interior balls $B_{7r}(x_l)$ (using bounded overlap). Because every
interior ball in $D_8$ misses $\partial N$ and every boundary-centered ball
is radial in $\rho_{x_l}^{\mathrm F}$ (with $\partial_t\rho_{x_l}^{\mathrm F}|_{t=0}=0$),
the limiting function $\zeta$ satisfies
$\partial_{\nu_{\partial N}}\zeta\equiv 0$ identically on $\partial N$.
Smoothly freeze $\zeta$ in the $F_{Z_i}$-coordinate $v$ on an inner strip of
vanishing thickness $\eta_i\downarrow 0$ just before $s=0$ (replacing $v$ by
a smooth nondecreasing function $\beta_i(v)$ with $0\le\beta_i'\le 2$,
equal to $v$ for $v\le -\eta_i$ and $0$ near $v=0$), and continue it
constantly in $s$ along the end, obtaining $\zeta_i$ on $\widetilde P_i(L)$.
(Note that only the limiting function $\zeta$ on $\Omega_c$---which agrees
identically with $\zeta_i$ on every compact subset of $\Omega_c$ for large
$i$---requires $\partial_{\nu_{\partial N}}\zeta=0$ in
Remark~\ref{exhaustion:conformal_shift}.) Thus $\zeta_i=1$ on $D_6$ (so $D\zeta_i\equiv 0$ on $D_6$), $\zeta_i=0$ off
$D_9$, and $\zeta_i=\zeta$ eventually on every compact subset of $\Omega$.
Since $\operatorname{supp}(D\zeta_i)\subset D_9\setminus D_6$ lies strictly
outside $D_2$ (where $G_i\to\Gamma$ and $Z_i\to Z$ smoothly in $C^\infty$
and $h_i$ has uniformly bounded distortion relative to $g$ and $ds^2+g|_{G_i}$,
with $0\le\beta_i'\le 2$), we have $|D\zeta_i|_{h_i}\le C/r$ uniformly for
all large $i$. Choosing $a>0$ with slack therefore ensures
\begin{equation}\label{collar:smallgradient}
 n|D(t\zeta_i)|_{h_i} \le c/8 \qquad (0\le t\le u),
\end{equation}
so that the combined conformal factor
$\Phi_{i,t} := t\zeta_i - \alpha_c\widetilde\phi_\partial$ satisfies
$n|\partial_s\Phi_{i,t}|\le c/4$ everywhere on $\widetilde P_i(L)$,
$n|D\Phi_{i,t}|_{h_i}\le C c$ off $D_2$ (where $h_i$ is uniformly comparable
to $g$ and $ds^2+g|_{G_i}$), and $\partial_s\Phi_{i,t}\equiv 0$ on
$s\ge\epsilon_i$.

Set $h_{i,t} := e^{2\Phi_{i,t}} h_i = e^{2t\zeta_i}(e^{-2\alpha_c\widetilde\phi_\partial}h_i)$
and $w_i(t) := \omega_p(\widetilde P_i(L), h_{i,t})$. Because
$e^{-2\alpha_c\widetilde\phi_\partial}h_i$ is uniformly $(1+O(c+\kappa L)+o_i(1))$-bilipschitz
to the continuous product metric $g\cup(ds^2+g|_{G_i})$ throughout
$\widetilde P_i(L)$ (including across the Stage-1 transition and the
rounded gluing region, since $|\alpha_s|\le C_i\epsilon_i\to 0$,
$\psi_i(2\epsilon_i)\to 0$, and $\gamma_{i,v}$ is $o_i(1)$-close to
$\gamma_{i,0}$ in tangential $C^1$---hence uniformly in $C^0$---on
$[0,\epsilon_i]$), monotonicity and \eqref{collar:glue} (applied on
$\widetilde P_i(L)$ with base metric
$e^{-2\alpha_c\widetilde\phi_\partial}h_i$ and $\alpha=1/2$; note that
restricting the coordinate-slice polynomial fillings of
Lemma~\ref{collar:products} from $P_i(L)$ to the rounded subdomain
$\widetilde P_i(L)\subset P_i(L)$ preserves zero boundary cost on
$\partial\widetilde P_i(L)$ and retains the same vertical-interface upper
bound) yield
\[
 0 \le w_i(u) - w_i(0) \le C_{c,p} L r^{11/2}.
\]
Pick a point of differentiability $t_i\in(0,u)$ with
$w_i'(t_i)\le 2(w_i(u)-w_i(0))/u$. Define the auxiliary metric
\[
 d_{\mathrm{aux},i}(x,y)
 := \operatorname{dist}_g\bigl(\pi_i(x),\pi_i(y)\bigr)
    + \lambda_i\,\operatorname{dist}_{h_{i,t_i}}(x,y)
\]
on $\widetilde P_i(L)$, where $\pi_i:\widetilde P_i(L)\to P_i\subset N$ is
the Lipschitz footpoint collapse equal to the identity on $P_i$ and
$(x,s)\mapsto x\in G_i$ on the warped end $s\ge 0$, and $\lambda_i>0$ is
chosen so small that
$\lambda_i\operatorname{diam}_{h_{i,t_i}}(\widetilde P_i(L))\le 2^{-i}$.
Because $\pi_i$ is Lipschitz in the product charts of $\widetilde P_i(L)$
and $\lambda_i>0$, $d_{\mathrm{aux},i}$ is a genuine metric on
$\widetilde P_i(L)$ locally bilipschitz to $\operatorname{dist}_{h_{i,t_i}}$
(at fixed $i$), while on $P_i$ it satisfies
$\operatorname{dist}_g(x,y)\le d_{\mathrm{aux},i}(x,y)\le \operatorname{dist}_g(x,y)+2^{-i}$.
By Lemma~\ref{collar:selection} on the smooth manifold-with-boundary
$(\widetilde P_i(L), h_{i,t_i})$ with auxiliary metric $d_{\mathrm{aux},i}$,
there exists a varifold $V_i$ of mass $w_i(t_i)$, free-boundary stationary on
$\partial\widetilde P_i(L)$, satisfying \eqref{collar:outward} and the
simultaneous $5^m$ free-boundary almost-minimizing condition with respect to
$d_{\mathrm{aux},i}$. Denote its measure on
points and $n$-planes (and also its weight measure) by $\mu_i$. Since
$\alpha=1/2$ and $L=r^{-5/4}$,
\begin{align}
 \mu_i(D_6) &\le \int \zeta_i\,d\mu_i
   \le C_{c,p} L r^{9/2} =: B_r = O_{c,p}(r^{13/4}),
   \label{collar:bad}\\
 \mu_i\bigl(\widetilde P_i(L)\bigr)
   &= b_p(c,L) + O_p(\kappa L + u + c) + o_i(1),
   \label{collar:mass}
\end{align}
where \eqref{collar:mass} compares $h_{i,t_i}$ pointwise with the product
metric on the nested domains $P_i(L-\delta_i')\subset\widetilde P_i(L)\subset P_i(L)$
(using $e^{-2\alpha_c\widetilde\phi_\partial}=1+O(c)$, length rescaling
$L-\delta_i'\to L$ with $\delta_i'\downarrow 0$, and Lemma~\ref{collar:products}). Thus total mass is uniformly bounded by $C_p$
and has iterated limit $b$ as $i\to\infty$, $r\downarrow 0$, and $c\downarrow 0$.

For an $n$-plane $T$ on the end (or on the inner strip $s\in[-\delta,0]$),
put $z := |\operatorname{proj}_T\partial_s|_{h_i}$ and decompose the unit
normal $\nu_T$ of $T$ as
$\nu_T = \sqrt{1-z^2}\,\partial_s + z\,v$ with $v\perp_{h_i}\partial_s$,
$|v|_{h_i}=1$ (chosen arbitrarily if $z=0$). Since $|\partial_s|_{h_i}\equiv 1$
and $\langle\nabla^T s,\partial_s\rangle = ds(\partial_s) - ds(\nu_T)\,h_i(\partial_s,\nu_T) = z^2 - z\sqrt{1-z^2}\,ds(v)$,
the exact vertical divergence identities (cf.\ \cite[Appendix~B]{Wan24} for
the cylindrical-end calculation) are
\begin{align}
 \operatorname{div}^{h_{i,t_i}}_T X
   &= \operatorname{div}^{h_i}_T X + n X(\Phi_{i,t_i}),
   \label{collar:div}\\
 \operatorname{div}^{h_i}_T\bigl(F(s)\partial_s\bigr)
   &= F(s)\operatorname{div}^{h_i}(\partial_s)
      + \bigl(F'(s) - F(s)\,h_i(\nabla^{h_i}_v\partial_s, v)\bigr)z^2
      \notag\\
   &\quad - F'(s)z\sqrt{1-z^2}\,ds(v)
      - F(s)z\sqrt{1-z^2}\,h_i(\nabla^{h_i}_{\partial_s}\partial_s, v).
   \label{collar:vert}
\end{align}
On Stage~2 and the warped tail ($s\ge \epsilon_i$), $h_i$ is an exact warped
product, so $ds(v)\equiv 0$, $\nabla^{h_i}_{\partial_s}\partial_s\equiv 0$,
and $\partial_s\Phi_{i,t_i}\equiv 0$; thus the conformal term and cross-terms
vanish identically on $s\ge\epsilon_i$ and \eqref{collar:vert} simplifies to
$-\psi_i'(s)(n-z^2)F + F'z^2$. On Stage~1 ($s\in[0,\epsilon_i]$),
$0 = h_i(\partial_s,v) = ds(v) + \alpha_s(v_{\mathrm{hor}})$ gives
$|ds(v)|\le C_i\epsilon_i$ everywhere (and $\le C_0(c,r)\epsilon_i$ off
$D_2$); similarly, on the inner strip $s\in[-\delta,0]$ off $D_2$,
$|ds(v)| = |\omega_{i,s}(v_{\mathrm{hor}})|\le C_0(c,r)|s|$. At any fixed
interior level $s_0\in[\epsilon_i,L-1]$ (strictly below the rounding zone
$s\ge L-\delta_i'$ since $\delta_i'<1/4$, and where $ds(v)\equiv 0$ since
$q_i'(s_0)=0$), testing free-boundary stationarity with $(s-s_0)\partial_s$
cut off in shrinking strips around $s_0$ (which is tangent to
$\partial_0\widetilde P_i(L)$) shows that $z=0$ almost everywhere on
$\{s=s_0\}$, justifying continuous piecewise-smooth vertical test functions
with slope kinks at any $s_0\in[\epsilon_i,L-1]$.

\begin{lemma}\label{collar:tilt}
The short initial interval satisfies
\[
 \int_{0<s<r} z^2\,d\mu_i \le C_p(r/L + \kappa r) + o_i(1).
\]
\end{lemma}

\begin{proof}
Define $F(s)=0$ on the core, $F(s)=s$ on $[0,r]$, $F(s)=r\frac{L-1-s}{L-1-r}$
on $[r,L-1]$, and $F(s)=0$ on $[L-1,L]$ (smoothing the kink at $s=0$ on
$[0,\eta]$ with $F'\in[0,2]$, $0\le F\le\eta$, and letting $\eta\downarrow 0$;
the kinks at $s=r$ and $s=L-1$ lie in $[\epsilon_i,L-1]$ where $ds(v)=0$).
Then $X=F(s)\partial_s$ vanishes identically on $\{s\ge L-1\}$---and in
particular on an open neighborhood of the rounded corner and terminal face
$\{s\ge L-\delta_i'\}$ (since $\delta_i'<1/4$)---and is tangent to
$\partial_0\widetilde P_i(L)$ everywhere, so free-boundary stationarity gives
$\delta_{h_{i,t_i}}V_i(X)=0$. In \eqref{collar:div}--\eqref{collar:vert}, on
$[0,2\epsilon_i]$ we have $|F(s)|\le 2\epsilon_i$, $|F'(s)|\le 2$, and
$|ds(v)|\le C_i\epsilon_i$, so the terms involving $\nabla^{h_i}\partial_s$,
$F'z\sqrt{1-z^2}\,ds(v)$, and $n\partial_s\Phi_{i,t_i}$ have integral bounded
by $C(n)\,\epsilon_i(1+c+C_i+\sup|\nabla^{h_i}\partial_s|)\mu_i(\widetilde P_i(L))=o_i(1)$
for a dimensional constant $C(n)$ by the choice of $\epsilon_i$. On $[2\epsilon_i,L-1]$ we have
$ds(v)\equiv 0$, $\partial_s\Phi_{i,t_i}\equiv 0$, and $\psi_i'(s)=\kappa$,
so the warped-product terms have integral at most
$n\kappa r\,\mu_i(\widetilde P_i(L))$. Finally, the negative part of $F'$ has
magnitude $r/(L-1-r)$ on $[r,L-1]$, contributing at most
$r\,\mu_i(\widetilde P_i(L))/(L-1-r)$. Combining these bounds proves the lemma.
\end{proof}

Fix a smooth cutoff $\beta:[0,\infty)\to[0,1]$ equal to $1$ near $0$ and $0$
on $[1,\infty)$. Define a varifold $W_i$ in $(N,g)$ by keeping $\mu_i$ on
the closed core $P_i$ with its planes, and adding the pushforward of
$\beta(s/r)\mu_i$ from $s>0$ under $(x,s,T)\mapsto (x, T_x G_i)$ (transporting
the mass without projection Jacobian). Let
$\mathfrak X^{\mathrm{tan}}(\widehat N;\overline{\partial_0 U})$ denote the
space of smooth compactly supported vector fields on the closed ambient
extension $\widehat N\supset N$ that are tangent to $\partial N$ along
$\overline{\partial_0 U}$ (with no tangency restriction along
$\partial N\setminus\overline{\partial_0 U}$, in particular none along
$\operatorname{Touch}(S_j)$ or any closed minimal boundary wall
$S_j\subset\partial N$).

\begin{lemma}\label{collar:variation}
For every smooth vector field
$Y\in\mathfrak X^{\mathrm{tan}}(\widehat N;\overline{\partial_0 U})$,
\[
 |\delta_g W_i(Y)|
 \le C_p c\|Y\|_\infty
     + \Bigl[C_{c,p}\bigl(B_r/r + r^{1/8}\bigr) + o_i(1)\Bigr]\|Y\|_{C^1}.
\]
\end{lemma}

\begin{proof}
Because $P_i\subset\Omega_c\Subset U$, the boundary face
$\partial_0 P_i = P_i\cap\partial N$ (and $\partial_0 G_i\subset\partial_0 P_i$)
lies strictly inside $\partial_0 U\subset\overline{\partial_0 U}$, so $Y$ is
tangent to $\partial_0 P_i$ everywhere along $\partial_0 P_i$.
Multiply $Y$ by a smooth ambient cutoff equal to $0$ on $D_2$ and $1$ off
$D_4$ (with gradient $\le C/r$), writing $Y_0$ for the result; note
$Y_0\in\mathfrak X^{\mathrm{tan}}(\widehat N;\overline{\partial_0 U})$.
The error in first variation is at most $C B_r\|Y\|_{C^1}/r$ by
\eqref{collar:bad}. Keep $Y_0$ on $P_i$, and extend it to the end $s\ge 0$
(supported in $s\le r < L-1$, hence away from the rounded corner) by
\[
 X(x,s) := \beta(s/r)\bigl(Y_0^\top(x) + g(Y_0(x),\nu_i(x))\,\partial_s\bigr),
\]
where $Y_0^\top(x) = Y_0(x) - g(Y_0(x),\nu_i(x))\nu_i(x)\in T_x G_i$ is lifted
in product coordinates. Along $\partial_0 G_i\subset\partial_0 U$, both $Y_0$
and $\nu_i = Z_i$ lie in $T(\partial_0 U)$, so $Y_0^\top\in T(\partial_0 G_i)$
and hence $X$ is continuous and piecewise smooth (smooth on $s\le 0$ and
$s\ge 0$ with matching tangential derivatives along $G_i = \{s=0\}$) and
tangent to $\partial_0\widetilde P_i(L)$. Because $\partial_s|_{s=0} = Z_i\perp G_i$
(so $ds(v)=0$ along $\{s=0\}$), testing free-boundary stationarity with
$s\eta(s/\rho)\partial_s$ as $\rho\downarrow 0$ shows $z=0$ $\|V_i\|$-a.e.\ on
the seam $\{s=0\}$ (mass on $\{s=0\}$ has horizontal tangent $T = T G_i$);
regularizing $X$ smoothly in $s\in[-\rho,\rho]$ (preserving tangency to
$\partial_0\widetilde P_i(L)$ and uniformly bounded $|\nabla^{h_i}X|$) and
letting $\rho\downarrow 0$ therefore yields $\delta_{h_{i,t_i}}V_i(X)=0$
with zero jump contribution from $\partial_s X$ across $\{s=0\}$.

Since $X$ is supported off $D_2$ with $|X|_{h_i}\le C\|Y\|_\infty$,
\eqref{collar:smallgradient} and \eqref{collar:div} cost at most
$C_p c\|Y\|_\infty$ to replace the $h_{i,t_i}$-divergence by the
$h_i$-divergence (which agrees with the $g$-divergence on the core). On the end off $D_2$, we have
$|\alpha_s|\le C_0(c,r)\epsilon_i$, $|\partial_s\alpha_s|\le C_0'(c,r)$,
and $|A_{i,v}|\le C_c/r$ (note $\epsilon_i$ is chosen after $(c,r)$ so
$C_0'(c,r)\epsilon_i = o_i(1)$ on $[0,\epsilon_i]$, while on $[\epsilon_i,r]$
the metric is an exact warped product with $|A_{i,\bar\epsilon_i}|\le C_c/r$),
giving $|\nabla^{h_i}X|\le C_c r^{-1}\|Y\|_{C^1}$ on $[\epsilon_i,r]$ and
$|\nabla^{h_i}X|\le C_0''(c,r)\|Y\|_{C^1}$ on $[0,\epsilon_i]$.
Because the $h_i$-orthogonal projection onto $T$ differs from horizontal
projection onto $\partial_s^\perp$ by operator norm $O(z)$, replacing
$\operatorname{div}^{h_i}_T X$ by the horizontal trace costs at most
\[
 C_c r^{-1}\|Y\|_{C^1}\int_{\epsilon_i<s<r} z\,d\mu_i
 + C_0''(c,r)\|Y\|_{C^1}\Bigl(\int_{0<s<\epsilon_i} z^2\,d\mu_i\Bigr)^{1/2}\mu_i(\widetilde P_i(L))^{1/2};
\]
note that on $[0,\epsilon_i]$, repeating Lemma~\ref{collar:tilt} with $r$
replaced by $\epsilon_i$ (using $F(s)=s$ on $[0,\epsilon_i]$ and
$F(s)=\epsilon_i\frac{L-1-s}{L-1-\epsilon_i}$ on $[\epsilon_i,L-1]$) yields
$\int_{0<s<\epsilon_i} z^2\,d\mu_i \le C_p(\epsilon_i/L + \kappa\epsilon_i) + C_p\epsilon_i(1+c+C_i+\sup|\nabla^{h_i}\partial_s|)$,
so choosing $\epsilon_i$ after $(c,r)$ sufficiently small relative to
$C_0''(c,r)^2$ makes the Stage~1 projection term $o_i(1)\|Y\|_{C^1}$.
By Cauchy--Schwarz and Lemma~\ref{collar:tilt}, the total projection error is
bounded by $\bigl(C_{c,p} r^{1/8} + o_i(1)\bigr)\|Y\|_{C^1}$. Up to
$o_i(1)\|Y\|_{C^1}$ (since in Stage~1 the $h_i$-orthogonal complement
$\partial_s^\perp$ differs from the coordinate horizontal tangent space
$T G_i$ by $O(|\alpha_s|) = O_{c,r}(\epsilon_i)$, and $\gamma_{i,q_i(s)}$
is $C^1$-close to $\gamma_{i,0}$), the horizontal trace equals
\[
 \beta(s/r)\Bigl(\operatorname{div}_{\gamma_{i,0}} Y_0^\top
   + g(Y_0,\nu_i)\,\operatorname{div}^{h_i}(\partial_s)\Bigr).
\]
On Stage~1 ($s\in[0,\epsilon_i]$) off $D_2$, $\operatorname{div}^{h_i}(\partial_s)$
differs from $-c$ by at most $\frac{1}{4}c + o_i(1)$; on Stage~2 and the tail
($s\ge\epsilon_i$), $\operatorname{div}^{h_i}(\partial_s) = -n\psi_i'(s)\in[-c,-n\kappa]$,
which differs from $-c$ by at most $c$. In both regimes the error is bounded
by $C(c+\kappa)\|Y\|_\infty$ with $C$ independent of the wall. Comparing
with $\delta_g W_i(Y_0)$ proves the estimate.
\end{proof}

\subsection{Separating the wall and recovering the full mass}

\begin{lemma}\label{collar:separation}
Let $W$ be an $n$-varifold supported in $\widehat U$ satisfying
$\delta_g W(Y)=0$ for all
$Y\in\mathfrak X^{\mathrm{tan}}(\widehat N;\overline{\partial_0 U})$, whose
restriction $I := W\llcorner U$ is an integral $n$-varifold of optimal
regularity up to $\partial_0 U$ satisfying~(W1) and local full scalar
stability~(W2) in $U$.
\begin{enumerate}
\item[(1)] The zero extension of $I$ across $\bigcup_{j=1}^q S_j$ satisfies
$\delta_g I(Y)=0$ for all
$Y\in\mathfrak X^{\mathrm{tan}}(\widehat N;\overline{\partial_0 U})$
(in particular, $I$ is free-boundary stationary in $(N,\partial N,g)$), and
is strictly disjoint from the regular wall locus:
$\operatorname{spt}\|I\|\cap\operatorname{reg}(S_j)=\emptyset$ for every
$j=1,\dots,q$ (whence $\operatorname{spt}\|I\|\cap\partial U\subset\bigcup_{j=1}^q\operatorname{Sing}(S_j)$).
\item[(2)] Suppose further that around every singular wall point
$p\in\bigcup_{j=1}^q\operatorname{Sing}(S_j)$ there exists a contractible
Fermi half-ball or interior ball $B_{\rho_0(p)}^{\mathrm F}(p)\subset N$
such that every connected component $\Sigma$ of
$\operatorname{reg}(I)\cap B_{\rho_0(p)}^{\mathrm F}(p)\cap U$
(two-sided by~(1) and the pushed-loop argument in Step~1 of
Theorem~\ref{core:maxp}, as detailed below) satisfies the full scalar
stability inequality
\eqref{core:stab} for every $\varphi\in C_c^\infty(\Sigma)$. Then
$\operatorname{spt}\|I\|\cap\operatorname{Sing}(S_j)=\emptyset$ for every
$j=1,\dots,q$ as well, so $I$ is compactly supported in $U$.
\end{enumerate}
\end{lemma}

\begin{proof}
Fix a boundary wall $S_j$; by Proposition~\ref{core:package}, $S_j$ is proper
on the $U$-side. Consider any compact regular patch of $S_j$, distinguishing
two local geometries:
\begin{enumerate}
\item[(i)] Near any interior regular point $x\in\operatorname{reg}_i(S_j)$:
if $x\in\operatorname{int}(N)$, work in ordinary normal exponential tubular
coordinates of $S_j$ in a small ball $B_\rho(x)\Subset\operatorname{int}(N)$
(which trivially misses $\overline{\partial_0 U}$); if instead
$x\in\operatorname{Touch}(S_j)\subset\partial N$ or $x$ lies on a closed
minimal boundary wall $S_j\subset\partial N$, properness of $S_j$ on the
$U$-side implies that in a small Fermi cylinder around $x$, $S_j$ is a
smooth minimal graph $\{t=u(y)\}$ ($u\ge 0$) and $U$ lies strictly in
$\{t>u(y)\}$, which is disjoint from $\partial N = \{t=0\}$, so again
$B_\rho(x)\cap\overline{\partial_0 U}=\emptyset$ in a small ambient ball
$B_\rho(x)\subset\widehat N$. In both subcases, \emph{every} smooth vector
field compactly supported in $B_\rho(x)\subset\widehat N$ lies in
$\mathfrak X^{\mathrm{tan}}(\widehat N;\overline{\partial_0 U})$, including
the smooth inward unit normal field $Z_j$ of $S_j$ in $\widehat N$
(extended via normal exponential coordinates of $S_j$ in $\widehat N$).
\item[(ii)] Near any orthogonal free-boundary regular point
$x\in\operatorname{reg}_b(S_j)\subset\partial N$, $S_j$ meets $\partial N$
orthogonally, so the adapted unit field $Z_j$ of \cite[Lemma~4.3]{BLPS26}
satisfies $Z_j|_{S_j}=\nu_{S_j}^{\mathrm{in}}$ (pointing into $U$) and
$Z_j\in T(\partial N)$ along $\partial N$, hence
$Z_j\in\mathfrak X^{\mathrm{tan}}(\widehat N;\overline{\partial_0 U})$.
\end{enumerate}
In both cases~(i) and~(ii), the flow $F_{Z_j}$ defines a smooth nonnegative
coordinate $v := t_{Z_j}\ge 0$ in $U$ near the patch with $v=0$ on $S_j$ and
$\nabla v = Z_j$ along $S_j$ (hence $|\nabla v - Z_j|\le C v$), and every
scalar multiple of $Z_j$ supported in the patch belongs to
$\mathfrak X^{\mathrm{tan}}(\widehat N;\overline{\partial_0 U})$.

First, to see that the wall mass $W\llcorner S_j$ is tangent to $S_j$ on any
smooth patch, test $\delta_g W = 0$ with
$X_\epsilon := \chi\, v\,\eta(v/\epsilon)\, Z_j \in \mathfrak X^{\mathrm{tan}}(\widehat N;\overline{\partial_0 U})$,
where $\chi\ge 0$ is a smooth patch cutoff and $\eta$ is smooth, compactly
supported, and equal to $1$ near $0$. The derivatives of $X_\epsilon$ are
uniformly bounded and at $v=0$ we have
$\operatorname{div}_T X_\epsilon = \chi|\operatorname{proj}_T Z_j|^2$;
dominated convergence as $\epsilon\downarrow 0$ yields tangency of $W\llcorner S_j$.
Because $S_j$ satisfies~(W1) ($H_{S_j}\equiv 0$ on $\operatorname{reg}_i(S_j)$),
$\operatorname{div}_{T S_j}(f Z_j) = 0$ pointwise on $S_j$ for every smooth
scalar $f$, so $I = W\llcorner U$ has vanishing first variation against
every field of the form $f Z_j$ supported in the patch.

Put $z := |\operatorname{proj}_T Z_j|$. On a compact regular patch of $S_j$,
minimality at $v=0$ gives $|\operatorname{div}_T Z_j|\le C(v+z)$, and
$|\nabla v - Z_j|\le C v$ gives
$\langle \operatorname{proj}_T\nabla v, Z_j\rangle \ge \frac{3}{4}z^2 - C v^2$.
For any nonnegative patch cutoff $\chi$, test $\delta_g I = 0$ against
$\chi^2 e^{-\lambda v} Z_j$:
\[
 0 = \int \Bigl[-\lambda \chi^2 e^{-\lambda v}\langle\operatorname{proj}_T\nabla v, Z_j\rangle
     + \chi^2 e^{-\lambda v}\operatorname{div}_T Z_j
     + 2\chi e^{-\lambda v}\langle\operatorname{proj}_T\nabla\chi, Z_j\rangle\Bigr]\,dI.
\]
Absorbing the linear-in-$z$ terms ($C\chi^2 z$ and $2\chi|D\chi|z$) into
$\frac{1}{4}\lambda\chi^2 z^2$ via Young's inequality and multiplying by
$\lambda$ yields, for all sufficiently large $\lambda$,
\[
 \lambda^2 \int \chi^2 z^2 e^{-\lambda v}\,dI
 \le C_\chi \int_{\operatorname{supp}\chi}
     \bigl(1 + \lambda v + (\lambda v)^2\bigr) e^{-\lambda v}\,d\|I\|
 \longrightarrow 0 \qquad (\lambda\to\infty),
\]
by dominated convergence since $I$ charges no wall ($v>0$ on $U$). Now for
any $Y\in\mathfrak X^{\mathrm{tan}}(\widehat N;\overline{\partial_0 U})$
supported in the patch, choose $\chi=1$ on $\operatorname{supp}Y$ and test
with $(1-e^{-\lambda v})Y\in\mathfrak X^{\mathrm{tan}}(\widehat N;\overline{\partial_0 U})$
(which vanishes on $S_j$):
\begin{align*}
 \Bigl|\int (1-e^{-\lambda v})\operatorname{div}_T Y\,dI\Bigr|
 &= \Bigl|\lambda\int e^{-\lambda v}\langle\operatorname{proj}_T\nabla v, Y\rangle\,dI\Bigr|\\
 &\le \|Y\|_\infty\Bigl(\lambda^2\int\chi^2 z^2 e^{-\lambda v}\,dI\Bigr)^{1/2}
     \|I\|(\operatorname{supp}\chi)^{1/2}\\
 &\quad + C\|Y\|_\infty\int (\lambda v)e^{-\lambda v}\,d\|I\|
 \longrightarrow 0.
\end{align*}
Hence $\delta_g I(Y)=0$ across every smooth patch of $S_j$ (both cases~(i)
and~(ii)).

Near $\operatorname{Sing}S_j$ (interior or boundary), since $W$ is
free-boundary stationary in $(N,\partial N,g)$ (as
$\mathfrak X^{\mathrm{tan}}(N)\subset\mathfrak X^{\mathrm{tan}}(\widehat N;\overline{\partial_0 U})$),
interior and boundary monotonicity (Step~4 of Theorem~\ref{exhaustion:blps_c},
cf.\ \cite{All72,GLZ20}) give
$\|I\|(B_\rho)\le\|W\|(B_\rho)\le C\rho^n$. Since
$\mathcal H^{n-1}(\operatorname{Sing}S_j)=0$, covering $\operatorname{Sing}S_j$
by finitely many balls with arbitrarily small sum of $(n-1)$-st powers of
radii and cutting off $Y\in\mathfrak X^{\mathrm{tan}}(\widehat N;\overline{\partial_0 U})$
(which preserves tangency along $\overline{\partial_0 U}$) extends
$\delta_g I(Y)=0$ to all
$Y\in\mathfrak X^{\mathrm{tan}}(\widehat N;\overline{\partial_0 U})$.
In particular, $I$ is an integral free-boundary stationary varifold in
$(N,\partial N,g)$ supported in $\widehat U$ with zero mass on $S_j$, and
near any point $x\in\operatorname{reg}_i(S_j)$ (case~(i), including
$\operatorname{Touch}(S_j)$ and closed minimal boundary walls
$S_j\subset\partial N$), $I$ is \emph{interior stationary in $\widehat N$}.
Therefore contact of $\operatorname{spt}\|I\|$ with any point of
$\operatorname{reg}_i(S_j)$ is excluded by White's interior strong maximum
principle \cite[Theorem~4(1)--(2)]{Whi10} in $\widehat N$: in a small
connected one-sided neighborhood $B_\epsilon(x)\subset\widehat N$ of $x$,
part~(1) forces $S_j\cap B_\epsilon(x)\subset\operatorname{spt}\|I\|$, and
part~(2) splits the stationary integral varifold $I\llcorner B_\epsilon(x)$
as $W_0 + W'$ with $\operatorname{spt}\|W_0\| = S_j\cap B_\epsilon(x)$
(nonzero since $x\in\operatorname{spt}\|I\|$) and
$\operatorname{spt}\|W'\|\cap S_j=\emptyset$, yielding
$\|I\|(S_j)\ge\|W_0\|(S_j)>0$, contradicting zero mass on $S_j$.

Next we exclude contact of $\operatorname{spt}\|I\|$ with
$\operatorname{reg}_b(S_j)$ directly via a localized mixed-boundary
foliation barrier (cf.\ \cite[Lemma~A.1 and Proposition~A.2]{Wan24},
without assuming any regularity or stability of $I$ at $\operatorname{reg}_b(S_j)$).
Suppose for contradiction that $p\in\operatorname{spt}\|I\|\cap\operatorname{reg}_b(S_j)$.
Choose Fermi coordinates $(y',y_n,t)$ centered at $p$ ($t=\operatorname{dist}_g(\cdot,\partial N)\ge 0$)
in which $S_j$ is locally a smooth graph $y_n = u(y',t)$ with
$u(0,0)=0$, $\nabla u(0,0)=0$, $\partial_t u(y',0)\equiv 0$, and $U$ lies
in $\{y_n > u(y',t)\}$. Set $v := y_n - u(y',t)$, so on a small closed
half-ball patch $\overline{B_{\rho_1}^+}:=\{(y',t):|y'|^2+t^2\le\rho_1^2,\,t\ge 0\}$
(giving the compact smooth patch $S_j\cap\overline{W_p}$ with free face
$B_{\rho_1}^+\cap\{t=0\}$ and artificial interior Dirichlet rim
$\Gamma_2 := \partial^+ B_{\rho_1}^+ = \{|y'|^2+t^2=\rho_1^2,\,t\ge 0\}$),
the adapted collar coordinates $\Phi(y',t,v) := (y',u(y',t)+v,t)$ map
$\overline{B_{\rho_1}^+}\times[-\delta,\delta]$ diffeomorphically onto a
neighborhood of $p$ in $N$ with $S_j=\{v=0\}$ and
$\operatorname{spt}\|I\|\cap\Phi(\overline{B_{\rho_1}^+}\times[-\delta,\delta])\subset\{v\ge 0\}$.
Fix first a smooth nontrivial nonnegative unit-scale profile
$\tilde\eta\in C_c^\infty(\operatorname{int}(\partial_1 B_1^+))$ supported
strictly away from the corner $\{t=0\}$ (independent of $\rho_1$), and after
choosing $\rho_1>0$ small enough below, set
$\eta(y',t) := \tilde\eta(y'/\rho_1, t/\rho_1)$ on $\Gamma_2$ (supported
strictly inside $\operatorname{int}(\Gamma_2)\subset\operatorname{reg}_i(S_j)$),
fix $\delta'\in(0,\delta)$, and put
$\overline{K_p} := \Phi(\overline{B_{\rho_1}^+}\times[-\delta',\delta'])$.
Applying the local mixed-boundary foliation lemma
(Lemma~\ref{lem:mixed_foliation}, cf.\ \cite[Proposition~A.2]{Wan24})
directly on $\overline{B_{\rho_1}^+}$ with the fixed profile $\tilde\eta$,
shift parameter $\tau/\rho_1$, rim amplitude $\theta/\rho_1$, and constant
scalar mean curvature parameter of magnitude $s\ge 0$ (signed so the mean
curvature vector points into $\{v>v_{s,\tau}\}$ toward $I$), for sufficiently
small $\rho_1>0$ there exists a small shift range
$\epsilon_0 = \epsilon_0(\rho_1)>0$
and locally unique $C^{2,\alpha}(\overline{B_{\rho_1}^+})$ solutions
$v_{s,\tau}$ (for $\tau\in[-\epsilon_0,\epsilon_0]$ and sufficiently small
$s,\theta$) depending in $C^1$ on $(s,\theta,\tau)$---and $C^\infty$-smooth on
every compact subset of $\overline{B_{\rho_1}^+}\setminus\Gamma_2$, where
the closed artificial rim
$\Gamma_2 = \overline{\partial_1 B_{\rho_1}^+} = \{|y'|^2+t^2=\rho_1^2,\,t\ge 0\}$
includes the corner $\partial\Gamma_2 = \{|y'|=\rho_1,\,t=0\}$ (so $v_{s,\tau}$
is smooth in particular on $\overline{B_{3\rho_1/4}^+}$ and on a
neighborhood of any contact point $q\notin\Gamma_2$ below, excluding the
entire closed rim)---whose graph $G_{s,\tau} = \{\Phi(x,v_{s,\tau}(x))\}$ meets
$\partial N$ orthogonally along $B_{\rho_1}^+\cap\{t=0\}$, has prescribed
mean curvature vector of constant magnitude $s\ge 0$ pointing into
$\{v>v_{s,\tau}\}$ toward $I$, and equals $\theta\eta + \tau$ on $\Gamma_2$
(with $v_\tau^{\mathrm{fol}} := v_{0,\tau}|_{\theta=0}$ satisfying
$v_0^{\mathrm{fol}}\equiv 0$ and $\partial_\tau v_\tau^{\mathrm{fol}}\ge \frac{1}{2} > 0$,
forming a strictly ordered $C^{2,\alpha}$ minimal foliation on
$\overline{B_{\rho_1}^+}$).
First, at zero boundary perturbation ($\theta=0$, $s=0$),
fix $\epsilon\in(0,\epsilon_0)$ small
enough that $-\delta'<v^{\mathrm{fol}}_{-\epsilon}<0$ strictly everywhere on
$S_j\cap\overline{W_p}$. Next, because
$\operatorname{spt}\|I\|\cap\operatorname{reg}_i(S_j)=\emptyset$,
$\operatorname{supp}\eta$ lies at strictly positive distance from
$\operatorname{spt}\|I\|$; by $C^1$-continuous dependence on the boundary
data, shrink $\theta>0$ sufficiently small
that (a) every point $\Phi(x,v)\in\operatorname{spt}\|I\|\cap\overline{K_p}$
with $x\in\Gamma_2$ satisfies $v\ge\theta\eta(x)$, and (b) the perturbed
family $G_{s,\tau}=\{\Phi(x,v_{s,\tau}(x))\}$
satisfies $-\delta'<v_{0,\tau}<\delta'$ for all $\tau\in[-\epsilon,0]$,
$v_{0,-\epsilon}<0$, and $v_{0,0}>v^{\mathrm{fol}}_{-\epsilon}$ everywhere
on $S_j\cap\overline{W_p}$. To justify $v_{0,0}\ge 0$ on
$S_j\cap\overline{W_p}$, set
$\tau_* := \sup\{\tau\in[-\epsilon,0] : v^{\mathrm{fol}}_\tau\le v_{0,0}\text{ on }S_j\cap\overline{W_p}\}$.
Both $v_{0,0}$ and every leaf $v^{\mathrm{fol}}_\tau$ solve the same smooth
minimal-graph equation on $S_j\cap W_p$ and the same smooth nonlinear
oblique orthogonality boundary condition $B(x,v,\nabla v)=0$ along
$\partial(S_j\cap W_p)\cap\partial N$; integrating the derivatives of these
smooth operators along the convex segment $(1-\lambda)v^{\mathrm{fol}}_\tau+\lambda v_{0,0}$
($\lambda\in[0,1]$) shows that the finite difference
$w_\tau := v_{0,0}-v^{\mathrm{fol}}_\tau$ solves a linear uniformly elliptic PDE
on $S_j\cap W_p$ and a linear oblique/Robin boundary condition
$\partial_{\tilde\eta}w_\tau+\tilde\beta(x)w_\tau=0$ along
$\partial(S_j\cap W_p)\cap\partial N$ with outward oblique direction
$\tilde\eta$ strictly transverse to $\partial(S_j\cap W_p)\cap\partial N$.
If $\tau_*<0$, then on $\Gamma_2$ we have
$v^{\mathrm{fol}}_{\tau_*}=\tau_*<0\le\theta\eta=v_{0,0}$, so by compactness of
$S_j\cap\overline{W_p}$, $w_{\tau_*}\ge 0$ attains $0$ at an interior point or
at a free-boundary point on $\partial(S_j\cap W_p)\cap\partial N$; the
strong maximum principle and oblique Hopf boundary-point lemma then force
$w_{\tau_*}\equiv 0$, contradicting their values on $\Gamma_2$. Hence $\tau_*=0$
and $w := v_{0,0}-0\ge 0$ everywhere on $S_j\cap\overline{W_p}$. Since
$w\ge 0$ has nontrivial nonnegative Dirichlet data $\theta\eta$ on
$\Gamma_2$, the strong maximum principle gives $w>0$ in the interior of
$S_j\cap W_p$, and if $w(p)=0$ then $\tilde\beta(p)w(p)=0$ while the oblique
Hopf boundary-point lemma forces $\partial_{\tilde\eta}w(p)<0$,
contradicting $\partial_{\tilde\eta}w(p)+\tilde\beta(p)w(p)=0$. Thus
$v_{0,0}(p)>0$. Finally, keeping $\epsilon>0$ and $\theta>0$ fixed, by
$C^1$-continuity in $s$ shrink $s>0$ small enough that
$-\delta'<v_{s,\tau}<\delta'$ for all $\tau\in[-\epsilon,0]$, $v_{s,0}(p)>0$, and
$v_{s,-\epsilon}<0$ everywhere on $S_j\cap\overline{W_p}$. Then
$\operatorname{spt}\|I\|\cap\overline{K_p}\subset\{v\ge 0\}\subset\{v>v_{s,-\epsilon}\}$,
while $p=\Phi(p,0)\in\operatorname{spt}\|I\|\cap\overline{K_p}$ has
$0<v_{s,0}(p)$, so
$\tau_0 := \sup\{\tau\in(-\epsilon,0) : \operatorname{spt}\|I\|\cap\overline{K_p}\subset\{v>v_{s,\tau}\}\}$
satisfies $-\epsilon<\tau_0<0$. By compactness of
$\operatorname{spt}\|I\|\cap\overline{K_p}$ and continuity of $v_{s,\tau}$,
$\operatorname{spt}\|I\|\cap\overline{K_p}$ lies in $\{v\ge v_{s,\tau_0}\}$
and attains first contact with $G_{s,\tau_0}$ at a point
$q\in\operatorname{spt}\|I\|\cap G_{s,\tau_0}\cap\overline{K_p}$. Because
$|v_{s,\tau_0}|<\delta'$ everywhere on $S_j\cap\overline{W_p}$, $q$ cannot lie
on the top or bottom collar faces $\{v=\pm\delta'\}$, and since $\tau_0<0$, on
$\Gamma_2$ we have $v_{s,\tau_0}(x)=\theta\eta(x)+\tau_0<\theta\eta(x)\le v$, so
$q\notin\Gamma_2$. Because $G_{s,\tau_0}$ meets $\partial N$ orthogonally with
mean curvature vector of magnitude $s>0$ pointing strictly into
$\{v>v_{s,\tau_0}\}$ (toward $I$), contact at an interior point
$q\in\operatorname{int}G_{s,\tau_0}$ is ruled out by White's interior strong
maximum principle \cite[Theorem~4(1)]{Whi10}, and contact at a free-boundary
point $q\in\partial G_{s,\tau_0}\cap\partial N$ is ruled out by the local
free-boundary strong maximum principle obtained by restricting the localized
proof of \cite[Theorem~1.2, Section~3, pp.~6--9]{LZ21a} to a small
neighborhood of the strictly mean-convex contact point $q$ disjoint from the
artificial rim $\Gamma_2$, a contradiction. Hence $\operatorname{spt}\|I\|\cap\operatorname{reg}(S_j)=\emptyset$
for every $j=1,\dots,q$, proving~(1).

For~(2), since $\operatorname{spt}\|I\|\cap\partial U\subset\bigcup_{j=1}^q\operatorname{Sing}(S_j)$,
for every $p\in\operatorname{Sing}(S_j)$ (shrinking $\rho_0(p)>0$ so that
$B_{\rho_0(p)}^{\mathrm F}(p)$ is disjoint from all other boundary walls
$S_{j'}$ with $j'\neq j$) the closed exceptional set
$\mathcal S_p := (\operatorname{Sing}(I)\cup\operatorname{Sing}(S_j))\cap B_{\rho_0(p)}^{\mathrm F}(p)$
of the zero extension of $I$ inside $B_{\rho_0(p)}^{\mathrm F}(p)$ satisfies
$\dim_{\mathcal H}(\mathcal S_p)\le n-7$, so $\mathcal H^{n-2}(\mathcal S_p)=0$.
The pushed loops of Step~1 of Theorem~\ref{core:maxp} thus bound
transverse disk maps in the interior of the ball avoiding $\mathcal S_p$.
The same parity count gives two-sidedness of every connected component of
$\operatorname{reg}(I)\cap B_{\rho_0(p)}^{\mathrm F}(p)\cap U$.
In every dimension $n\ge 7$, by local horizontal-field constancy (Step~3 of
Lemma~\ref{collar:interior}), each connected regular component of
$I\cap B_{\rho_0(p)}^{\mathrm F}(p)\cap U$ has constant positive integer
multiplicity, so passing to the unit-weight multiplicity-one support
$\Sigma_I := |\operatorname{spt}\|I\|\cap B_{\rho_0(p)}^{\mathrm F}(p)|$
yields a smooth two-sided multiplicity-one hypersurface outside $\mathcal S_p$
with area bounded by $\|\Sigma_I\|(B_\rho)\le\|I\|(B_\rho)\le\|W\|(B_\rho)\le C\rho^n$,
zero geometric mean curvature on $\operatorname{reg}_i(\Sigma_I)$ (including
any touching points), and orthogonal contact along $\operatorname{reg}_b(\Sigma_I)$.
By \cite[Proposition~B.5]{BLPS26} ($\mathcal H^{n-2}(\mathcal S_p)=0$),
$\Sigma_I$ is free-boundary stationary across $\mathcal S_p$, and by
hypothesis $\Sigma_I$ satisfies \eqref{core:stab} on every connected
component of $\operatorname{reg}(\Sigma_I)\cap B_{\rho_0(p)}^{\mathrm F}(p)\cap U$,
so logarithmic $2$-capacity cutoffs (\cite[Corollary~B.6]{BLPS26}) extend
full scalar stability \eqref{core:stab} of $\Sigma_I$ across $\mathcal S_p$
to \emph{all} of $\operatorname{reg}(\Sigma_I)\cap B_{\rho_0(p)}^{\mathrm F}(p)$.
When $n=7$, we now deduce discreteness of the singular set of $\Sigma_I$ in
$B_{\rho_0(p)}^{\mathrm F}(p)$ (without assuming it beforehand):
Theorem~\ref{exhaustion:blps_c}(1) ($a_k\equiv 0$) requires only
$\dim_{\mathcal H}(\mathcal S_p)\le n-7$ (already established above, with no
prior discreteness assumption in $n=7$), geometric minimality, locally
uniform area bounds, and full scalar stability \eqref{core:stab}, so applying
Theorem~\ref{exhaustion:blps_c}(1) directly to the constant sequence
$\Sigma_k \equiv \Sigma_I$ on $B_{\rho_0(p)}^{\mathrm F}(p)$ immediately
yields discreteness of $\operatorname{Sing}(\Sigma_I)$ inside
$B_{\rho_0(p)}^{\mathrm F}(p)$. Thus on $B_{\rho_0(p)}^{\mathrm F}(p)$ both
unit-weight supports $\Sigma_I$ and $S_j$ satisfy optimal regularity
(including discreteness when $n=7$), (W1), and full scalar stability~(W2),
so the Free-Boundary Singular Maximum Principle (Theorem~\ref{core:maxp}(a))
rules out contact at $p$ as well. Hence $\operatorname{spt}\|I\|\Subset U$.
\end{proof}

By varifold compactness, pass to successive limits of $W_i$ as specified
after Theorem~\ref{collar:realization}, obtaining a varifold $W$ supported
in $\widehat U$. By Lemma~\ref{collar:variation}, $\delta_g W(Y)=0$ for all
$Y\in\mathfrak X^{\mathrm{tan}}(\widehat N;\overline{\partial_0 U})$.
Fix a nested precompact exhaustion $O_1\Subset O_2\Subset\cdots\uparrow U$
(allowing portions of $\partial_0 U$), a countable dense family
$\{\varphi_\nu\}_{\nu=1}^\infty\subset C_c^0(G_n(U))$ of local varifold test
functions (with $\operatorname{supp}\varphi_\nu\subset G_n(O_\nu)$), and a
countable dense family $\{\psi_\nu\}_{\nu=1}^\infty\subset C^0(G_n(\widehat N))$
of global test functions. Because the iterated limit $I := W\llcorner U$ is
reached successively as $i\to\infty$, $r\downarrow 0$, $c\downarrow 0$ with
total masses $\|V_{c,r,i}\|_{h_{i,t_i}}(\widetilde P_i(L))\to b$ and
collapsed measures $W_{c,r,i}\rightharpoonup W$ on $\widehat N$, we extract
a single diagonal sequence $V_k := V_{c_k,r_k,i_k}$ (with $c_k\downarrow 0$,
$r_k\downarrow 0$, $i_k\to\infty$) on the compact manifolds
$P_k := \widetilde P_{i_k}(L_k)$ with metrics $h_k := h_{i_k,t_{i_k}}$ and
auxiliary metrics $d_{\mathrm{aux},k} := d_{\mathrm{aux},i_k}$, together
with a single diagonal choice of canonical mod-$2$ relative boundaries
$\tau_k = \partial[[D_k]]\in\mathcal Z_n(P_k,\partial P_k;\mathbb Z_2)$
from Lemma~\ref{collar:selection} satisfying the simultaneous $5^m$
free-boundary almost-minimizing condition with respect to $d_{\mathrm{aux},k}$
(with parameters $\epsilon_k,\delta_k\downarrow 0$) and simultaneously:
\begin{enumerate}
\item[(a)] $O_k\Subset P_{i_k}\setminus G_{i_k}$ and $O_k\cap D_9=\emptyset$
(choosing $r_k$ sufficiently small after $c_k$, since $O_k\Subset\Omega_{c_k}$
stays at positive distance from $\Gamma_{c_k}$, so $\zeta_{i_k}\equiv 0$ on
$O_k$; thus $\{O_k\}$ is a strictly increasing precompact exhaustion of $U$
contained in the unwarped core $P_{i_k}\setminus G_{i_k}$, where
$\pi_{i_k}=\operatorname{id}$,
$\operatorname{dist}_g\le d_{\mathrm{aux},k}\le\operatorname{dist}_g+2^{-i_k}$,
and $h_k|_{O_k} = g^{(c_k)} = e^{-2\alpha_{c_k}\phi_\partial}g\to g$
smoothly in $C^\infty_{\mathrm{loc}}(U)$);
\item[(b)] $\mathbf F_{P_k,h_k}(|\tau_k|,V_k)<2^{-k}$ (in particular
$|\mathbf M_{h_k}(\tau_k)-\|V_k\|_{h_k}(P_k)|<2^{-k}$) and
$\bigl|\int\varphi_\nu\,d|\tau_k|_{h_k} - \int\varphi_\nu\,dI\bigr|<2^{-k}$
for every $1\le\nu\le k$ (explicitly ensuring $|\tau_k|_{h_k}\to I$ locally
on $U$ independently of the varying ambient identifications);
\item[(c)] $\bigl|\|V_k\|_{h_k}(P_k)-b\bigr|<2^{-k}$ (hence
$\mathbf M_{h_k}(\tau_k)\to b$) and
$\bigl|\int\psi_\nu\,dW_{c_k,r_k,i_k} - \int\psi_\nu\,dW\bigr|<2^{-k}$ for
every $1\le\nu\le k$ (ensuring collapsed-measure convergence
$W_{c_k,r_k,i_k}\rightharpoonup W$ simultaneously).
\end{enumerate}
In particular, for any fixed $y\in U$ and any
fixed $5^m$-tuple of concentric $g$-Fermi or geodesic annuli
$\{A_a = A(y;s_a,r_a)\}_{a=1}^{5^m}\Subset U$ with $s_a > 50 r_{a+1}$ and
$B_{r_1}^{\mathrm F}(y)\Subset U$ below the Fermi comparability radius
(where $\frac{1}{2}\operatorname{dist}_g(\cdot,y)\le\rho_y^{\mathrm F}\le 2\operatorname{dist}_g(\cdot,y)$
on $B_{r_1}^{\mathrm F}(y)$), for all sufficiently large $k$ we have
$\bigcup_{a=1}^{5^m}\overline{A_a}\subset\overline{B_{r_1}^{\mathrm F}(y)}\Subset O_k\Subset P_{i_k}\setminus G_{i_k}$
and $2^{-i_k} < r_{5^m}$, whence by the triangle inequality
$\operatorname{diam}_{d_{\mathrm{aux},k}}(A_a)\le 4r_a+2^{-i_k}<5r_a$ while
$d_{\mathrm{aux},k}(A_a,A_{a+1})\ge\operatorname{dist}_g(A_a,A_{a+1})\ge\frac{1}{2}s_a-2r_{a+1}>23 r_{a+1}>2(5r_{a+1})$,
making $\{A_a\}_{a=1}^{5^m}$ $d_{\mathrm{aux},k}$-$2$-admissible for all
large $k$. Thus $\{(\tau_k,P_k,h_k)\}$ on the increasing exhaustion
$\{O_k\}$ literally satisfies the uniform $5^m$ annular almost-minimizing
hypothesis of Lemma~\ref{collar:interior}(b) on $U$, so $I = W\llcorner U$
is an integral $n$-varifold of optimal regularity up to $\partial_0 U$
satisfying~(W1) and local full scalar stability~(W2) in $U$.

Applying Lemma~\ref{collar:separation}(1) immediately yields $\delta_g I=0$
and excludes all smooth-wall contact:
$\operatorname{spt}\|I\|\cap\operatorname{reg}(S_j)=\emptyset$, so
$\operatorname{spt}\|I\|\cap\partial U\subset\bigcup_{j=1}^q\operatorname{Sing}(S_j)$.
We now verify the singular-wall stability hypothesis of
Lemma~\ref{collar:separation}(2). Fix any singular wall point
$p\in\bigcup_{j=1}^q\operatorname{Sing}(S_j)$. For radii $0<s<r$, define
the ambient geodesic shell $A(p;s,r) := \{x\in N : s<\operatorname{dist}_g(x,p)<r\}$
and its intersection $A_k(p;s,r) := A(p;s,r)\cap(P_{i_k}\setminus G_{i_k})$,
which is a \emph{relatively open subset} of $P_k = \widetilde P_{i_k}(L_k)$
(since $G_{i_k} = G_{i_k}\times\{0\}$ separates $P_{i_k}\setminus G_{i_k}$
from the open end) on which $\pi_{i_k}=\operatorname{id}$. By the ambient
triangle inequality for $\operatorname{dist}_g$, its
$d_{\mathrm{aux},k}$-diameter satisfies
$\operatorname{diam}_{d_{\mathrm{aux},k}}(A_k(p;s,r))\le 2r + 2^{-i_k}$,
while for any $0<s'<r'<s/10$ the $d_{\mathrm{aux},k}$-separation satisfies
$d_{\mathrm{aux},k}(A_k(p;s,r),A_k(p;s',r'))\ge \operatorname{dist}_g(A(p;s,r),A(p;s',r'))\ge s-r'>9r'>2(2r'+2^{-i_k})$
for all sufficiently large $k$. Call a shell $A(p;s,r)$ \emph{$k$-bad} if
$\tau_k\notin\mathcal A_n(A_k(p;s,r);\epsilon_k,\delta_k;\mathbf M)$ in
$(P_k,h_k)$. Constructing nested subsequences
$S^{(0)}\supset S^{(1)}\supset\dots$ and radii $\rho_0 > \rho_1 > \dots$
inductively (starting with $\rho_0>0$ so small that $B_{\rho_0}(p)$ lies
inside a contractible Fermi chart around $p$): at step $q\ge 0$, if no
$s_q\in(0,\rho_q/2)$ has $A(p;s_q,\rho_q/2)$ $k$-bad along a subsequence
$S^{(q+1)}\subset S^{(q)}$, stop; otherwise set $\rho_{q+1} := s_q/10$ and
continue. This loop must terminate at some $q\le 5^m-1$: otherwise the
$5^m$ concentric intersected shells
$\{A_k(p;s_a,\rho_a/2)\}_{a=0}^{5^m-1}$ would form a
$d_{\mathrm{aux},k}$-$2$-admissible $5^m$-tuple simultaneously $k$-bad for
all sufficiently large $k\in S^{(5^m)}$, contradicting the simultaneous
$5^m$ property of $\tau_k$ with respect to $d_{\mathrm{aux},k}$. Setting
$\bar\rho(p) := \rho_q/2$ and $S_p := S^{(q)}$, for every
$0<s<r<\bar\rho(p)$ we have
$\tau_k\in\mathcal A_n(A_k(p;s,r);\epsilon_k,\delta_k;\mathbf M)$ for all
sufficiently large $k\in S_p$. Choose a smaller contractible Fermi
half-ball (or interior ball)
$B_{\rho_0(p)}^{\mathrm F}(p)\subset B_{\bar\rho(p)}(p)$. Because
smooth-wall exclusion is already proved,
the pushed-loop argument of Theorem~\ref{core:maxp}, Step~1,
applies as in the proof of Lemma~\ref{collar:separation}(2), with
$\dim_{\mathcal H}(\operatorname{Sing}(I)\cup\operatorname{Sing}(S_j))\le n-7$.
Thus every connected component $\Sigma$ of
$\operatorname{reg}(I)\cap B_{\rho_0(p)}^{\mathrm F}(p)\cap U$ admits a
global smooth unit normal $\nu_\Sigma$. Now let
$\varphi\in C_c^\infty(\Sigma)$. Because $p\notin U$ and $\operatorname{supp}\varphi$
is a compact subset of $\Sigma\subset\operatorname{reg}(I)\cap U$, we have
$\operatorname{supp}\varphi\Subset A(p;s,r)\cap U$ for some $0<s<r<\bar\rho(p)$, so we
can pick an open set $O\Subset A(p;s,r)\cap U$ containing
$\operatorname{supp}\varphi$ and disjoint from $\operatorname{Sing}(I)$ and
from all other components of $\operatorname{spt}\|I\|$. For all large $k\in S_p$,
$O\Subset A_k(p;s,r)$ and $h_k|_O = g^{(c_k)}\to g$ smoothly, so our
self-contained mod-$2$ localized set interpolation (item~(i) of
Section~\ref{collar:selection_subsec}, applying identically whether $O$
meets $\partial_0 U$ or is strictly interior) gives
$\tau_k\in\mathcal A_n(O;\epsilon_k,\delta'_k;\mathcal F)$ in $(P_k,h_k)$,
and Step~4 of Lemma~\ref{collar:interior} (applied directly on $O$ with the
smooth unit normal $\nu_\Sigma$) yields $Q_\Sigma(\varphi)\ge 0$. Thus $I$
satisfies Lemma~\ref{collar:separation}(2), whence
$\operatorname{spt}\|I\|\Subset U$ (allowing $I=0$ for the moment).

Choose $d_0>0$ so small that the closed $4d_0$-neighborhood of
$\bigcup_{j=1}^q S_j$ in $\widehat U$ is disjoint from both
$\operatorname{spt}\|I\|$ and $\overline{E}_0$. Then along the nested
subsequences realizing the iterated limit
$W = \lim_{c\downarrow 0}\lim_{r\downarrow 0}\lim_{i\to\infty} W_i$, for all
sufficiently late $c$, for each such $c$ all sufficiently late $r$, and for
each such pair $(c,r)$ all sufficiently late $i$ in that realized
subsequence, the support of $V_i$ misses the core band
\begin{equation}\label{collar:empty}
 d_0 \le \operatorname{dist}_g\Bigl(x, \bigcup_{j=1}^q S_j\Bigr) \le 3d_0.
\end{equation}
Indeed, on the wider band $[d_0/2,7d_0/2]$ the metric is eventually $g^{(c)}$
(uniformly $C^\infty$-close to $g$), and each individual varifold $V_i$ is
already an integral $n$-varifold on the smooth rounded compact manifold
$(\widetilde P_i(L),h_{i,t_i})$ by Lemma~\ref{collar:interior}(a) (applied
to the simultaneous $5^m$ varifold $V_i$ of Lemma~\ref{collar:selection}),
with $\Theta^n(\|V_i\|,\cdot)\ge 1$ a.e.\ on
$\operatorname{spt}\|V_i\|\cap\operatorname{int}P_i$ and $\ge 1/2$ at
boundary support points on $\operatorname{spt}\|V_i\|\cap\partial_0 U$. Fixing a small uniform radius $r_0\in(0,d_0/8)$ below the
Fermi comparability radius of $\partial_0 U$ on $[d_0/2,7d_0/2]$, any
support point $z\in\operatorname{spt}\|V_i\|$ in \eqref{collar:empty} has a
nearby point $w\in B_{r_0/4}(z)$ (in $[3d_0/4,13d_0/4]$) with
$\Theta^n(\|V_i\|,w)\ge 1$ (interior) or $\ge 1/2$ (boundary). Writing
$b := \operatorname{dist}_{g^{(c)}}(w,\partial_0 U)$, the same two-center
monotonicity argument as in Lemma~\ref{collar:interior} (interior
monotonicity \cite{All72} on $B_{r_0/16}(w)$ if $b\ge r_0/8$; interior
monotonicity on $B_{b/2}(w)\subset B_{2b}^{\mathrm F}(p)$ followed by
boundary-centered monotonicity at the nearest boundary point
$p\in\partial_0 U$ from $2b$ to $r_0/2$ via Step~4 of
Theorem~\ref{exhaustion:blps_c}, cf.\ \cite[Theorem~3.4]{GLZ20}, if
$0<b<r_0/8$; or direct boundary-centered monotonicity at $w\in\partial_0 U$
up to $r_0/2$ if $b=0$) gives a uniform positive lower mass bound in the
wider band $[d_0/2,7d_0/2]$ independent of $i,r,c$, contradicting convergence
to $0$ of the integral of a cutoff supported in $[d_0/4,15d_0/4]$.

Restrict $V_i$ to the outer component of $\widetilde P_i(L)$ outside the
empty band \eqref{collar:empty} (the part of the core within distance $2d_0$
of $\bigcup_j S_j$, together with the entire warped end), calling this
restriction $\widehat V_i$ with measure $\lambda_i$. Multiplying test fields
by a smooth cutoff equal to $1$ on the outer component and $0$ on the inner
component shows that $\widehat V_i$ inherits free-boundary stationarity and
\eqref{collar:outward}. Put
$\mathcal O_{\mathrm{out}} := \{\operatorname{dist}_g(\cdot,\bigcup S_j)<3d_0\}\cap\Omega_c$.
Note that $\widehat V_i\equiv 0$ on
$(P_i\setminus G_i)\setminus\mathcal O_{\mathrm{out}}$, while on
$\mathcal O_{\mathrm{out}}\cap(P_i\setminus G_i)$ we have
$\widehat V_i \equiv V_i$ identically (so on every fixed relatively compact
subset $O\Subset\mathcal O_{\mathrm{out}}$, $\widehat V_i\equiv V_i$ holds
for all sufficiently large $i$).

Fix such late $(c,r)$ (in the realized nested subsequences above) and let
$\{i_\nu\}$ be an \emph{arbitrary} subsequence of the realized $i$-sequence
at $(c,r)$. By compactness of $[0,u]$ and the uniform mass bound
$\|\widehat V_{i_\nu}\|(\widetilde P_{i_\nu}(L))\le C_p$, pass to a further
subsequence (still denoted $\{i_\nu\}$) with $t_{i_\nu}\to t\in[0,u]$ and
$\widehat V_{i_\nu}\to\widehat V$ locally on $\Omega_c$. On compact subsets
of $\Omega_c$ (including $\Omega_c\cap\partial_0 U$), the metrics
$h_{i_\nu,t_{i_\nu}}$ converge smoothly in $C^\infty$ to
$h := e^{2t\zeta}g^{(c)}$, where the limiting cutoff $\zeta$ satisfies
$\partial_{\nu_{\partial_0 U}}\zeta = 0$ and $n|D(t\zeta)|_g\le c/8$ by
\eqref{collar:smallgradient}. Since $0\le t\zeta\le a c r$ and
$|\alpha_c\phi_\partial|=O(c)$, for all small $c$ we have
$\frac{9}{10}g\le h\le\frac{11}{10}g$ globally on $\Omega_c$, so on every
small $h$-Fermi ball $B_{r_1}^{\mathrm F,h}(y)\Subset\mathcal O_{\mathrm{out}}$
(below the Fermi comparability radius) we have
$\frac{1}{2}\operatorname{dist}_g(\cdot,y)\le\rho_y^{\mathrm F,h}\le 2\operatorname{dist}_g(\cdot,y)$.
Pick a fixed nested exhaustion by relatively open precompact subsets
$\mathcal O_1\Subset\mathcal O_2\Subset\dots\uparrow\mathcal O_{\mathrm{out}}$,
extract a further subsequence $i_{\nu_k}\to\infty$ of $\{i_\nu\}$ with
$\mathcal O_{k+1}\Subset P_{i_{\nu_k}}\setminus G_{i_{\nu_k}}$
(using $\mathcal O_{k+1}$ for the cutoff around $\overline{\mathcal O_k}$, without requiring
the smoothings $P_i$ to be nested), and for each $k$ select from the
simultaneous $5^m$ witness sequence of $V_{i_{\nu_k}}$ on
$\widetilde P_{i_{\nu_k}}(L)$ (Lemma~\ref{collar:selection}) a canonical
relative boundary $\tau_k$ with
$\mathbf F_{\overline{\mathcal O_k},h_{i_{\nu_k},t_{i_{\nu_k}}}}(|\tau_k|,V_{i_{\nu_k}})<2^{-k}$
and parameters $\epsilon_k,\delta_k<2^{-k}$. Because
$\operatorname{dist}_g\le d_{\mathrm{aux},i_{\nu_k}}\le\operatorname{dist}_g+2^{-i_{\nu_k}}$
on $\mathcal O_k$ and $\widehat V_{i_{\nu_k}}\equiv V_{i_{\nu_k}}$ on
$\mathcal O_k$, any fixed $5^m$-tuple of concentric $h$-Fermi or $h$-geodesic
annuli $\{A_a = A^h(y;s_a,r_a)\}_{a=1}^{5^m}$ with
$B_{r_1}^{\mathrm F,h}(y)\Subset\mathcal O_{\mathrm{out}}$ and
$s_a > 50 r_{a+1}$ satisfies
$\operatorname{diam}_{d_{\mathrm{aux},i_{\nu_k}}}(A_a)\le 4r_a+2^{-i_{\nu_k}}<5r_a$
and
$d_{\mathrm{aux},i_{\nu_k}}(A_a,A_{a+1})\ge\frac{1}{2}s_a-2r_{a+1}>23 r_{a+1}>2(5r_{a+1})$
for all large $k$, so
$\{(\tau_k,\widetilde P_{i_{\nu_k}}(L),h_{i_{\nu_k},t_{i_{\nu_k}}})\}$
satisfies the uniform $5^m$ annular almost-minimizing hypothesis of
Lemma~\ref{collar:interior}(b) on $\mathcal O_{\mathrm{out}}$ (while
$\widehat V\equiv 0$ on $\Omega_c\setminus\mathcal O_{\mathrm{out}}$). Hence
$\widehat V$ is a free-boundary stationary integral $n$-varifold in
$(\Omega_c, e^{2t\zeta}g^{(c)})$, satisfying~(W1), local full scalar
stability~(W2), optimal regularity up to $\partial_0\Omega_c$, and disjoint
from $\overline{E}_0$. By Theorem~\ref{exhaustion:package}(3),
Remark~\ref{exhaustion:conformal_shift}, and
Proposition~\ref{exhaustion:avoidance}, $\widehat V=0$. Because every
subsequence of the realized $i$-sequence at $(c,r)$ admits a further
subsequence converging locally to $0$ on $\Omega_c$, the entire realized
$i$-sequence at $(c,r)$ satisfies $\|\widehat V_i\|(K)\to 0$ as $i\to\infty$
on every compact subset $K\Subset\Omega_c$.

\begin{lemma}\label{collar:loss}
For the outer restriction $\widehat V_i$ along the realized $i$-sequence at
fixed late $(c,r)$ above (with $\alpha=1/2$),
\[
 \limsup_{i\to\infty}\|\widehat V_i\|\bigl(\widetilde P_i(L)\bigr)
 \le C_{c,p}\bigl(B_r + B_r/(r\kappa)\bigr) = O_{c,p}(r^{3/4}).
\]
\end{lemma}

\begin{proof}
Construct a smooth base cutoff $\xi:N\to[0,1]$ equal to $0$ on the open
set $D_{2.1}\supset\overline{D_2}$ and equal to $1$ off
$D_{3.9}\Subset D_4$ (so its transition occurs strictly inside levels $2$
and $4$, giving $\operatorname{supp}(D\xi)\subset D_4\setminus\overline{D_2}$),
with $|D\xi|_g\le C/r$ (using the same Fermi/interior ball construction as
for $\zeta$; when $J=0$, $D_\lambda=\emptyset$ for all $\lambda\in(0,18)$
and $\xi\equiv 1$). Recall from Lemma~\ref{collar:products} the strictly
positive constant $C_L\ge 1$ such that $|\nabla^g\varrho|_g\le C_L/r$ a.e.\
globally on $N$. Fix the compact regular patch
$K_{\mathrm{reg}} := \Gamma_c\setminus D_{5/4}\Subset\operatorname{reg}(\Gamma_c)$
(which contains a relative neighborhood of $\Gamma_c\setminus D_{3/2}$ in
$\operatorname{reg}(\Gamma_c)$, with $K_{\mathrm{reg}}=\Gamma_c$ when $J=0$).
By the glued regular-exhaustion collar construction before
Lemma~\ref{collar:products} (fixing $m_0\ge 1$ with
$K_{\mathrm{reg}}\subset K^{(m_0)}$ so that $W^{(m_0)}\subset W^{(m(i))}$ for
all $m(i)\ge m_0$), there exists a fixed width
$\delta_* = \delta_*(c,r)>0$ (independent of large $i$) such that for all
sufficiently large $i$ ($m(i)\ge m_0$): $Z_i \equiv Z$ identically on the
fixed ambient neighborhood $W^{(m_0)}\subset\widehat N$ of $K_{\mathrm{reg}}$
(matching its $N$-side definition on $W^{(m_0)}\cap N$ and independent of the
shrinking saturation threshold $\theta_i\downarrow 0$);
the smooth shifted image
$K_{\mathrm{reg},i} := \{F_Z(x,-\tau_i(x)) : x\in K_{\mathrm{reg}}\}\subset G_i$
($\tau_i = O(\sigma_i)\to 0$ smoothly in $C^\infty$ on the fixed parameter
domain $K_{\mathrm{reg}}$) satisfies $G_i\setminus D_{3/2}\subset K_{\mathrm{reg},i}$;
and the inward flow map
$(x,s)\mapsto F_{Z_i}(F_Z(x,-\tau_i(x)),s) = F_Z(x,s-\tau_i(x))$ on the
fixed parameter domain $K_{\mathrm{reg}}\times[-\delta_*,0]$ stays inside
$W^{(m_0)}$ and is a smooth embedding into $P_i\subset\Omega_c$ (mapping
$(K_{\mathrm{reg}}\cap\partial\operatorname{reg}\Gamma_c)\times[-\delta_*,0]$
into $\partial_0 U$ and the remainder into $\operatorname{int}(U)$),
converging smoothly in $C^\infty$ on $K_{\mathrm{reg}}\times[-\delta_*,0]$
to the smooth embedding $F_Z: K_{\mathrm{reg}}\times[-\delta_*,0]\to\overline{\Omega_c}$.
Restricting this uniform smooth embedding afterwards to the subset
$G_i\setminus D_{3/2}\subset K_{\mathrm{reg},i}$ (without claiming smooth
convergence of the clipped boundary $\partial(G_i\setminus D_{3/2})$) gives
a uniform inward collar strip
$S_i(\delta_*) := F_{Z_i}\bigl((G_i\setminus D_{3/2})\times[-\delta_*,0]\bigr)\subset P_i$,
on which all derivatives of $Z_i$ and $F_{Z_i}$ are bounded independently
of large $i$. (We never require a uniform-width flow over the
excised/rounded region $G_i\cap D_{3/2}$.)

Fix any inner strip width $\delta = \delta(c,r)\in\bigl(0,\min(\delta_*(c,r), r/(4 C_L))\bigr)$
(shrunk further below independently of large $i$), and write
$S_i(\delta) := F_{Z_i}\bigl((G_i\setminus D_{3/2})\times[-\delta,0]\bigr)\subset P_i$.
Define the lifted cutoff $\widehat\xi$ on the restricted inner collar
$S_i(\delta)$ by $\widehat\xi(F_{Z_i}(x,s)) := \xi(x)$ for
$(x,s)\in(G_i\setminus D_{3/2})\times[-\delta,0]$, and on the entire end
$G_i\times[0,L]$ (including the rounded corner) by
$\widehat\xi(x,s) := \xi(x)$. Note that $\widehat\xi$ is well-defined and
smooth on $S_i(\delta)$ because $F_{Z_i}$ is an embedding on
$K_{\mathrm{reg},i}\times[-\delta_*,0]\supset(G_i\setminus D_{3/2})\times[-\delta,0]$,
matches the end definition at $s=0$, and vanishes identically on the entire
open lateral buffer $F_{Z_i}\bigl((G_i\cap(D_{2.1}\setminus\overline{D_{3/2}}))\times[-\delta,0]\bigr)$
(as well as on $(G_i\cap D_{2.1})\times[0,L]$) because $\xi\equiv 0$ on
$D_{2.1}\supset\overline{D_2}$. Define the flow-lifted transition region
(restricted to where the uniform flow exists and intersected with the
rounded domain $\widetilde P_i(L)$) by
\[
 \widehat D_4^{\mathrm{reg}}
 := \bigl(((G_i\cap D_4)\times[0,L])\cap\widetilde P_i(L)\bigr)
    \cup F_{Z_i}\bigl((G_i\cap(D_4\setminus D_{3/2}))\times[-\delta,0]\bigr),
\]
and set
$D_6^{\mathrm{tot}} := D_6\cup\bigl(((G_i\cap D_6)\times[0,L])\cap\widetilde P_i(L)\bigr)$
(on which $\zeta_i\equiv 1$, so $\|\widehat V_i\|(D_6^{\mathrm{tot}})\le B_r$
by \eqref{collar:bad}). Because $|Z_i|_g\equiv 1$ and $\varrho$ has global
Lipschitz constant $\le C_L/r$, for every $x\in G_i\cap(D_{3.9}\setminus D_{3/2})$
and $s\in[-\delta,0]$ we have
$|\varrho(F_{Z_i}(x,s)) - \varrho(x)| \le (C_L/r)\delta < 1/4$, so
$F_{Z_i}(x,s)\in D_5\subset D_6$ (while for $x\in G_i\setminus D_2$,
$F_{Z_i}(x,s)\notin D_{7/4}\supset D_{3/2}$). Consequently,
$\operatorname{supp}(D\widehat\xi)\subset\widehat D_4^{\mathrm{reg}}\subset D_6^{\mathrm{tot}}$
with $|D\widehat\xi|_{h_i}\le C/r$ (after shrinking $\delta$ below so that
$e^{D\delta}\le 2$ with $D\ge 2C_c/r$ gives $(C_c/r)\delta\le\frac{1}{2}\ln 2$
and hence $\|d(\pi_1\circ F_{Z_i}^{-1})\|_g\le 2$ on $S_i(\delta)$).

Restricting the uniform $C^\infty$ bounds on
$K_{\mathrm{reg},i}\times[-\delta,\epsilon_i]$ to $S_i(\delta)$ and
$(G_i\setminus D_{3/2})\times[0,\epsilon_i]$ gives a constant $C_0(c,r)$
(independent of large $i$ and $\epsilon_i$) such that
$|\nabla^{h_i}_{\partial_s}\partial_s|\le C_0(c,r)$,
$|\partial_s\alpha_s|\le C_0(c,r)$ (with $\alpha_s := q_i'(s)\omega_{i,q_i(s)}$
on $[0,\epsilon_i]$ and $\alpha_s := \omega_{i,s}$ on $[-\delta,0]$), and
$|ds(v)|\le C_0(c,r)\max(|s|,\epsilon_i)$ throughout Stage~1
($s\in[0,\epsilon_i]$) and $S_i(\delta)$, while
$|A_{i,\sigma}|\le C_c/r$ there (denoting the flow parameter by $\sigma$ to
distinguish it from the unit vector $v$). For any unit vector
$v\perp_{h_i}\partial_s$, decompose $v = a\,\partial_s + w$ with
$w\in TG_i$ and $a = ds(v) = -\alpha_s(w)$
(so $|w|_{h_i} = 1+O_{c,r}(\max(|s|,\epsilon_i))$). Extending $w\in TG_i$
independently of $s$ (so $[w,\partial_s]=0$) and using $|\partial_s|_{h_i}\equiv 1$,
the Koszul formula for the full mixed-coefficient metric \eqref{collar:twostage}
gives the exact identity
\[
 h_i(\nabla^{h_i}_v\partial_s, v)
 = ds(v)\,(\partial_s\alpha_s)(w)
   - \psi_i'(s)\,e^{-2\psi_i(s)}\gamma_{i,q_i(s)}(w,w)
   + q_i'(s)\,e^{-2\psi_i(s)}\frac{1}{2}(\partial_\sigma\gamma_{i,\sigma})\big|_{\sigma=q_i(s)}(w,w),
\]
where $\frac{1}{2}(\partial_\sigma\gamma_{i,\sigma})(w,w) = g(\nabla^g_w Z_i,w)$ is
bounded by $(C_c/r + O_{c,r}(|\sigma|))|w|_g^2$ on $S_i(\delta)$ and Stage~1 off
$D_{3/2}$, and the cross-term
satisfies $|ds(v)|\,|(\partial_s\alpha_s)(w)| \le 2 C_0(c,r)^2\max(|s|,\epsilon_i)$.
Fix $D = D(c,r) := 2 C_c/r + 2 + 4 C_0(c,r)^2/c$, and shrink
$\delta = \delta(c,r)\in\bigl(0,\min(\delta_*(c,r), r/(4 C_L))\bigr)$
(independent of large $i$) so small that on $S_i(\delta)$ we have
$\operatorname{div}^g Z_i\le -3c/4$, $2C_0(c,r)^2\delta\le 1$,
$|h_i(\nabla^{h_i}_v\partial_s,v)|\le 2C_c/r+2$, $e^{D\delta}\le 2$
(in particular $(C_c/r)\delta\le\frac{1}{2}\ln 2$ and
$\|d(\pi_1\circ F_{Z_i}^{-1})\|_g\le 2$ on $S_i(\delta)$, justifying the
$(c,r)$-independent bound $|D\widehat\xi|_{h_i}\le C/r$ above), and
$D(c,r)\,C_0(c,r)\,\delta \le c/16$. (On Stage~1
$(G_i\setminus D_{3/2})\times[0,\epsilon_i]$, we have
$|ds(v)|\,|(\partial_s\alpha_s)(w)| = O_{c,r}(\epsilon_i) = o_i(1)$,
so $|h_i(\nabla^{h_i}_v\partial_s,v)|\le 2C_c/r+2$ holds there as well for
all large $i$.)

Define the continuous piecewise-smooth vertical test field on
$\widetilde P_i(L)$ by
\[
 X := \begin{cases}
  \widehat\xi\, F(s)\,\partial_s & \text{on } (G_i\times[0,L])\cap\widetilde P_i(L),\\
  \widehat\xi\, F(s)\, Z_i       & \text{on } S_i(\delta),\\
  0                              & \text{on } P_i\setminus S_i(\delta),
 \end{cases}
\]
where $F(s) := \exp\bigl(-D\min(s,\epsilon_i)\bigr)$ for $s\ge -\delta/2$,
smoothly cut off to $0$ on $[-\delta,-\delta/2]$ (vanishing identically near
$s=-\delta$, with $F\ge 1/2$ on $[0,L]$ for large $i$ since
$D(c,r)\epsilon_i\to 0$). Because $\widehat\xi\equiv 0$ on the open lateral
buffer $F_{Z_i}\bigl((G_i\cap(D_{2.1}\setminus\overline{D_{3/2}}))\times[-\delta,0]\bigr)$
and $F\equiv 0$ near $s=-\delta$, extending $X$ by $0$ across both the
lateral and inner edges of $S_i(\delta)$ yields a globally well-defined,
continuous, piecewise-smooth vector field on $\widetilde P_i(L)$ (smooth
everywhere except the interior kink at $s=\epsilon_i$, where $ds(v)\equiv 0$).
By \eqref{collar:cornernormal} and tangency of $Z_i$ to $\partial_0 U$, we
have $h_{i,t_i}(X,\nu_{\partial\widetilde P_i(L)})\ge 0$ everywhere on
$\partial\widetilde P_i(L)$ (vanishing on $\partial_0 P_i$ and
$\partial_0 G_i\times[0,L-\delta_i']$, nonnegative on the rounded corner and
terminal face). Therefore \eqref{collar:outward} gives
$\delta_{h_{i,t_i}}\widehat V_i(X)\ge 0$ (with the kink at $s=\epsilon_i$
justified by the interior-level remark after \eqref{collar:vert}).

We estimate $\operatorname{div}^{h_{i,t_i}}_T X$ on $\operatorname{supp}(X)$
(where $x\in G_i\setminus D_2$):
\begin{enumerate}
\item On the deeper half $F_{Z_i}\bigl((G_i\setminus D_2)\times[-\delta,-\delta/2]\bigr)$
of the restricted inner strip (where the cutoff on $F$ acts), since
$G_i\setminus D_2\subset K_{\mathrm{reg},i}$ and
$F_{Z_i}(F_Z(x,-\tau_i(x)),s)=F_Z(x,s-\tau_i(x))$ converges uniformly on
$K_{\mathrm{reg}}\times[-\delta,-\delta/2]$ to the smooth embedding
$F_Z: K_{\mathrm{reg}}\times[-\delta,-\delta/2]\to\Omega_c$ (which stays
compactly inside $\Omega_c$ because $F_Z$ meets $\Gamma_c$ only at $s=0$),
this region is contained for all sufficiently large $i$ in a fixed compact
subset $K_1\Subset\Omega_c$ (a thin closed neighborhood of
$F_Z(K_{\mathrm{reg}}\times[-\delta,-\delta/2])\Subset\Omega_c$), so the
integral over it is $o_i(1)$.
\item On the outer half $F_{Z_i}\bigl((G_i\setminus D_2)\times[-\delta/2,0]\bigr)$
of the restricted inner strip and on Stage~1
$(G_i\setminus D_2)\times[0,\epsilon_i]$, we have
$\operatorname{div}^{h_i}(\partial_s)\le -3c/4 + o_i(1)$
by \eqref{collar:divstage1}, $F'(s)=-D F(s)$, and
$|\nabla^{h_i}_{\partial_s}\partial_s|\le C_0(c,r)$. By Young's inequality,
\[
 \bigl|z\sqrt{1-z^2}\,h_i(\nabla^{h_i}_{\partial_s}\partial_s, v)\bigr|
 \le \frac{c}{8} + \frac{2C_0(c,r)^2}{c} z^2.
\]
The cross-term $-F'(s)z\sqrt{1-z^2}\,ds(v)$ in \eqref{collar:vert} has
magnitude at most $D(c,r)C_0(c,r)\epsilon_i F(s)$ (which is $o_i(1)F(s)$) on
$[0,\epsilon_i]$, and at most $D(c,r)C_0(c,r)\delta F(s)\le\frac{c}{16}F(s)$
on $[-\delta/2,0]$. The conformal term $n X(\Phi_{i,t_i})$ has magnitude at
most $\frac{c}{4}\widehat\xi F$ on $[-\delta/2,\epsilon_i]$ because
$n|D(t_i\zeta_i)|_{h_i}\le c/8$ by \eqref{collar:smallgradient} and
$n\alpha_c|\partial_s\widetilde\phi_\partial|\le c/8$.
Since $D\ge 2C_c/r + 2 + 4C_0(c,r)^2/c$ absorbs both the full
mixed-coefficient term $|h_i(\nabla^{h_i}_v\partial_s,v)|$ and
$\frac{2C_0(c,r)^2}{c}z^2$, we obtain in \eqref{collar:div}--\eqref{collar:vert}
a negative contribution $\le -\frac{c}{4}\widehat\xi F$ (modulo the
$\nabla\widehat\xi$ term and $o_i(1)\widehat\xi F$).
\item On Stage~2 and the entire warped tail $(G_i\setminus D_2)\times[\epsilon_i,L]$
(including the rounded corner and terminal face), $ds(v)\equiv 0$,
$\nabla^{h_i}_{\partial_s}\partial_s\equiv 0$, $F$ is constant,
$\partial_s\Phi_{i,t_i}\equiv 0$ (so the conformal term vanishes identically),
and $\psi_i'(s)\ge \kappa$, so the trace without the $\nabla\widehat\xi$
term equals $-\psi_i'(s)(n-z^2)\widehat\xi F\le -\kappa(n-1)\widehat\xi F$.
\end{enumerate}
Since $\nabla\widehat\xi$ is supported in
$\widehat D_4^{\mathrm{reg}}\subset D_6^{\mathrm{tot}}$ (where $\zeta_i=1$)
with $|D\widehat\xi|_{h_i}\le C/r$, its integral is bounded by $C B_r/r$.
Set
\[
 Q_i^{\mathrm{good}}
 := \bigl(((G_i\setminus D_4)\times[0,L])\cap\widetilde P_i(L)\bigr)
    \cup F_{Z_i}\bigl((G_i\setminus D_4)\times[-\delta/2,0]\bigr),
\]
on which $\widehat\xi\equiv 1$ (while on the remaining transition part of
$\operatorname{supp}(X)$ in $(2)$--$(3)$, the non-$\nabla\widehat\xi$
contribution is $\le 0$ since $\widehat\xi\ge 0$). Thus for a dimensional
constant $a_1>0$ and small $r$,
\[
 0 \le \delta_{h_{i,t_i}}\widehat V_i(X)
 \le -a_1\kappa\,\lambda_i(Q_i^{\mathrm{good}}) + C B_r/r + o_i(1),
\]
giving
$\limsup_{i\to\infty}\|\widehat V_i\|(Q_i^{\mathrm{good}})\le C_{c,p} B_r/(r\kappa)$.
Finally, we claim that the complement
$\widetilde P_i(L)\setminus\bigl(Q_i^{\mathrm{good}}\cup D_6^{\mathrm{tot}}\bigr)$
is contained in a fixed compact subset $K_2\Subset\Omega_c$ for all
sufficiently large $i$. Indeed, since $D_4\subset D_6$, the entire rounded
end $(G_i\times[0,L])\cap\widetilde P_i(L)$ is covered by
$Q_i^{\mathrm{good}}\cup D_6^{\mathrm{tot}}$,
so any remaining point lies in
$P_i\setminus\bigl(D_6\cup F_{Z_i}((G_i\setminus D_4)\times[-\delta/2,0])\bigr)$.
Suppose for contradiction that a sequence $p_{i_k}$ in this remainder
approaches $\Gamma_c$; passing to a subsequence, $p_{i_k}\to p\in\Gamma_c$.
Since $D_6$ is open and $p_{i_k}\notin D_6$, we have
$p\in\Gamma_c\setminus D_6\Subset\Gamma_c\setminus\overline{D_5}\subset\operatorname{int}_{\Gamma_c}(K_{\mathrm{reg}})$.
Choose a small open neighborhood $U_p\Subset\Gamma_c\setminus\overline{D_5}$
of $p$ in $\operatorname{reg}(\Gamma_c)$ and $\eta>0$ (independent of large
$i$) as follows: because $Z = -\nabla^g u_0/|\nabla^g u_0|_g$ points outward
from $\Omega_c$ (so the inward side $\overline{\Omega_c}$ corresponds to
negative flow times $s\le 0$), in the inverse flow chart
$F_Z: U_p\times(-\delta_*,\delta_*)\to\widehat N$ in the ambient extension
$\widehat N$ at an interior regular point $p\in\operatorname{reg}_i(\Gamma_c)$
(including any boundary-parallel touching point in $K_{\mathrm{tan}}$, if
present; intersected with the inward side
$\overline{\Omega_c}$), or in the boundary-preserving half-chart
$F_Z: U_p\times[-\delta_*,0]\to\overline{\Omega_c}$ at a genuine
free-boundary point $p\in\partial\operatorname{reg}(\Gamma_c)$ (where
$Z\in T(\partial_0 U)$), shrink $\eta>0$ so small that
$B_\eta(p)\cap\overline{\Omega_c}\subset F_Z(U_p\times[-\delta/4,0])$
and $F_Z(x,-\tau_i(x))\in G_i\setminus D_4$ for all $x\in U_p$ and all
sufficiently large $i$. In the fixed inward flow chart
$F_Z(U_p\times[-\delta_*,0])$, every point
$q = F_Z(x,-a)\in B_\eta(p)\cap P_i$ satisfies $x\in U_p$ and
$\tau_i(x)\le a\le\delta/4$ (since $P_i\subset\Omega_c$ lies on the inward
side $a\ge\tau_i(x)$ of $G_i = \{F_Z(x,-\tau_i(x))\}$ over $U_p$); setting $s := \tau_i(x)-a\in[-\delta/4,0]\subset[-\delta/2,0]$ and using
$Z_i\equiv Z$ identically on the fixed ambient neighborhood
$W^{(m_0)}\subset W^{(m(i))}\subset\widehat N$ of $K_{\mathrm{reg}}$ (for all
large $i$ with $m(i)\ge m_0$) gives
$x_i := F_Z(x,-\tau_i(x))\in G_i\setminus D_4$ and
$q = F_Z(x,-a) = F_{Z_i}(x_i,s)\in F_{Z_i}((G_i\setminus D_4)\times[-\delta/2,0])$.
Hence $B_\eta(p)\cap P_i\subset F_{Z_i}((G_i\setminus D_4)\times[-\delta/2,0])$
for all sufficiently large $i$, contradicting $p_{i_k}\to p$ with
$p_{i_k}\in P_{i_k}\setminus F_{Z_{i_k}}((G_{i_k}\setminus D_4)\times[-\delta/2,0])$.
Thus the remainder stays at uniform positive distance from $\Gamma_c$ inside
$P_i\subset\Omega_c$, lying in a fixed compact set $K_2\Subset\Omega_c$
whose $\widehat V_i$-mass tends to $0$ as $i\to\infty$. Summing the three
regions $Q_i^{\mathrm{good}}$, $D_6^{\mathrm{tot}}$ (mass $\le B_r$ by
\eqref{collar:bad}), and $K_2$ (mass $o_i(1)$), and recalling
$B_r = O_{c,p}(r^{13/4})$ and $\kappa = r^{3/2}$, gives
$B_r/(r\kappa) = O_{c,p}(r^{3/4})$ and proves the lemma.
\end{proof}

Sending $r\downarrow 0$ at fixed $c$ eliminates all outer and end mass, so
$W = I$ with full mass $b$ by \eqref{collar:mass}. By our simultaneous
diagonal selection conditions~(a)--(c) above
($|\mathbf M_{h_k}(\tau_k)-\|V_k\|_{h_k}(P_k)|<2^{-k}$,
$|\|V_k\|_{h_k}(P_k)-b|<2^{-k}$, local test-function convergence on the
increasing exhaustion $\{O_k\}$, and collapsed-measure convergence
$W_{c_k,r_k,i_k}\rightharpoonup W = I$), the diagonal sequence
$V_k := V_{c_k,r_k,i_k}$ and its simultaneous $5^m$ almost-minimizing
canonical relative boundaries $\tau_k = \partial[[D_k]]$ (from
Lemma~\ref{collar:selection}) both converge locally on $U$ to $I$ with no
mass loss ($\mathbf M_{h_k}(\tau_k)\to\|I\|_g(U)=b$), with metrics
$h_k$ satisfying $h_k|_{O_k} = g^{(c_k)} = e^{-2\alpha_{c_k}\phi_\partial}g$
converging smoothly in $C^\infty$ to $g$ on every relatively compact subset of $U$.

\subsection{Even multiplicity of one-sided components}

To complete Theorem~\ref{collar:realization}, let $\Sigma$ be a connected
component of $\operatorname{spt}\|I\|$ of fixed multiplicity $Q\in\mathbb N_{>0}$,
and suppose $\Sigma$ is one-sided. (Note that if $\Sigma$ is a closed
minimal component of $\partial_0 U$, then $\Sigma$ is automatically
two-sided, oriented by $\mathbf n_{\partial_0 U}$, so the claim is vacuous
for such components.) Choose a relatively open neighborhood $O\Subset U$ of
$\Sigma$ disjoint from all other components of $\operatorname{spt}\|I\|$ and
from $\bigcup_{l=1}^q S_l$. Use the \emph{single} diagonal sequence of good
canonical relative boundaries $\tau_k = \partial[[D_k]]$ produced by
Lemma~\ref{collar:selection} above (satisfying $\mathbf F_{O,h_k}(|\tau_k|,V_k)\to 0$
and the simultaneous $5^m$ free-boundary almost-minimizing property on
$\widetilde P_{i_k}(L_k)$ with respect to $d_{\mathrm{aux},k}$ and parameters
$\epsilon_k,\delta_k\downarrow 0$, where $O\Subset P_{i_k}\setminus G_{i_k}$,
$\operatorname{dist}_g\le d_{\mathrm{aux},k}\le\operatorname{dist}_g+2^{-i_k}$
on $O$, and $h_k = g^{(c_k)}\to g$ smoothly in $C^\infty(O)$). Pass to a
subsequence so that $D_k\to D$ in $L^1(O)$ for a single global
finite-perimeter set $D\subset O$. Since $|\tau_k|\to I = Q|\Sigma|$ on $O$,
the relative boundary $\partial[[D]]$ in $\operatorname{int}(O)$ is
supported on $\Sigma$; in particular, $\mathbf 1_D$ is locally constant on
$\operatorname{int}(O)\setminus\Sigma$.

We first extract a finite exceptional set $\mathcal E\subset O\cap\operatorname{int}(U)$
of size at most $5^m-1$ and a common subsequence $S$ along which
\emph{this exact same sequence $\{\tau_k\}_{k\in S}$} is locally almost
minimizing at every point of $(O\cap\operatorname{int}(U))\setminus\mathcal E$. For each $x\in O\cap\operatorname{int}(U)$ and
large $k$, set
$r_k(x) := \sup\{\rho\in(0,\frac{1}{2}\operatorname{dist}_g(x,\partial O\cup\partial N)) : \tau_k\in\mathcal A_n(B_\rho(x);\epsilon_k,\delta_k;\mathbf M)\}$
(with the convention $\sup\emptyset := 0$).
Construct nested subsequences $S_0\supset S_1\supset\dots$ and finite sets
$\mathcal E_0 = \emptyset\subset\mathcal E_1\subset\dots$ inductively: at
step $s$, if $\liminf_{k\in S_s} r_k(x) > 0$ for every
$x\in(O\cap\operatorname{int}U)\setminus\mathcal E_s$, stop and set
$\mathcal E := \mathcal E_s$, $S := S_s$; otherwise pick a point
$x_{s+1}\in(O\cap\operatorname{int}U)\setminus\mathcal E_s$ with
$\liminf_{k\in S_s} r_k(x_{s+1})=0$, pass to a subsequence $S_{s+1}\subset S_s$
along which $r_k(x_{s+1})\to 0$, and put
$\mathcal E_{s+1} := \mathcal E_s\cup\{x_{s+1}\}$. This loop terminates at
some $s\le 5^m-1$: otherwise for the $5^m$ distinct points
$x_1,\dots,x_{5^m}\in O\cap\operatorname{int}U$, choosing a common radius
\[
 0 < \rho < \min\biggl\{\frac{1}{10}\min_{a\neq b}\operatorname{dist}_g(x_a,x_b),\;
   \frac{1}{4}\min_{1\le a\le 5^m}\operatorname{dist}_g(x_a,\partial O\cup\partial N)\biggr\}
\]
ensures that every ball $B_\rho(x_a)$ lies strictly inside $O\cap\operatorname{int}U$
within the cutoff radius of $x_a$ and that $\{B_\rho(x_a)\}_{a=1}^{5^m}$ is
a $d_{\mathrm{aux},k}$-$2$-admissible $5^m$-tuple for all sufficiently large
$k\in S_{5^m}$ on all of which
$\tau_k\notin\mathcal A_n(B_\rho(x_a);\epsilon_k,\delta_k;\mathbf M)$,
contradicting the simultaneous $5^m$ property of $\tau_k$. Note that passing
to the subsequence $S$ does \emph{not} alter the $L^1$-limit
$D = \lim_{k\in S} D_k$.

Now fix any point $x\in(\operatorname{reg}(\Sigma)\cap\operatorname{int}(U))\setminus\mathcal E$.
Since $r_*(x) := \liminf_{k\in S} r_k(x) > 0$, choose a small coordinate
ball $B_x := B_r(x)\Subset O\cap\operatorname{int}(U)$ with
$2r < r_*(x)$, a compact minimal-foliation neighborhood
$\widetilde K_x = \bigcup_{t\in[-1,1]} L_t\Subset B_x$ of $x$ (foliated by
smooth $g$-minimal graphical disks $\{L_t\}_{t\in[-1,1]}$ over a small
closed disk in $\Sigma$ around $x$, with central leaf
$L_0 = \Sigma\cap\widetilde K_x$, $L_t\subset B_x^+$ for $t>0$, and
$L_t\subset B_x^-$ for $t<0$), and a smaller closed ball
$K_x\Subset\operatorname{int}(\widetilde K_x)$ centered at $x$ such that
$\Sigma\cap B_x$ divides $B_x$ into two connected open half-balls $B_x^\pm$
(with $B_x^\pm\setminus K_x$ connected and nonempty). Note that both the
lateral boundary $\bigcup_{t\in[-1,1]}\partial L_t$ and the extreme leaves
$L_{\pm 1}$ lie strictly inside the open exterior $B_x\setminus K_x$. For all
large $k\in S$, $\tau_k\in\mathcal A_n(B_{2r}(x);\epsilon_k,\delta_k;\mathbf M)$,
so the strictly interior case of our self-contained mod-$2$ localized set
interpolation (item~(i) of Section~\ref{collar:selection_subsec}, since
$\overline{B_x}\cap\partial P=\emptyset$, with $\delta'_k\le\delta_k/2$
below the relative isoperimetric threshold $\eta_0$ and
$\frac{1}{3}|P_k\setminus\overline{B_x}|_{h_k}$) gives $\delta'_k\downarrow 0$
such that \emph{the exact same cycle}
$\tau_k$ satisfies $\tau_k\in\mathcal A_n(B_x;\epsilon_k,\delta'_k;\mathcal F)$.
Taking the $h_k$-mass-minimizing replacement $\tau_k^* = [T_{D_k^*}]$
of $\tau_k = [T_{D_k}]$ on $K_x$ (without switching sequences), by the
definition of phase-local $\mathcal F$-deformations supported in $K_x$
($\operatorname{spt}_{\mathrm{ph}}(\tau_k^*-\tau_k)\subset K_x\Subset B_x$), the aligned
phase $D_k^*\in\mathcal C(P_k)$ already satisfies $D_k^* = D_k$ a.e.\ outside
$K_x$ (in particular $D_k^* = D_k$ on the connected exterior
$B_x\setminus K_x$). The replacement varifold limit
$I' = \lim_k|\tau_k^*|_{h_k}$ is stationary in $B_x$ and agrees with $Q|\Sigma|$
on the open exterior $B_x\setminus K_x$, so
$\operatorname{spt}\|I'\|\cap\widetilde K_x\subset K_x\cup L_0$; in
particular, $\operatorname{spt}\|I'\|$ is strictly disjoint from $L_{\pm 1}$
and from $\partial L_t$ for every $t\neq 0$.
If $\operatorname{spt}\|I'\|\cap K_x$ (including any point of $\partial K_x$)
met $B_x^+$, then by compactness of $\operatorname{spt}\|I'\|\cap\widetilde K_x\subset K_x\cup L_0$
the extremal level
$t_+ := \sup\{t\in(0,1]: \operatorname{spt}\|I'\|\cap L_t\neq\emptyset\}$
would satisfy $0<t_+<1$ and be attained at a point
$q\in\operatorname{spt}\|I'\|\cap L_{t_+}\cap K_x$, which lies strictly in
the interior of the smooth $g$-minimal disk $L_{t_+}$ (since
$K_x\Subset\operatorname{int}(\widetilde K_x)$), with $\operatorname{spt}\|I'\|$
lying on the $\{t\le t_+\}$ side of $L_{t_+}$ inside $\operatorname{int}(\widetilde K_x)\subset B_x$.
White's interior strong maximum principle \cite[Theorem~4(1)]{Whi10} would
then force the connected open interior $\operatorname{int}(L_{t_+})\subset\operatorname{spt}\|I'\|$,
and closedness of $\operatorname{spt}\|I'\|$ would yield the full closed leaf
$L_{t_+}\subset\operatorname{spt}\|I'\|$, contradicting
$\partial L_{t_+}\cap\operatorname{spt}\|I'\|=\emptyset$; the identical
argument on $t\in[-1,0)$ excludes $B_x^-$. Hence
$\operatorname{spt}\|I'\|\cap B_x\subset\Sigma\cap B_x$,
so by the constancy theorem \cite{All72} on the connected smooth disk
$\Sigma\cap B_x$ and agreement $I'=Q|\Sigma|$ on the exterior overlap
$\Sigma\cap(B_x\setminus K_x)$, we obtain $I' = Q|\Sigma|$ on $B_x$. Passing to
a subsequential $L^1$-limit $D^* = \lim_k D_k^*$ on $B_x$, we have
$D^* = D$ on $B_x\setminus K_x$; since both $\mathbf 1_D$ and
$\mathbf 1_{D^*}$ are constant on each connected half-ball $B_x^\pm$, it
follows that $D^* = D$ identically on $B_x$.
On $\operatorname{int}(K_x)$, each $\tau_k^* = [T_{D_k^*}]$ is a local
$h_k$-perimeter minimizer converging as varifolds to the smooth multiplicity-$Q$
minimal disk $Q|\Sigma\cap\operatorname{int}(K_x)|$. Choose a strictly
smaller radius $r'\in(0,r/4)$ so that the normal graphical cylinder
$C_x := D_{x,r'}\times(-r',r')\Subset\operatorname{int}(K_x)$ around $x$
over the geodesic disk $D_{x,r'}\subset\Sigma\cap\operatorname{int}(K_x)$
fits compactly inside $\operatorname{int}(K_x)$, with half-cylinder
$\frac{1}{2}C_x := D_{x,r'/2}\times(-r'/2,r'/2)$. By interior
Schoen--Simon sheeting \cite{SS81} (or Theorem~\ref{exhaustion:blps_c}(1)
with $a_k=0$), for all sufficiently large $k$,
$\operatorname{spt}\|\tau_k^*\|\cap\frac{1}{2}C_x = \partial^* D_k^*\cap\frac{1}{2}C_x$
is a union of $Q$ strictly ordered smooth graphs $u_{k,1}<\dots<u_{k,Q}$
over the disk $D_{x,r'/2}\subset\Sigma$ converging in $C^\infty$ to $0$.
Crossing each smooth sheet $u_{k,a}$ switches $\mathbf 1_{D_k^*}$ between
$0$ and $1$ exactly once, so for any two fixed small open balls
$U^+\Subset B_x^+\cap\frac{1}{2}C_x$ and
$U^-\Subset B_x^-\cap\frac{1}{2}C_x$ (which lie strictly above $u_{k,Q}$ and
strictly below $u_{k,1}$, respectively, for all sufficiently large $k$),
$\mathbf 1_{D_k^*}$ is constant on each of $U^\pm$ and satisfies
$\mathbf 1_{D_k^*}|_{U^+}\equiv\mathbf 1_{D_k^*}|_{U^-}+Q\pmod 2$. Passing
to the $L^1$-limit $D^* = D$ on $U^\pm$ yields
$\mathbf 1_D|_{B_x^+} \equiv \mathbf 1_D|_{B_x^-} + Q \pmod 2$ for every
$x\in(\operatorname{reg}(\Sigma)\cap\operatorname{int}(U))\setminus\mathcal E$.
Because $\mathcal E$ is finite and $\mathbf 1_D$ is locally constant on
$\operatorname{int}(O)\setminus\Sigma$ (and puncturing a connected
half-ball $B_x^\pm$ at finitely many boundary points leaves it connected),
the parity jump holds at \emph{every} $x\in\operatorname{reg}(\Sigma)\cap\operatorname{int}(U)$:
\[
 \mathbf 1_D|_{B_x^+} \equiv \mathbf 1_D|_{B_x^-} + Q \pmod 2
 \qquad \text{for every } x\in\operatorname{reg}(\Sigma)\cap\operatorname{int}(U).
\]

Now suppose for contradiction that $Q$ is odd. By Lemma~\ref{core:decompose},
$\operatorname{reg}(\Sigma)$ is connected, and since $\Sigma$ is one-sided
there exists a smooth closed normal-line-reversing loop
$\gamma:S^1\to\operatorname{reg}_i(\Sigma)$ (pushing any loop in
$\operatorname{reg}(\Sigma)$ slightly off $\partial\operatorname{reg}(\Sigma)$).
Define a unit normal vector field $\nu(t)\in N_{\gamma(t)}\Sigma$ along
$\gamma$ as follows:
\begin{itemize}
\item If $\gamma(t)\in\operatorname{int}(U)$, let $\nu(t)$ be the unit
normal to $\Sigma$ at $\gamma(t)$ pointing from $\{D=0\}$ into $\{D=1\}$
(well-defined since $Q$ is odd and $D$ takes opposite values on the two
sides of $\Sigma$ at $\gamma(t)$).
\item If $\gamma(t)\in\operatorname{Touch}(\Sigma)\subset\partial_0 U$,
choose a small Fermi cylinder $C_t = B_\rho^{\partial_0 U}(\gamma(t))\times[0,\rho)\Subset O$
in which $\Sigma\cap C_t$ is a smooth minimal graph $\{s = u(y)\}$ ($u\ge 0$,
$u(0)=0$). Because the upper collar
$C_t^+ := \{s>u(y)\}\subset C_t\cap(\operatorname{int}(U)\setminus\Sigma)$
is connected, $\mathbf 1_D$ takes a single constant value $\varepsilon_t\in\{0,1\}$
on $C_t^+$. Set $\nu(t) := (2\varepsilon_t-1)\,\mathbf n_{\partial_0 U}(\gamma(t))$
(pointing into $C_t^+$ if $\varepsilon_t=1$, and out of $C_t^+$ if $\varepsilon_t=0$).
\end{itemize}
We verify that $\nu:S^1\to N\Sigma$ is continuous everywhere on $S^1$.
Continuity at every $t_0$ with $\gamma(t_0)\in\operatorname{int}(U)$ is
immediate. If $\gamma(t_0)\in\operatorname{Touch}(\Sigma)$, let $C_{t_0}$
be the Fermi cylinder above with $\mathbf 1_D\equiv\varepsilon_{t_0}$ on
$C_{t_0}^+$. For any $t$ close enough to $t_0$ that $\gamma(t)\in C_{t_0}$:
if $\gamma(t)\in\operatorname{Touch}(\Sigma)$, then $C_t^+\cap C_{t_0}^+$ is
nonempty and open, so $\varepsilon_t=\varepsilon_{t_0}$ and
$\nu(t) = (2\varepsilon_{t_0}-1)\mathbf n_{\partial_0 U}(\gamma(t))\to\nu(t_0)$;
if $\gamma(t)\in\operatorname{int}(U)$, the upward unit normal
$\nu^{\mathrm{up}}(\gamma(t))$ of $\{s=u(y)\}$ points into $C_{t_0}^+$
(where $\mathbf 1_D\equiv\varepsilon_{t_0}$), while oddness of $Q$ forces
$\mathbf 1_D\equiv 1-\varepsilon_{t_0}$ on the lower side $\{0<s<u(y)\}$
near $\gamma(t)$, so $\nu(t) = (2\varepsilon_{t_0}-1)\nu^{\mathrm{up}}(\gamma(t))\to(2\varepsilon_{t_0}-1)\mathbf n_{\partial_0 U}(\gamma(t_0)) = \nu(t_0)$.
Thus $\nu$ is a globally continuous unit normal along $\gamma$, contradicting
that $\gamma$ reverses the normal line of $\Sigma$. Therefore $Q$ must be even
(directly establishing the mod-$2$ even-multiplicity conclusion, cf.\
\cite[Theorem~1.1]{Whi09}), completing the proof of
Theorem~\ref{collar:realization}.

\section{Free-boundary volume spectrum, counting contradiction, and non-empty boundary}\label{spectrum:sec}

We keep the good core $(N,\partial N,g)$, $U$, $S_1,\dots,S_q$, $A_0$,
$\varepsilon_0$ of Proposition~\ref{core:package} and the admissible
exhaustion parameters $c\downarrow 0$ of Theorem~\ref{exhaustion:package}.
Write $A_c$ for the largest $n$-area of a connected component of
$\operatorname{reg}\Gamma_c$.

\begin{lemma}\label{spectrum:area}
For each admissible $c$, $\operatorname{reg}\Gamma_c$ has finitely many
connected components, and there exists $a_0>0$ independent of $c$ such that
\[
 a_0 \le A_c \le A_0 + \varepsilon_0,
 \qquad
 |\Gamma_c| \le \sum_{j=1}^q |S_j| + q\varepsilon_0.
\]
\end{lemma}

\begin{proof}
The upper bounds follow directly from Theorem~\ref{exhaustion:package}(2)
(summing over the disjoint wall collars $N_\delta(S_j)$). Since
$\dim_{\mathcal H}(\operatorname{Sing}\Gamma_c)\le n-7$,
$\|\Gamma_c\|(\partial_0 U)=0$, and $\overline{\Gamma_c}\Subset U$ is
strictly disjoint from the old walls $\bigcup_{j=1}^q S_j$, each connected
component $\Lambda$ of $\operatorname{reg}\Gamma_c$, extended by zero to
all of $(N,\partial N,g)$, separately defines a free-boundary integral
varifold in $(N,\partial N,g)$ with generalized mean curvature of constant
norm $c$ across $\operatorname{Sing}\Gamma_c$ (by Step~0 of
Theorem~\ref{exhaustion:blps_c}).
Pick a point $x\in\Lambda$. Fix $r_0>0$ (depending only on $(\widehat N,g)$
and $c_0$) smaller than half the injectivity radius of the fixed smooth
closed ambient extension $(\widehat N,g)$ and half the normal collar
injectivity radius of $\partial N$. If
$\operatorname{spt}\|\Lambda\|\cap\partial N\cap B_{r_0/2}(x)=\emptyset$,
then extending $\Lambda$ by zero into the closed ambient extension
$(\widehat N,g)$ yields an interior integral $n$-varifold of bounded mean
curvature $|H|\le c_0$ in $B_{r_0/2}(x)\subset\widehat N$, so interior
monotonicity \cite{All72} centered at $x$ gives a uniform positive lower
bound on $\mathcal H^n(\Lambda\cap B_{r_0/2}(x))$ independent of $c\le c_0$.
Otherwise there exists a boundary contact point
$z\in\operatorname{spt}\|\Lambda\|\cap\partial N\cap B_{r_0/2}(x)$ (which
automatically lies in $\partial_0 U = U\cap\partial N$ since
$\overline{\Gamma_c}\Subset U$); by the two-center lower-density argument (Step~4 of
Theorem~\ref{exhaustion:blps_c}) applied to the bounded-mean-curvature
integral component varifold $\Lambda$ ($|H|\le c_0$), the density at $z$ is
positive and \cite[Proposition~3.17]{LPS26} yields a nonzero free-boundary
stationary integral tangent cone in $\mathbb R^{n+1}_+$; reflecting it
evenly across $\partial\mathbb R^{n+1}_+$ via \cite[Lemma~2.2]{LZ21b} gives
a nonzero stationary integral $n$-cone in $\mathbb R^{n+1}$ of vertex
density at least~$1$, hence $\Theta^n(\|\Lambda\|,z)\ge 1/2$, and the bounded-mean-curvature
boundary monotonicity formula (derived in Step~4 of
Theorem~\ref{exhaustion:blps_c}, cf.\ \cite[Theorem~3.4]{GLZ20}) centered at
$z$ on $B_{r_0}^{\mathrm F}(z)$ yields a uniform positive lower bound on
$\mathcal H^n(\Lambda\cap B_{r_0}^{\mathrm F}(z))$ independent of $c\le c_0$.
This proves both finiteness of regular components and $A_c\ge a_0$.
\end{proof}

Set $b_0(c) := 0$ and recall $b_p(c,T)$ and $b_p(c)$ from
Lemma~\ref{collar:products}.

\begin{proposition}[cf.\ {\cite[Lemma~3.7]{Wan24}}]\label{spectrum:bounds}
There is a constant $C$ independent of $p$ and $c$ such that
\[
 b_{p+1}(c) - b_p(c) \ge A_c \quad (p\ge 0),
 \qquad
 b_p(c) \le p A_c + C p^{1/(n+1)} \quad (p\ge 1).
\]
\end{proposition}

\begin{proof}
Work with the continuous product domains $P_i(T) = P_i\cup(G_i\times[0,T])$
of Lemma~\ref{collar:products}.

\smallskip
\noindent\emph{Upper estimate.}
By the free-boundary Weyl growth upper bound of
Liokumovich--Marques--Neves \cite[Theorem~1.1]{LMN18} (valid for compact
Riemannian manifolds with boundary in all dimensions $n+1\ge 2$, and
transferring to our zero relative homology component as noted in
Section~\ref{collar:selection_subsec}, since finiteness of
$H_n(N,\partial N;\mathbb Z_2)$ incurs at most a uniformly bounded additive
translation error), the fixed
compact manifold-with-boundary $(N,\partial N,g)$ admits a relative mod-$2$
$p$-sweepout of maximum mass at most $C_N p^{1/(n+1)}$. Restrict to the $p$-skeleton, pass to a connected
component still detecting the $p$-th cup power, lift to an odd-equivariant
volume-continuous family of finite-perimeter sets on the double cover of the
parameter complex, and choose an odd-equivariant map $v$ from this cover to
$S^p$. Put $P_v(s) := \sum_{j=0}^p v_j s^j$.

Fix $c,p,T$ and $\eta>0$. Using $\mathcal H^{n-1}(\operatorname{Sing}\Gamma_c)=0$
and coarea on $\operatorname{reg}\Gamma_c$, cover the compact set
$\operatorname{Sing}\Gamma_c$ by finitely many small open Fermi/geodesic
balls $B^{(1)},\dots,B^{(K)}$ whose radii are chosen successively and
generically by Sard's theorem so that every sphere $\partial^+ B^{(a)}$ and
every finite intersection of these spheres meets $\operatorname{reg}\Gamma_c$,
$\partial\operatorname{reg}\Gamma_c$, and the remaining spheres transversely,
with
\[
 \sum_{a=1}^K |\Gamma_c\cap\overline{B^{(a)}}| < \eta,
 \qquad
 \sum_{a=1}^K \mathcal H^{n-1}(\operatorname{reg}\Gamma_c\cap\partial^+ B^{(a)}) < \eta,
\]
and set $G := \bigcup_{a=1}^K B^{(a)}$ (so $|\Gamma_c\cap\overline G|<\eta$
and $\mathcal H^{n-1}(\operatorname{reg}\Gamma_c\cap\partial^+ G)<\eta$).
For each of the finitely many connected components $\Lambda$ of
$\operatorname{reg}\Gamma_c$, put $D_\Lambda := \Lambda\setminus G$ (a
compact regular piece with corners, possibly empty or disconnected).
Because $\operatorname{Sing}\Gamma_c$ lies inside the open union $G$, the
union $\bigcup_\Lambda D_\Lambda = \Gamma_c\setminus G$ is compactly
contained in $\operatorname{reg}\Gamma_c$. For all sufficiently large $i$,
the smooth inward graph map $F_i$ onto the shifted level set
$\{u_0=\sigma_i\}\cap N\subset G_i$ on a slightly larger compact
regular patch strictly avoiding $\operatorname{Sing}\Gamma_c$ (from the
smoothing construction above, preserving
the genuine free boundary $\partial\operatorname{reg}\Gamma_c$ and
converging in $C^\infty$ to the identity) carries the pieces $D_\Lambda$
diffeomorphically onto pairwise disjoint compact smooth pieces with corners
$H_{i,\Lambda} := F_i(D_\Lambda)\subset G_i$. Set
$R_i := G_i\setminus\bigcup_\Lambda H_{i,\Lambda}$. Since
$|H_{i,\Lambda}| = |D_\Lambda| + o_i(1)\le A_c + o_i(1)$ and
$|G_i|\to|\Gamma_c|$, we have
$|R_i| = |G_i| - \sum_\Lambda |H_{i,\Lambda}| = |\Gamma_c\cap G| + o_i(1) < 2\eta$
for all sufficiently large $i$ (without relating $R_i$ to the fixed
ambient balls or claiming full-sphere convergence of $G_i\cap\partial^+ B^{(a)}$).
Every charged cut interface of the partition $\{H_{i,\Lambda}\}_\Lambda\cup\{R_i\}$
of $G_i$ is contained in the smooth $F_i$-image of an \emph{exposed} face
$D_\Lambda\cap\partial^+ B^{(a)}$ (compact and strictly away from
$\operatorname{Sing}\Gamma_c$), while lower-dimensional corner intersections
have zero $\mathcal H^{n-1}$-measure and the genuine free boundary
$\partial_0 G_i$ carries zero relative cost; hence the total
$(n-1)$-measure of the charged cut interfaces is at most
$(1+o_i(1))\sum_{a=1}^K\sum_\Lambda\mathcal H^{n-1}(D_\Lambda\cap\partial^+ B^{(a)})
\le(1+o_i(1))\sum_{a=1}^K\mathcal H^{n-1}(\operatorname{reg}\Gamma_c\cap\partial^+ B^{(a)})\le 2\eta$
for all sufficiently large $i$. Restrict the lifted ambient
family from $N$ to the core $P_i$. On the product end $G_i\times[0,T]$,
assign disjoint height shifts $\tau$ to each image $H_{i,\Lambda}$
and one extra shift to $R_i$, setting the filling on each piece to
$\{P_v(s+\tau)<0\}$. Because the shifted intervals $[0,T]+\tau$ are pairwise
disjoint, $P_v$ has at most $p$ roots across all of them combined, so the
horizontal slices have total area at most $p A_c + 2p\eta + o_i(1)$. Vertical
interfaces over the exposed-face images cost at most $2T\eta$, the seam at $s=0$
costs at most $|G_i|$, and both $\partial_0 P_i(T)$ and $G_i\times\{T\}$
carry zero relative boundary cost. Volume continuity (hence flat
continuity), no concentration of mass, and cohomological detection of the
$p$-th cup power $\lambda^p$ for this set-valued gluing follow verbatim as
in Lemma~\ref{collar:products} (since the ambient sweepout and the
polynomial slices are odd-equivariant and $L^1$-continuous on the same
double cover, and all gluing interfaces and coordinate slices have uniformly
$O(\rho^n)$ mass in small balls). Letting $i\to\infty$, then $\eta\downarrow 0$
(using Lemma~\ref{spectrum:area} to bound the seam $|\Gamma_c|$ uniformly
in $c$), and finally $T\to\infty$ gives $b_p(c)\le p A_c + C p^{1/(n+1)}$.

\smallskip
\noindent\emph{Lower estimate.}
Fix a compact connected smooth subdomain $D'\subset\operatorname{reg}\Gamma_c$
(a smooth manifold-with-corners whose intrinsic boundary decomposes into its
free-boundary face
$\partial_0 D' := D'\cap\partial\operatorname{reg}\Gamma_c\subset\partial_0 U$,
which may be empty, and its interior cut boundary
$\partial_{\mathrm{int}} D' := \overline{\partial D'\setminus\partial_0 D'}$,
meeting transversely along $\partial_0 D'\cap\partial_{\mathrm{int}} D'$ if
both are nonempty).
For large $i$, the smooth inward shift $\{u_0=\sigma_i\}$ carries $(D',\partial_0 D')$
diffeomorphically onto a compact connected smooth subdomain
$(D'_i,\partial_0 D'_i)\subset(G_i,\partial_0 G_i)$ converging smoothly in
$C^\infty$ to $(D',\partial_0 D')$ (hence $(1+o_i(1))$-bilipschitz to $D'$,
with $|D'_i|\to|D'|$, and with $D'_i\setminus\partial_0 D'_i\subset\operatorname{int}(U)$
completely detached from $K_{\mathrm{tan}}$). Inside $P_i(T+2+T')$, the two compact regions $P_i(T)$ and
$R_i := D'_i\times[T+1,T+1+T']$ are strictly disjoint (separated by the
buffer cylinder $G_i\times(T,T+1)$ of length $1$, and both separated from
the terminal corner $\partial_0 G_i\times\{T+2+T'\}$ by distance $\ge 1$).
Let $J(D'_i,T')$ be the infimum of relative perimeters of half-volume
subsets of $R_i$ inside the relative interior
$\operatorname{int}_{\mathrm{rel}}(R_i) := (D'_i\setminus\partial_{\mathrm{int}} D'_i)\times(T+1,T+1+T')$;
note that the ambient boundary face $\partial_0 D'_i\times[T+1,T+1+T']$ lies
in $\partial_0 P_i(T+2+T')$ and is therefore free in both $R_i$ and
$P_i(T+2+T')$. We prove the Lusternik--Schnirelmann lower bound
\begin{equation}\label{spectrum:ls}
 \omega_{p+1}\bigl(P_i(T+2+T')\bigr)
 \ge \omega_p\bigl(P_i(T)\bigr) + J(D'_i,T')
 \qquad (p\ge 1),
\end{equation}
and $\omega_1(P_i(T+2+T'))\ge J(D'_i,T')$ for $p=0$, directly in our
codimension-one mod-$2$ phase framework (without applying the Euclidean
Lipschitz-domain restriction lemma \cite[Lemma~2.15]{LMN18} to joined
domains with corners). Smoothly round the far-end corner
$\partial_0 G_i\times\{T+2+T'\}$ inside a $\delta$-neighborhood
($\delta\in(0,1/4)$) to obtain a smooth compact manifold-with-boundary
$\widetilde P_i(T+2+T')\subset P_i(T+2+T')$ containing both disjoint compact
subdomains $P_i(T)$ and $R_i$ in its unrounded portion, and approximate the
continuous joined metric $g_{\mathrm{join}}$ uniformly by smooth metrics
$g_\varepsilon$ on $\widetilde P_i(T+2+T')$ with
$(1-\varepsilon)g_{\mathrm{join}}\le g_\varepsilon\le(1+\varepsilon)g_{\mathrm{join}}$
and $g_\varepsilon\equiv g_{\mathrm{join}}$ identically on $R_i$ (where
$g_{\mathrm{join}} = ds^2 + g|_{G_i}$ is already smooth, staying at
distance $\ge 1$ from the seam $s=0$), so the half-volume relative-perimeter
infimum on $(R_i,g_\varepsilon)$ is literally $J_{g_\varepsilon}(D'_i,T') = J(D'_i,T')$. Suppose for contradiction that for some
$\Delta>0$,
\[
 \omega_{p+1}\bigl(\widetilde P_i(T+2+T'),g_\varepsilon\bigr)
 \le \omega_p\bigl(P_i(T),g_\varepsilon\bigr) + J_{g_\varepsilon}(D'_i,T') - \Delta
\]
(for $p=0$, set $\omega_0=0$ throughout these inequalities).
By discretization and interpolation
(Section~\ref{collar:selection_subsec}, cf.\ \cite[Corollary~2.13]{LMN18}),
choose a mass-norm-continuous (hence $\mathbf F_{g_\varepsilon}$-continuous,
scalar-mass-continuous, and weak-Radon-continuous) relative $(p+1)$-sweepout
$\Phi: X\to\mathcal Z_n(\widetilde P_i(T+2+T'),\partial;\mathbb Z_2)$
realized by an odd-equivariant volume-continuous phase family
$E: \widetilde X\to\mathcal C(\widetilde P_i(T+2+T'))$ on the double cover
$\widetilde X\to X$ with $\lambda_X^{p+1}\neq 0$ and
$\sup_{x\in X}\mathbf M_{g_\varepsilon}(\Phi(x))
 < \omega_p(P_i(T),g_\varepsilon) + J_{g_\varepsilon}(D'_i,T') - \frac{2}{3}\Delta$.
Because $P_i(T)$ and $R_i$ are disjoint compact subsets of
$\widetilde P_i(T+2+T')$, we have
$\|\Phi(x)\|_{g_\varepsilon}(P_i(T)) + \|\Phi(x)\|_{g_\varepsilon}(R_i)\le\mathbf M_{g_\varepsilon}(\Phi(x))$
for every $x\in X$, and weak Radon continuity of $x\mapsto\|\Phi(x)\|_{g_\varepsilon}$
makes both maps $x\mapsto\|\Phi(x)\|_{g_\varepsilon}(P_i(T))$ and
$x\mapsto\|\Phi(x)\|_{g_\varepsilon}(R_i)$ upper semicontinuous on $X$.
Hence the two sublevel sets with positive slack,
\begin{align*}
 O_1 &:= \bigl\{x\in X : \|\Phi(x)\|_{g_\varepsilon}(P_i(T)) < \omega_p(P_i(T),g_\varepsilon) - \Delta/3\bigr\},\\
 O_2 &:= \bigl\{x\in X : \|\Phi(x)\|_{g_\varepsilon}(R_i) < J_{g_\varepsilon}(D'_i,T') - \Delta/3\bigr\},
\end{align*}
are \emph{open} and cover compact $X$ (if $x\notin O_1\cup O_2$, summing
contradicts the upper bound on $\mathbf M_{g_\varepsilon}(\Phi(x))$).
For $p=0$ the first threshold is negative, so we take
$O_1=X_1=\varnothing$ and $O_2=X_2=X$. For $p\ge1$, pass to a sufficiently
fine cubical subdivision of $X$ and cover $X$ by closed subcomplexes
$X_1\subset O_1$ and $X_2\subset O_2$. In this latter case restrict the
phases over $X_1$ to $P_i(T)$. The resulting odd-equivariant family is
volume-continuous and has no concentration of mass. Each relative perimeter
is at most $\|\Phi(x)\|_{g_\varepsilon}(P_i(T))$, so the maximum is strictly
below $\omega_p(P_i(T),g_\varepsilon)$. By definition of $\omega_p$ this
forces $\lambda_X^p|_{X_1}=0\in H^p(X_1;\mathbb Z_2)$.

For every $p\ge0$, restricting the phases over $X_2$ to $R_i$ gives
$\operatorname{Per}_{g_\varepsilon}(E(\tilde x)\cap R_i;\operatorname{int}_{\mathrm{rel}}(R_i))\le\|\Phi(x)\|_{g_\varepsilon}(R_i) < J_{g_\varepsilon}(D'_i,T')$,
so $|E(\tilde x)\cap R_i|_{g_\varepsilon}\neq \frac{1}{2}|R_i|_{g_\varepsilon}$
everywhere on $\widetilde X_2$; selecting the unique lift $\tilde x\in\widetilde X_2$
with $|E(\tilde x)\cap R_i|_{g_\varepsilon}<\frac{1}{2}|R_i|_{g_\varepsilon}$
produces a continuous section of $\widetilde X_2\to X_2$, forcing
$\lambda_X|_{X_2}=0\in H^1(X_2;\mathbb Z_2)$. For $p=0$ this already
contradicts $\lambda_X\neq 0$ since $X_2=X$. For $p\ge1$ the exact sequence
of pairs and the relative cup product on $(X; X_1, X_2)$ give
$\lambda_X^{p+1}=\lambda_X^p\smile\lambda_X = 0$ on $X=X_1\cup X_2$,
again a contradiction. Thus
$\omega_{p+1}(\widetilde P_i(T+2+T'),g_\varepsilon)\ge\omega_p(P_i(T),g_\varepsilon)+J_{g_\varepsilon}(D'_i,T')$;
letting $\varepsilon\downarrow 0$ and using domain monotonicity
$\widetilde P_i(T+2+T')\subset P_i(T+2+T')$ yields \eqref{spectrum:ls}
and the stated first-width bound. Because $(D'_i,\partial_0 D'_i)\to(D',\partial_0 D')$ smoothly via
$(1+o_i(1))$-bilipschitz diffeomorphisms $F_i:R_i\to R$ (with Jacobian
$1+o_i(1)$), we have $J(D'_i,T')\to J(D',T')$ as $i\to\infty$: indeed, for
$\limsup_i J(D'_i,T')\le J(D',T')$, given any half-volume competitor
$E\subset R$ near $J(D',T')$, picking a reduced-boundary point
$z\in\partial^* E\cap\operatorname{int}R$ and a local compactly supported
flow $\psi_\tau$ changing $|E|$ with nonzero speed, pulling back
$\psi_{\tau_i}(E)$ by $F_i$ for $\tau_i = o_i(1)$ restores exact half-volume
in $R_i$ at $o_i(1)$ perimeter cost; for $\liminf_i J(D'_i,T')\ge J(D',T')$,
pushing forward nearly minimizing half-volume sets $E_i\subset R_i$ by
$F_i$ and applying $\mathrm{BV}$ compactness in $R$ yields an $L^1$-limit
$E\subset R$ of exact half-volume $|R|/2$ and perimeter at most
$\liminf_i (1+o_i(1))\operatorname{Per}(E_i;R_i) = \liminf_i J(D'_i,T')$.

Testing with the horizontal half-cylinder $D'\times[T+1,T+1+T'/2]$ gives the
upper bound $J(D',T')\le |D'|$, so to bound $J(D',T')$ from below we need
only consider half-volume competitors $E\subset R := D'\times[T+1,T+1+T']$
satisfying $\operatorname{Per}(E;\operatorname{int}_{\mathrm{rel}}(R))\le 2|D'|$,
where $\operatorname{int}_{\mathrm{rel}}(R) := (D'\setminus\partial_{\mathrm{int}} D')\times(T+1,T+1+T')$.
For any such competitor,
slicing in $s\in(T+1,T+1+T')$ bounds the total variation of the
cross-sectional area $a(s) := \mathcal H^n(E_s)$ by
$\operatorname{Per}(E;\operatorname{int}_{\mathrm{rel}}(R))$
(testing with vertical fields $\chi(x)\phi(s)\partial_s$ supported away from
$\partial_{\mathrm{int}} D'$---note $\partial_s$ is tangent to
$\partial_0 D'\times[T+1,T+1+T']$), and the coarea integral
$\int_{T+1}^{T+1+T'}\operatorname{Per}(E_s; D'\setminus\partial_{\mathrm{int}} D')\,ds$
by $\operatorname{Per}(E;\operatorname{int}_{\mathrm{rel}}(R))\le 2|D'|$.
By the relative isoperimetric inequality on the fixed connected compact
subdomain $D'$ (smooth up to its transverse corners), for any $\eta\in(0,|D'|/2)$ the set of heights
with $a(s)\in[\eta,|D'|-\eta]$ has length bounded independently of $T'$.
For large $T'$, the half-volume constraint forces heights with $a(s)<\eta$
and heights with $a(s)>|D'|-\eta$, so
$\operatorname{Per}(E;\operatorname{int}_{\mathrm{rel}}(R))\ge |D'|-2\eta$.
Letting $T'\to\infty$ and $\eta\downarrow 0$ gives
$\lim_{T'\to\infty} J(D',T') = |D'|$. Passing to $i\to\infty$, $T'\to\infty$,
and $T\to\infty$ in both bounds and exhausting the largest connected
component of $\operatorname{reg}\Gamma_c$ by compact connected smooth
subdomains $D'$ yields $b_1(c)\ge A_c$ and
$b_{p+1}(c)-b_p(c)\ge A_c$ for $p\ge1$.
\end{proof}

\subsection{End of the proof of Theorem~\ref{main}}

Pass along the admissible sequence $c\downarrow 0$ to a common subsequence
along which $A_c\to A_*$ and $b_p(c)\to w_p$ for every integer $p\ge 1$.
By Lemma~\ref{spectrum:area} and Proposition~\ref{spectrum:bounds},
\[
 0 < a_0 \le A_* \le A_0 + \varepsilon_0,
 \qquad
 w_1 \ge A_*, \quad w_{p+1}-w_p \ge A_*, \quad w_p \le p A_* + C p^{1/(n+1)}.
\]
By Theorem~\ref{collar:realization} and Lemma~\ref{core:decompose}, each
$w_p$ is realized as a positive integer linear combination of areas of
disjoint interior walls in $U$, with even coefficients on one-sided walls.
By the Frankel intersection property of the good core
(Proposition~\ref{core:package}), any two interior walls in $U$ intersect,
so each $w_p$ is realized by a single interior wall $\Sigma_i$ ($1\le i\le R$,
where $R$ is the finite number of interior walls in $U$; note $R\ge 1$
since $w_1\ge A_*>0$), with multiplicity
a positive integer multiple of $d_i\in\{1,2\}$ ($d_i=2$ if $\Sigma_i$ is
one-sided). Moreover, Proposition~\ref{core:package} guarantees
$d_i|\Sigma_i| > A_0 + 4\varepsilon_0 > A_0 + \varepsilon_0 \ge A_*$.
Setting $u_p := w_p/A_*$ and $\alpha_i := d_i|\Sigma_i|/A_* > 1$, we have
\[
 u_p \in \bigcup_{i=1}^R \alpha_i\mathbb N_{>0},
 \qquad u_{p+1}-u_p \ge 1,
 \qquad \lim_{p\to\infty}\frac{u_p}{p} = 1,
\]
which yields the counting contradiction of Song \cite{Son23}.

For completeness, this contradiction follows directly from uniform recurrence
on the torus $\prod_{i=1}^R (\mathbb R/\alpha_i\mathbb Z)$: pick $\eta>0$
with $\min_i\alpha_i > 1+4\eta$. Because the closure of the diagonal flow
$t\mapsto (t\bmod \alpha_i)_{i=1}^R$ is compact, the return times $t$ lying
within $\eta$ of all lattices $\alpha_i\mathbb Z$ simultaneously have
uniformly bounded gaps. At every such return $t$, the interval
$(t+\eta, t+1+3\eta)$ meets none of the lattices $\alpha_i\mathbb Z$. Hence
for large $L := u_p - u_1$, $[u_1,u_p]$ contains at least $c_1 L$ pairwise
disjoint empty intervals of length $1+2\eta$. Every gap $[u_k,u_{k+1}]$
containing $j\ge 1$ of these intervals has length at least
$j(1+2\eta)\ge 1+2j\eta$, so summing over $k=1,\dots,p-1$ yields
$L\ge (p-1) + 2\eta c_1 L$, contradicting $L/p\to 1$ as $p\to\infty$.
This contradicts the finiteness assumption and establishes Theorem~\ref{main}.

\subsection{Non-empty boundary under nonnegative Ricci curvature and strictly mean-convex boundary}

As in \cite[Appendix~D.2]{BLPS26}, when $(M^{n+1},\partial M,g)$ is
connected with nonempty boundary, nonnegative Ricci curvature, and strictly
mean-convex boundary, no component of our infinite family can be a closed
interior hypersurface or touch $\partial M$ at an interior point. For any
wall $\Sigma$ of Theorem~\ref{main}, we define its free boundary to be the
closure $\partial\Sigma := \overline{\operatorname{reg}_b(\Sigma)}\subset\partial M$.

\begin{proof}[Proof of Corollary~\ref{main:nonempty}]
Let $\Sigma$ be a nonempty connected closed support with the properties listed in
Theorem~\ref{main}: optimal regularity, geometric minimality~(W1)
($H_{\Sigma}\equiv 0$ on $\operatorname{reg}_i(\Sigma)$ and orthogonal
contact along $\operatorname{reg}_b(\Sigma)$), and local full scalar
stability~(W2). Theorem~\ref{main} provides infinitely many of them. By compactness of $\partial M$,
$H_{\partial M}\ge c_{\partial M} > 0$.

First, we rule out interior touching with $\partial M$:
$(\Sigma\setminus\partial\Sigma)\cap\partial M = \emptyset$. Indeed, any
regular interior touching point $x\in\operatorname{reg}_i(\Sigma)\cap\partial M$
is impossible by the smooth strong maximum principle because
$H_{\partial M}(x) \ge c_{\partial M} > 0 = H_\Sigma(x)$ by~(W1), and any singular
interior touching point $x\in(\Sigma\setminus\partial\Sigma)\cap\partial M$
is impossible by Lemma~\ref{core:notouchsing} (a purely local result
independent of the standing finiteness hypothesis of Section~\ref{core:sec},
using White's stationary integral splitting \cite[Theorem~4(2)]{Whi10} on
tangent cones and \cite[Theorem~1.12(ii)]{BLPS26}, cf.\
\cite[Remark~1.5]{BLPS26}).
Thus $\Sigma$ is properly embedded in $(M,\partial M)$ in the
optimal-regularity sense (allowing boundary singularities in $\partial\Sigma$
of Hausdorff dimension at most $D-8$).

Second, suppose for contradiction that $\partial\Sigma = \emptyset$. By the
previous paragraph, $\Sigma\cap\partial M = \emptyset$, so
$\operatorname{dist}_g(\Sigma,\partial M) > 0$. Choose $x\in\Sigma$
minimizing $d_{\partial M} := \operatorname{dist}_g(\cdot,\partial M)$ on
$\Sigma$. By the strict upper-barrier construction in the proof of
\cite[Lemma~D.1, p.~59]{BLPS26} (adapting the distance-perturbation argument
in the proof of \cite[Lemma~2.2]{CF18} together with the Laplacian
comparison of \cite[Lemma~2.1]{CF18}, using $\operatorname{Ric}_g\ge 0$ and
$H_{\partial M}\ge c_{\partial M}$), there exist a
neighborhood $W$ of $x$ in $\operatorname{int}M$ and a smooth upper barrier
function $u:W\to\mathbb R$ for $d_{\partial M}$ satisfying
$u(x)=d_{\partial M}(x)$, $|\nabla^g u|\equiv 1$, and
$\Delta_g u(x)\le -c_{\partial M}/2 < 0$. Then $\Sigma\cap W$ lies on the side
$\{u\ge u(x)\}$ of the smooth hypersurface $S = \{u=u(x)\}$ and touches $S$
at $x$, while $S$ has mean curvature $H_S(x) = -\Delta_g u(x)\ge c_{\partial M}/2 > 0$
pointing into $\{u\ge u(x)\}$, contradicting White's varifold maximum
principle \cite[Theorem~4(1)]{Whi10}.
Hence $\partial\Sigma\neq\emptyset$.
\end{proof}

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author assumes full responsibility for the correctness of this manuscript.

\end{document}